\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Convergent subsequences of diagonal Pade approximants in the unit disk}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\DD}{\mathbb D}
\newcommand{\Ai}{\operatorname{Ai}}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spr}{spr}
\DeclareMathOperator{\capa}{cap}

\title[Subsequences of diagonal Pad\'e approximants]{Convergent subsequences of diagonal\\ Pad\'e approximants in the unit disk}

\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}

\date{December 20, 2026}

\begin{document}
\begin{abstract}
We study subsequences of the diagonal Pad\'e approximants of functions meromorphic in the unit disk.
We construct a function $f$ analytic in the unit disk such that, for every finite list of diagonal subsequences, some point of the disk has no member of the list converging to $f$ there.
This disproves the open-disk form of Baker's patchwork conjecture, stated by Lubinsky as Conjecture~3.9 of his survey.
The same holds with any prescribed finite or infinite number of poles.
We construct a real power series, holomorphic on a neighborhood of the closed unit disk, whose diagonal Pad\'e approximants have at least $n/8192$ poles, counted with multiplicity, in a fixed compact subset of the disk at every large degree $n$.
The error is at least $(8/5)^{n/8192}$ minus a constant on a set of area bounded below.
Hence no subsequence of the diagonal converges in capacity on every compact subset of the disk.
This disproves Conjecture~6.12 of Aptekarev, Buslaev, Mart\'inez-Finkelshtein and Suetin, which goes back to Stahl.
For its subseries the full diagonal converges in capacity exactly when finitely many blocks are kept, and for computable Taylor coefficients the existence of a subsequence converging in capacity on every compact subset of the disk is a $\Pi^0_2$-complete question.
In the other direction, every germ analytic at the origin has one diagonal subsequence that converges in planar measure on a fixed disk about the origin, with error threshold $e^{-n}$.
This proves Lubinsky's Conjecture~3.10, which asks for convergence in measure or in capacity on some disk about the origin.
For a function meromorphic in the disk and regular at the origin, every point of the disk of radius $1/44$ has its own convergent subsequence.
For every function meromorphic in the plane and regular at the origin, one sequence of pairs of consecutive approximants has smaller chordal error tending to zero locally uniformly, faster than any geometric rate.
For a function meromorphic in the disk and regular at the origin, the existence of a subsequence that converges in capacity on every compact subset of the disk is equivalent to an asymptotic condition on numbers computed from finite Taylor jets. No bounded jet decides it.
For the Rogers--Ramanujan continued fraction $H_q$ with $q=e^{2\pi i\theta}$ and $\theta$ irrational, every reflection in a line through the origin misses infinitely many poles.
So no diagonal subsequence converges uniformly on compact subsets of the disk off the poles.
For each angle the centered disks that admit such a subsequence are exactly those of radius at most $s_*(\theta)<1$.
We give a formula for $s_*(\theta)$ in terms of the angle alone, and $1/4$ is the largest radius that works for all angles.
These statements rest on a general theorem for continued fractions whose coefficients tend to an irrational rotation.
The results of version 1 on geometrically receding poles, Pad\'e heights and slowly receding grids now appear, with extensions, in three companion papers (Hexagon 2612.05575, 2612.05580 and 2612.05574).
\end{abstract}
\maketitle

\section{Introduction}\label{se:intro}

Let $F(z)=\sum_{k\ge0}u_kz^k$ be a power series.
The Pad\'e approximant of type $[m/r]$ is the rational function $P/Q$ with $\deg P\le m$, $\deg Q\le r$, $Q\not\equiv0$ and $QF-P=O(z^{m+r+1})$.
It is unique as a rational function.
We write $[m/r]_F=P/Q$ and call $[n/n]_F$ the diagonal approximants.
A pole of $P/Q$ is counted after common factors are cancelled.
This paper asks when a subsequence of the diagonal converges to a function meromorphic in the unit disk, and in which sense.
The result on convergence in measure near the origin holds for every germ analytic there.
The examples have a circle or two circles as natural boundary, and the poles of the Rogers--Ramanujan continued fraction accumulate on the unit circle.

\subsection{The results}\label{su:results}

Write $\DD=\{|z|<1\}$ and $\T=\partial\DD$.
A subsequence of the diagonal is a Baker--Gammel--Wills subsequence, or BGW subsequence, on an open set $\Omega$ if it converges uniformly on every compact subset of $\Omega$ that contains no pole of the target.
Baker, Gammel and Wills conjectured that every function meromorphic in $\DD$ and regular at the origin has a BGW subsequence on $\DD$~\cite{BGW}.
Lubinsky disproved this with the Rogers--Ramanujan continued fraction at one angle~\cite{Lubinsky03}.
Buslaev gave an algebraic counterexample~\cite{Buslaev02}.
A weaker form asks only for convergence in logarithmic capacity.
Aptekarev, Buslaev, Mart\'inez-Finkelshtein and Suetin stated this form as Conjecture~6.12 of~\cite{ABMS}: one diagonal subsequence should converge in capacity on every compact subset of $\DD$.
The question goes back to Stahl, see~\cite[Section~8]{Lubinsky03}.

\medskip
\noindent\textbf{Finite lists.}
Baker observed that two subsequences repair the classical counterexamples, and conjectured that finitely many subsequences always suffice~\cite{Baker03,Baker05}.
His formulation concerns the closed unit disk.
Lubinsky stated the open-disk form as Conjecture~3.9 of~\cite{Lubinsky18}: for $f$ analytic in $\DD$ except for finitely many poles, none at the origin, there should be finitely many diagonal subsequences such that at every regular point of $\DD$ one of them converges to $f$.
Theorem~\ref{th:finite} disproves this conjecture, already for functions analytic in $\DD$.
For each $p\in\{0,1,2,\dots\}\cup\{\infty\}$ it constructs $f_p$ with exactly $p$ poles and points $z_k\in\DD$ such that, for every $K\ge10$ and every large $n$, at most one of $z_K,\dots,z_{2K}$ has error at most one.
So every finite list fails at some regular point, and no bound on the length of the list in terms of the number of poles holds.

\medskip
\noindent\textbf{The capacity conjecture.}
Theorem~\ref{th:C} constructs a real power series $f$, holomorphic in a disk of radius larger than one, with the following property.
There are a compact set $K\subset\DD$ and constants $c>0$ and $C_0$ such that, for every large $n$, the approximant $[n/n]_f$ has at least $n/8192$ poles in $K$, counted with multiplicity, and
\[
\operatorname{area}\bigl\{z\in K:\ |[n/n]_f(z)-f(z)|\ge(8/5)^{n/8192}-C_0\bigr\}\ge c .
\]
The same holds for $f(z)+e^{1+z}$, for which every diagonal entry has full degree and exact contact.
Corollary~\ref{co:C} draws the consequence: no subsequence converges in capacity, or in planar measure, on $K$.
This disproves Conjecture~6.12 of~\cite{ABMS}, and it answers the whole-disk part of Lubinsky's Problem~8.2(I) in~\cite{Lubinsky03} in the negative.
Theorem~\ref{th:D} classifies the subseries of $f$.
Two subseries with the same natural boundary, the same two circles, have opposite answers.
So no criterion that depends only on the singular set or the domain of continuation can decide the question.
Theorem~\ref{th:Dw} extends this classification to complex weights on the blocks with each nonzero $w_i$ satisfying $(3/4)^{m_i}\le|w_i|\le1$ and a background meromorphic in the plane, and decides the full diagonal: it converges in capacity on every compact subset of $\DD$ exactly when only finitely many blocks are kept.
Theorem~\ref{th:cat} shows that success is generic in the sense of Baire category, while failure is dense.

\medskip
\noindent\textbf{A finite-jet criterion.}
The question can nevertheless be decided from the Taylor coefficients.
For $f$ meromorphic in $\DD$ and analytic at the origin, Proposition~\ref{pr:A} attaches to each index $n$ and each $k\ge2$ a number $\sigma_{n,k}\in[0,1]$ that depends only on the Taylor coefficients of $f$ of order at most $2n$, and it combines them into one number $\sigma_n$.
For fixed $n$ and $k$ the test $\sigma_{n,k}\ge s$ is the solvability of a finite system of polynomial inequalities.
A diagonal subsequence converges in capacity on every compact subset of $\DD$ exactly when $\liminf_n\sigma_n=0$.
The answer is the same if only indices with normalized full contact are admitted.
Remark~\ref{re:jet-asymp} shows that the criterion is necessarily asymptotic: no bounded initial jet decides the question.
Proposition~\ref{pr:Pi2} shows that its logical form is optimal: for germs given by programs computing exact rational coefficients, the existence of a convergent subsequence is $\Pi^0_2$-complete, even within the subseries of Theorem~\ref{th:D}.

\medskip
\noindent\textbf{Smaller disks.}
In his survey~\cite[Conjecture~3.10]{Lubinsky18} Lubinsky conjectured that every function meromorphic in $\DD$ and analytic at the origin has one diagonal subsequence that converges in measure or in capacity on some disk about the origin.
Theorem~\ref{th:F} proves this conjecture for every germ analytic at the origin.
There are $s>0$ and indices $n_\nu\to\infty$, each with normalized full contact, such that the set of $|z|\le s$ with $|[n_\nu/n_\nu]_f(z)-f(z)|\ge e^{-n_\nu}$ has area tending to zero.
The same subsequence converges almost everywhere on that disk.
Theorem~\ref{th:G} shows that every point of $|z|<1/44$ has its own convergent subsequence, which answers Lubinsky's Problem~8.2(II) on that disk.
Theorem~\ref{th:Gopen} gives two fixed subsequences, one converging in area and one locally uniformly, on two open sets whose union is dense among the regular points of that disk.
Theorem~\ref{th:hankel} gives one subsequence converging in capacity on every compact subset of $\DD$, and pointwise selection in all of $\DD$, when the inverses of the Hankel matrices of the Taylor coefficients grow subexponentially along a subsequence.
Theorem~\ref{th:cesaro} gives one subsequence converging uniformly near the origin when the pole counts near the origin have a finite lower Ces\`aro mean, and Theorem~\ref{th:dyadic} gives it for every series $\alpha+\sum_ja_jz^{2^j}$ analytic in $\DD$, with every radius below $1/2$.
For the examples of Theorem~\ref{th:C}, Theorem~\ref{th:H} gives two subsequences on open sets that cover $\DD$, with local uniform convergence for $f$ and local convergence in capacity for $f+e^{1+z}$.
The stronger form with capacity on one fixed disk remains open in general.
It is the second part of Lubinsky's Problem~8.2(I) in~\cite{Lubinsky03}, which asks for convergence in capacity on some disk about the origin, and it is Problem~\ref{op:capdisk} of Section~\ref{se:open}.
After the normalization of Section~\ref{se:smalldisks}, Theorem~\ref{th:F2} gives convergence in capacity along the full diagonal if $|W_{i,i+1}|^{1/i}\to0$.
Theorem~\ref{th:K} settles it under hypotheses on the weak limits of the empirical zero distributions of the normalized homogeneous denominators.
Theorem~\ref{th:J} gives a necessary condition for failure on every disk about the origin.
By Proposition~\ref{k:pr-cutoff} it suffices to find one disk and one subsequence along which the exceptional set at one fixed threshold has capacity tending to zero.
For every germ analytic at zero, after the normalization of Section~\ref{se:smalldisks}, Theorem~\ref{th:K1} gives the following shrinking-disk bound: for each sufficiently large fixed $X$, infinitely many $i$ have an exceptional set at threshold $e^{-i}$ of capacity at most $\exp(-X^3/100000)$ on $|z|\le e^{-X}/2$.
Subsection~\ref{su:capwhich} lists which forms of the question are decided.

\medskip
\noindent\textbf{Consecutive pairs.}
For functions meromorphic in the plane and regular at the origin, Theorem~\ref{th:G1} gives one sequence of disjoint pairs of consecutive indices $\{n_k,n_k+1\}$ such that the $n_k$-th root of the smaller chordal error tends to zero uniformly on compact subsets of $\C$.
On compact sets of regular points the same holds for the absolute error.
Lubinsky proved this for entire functions whose best rational approximation errors decay faster than a stated rate, which includes all entire functions of finite order, and he remarked that he believed it for all entire functions~\cite[Theorem~1.1]{LubinskyPatchwork}.
Theorem~\ref{th:G1} proves this for every entire function, and in the chordal metric for every function meromorphic in $\C$.
A minimum over pairs does not make either fixed sequence of members converge.
So Theorem~\ref{th:G1} gives neither the finite list of fixed subsequences in Lubinsky's Conjecture~3.9 nor the single subsequence in his Conjecture~3.11~\cite{Lubinsky18}.
For the latter, Proposition~\ref{k:pr-plane} reduces the question to the poles of the entries on compact sets of regular points, and answers it for functions with finitely many poles whose numerator satisfies $\liminf_{Y\to\infty}Y^{-3}\log^+\max_{|z|=e^Y}|a|=0$.
This condition contains the coefficient condition $\limsup|a_n|^{1/n^2}<1$ under which Lubinsky proved the existence of such a subsequence for entire functions~\cite{Lubinsky96,LubinskyBGW}.

\medskip
\noindent\textbf{The Rogers--Ramanujan angles.}
Let $q=e^{2\pi i\theta}$ with $\theta$ irrational, and let
\[
H_q(z)=1+\cfrac{qz}{1+\cfrac{q^2z}{1+\cfrac{q^3z}{1+\cdots}}}
\]
be the Rogers--Ramanujan continued fraction.
It is meromorphic in $\DD$ at every irrational angle~\cite{Buslaev03}, also when the Rogers--Ramanujan series $G_q$ has radius of convergence zero.
Let $\mathcal P_q$ be its pole set and let $s_*(\theta)$ be the supremum of the radii $s$ for which a BGW subsequence exists on $D_s=\{|z|<s\}$.
The selection theorem, Theorem~\ref{th:R2}, says that a BGW subsequence of $H_q$ exists on $D_s$ exactly when a reflection in a line through the origin maps the poles of $H_q$ in $D_s$ onto themselves.
\begin{itemize}
\item For every irrational $\theta$ and every $b\in\T$ the set $\mathcal P_q\setminus b\overline{\mathcal P_q}$ is infinite.
So every reflection in a line through the origin misses infinitely many poles, and $H_q$ has no BGW subsequence on $\DD$ (Theorem~\ref{th:16}).
This extends Lubinsky's counterexample to every irrational angle, and the proof uses no numerical computation.
\item The disks $D_s$ that admit a BGW subsequence are exactly those with $0<s\le s_*(\theta)$, and $s_*(\theta)<1$ (Theorem~\ref{th:16}).
Theorem~\ref{th:formula} expresses $s_*(\theta)$ as a limit of explicit quantities that depend only on the angle, and Theorem~\ref{g:th:sv} gives a second formula through singular values of Hankel matrices and a finite reflection test.
\item The number $1/4$ is the largest radius that works for every irrational angle (Theorem~\ref{th:quarter}).
\item Lubinsky's Problem~8.3(ii) asks about the zeros of the series $G_q$ with $H_q(z)=G_q(z)/G_q(qz)$ on the series disk when $R(q)>0$.
Its meromorphic full-disk form holds at every irrational angle.
The literal form on the disk of convergence of $G_q$ is false.
For $R(q)>0$, the exact condition for asymmetry of the series zeros is $R(q)>s_*(\theta)$, where $R(q)$ is the radius of convergence (Theorem~\ref{th:series} and Subsection~\ref{e:su:83}).
\item For a limiting primitive root of order $m\ge2$ we give a leading-order upper bound, with equality when $C$ has no zero in $|z|\le4^{-1/m}$; at order $m=1$ we give the limit unconditionally (Theorem~\ref{th:rational}).
If $R(q)<1$, the angle is exponentially close to roots of unity of orders $m\to\infty$, and Theorem~\ref{th:Rlt1} shows that along the resulting sequence of orders and for all sufficiently large $m$ every reflection misses at least $m/12$ poles in an explicit annulus.
At Lubinsky's angle, Theorem~\ref{th:Lubangle} isolates the two smallest zeros of $G_q$ with explicit error bounds. Dividing them by $q$ gives the two smallest poles, and $s_*$ is the larger modulus.
\end{itemize}
These results rest on a theorem for continued fractions $1+a_1z/(1+a_2z/(1+\cdots))$. The general result assumes $a_j\in\C^\times$, $|a_j|\to1$ and $a_{j+1}/a_j\to q=e^{2\pi i\theta}$ with $\theta$ irrational (Theorems~\ref{th:R1}--\ref{th:R4}).
Such a fraction is meromorphic in $\DD$.
Along a subsequence with $a_m\to t$, the denominator zeros converge locally in $\DD$, with multiplicity, to the pole divisor of the function plus the extra divisor $q^{-2}t^{-1}\overline{P_q}$, where $P_q=P(H_q)$.
The extra divisor depends only on $q$ and the limit phase $t$.
This gives the selection criterion for the whole class, convergence in capacity of the full diagonal, and the Haar limit of the empirical denominator-zero measures.
For every irrational $\theta$ with $|\theta-1/12|<10^{-12}$ the fraction $H_q$ has exactly two poles in $D_{17/20}$, which no reflection matches (Theorem~\ref{th:R5}).

\medskip
\noindent\textbf{Exact weights on a rotation.}
Proposition~\ref{pr:V} treats $F(z)=\sum_{i\ge0}b^i/(1-q^iz)$ with $|q|=1$ and $0<|b|<1$.
Its singularities rotate like the poles of $H_q$, but its weights are exactly geometric.
At every irrational angle the diagonal entries $[N/N]_F$, with $N$ running through the continued-fraction convergent denominators of $\theta$, converge locally uniformly on $\DD$. These indices satisfy $q^N\to1$. The full diagonal and every fixed row of positive denominator degree fail to converge locally uniformly on $\DD$.
So rotation by an irrational angle does not by itself rule out a convergent subsequence.
The proof uses convergence tests in terms of the Taylor coefficients for the full diagonal, for diagonal subsequences and for fixed rows (Propositions~\ref{pr:U} and~\ref{m:pr:H}).

\subsection{Literature}\label{su:lit}

Pad\'e approximants and their convergence are treated in the monograph of Baker and Graves-Morris~\cite{BakerGM}.
The theory has three classical branches.

The first branch concerns rows.
The theorem of de Montessus de Ballore~\cite{Montessus} shows that the row of fixed denominator degree $r$ converges on the disk of $r$-fold meromorphy, and that the poles are recovered.
Gonchar related local uniform convergence on a region of regular points to the eventual absence of approximant poles from its compact subsets~\cite{Gonchar82}.
Adukov described the limit denominators of intermediate rows by a torus of phases~\cite{Adukov}.
Inverse results connect the asymptotic poles of a fixed row to meromorphic continuation~\cite{Gonchar81,VLP,Suetin84,Suetin85}. Buslaev proved analogues of Fabry's ratio theorem for generalized Pad\'e rows~\cite{Buslaev09}.

The second branch is convergence in measure and in capacity of the diagonal.
Nuttall proved convergence in measure for functions meromorphic in the plane~\cite{Nuttall}, and Pommerenke proved convergence in capacity~\cite{Pommerenke}.
Stahl proved convergence in capacity in the extremal domain for functions whose singular set is polar~\cite{Stahl97}, and he described the extremal sets~\cite{Stahl12}.
Lubinsky proved that at most $\delta n$ poles lie in $|z|<e^{-19/\delta}$ for infinitely many indices, together with estimates for exceptional sets on disks whose radius depends on the desired bound~\cite{Lubinsky95}.

The third branch concerns uniform convergence of diagonal subsequences.
Baker, Gammel and Wills stated their conjecture in~\cite{BGW}.
Rakhmanov and Lubinsky proved divergence of diagonal subsequences under growth conditions on the indices~\cite{Rakhmanov,Lubinsky83}.
Lubinsky also proved geometric smallness of the error on sets of circles of positive measure~\cite{Lubinsky00}.
Buslaev's algebraic example shows that spurious poles can prevent local uniform convergence of every subsequence~\cite{Buslaev02}.
Lubinsky's counterexample uses $H_q$ at an angle with $R(q)=1$~\cite{Lubinsky03}.
His Theorems~2.1--2.6 describe the Pad\'e table of $H_q$ inside the disk of convergence of $G_q$, his Section~7 gives the reflection form of the asymmetry, and his Section~8 lists Problems~8.1--8.4.
Buslaev proved that $H_q$ is meromorphic in $\DD$ at every irrational angle, that $\T$ is a natural boundary, and that the full sequence of convergents converges off the circles through the poles~\cite{Buslaev03}.
His Lemma~2 gives limits of the convergents on the whole disk at special indices when $R(q)<1$.
Buslaev and Buslaeva treated rational angles~\cite{BuslaevBuslaeva}.
Lubinsky and Saff treated partial theta functions through the Rogers--Szeg\H{o} polynomials~\cite{LubinskySaff}.
Driver and Lubinsky found, for a $q$-series with geometric weights on a rotation, a returning diagonal subsequence that converges locally uniformly in the disk~\cite{DriverLubinsky}.
Baker analyzed two counterexamples and the role of several subsequences~\cite{Baker03}, and he proposed the patchwork conjecture~\cite{Baker05}.
Lubinsky proved that consecutive pairs of entries give a minimum error that tends to zero for entire functions of restricted growth~\cite{LubinskyPatchwork}.
He also proved that a subsequence converges locally uniformly in the plane, off the poles, for meromorphic functions whose best rational approximations on a disk converge fast~\cite{Lubinsky96}.
The survey~\cite{ABMS} collects the conjectures of the field, and Lubinsky's survey~\cite{Lubinsky18} discusses spurious poles and states Conjectures~3.9--3.11.
Fournodavlos and Nestoridis proved that a generic holomorphic function has a convergent diagonal subsequence~\cite{FN}.
A recent preprint claims that for each fixed algebraic germ the number of spurious poles is bounded across the diagonal~\cite{Hexagon00395}.
That claim has not been refereed and we do not use it.

\subsection{What is needed beyond the existing methods}\label{su:needed}

The convergence theorems of Nuttall, Pommerenke and Stahl need a polar singular set.
Our examples have a circle or two circles as natural boundary, so these theorems do not apply.
The counterexamples of Buslaev and Lubinsky are tied to special functions and do not control the error at every degree.
Our finite-list counterexample makes the error large at all but one of arbitrarily many fixed points at every large degree, using the actual reduced approximant.
To disprove the capacity conjecture one must bound the error from below at every large index.
At some indices a block of poles in the Taylor table is replaced by the next block, and the denominator must be controlled through this change.
For the positive results on small disks one needs information about one Pad\'e table without any knowledge of its poles.
A criterion in terms of the coefficients needs a comparison function that converges in capacity along every index, even beyond the first pole.

For the Rogers--Ramanujan angles one must separate the true poles of the function from the poles produced by the far end of the continued fraction.
The true poles depend on the initial coefficients, and the extra poles depend only on the tail.
A method that separates the two is needed, also when two zeros collide.
To exclude reflection symmetry at every irrational angle one needs a mechanism that does not depend on the arithmetic type of the angle.

\subsection{The new ideas}\label{su:ideas}

\begin{enumerate}
\item \emph{A controlled change of blocks.}
The counterexample has two real sites.
Each carries blocks of poles that the Taylor table sees first truncated and then replaced.
At every change the Pad\'e quotient is expressed exactly through two short groups of powers.
An interpolation estimate shows that the two groups cannot cancel.
A root and Markov argument then spreads the lower bound over circles of positive relative length, and the winding number counts the poles (Section~\ref{se:capacity}).
\item \emph{A least-squares comparison and a configuration test.}
A rational function computed from the same jet by a weighted least-squares problem converges in capacity along all indices.
The capacity of a superlevel set of a rational function of bounded degree is detected by a configuration of $12n$ points at Pad\'e index $n$.
Together they give the finite-jet criterion (Subsection~\ref{su:jet}).
\item \emph{Cross polynomials of one table.}
For two diagonal entries with indices $i<j$, the difference of the cross products is $z^{2i+1}$ times a polynomial of degree less than $j-i$.
Three such polynomials satisfy one identity.
An overlap argument for the sets where the denominators are small gives the measure result.
Bisection paths give pointwise selection and the consecutive pairs, and comparison of zero counts on two circles gives the necessary condition for capacity (Section~\ref{se:smalldisks}).
Unequal splits that keep the decay of the later cross constant give the radius $1/44$.
\item \emph{A moving pole jet and a matched filter.}
The counterexample to Conjecture~3.9 renews blocks of poles at sites near the unit circle on a dyadic schedule.
At each degree the Pad\'e value at a site is an exact quadratic form in the moments.
A polynomial filter removes the pole jet that the Taylor table sees at the site and is small on the rest of the support.
Small random masses keep the inverse moment kernel polynomially bounded at every degree and every site (Subsection~\ref{k:su-finite}).
\item \emph{Two reference lines and one scalar.}
For continued fractions near an irrational rotation, the reference fraction $H_q$ supplies a holomorphic column and a holomorphic row, which are transverse.
One zero-free scalar normalizes the whole product of transfer matrices.
This separates the two ends of the continued fraction and makes the extra divisor $q^{-2}t^{-1}\overline{P_q}$ visible (Section~\ref{se:rotating}).
\item \emph{A change of periods and an entropy argument.}
A reflection symmetry of $\mathcal P_q$ would give invariant families of lines for the transfer matrices.
A period-change matrix built from a two-parameter quantum dilogarithm passes the invariance to every tail of the continued fraction of $\theta$.
For bounded digits an entropy computation gives a locally analytic transport of boundary measures, which an irrational rotation forbids (Section~\ref{se:angles}).
\item \emph{An angle-only formula.}
The radius $s_*(\theta)$ is the limit of the reciprocal $N$-th roots of explicit quantities built from polynomials with integer coefficients in $q$ (Section~\ref{se:angles}).
\end{enumerate}

Version~1 of this record also contained results on functions with geometrically receding poles, on Pad\'e heights and the Feigenbaum resolvent, and on slowly receding grids.
They now appear, with extensions, in three companion papers: whole-table asymptotics for geometrically receding poles~\cite{PadeGeometric}, Hankel pivots and Pad\'e heights~\cite{PadeHeights}, and Airy vacancies on slowly receding grids~\cite{PadeSlowGrids}.

\subsection{Organization}\label{su:org}

Section~\ref{se:prelim} fixes the notation and collects the standard facts on Pad\'e approximants, Hankel determinants, $q$-series, products of $2\times2$ matrices and capacity.
Table~\ref{tab:symbols} there lists the few letters whose meaning differs between sections.
Section~\ref{se:rotating} treats asymptotically rotating continued fractions and Section~\ref{se:angles} the Rogers--Ramanujan angles.
Section~\ref{se:capacity} gives the counterexample to Conjecture~6.12, the classification of its subseries, the finite-jet criterion and the genericity theorem.
Section~\ref{se:smalldisks} treats disks about the origin, pointwise selection, consecutive pairs, uniform convergence near the origin and finite lists of subsequences.
Section~\ref{se:complements} gives convergence tests for diagonal subsequences and fixed rows in terms of the Taylor coefficients, and applies them to exact geometric weights on a rotation, where a diagonal subsequence converges on $\DD$ at every irrational angle.
Section~\ref{se:open} lists open problems, and each is stated there once in full.
Every theorem is proved in full.
Notation used in one section only is introduced there.

\subsection{Computer assistance}\label{su:computer}

Theorems~\ref{th:R5} and~\ref{th:Lubangle} use explicit inequalities that are verified in exact or ball arithmetic, and each such inequality is stated where it is used.
All other numerical inequalities in the paper are elementary and are checked in the text.
The scripts and saved outputs accompany the manuscript in \texttt{anc/}. The repository location is \texttt{paper-pade/anc} in \url{https://github.com/slitsey/catalan-irrationality-measure}.
From that directory run \texttt{python -I <script>.py} and compare stdout with the corresponding \texttt{.out} file.
For Theorem~\ref{th:R5} the script \texttt{r5\_ball.py} checks the inequalities in ball arithmetic at $256$ bits, and \texttt{r5\_rational.py} rechecks them in exact rational arithmetic.
For Theorem~\ref{th:Lubangle} the script \texttt{lubinsky\_rational.py} checks the inequalities in exact rational arithmetic, and \texttt{lubinsky\_ball.py} rechecks them in ball arithmetic at $256$ bits.
\section{Preliminaries}\label{se:prelim}

This section fixes the notation of the paper and collects the standard facts that it uses.
Each fact is classical.
We give short proofs where they fit in a few lines, so that the paper is self-contained.

\subsection{Notation}\label{su:notation}

The open disk $\{|z|<s\}$ is $D_s$, its closure is $\overline D_s$, the unit disk is $\DD=D_1$ and $\T=\partial\DD$.
For a function meromorphic in a domain, $Z(\cdot)$ and $P(\cdot)$ are the divisors of zeros and poles in that domain, counted with order.
A bar on a divisor conjugates its points and keeps the orders, and multiplication of a divisor by a number moves its points and keeps the orders.
We write $(a;q)_k=\prod_{s=0}^{k-1}(1-aq^s)$ for $0\le k\le\infty$, and
\[
\genfrac{[}{]}{0pt}{}{b}{n}_q=\prod_{j=1}^n\frac{1-q^{b-n+j}}{1-q^j}
\]
for the Gaussian binomial coefficient.
For a polynomial $V$ we write $\|V\|_1$ for the sum of the moduli of its coefficients, and $\|\cdot\|_K$ for the supremum norm on a set $K$.
The letter $e$ denotes Euler's number, and $e(x)=e^{2\pi ix}$ where this is said, except that in Subsection~\ref{su:Mproducts} and Section~\ref{se:rotating} the letter $e$ also denotes the vector $(1,1)^T$.

On the Riemann sphere $\widehat\C$ we use the chordal metric
\[
\chi(\alpha,\beta)=\frac{|\alpha-\beta|}{\sqrt{1+|\alpha|^2}\sqrt{1+|\beta|^2}},\qquad\chi(\alpha,\infty)=\frac1{\sqrt{1+|\alpha|^2}}.
\]
It is a metric with maximum one, invariant under $w\mapsto1/w$.
If $\alpha=a_1/b_1$ and $\beta=a_2/b_2$ with $(a_k,b_k)\ne(0,0)$, then
\begin{equation}\label{eq:chordal}
\chi(\alpha,\beta)=\frac{|a_1b_2-a_2b_1|}{|(a_1,b_1)|\,|(a_2,b_2)|},\qquad|(a,b)|=(|a|^2+|b|^2)^{1/2}.
\end{equation}
The spherical derivative of a meromorphic function $g$ is $g^\#=|g'|/(1+|g|^2)$, computed in the reciprocal chart at a pole.

\begin{lemma}\label{le:chordal}
Let $M\ge0$, $|\alpha|\le M$ and $\beta\in\widehat\C$.
\begin{enumerate}
\item[(a)] $\chi(w,w+\delta)\le|\delta|$ for $w,\delta\in\C$.
\item[(b)] If $\chi(\alpha,\beta)\le1/(2\sqrt{1+M^2})$, then $\beta$ is finite and $|\alpha-\beta|\le2(1+M^2)\chi(\alpha,\beta)$.
\item[(c)] There is $c_M>0$ such that $|\alpha-\beta|\ge\epsilon$ with $0<\epsilon\le1$ implies $\chi(\alpha,\beta)\ge c_M\epsilon$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) holds since the denominator of $\chi$ is at least one.
For (b), $\chi(\beta,\infty)\ge\chi(\alpha,\infty)-\chi(\alpha,\beta)\ge1/(2\sqrt{1+M^2})$, so $\sqrt{1+|\beta|^2}\le2\sqrt{1+M^2}$.
For (c), if $|\beta|\le2M+1$ the definition gives the bound, and otherwise $\chi(\alpha,\beta)\ge(1+M^2)^{-1/2}-(1+(2M+1)^2)^{-1/2}>0$.
\end{proof}

The paper follows the notation of Lubinsky, Buslaev and the literature on convergence of diagonal approximants, where $n$ is the index of $[n/n]$ and $q$ is the Rogers--Ramanujan nome.
Where Hankel determinants are used, $n$ is a shift, as in the literature on Hankel determinants and orthogonal polynomials.
A few letters therefore have different meanings in different places.
Table~\ref{tab:symbols} lists them, and inside each section the meaning is fixed as stated there.
A letter not in the table, or a letter of the table outside the places listed, is local to the section, lemma or proof that defines it.

\begin{table}[ht]
\caption{Letters whose meaning depends on the section}\label{tab:symbols}
\small
\begin{tabular}{@{}p{1.3cm}p{13.4cm}@{}}
\hline
Symbol & Meaning \\
\hline
$[m/r]_F$ & The Pad\'e approximant with numerator degree at most $m$ and denominator degree at most $r$, everywhere.\\
$n$ & In Lemma~\ref{le:reduced}, in Sections~\ref{se:intro} and~\ref{se:rotating}--\ref{se:smalldisks}, and in Subsections~\ref{m:su:entries}--\ref{su:H}: the index of the diagonal entry $[n/n]$.
In Lemma~\ref{le:hankel} and Subsection~\ref{su:V}: the shift, with entries of type $[n+r-1/r]$ for every $n\ge0$. The diagonal is $n=1$.\\
$r$ & In Lemma~\ref{le:hankel} and Section~\ref{se:complements}: the denominator degree. Elsewhere: a radius, in Section~\ref{se:capacity} the fixed radius of~\eqref{q:eq-C-const} or of Subsection~\ref{q:su-three}.\\
$q$ & In Sections~\ref{se:rotating}, \ref{se:angles} and Subsection~\ref{su:V}: the nome of $H_q$, $q=e^{2\pi i\theta}$. In Section~\ref{se:capacity}: the reversal $t^nQ(1/t)$ of a Pad\'e denominator.\\
$h$ & In Lemma~\ref{le:reduced} and when denoting the degree of a reduced diagonal entry in Section~\ref{se:smalldisks}: the reduced degree. In Section~\ref{se:capacity}: the fixed constant of~\eqref{q:eq-C-const} or of Subsection~\ref{q:su-three}.\\
\hline
\end{tabular}
\end{table}

\subsection{Pad\'e approximants}\label{su:padeprelim}

Let $F(z)=\sum_{k\ge0}u_kz^k$ be a power series, with $u_k=0$ for $k<0$.
For integers $m,r\ge0$ consider pairs of polynomials $(P,Q)$ with
\begin{equation}\label{eq:padepair}
\deg P\le m,\qquad\deg Q\le r,\qquad Q\ne0,\qquad QF-P=O(z^{m+r+1}).
\end{equation}
Such pairs exist, since there are more unknown coefficients than conditions.
For two pairs the polynomial $PQ'-P'Q=Q(Q'F-P')-Q'(QF-P)$ has degree at most $m+r$ and vanishes to order $m+r+1$, so it is zero.
So all pairs give the same rational function, the Pad\'e approximant $[m/r]_F$~\cite{BakerGM}.
Written in lowest terms with denominator equal to one at $0$, it is the \emph{reduced pair} $(\tilde P,\tilde Q)$.
The poles of $[m/r]_F$ are the zeros of $\tilde Q$, with multiplicity.
A pair with $Q(0)=1$ is called \emph{normalized}, and when one exists we say that the entry of type $[m/r]$ \emph{exists}, or that the index has normalized full contact.
For the diagonal, $m=r=n$, a pair always exists, and we call it a \emph{homogeneous solution} at index $n$.
The entry has \emph{full degree and exact contact} if a normalized pair has $\deg P=m$, $\deg Q=r$, $\gcd(P,Q)=1$ and $QF-P$ vanishes to order exactly $m+r+1$.

\begin{lemma}\label{le:reduced}
\begin{enumerate}
\item[(a)] Every pair has the form $(g\tilde P,g\tilde Q)$ with a polynomial $g$.
If the entry of type $[m/r]$ exists, then $(\tilde P,\tilde Q)$ is a normalized pair, and among the normalized pairs it is the only one with denominator of least degree.
\item[(b)] For the diagonal let $h=\max(\deg\tilde P,\deg\tilde Q)$.
Then $\tilde QF-\tilde P=O(z^{n+h+1})$, so $[n/n]_F$ is the entry with normalized full contact at index $h$, and $(z^{n-h}\tilde P,z^{n-h}\tilde Q)$ is a homogeneous solution at index $n$.
If $h$ is bounded on an infinite set of indices, then $F$ is rational and $[n/n]_F=F$ for all large $n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first statement follows from $P\tilde Q=\tilde PQ$ and coprimality.
For a normalized pair $(g\tilde P,g\tilde Q)$ we have $g(0)\ne0$, and $g\cdot(\tilde QF-\tilde P)=O(z^{m+r+1})$ gives the contact for the reduced pair.
(b) A solution $(g\tilde P,g\tilde Q)$ at index $n$ has $\deg g\le n-h$, so $g$ vanishes at $0$ to order at most $n-h$, and $\tilde QF-\tilde P=O(z^{2n+1-(n-h)})$.
If $h\le H$ on an infinite set of indices, choose any two reduced pairs from that set at indices sufficiently large that both orders of contact exceed $2H$.
Their cross-difference has degree at most $2H$ and vanishes to order greater than $2H$, so the two rational functions coincide.
The common rational function has arbitrarily high contact with $F$, hence equals $F$.
If $F=P/Q$ in lowest terms with $\max(\deg P,\deg Q)=a$, then $(P,Q)$ is a solution at every index $n\ge a$.
\end{proof}

In Lemma~\ref{le:reduced} the integer $n$ is the index of the diagonal entry $[n/n]_F$.
In the next paragraph and Lemma~\ref{le:hankel}, as in the literature on Hankel determinants, $n$ is instead the shift of the Hankel determinants, and the entries are those of type $[n+r-1/r]_F$.
The diagonal entry $[r/r]_F$ is the case $n=1$.
For a given shift $n\ge0$ let $\Lambda$ be the linear functional on polynomials with $\Lambda(X^k)=u_{n+k}$.
For a function $g$ for which the entries make sense put
\[
\Delta_s[g]=\det\bigl(\Lambda(X^{i+k}g)\bigr)_{0\le i,k<s},\qquad\Delta_s=\Delta_s[1],
\]
so that $\Delta_s[X]$ is the Hankel determinant at shift $n+1$.
The coefficient of $z^{n+r+i}$ in $QF$, for $Q=z^rp(1/z)$ with $p=\sum_kp_kt^k$, is $\sum_kp_ku_{n+i+k}=\Lambda(X^ip)$.

\begin{lemma}\label{le:hankel}
Let $r\ge1$ and consider the entries of type $[n+r-1/r]_F$.
\begin{enumerate}
\item[(a)] If $\Delta_r\ne0$, there is a unique monic polynomial $p$ of degree $r$ with $\Lambda(X^ip)=0$ for $0\le i<r$, and
\[
p(t)=\frac{\Delta_r[t-X]}{\Delta_r},\qquad Q(z)=z^rp(1/z)=\frac{\Delta_r[1-zX]}{\Delta_r}.
\]
The normalized pair of type $[n+r-1/r]$ exists and is unique.
Its denominator is $Q$, its numerator is the truncation of $QF$ at degree $n+r-1$, and $QF-P=\sum_{i\ge r}\Lambda(X^ip)z^{n+r+i}$ with $\Lambda(X^rp)=\Delta_{r+1}/\Delta_r$.
\item[(b)] If moreover $\Delta_r[X]\ne0$, then $p(0)=(-1)^r\Delta_r[X]/\Delta_r\ne0$, $\deg Q=r$, and $\gcd(P,Q)=1$.
\item[(c)] If moreover $\Delta_{r+1}\ne0$, the contact has order exactly $n+2r$.
\item[(d)] For the diagonal, $n=1$, the numerator has degree $r$ if $\det(u_{a+b})_{0\le a,b\le r}\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The conditions on $p=\sum_kp_kt^k$, $p_r=1$, form a linear system with matrix $H=(\Lambda(X^{i+k}))_{i,k<r}$.
Let $H_1=(\Lambda(X^{i+k+1}))_{i,k<r}$.
In the monomial basis, $H^{-1}H_1$ is the matrix of the map $\phi\mapsto$ the unique polynomial $\tilde\phi$ of degree less than $r$ with $\Lambda(f\tilde\phi)=\Lambda(fX\phi)$ for $\deg f<r$.
It sends $X^k$ to $X^{k+1}$ for $k<r-1$ and $X^{r-1}$ to $X^r-p$, so it is a companion matrix with characteristic polynomial $p$.
Hence $\Delta_r[t-X]=\det(tH-H_1)=\Delta_rp(t)$, and similarly for $\Delta_r[1-zX]$.
By the remark before the lemma a polynomial $Q$ of degree at most $r$ with $Q(0)=1$ is the denominator of a normalized pair exactly when its reversal $t^rQ(1/t)$ satisfies the conditions, so the normalized pair is unique.
Replacing the last column of $(\Lambda(X^{i+k}))_{i,k\le r}$ by $\sum_kp_k$ times column $k$ gives $\Delta_{r+1}=\Delta_r\Lambda(X^rp)$.
(b) $p(0)=(-1)^r\det(H^{-1}H_1)$, so $\deg Q=r$.
A common factor $\varsigma$ of $P$ and $Q$ has $\varsigma(0)\ne0$, and dividing by it gives a normalized pair with a denominator of degree less than $r$, contrary to uniqueness.
(c) follows from (a).
(d) For $n=1$ the coefficient of $z^r$ in $P$ is $\sum_i([z^i]Q)\,u_{r-i}$.
If it vanished, the coefficient vector of $Q$, reversed, would be a nonzero kernel vector of $(u_{a+b})_{0\le a,b\le r}$, by the conditions in (a).
\end{proof}

Subsection~\ref{su:V} uses the functional $\Lambda(X^k)=1/(1-cq^k)$.
Its Hankel determinants are Cauchy determinants: for $a_i=q^i$, $b_k=cq^k$ and $j\ge1$,
\begin{equation}\label{eq:cauchy}
\det\Bigl(\frac1{1-cq^{i+k}}\Bigr)_{0\le i,k<j}=\frac{\prod_{0\le i<k<j}(a_k-a_i)(b_k-b_i)}{\prod_{0\le i,k<j}(1-a_ib_k)}
=\frac{c^{j(j-1)/2}\prod_{0\le i<k<j}(q^k-q^i)^2}{\prod_{0\le i,k<j}(1-cq^{i+k})}.
\end{equation}

We also use two classical $q$-series identities.
For $q$ not a root of unity and integers $b,n\ge0$,
\begin{equation}\label{eq:qbinom}
[u^n]\prod_{j=1}^b(1+uq^j)=q^{n(n+1)/2}\genfrac{[}{]}{0pt}{}{b}{n}_q .
\end{equation}
This follows by induction on $b$ from $\prod_{j\le b}(1+uq^j)=(1+uq^b)\prod_{j<b}(1+uq^j)$ and the Pascal rule $\genfrac{[}{]}{0pt}{}{b}{n}_q=\genfrac{[}{]}{0pt}{}{b-1}{n}_q+q^{b-n}\genfrac{[}{]}{0pt}{}{b-1}{n-1}_q$.
For $|q|=1$ not a root of unity, the formal power series $\mathcal E_q(z)=\exp\bigl(\sum_{n\ge1}z^n/(n(1-q^n))\bigr)$ satisfies $\mathcal E_q(qz)=(1-z)\mathcal E_q(z)$, hence
\begin{equation}\label{eq:qexp}
[z^j]\mathcal E_q=\frac1{(q;q)_j}.
\end{equation}

\subsection{Products of the matrices $M(v)$}\label{su:Mproducts}

Continued fractions enter through the matrices
\[
M(v)=\begin{pmatrix}1&v\\1&0\end{pmatrix},\qquad e=\binom11,\qquad e_1=\binom10,\qquad e_2=\binom01.
\]
A nonzero vector $(v_1,v_2)^T$ has the coordinate $v_1/v_2\in\widehat\C$, and $M(x)$ acts on it by the M\"obius map $w\mapsto1+x/w$.
Also $\det M(v)=-v$.

\begin{lemma}\label{le:Mprod}
Let $v_1,\dots,v_k\in\C$ and $\Pi_k=M(v_1)\cdots M(v_k)$.
\begin{enumerate}
\item[(a)] The first column of $\Pi_k$ is $(\alpha_k,\gamma_k)^T$, where $\alpha_k$ is the sum of $\prod_{j\in S}v_j$ over the sets $S\subseteq\{1,\dots,k-1\}$ without two consecutive integers, and $\gamma_k$ is the same sum over $S\subseteq\{2,\dots,k-1\}$, with $\gamma_0=0$.
The second column is $v_k$ times the first column of $\Pi_{k-1}$.
\item[(b)] If $v_j=p^{j_0+j}u$ with $|p|=1$, then $[u^s]\alpha_k=p^{sj_0+s(s-1)/2}[X^s]\prod_{j=1}^{k-s}(1+p^jX)$, and similarly for $\gamma_k$ with $k-s-1$ factors starting at $p^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\Pi_ke_1=\Pi_{k-1}e$ and $\Pi_{k-1}e_2=v_{k-1}\Pi_{k-2}e_1$, so the first columns satisfy $\Pi_ke_1=\Pi_{k-1}e_1+v_{k-1}\Pi_{k-2}e_1$.
The subset sums satisfy the same recursion, according to whether $k-1\in S$.
(b) The map $j_i\mapsto j_i-(i-1)$ on $S=\{j_1<\dots<j_s\}$ is a bijection onto the $s$-subsets of $\{1,\dots,k-s\}$ and lowers $\sum j_i$ by $s(s-1)/2$.
\end{proof}

\subsection{Capacity}\label{su:capprelim}

For a compact set $E\subset\C$ the logarithmic energy of a Borel probability measure $\mu$ on $E$ is $I(\mu)=\iint\log(1/|z-w|)\,d\mu(z)\,d\mu(w)$, and the logarithmic capacity is $\capa(E)=\exp(-\inf_\mu I(\mu))$.
For other sets capacity means inner capacity, the supremum over compact subsets.
It is monotone.
A sequence of rational functions $R_n$ converges to $f$ in capacity, respectively in area, on a compact set $K$ if for every $\epsilon>0$ the capacity, respectively the planar measure, of the set of $z\in K$ where $f$ or $R_n$ has a pole, or $|R_n(z)-f(z)|\ge\epsilon$, tends to zero.
On the closed unit disk we often use the kernel $\log(2/|z-w|)$, which is nonnegative there.

We use only the following elementary facts about capacity.

\begin{lemma}\label{le:cap}
\begin{enumerate}
\item[(a)] If $V\subset\C$ is compact with $\operatorname{area}(V)\ge c>0$, then $\capa(V)\ge\exp(-\pi/(2c))$.
\item[(b)] A union of $b\ge1$ closed disks of radius $\delta<1/4$ contained in $\DD$ has capacity at most $2(2\delta)^{1/b}$.
\item[(c)] For every $b>0$ there is $L_b\ge1$ such that $\sup_E|V|\ge e^{-L_b\deg V}\|V\|_{\overline\DD}$ for every polynomial $V\ne0$ and every set $E\subset\overline\DD$ of area at least $b$ or of capacity at least $b$.
\item[(d)] If $Q_n$ are polynomials of degree at most $n$ with $\|Q_n\|_1=1$ and $\log\beta_n/n\to-\infty$, then $\capa\{|z|\le1:|Q_n(z)|\le\beta_n\}\to0$.
\item[(e)] If $g$ is meromorphic in $\DD$ and rational functions $R_k$ converge to $g$ locally uniformly in the chordal metric, then $R_k\to g$ in capacity on every compact subset of $\DD$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For the normalized area measure $\mu$ on $V$, dropping the negative part of the kernel, the inner integral is at most $\int_{|w-z|<1}\log(1/|z-w|)\,dA(w)=\pi/2$, so $I(\mu)\le\pi/(2c)$.

(b) Split a probability measure $\nu$ on the union into the parts $\nu_i$ on the disks, of masses $m_i$.
Pairs in one disk contribute at least $\log(1/(2\delta))$ and all pairs at least $-\log2$, so $I(\nu)\ge\sum m_i^2\log(1/(2\delta))-\log2\ge b^{-1}\log(1/(2\delta))-\log2$.

(c) Write $V=c\prod(z-u)$, so $\|V\|_{\overline\DD}\le|c|\prod(1+|u|)$ and $\log|V(z)|\ge\log\|V\|-\sum_u\log((1+|u|)/|z-u|)$.
For a set of area at least $b$ average over the set: a root with $|u|\ge2$ contributes at most $\log3$, and a root with $|u|<2$ at most $\log3+\pi/(2b)$.
For a set of capacity at least $b$ take a compact subset $E$ of capacity at least $b/2$ and its equilibrium measure $\mu$.
For the kernel $\log(2/|z-w|)$ its energy is $I_0=\log(2/\capa E)\le\log(4/b)$, and its potential $p$ satisfies $\int p\,d\mu=I_0$.
So $F=\{z\in E:p(z)\le2I_0\}$ is compact with $\mu(F)\ge1/2$, and the normalized restriction $\nu$ of $\mu$ to $F$ has potential at most $4I_0$ on $F$.
For a root $u$ and a nearest point $u_*\in F$ one has $|z-u_*|\le2|z-u|$ on $F$, so $\int\log(1/|z-u|)\,d\nu\le4I_0$ for every $u\in\C$.
Averaging against $\nu$ gives $L_b=\log3+4\log(4/b)$.

(d) Since $\|Q_n\|_{\overline\DD}\ge\|Q_n\|_1/(n+1)$, part (c) gives $\beta_n\ge e^{-L_bn}/(n+1)$ on a set of capacity at least $b$, which fails for large $n$.

(e) Let $K\subset\DD$ be compact, $\epsilon>0$, and $\zeta_1,\dots,\zeta_b$ the poles of $g$ in $K$.
On $K$ minus the open $\delta$-disks about them $g$ is bounded, and Lemma~\ref{le:chordal}(b) shows that the exceptional set lies in the union of the closed $\delta$-disks for large $k$.
If $b=0$ it is empty for large $k$, and otherwise its capacity is at most $2(2\delta)^{1/b}$ by (b).
\end{proof}

\section{Asymptotically rotating continued fractions}\label{se:rotating}

This section determines the limiting zeros and poles of the diagonal Pad\'e approximants of a continued fraction whose coefficients tend to an irrational rotation.
It then decides when a subsequence of the diagonal converges ordinarily and uniformly off the poles.
The results are used in Section~\ref{se:angles}.
The main point is that the two ends of the continued fraction act separately.
The beginning of the fraction fixes the meromorphic function.
The far end contributes the same extra zeros to the numerator and to the denominator of the approximant.
A triangular matrix product separates the two effects, even when an extra zero collides with a true pole.

The key comparison is~\eqref{eq:R18} in Subsection~\ref{su:lines}, which rests on growth bounds for products along a rotation (Subsection~\ref{r:su:products}).

\subsection{Statements}\label{su:Rstatements}

Let $q=e^{2\pi i\theta}$ with $\theta$ irrational.
We assume only
\begin{equation}\label{eq:aassume}
a_j\in\C^\times,\qquad|a_j|\to1,\qquad a_{j+1}/a_j\to q.
\end{equation}
Let $F_a$ be the germ at $0$ of the continued fraction $1+a_1z/(1+a_2z/(1+\cdots))$.
Subsection~\ref{su:pair} shows that this germ exists.
Let $A_m/B_m$ be the convergent that ends at $a_mz/1$, normalized so that $A_m(0)=B_m(0)=1$.
Put $H_q=F_{(q^j)_{j\ge1}}$.
This is the Rogers--Ramanujan continued fraction $1+qz/(1+q^2z/(1+\cdots))$.
Divisors are taken in $\DD$.
Put
\begin{equation}\label{eq:Et}
P_q=P(H_q),\qquad E_t=q^{-2}t^{-1}\overline{P_q}\qquad(t\in\T).
\end{equation}
A regular compactum is a compact subset of the specified open disk that misses the poles of the target function.
A BGW subsequence on an open disk is a single infinite subsequence of diagonal Pad\'e approximants that converges ordinarily and uniformly on every regular compactum of that disk.

\begin{theorem}[The two divisors]\label{th:R1}
Assume~\eqref{eq:aassume}.
The function $F_a$ is meromorphic in $\DD$.
For every $n\ge0$ the $[n/n]$ Pad\'e approximant of $F_a$ is $A_{2n}/B_{2n}$, and this pair is coprime with $\deg B_{2n}=n$.
Let $m$ run through an infinite set of indices, even or odd, along which $a_m\to t\in\T$.
Then
\begin{equation}\label{eq:R2}
Z(B_m)\longrightarrow P(F_a)+E_t,\qquad Z(A_m)\longrightarrow Z(F_a)+E_t
\end{equation}
locally in $\DD$, with multiplicity.
Each count is eventually exact on every Jordan domain with closure in $\DD$ whose boundary misses the corresponding limiting support.
Orders add at collisions.
Along these indices the quotients $A_m/B_m$ converge to $F_a$ locally uniformly on $\DD\setminus\supp(P(F_a)+E_t)$.
At each point of $\supp E_t$ that is not a pole of $F_a$, uniform convergence fails on every neighborhood.
\end{theorem}

The last assertion concerns neighborhoods.
It makes no claim about divergence at the point itself.

\begin{theorem}[Selection]\label{th:R2}
Assume~\eqref{eq:aassume} and fix $0<s\le1$.
Let $I$ be an infinite set of nonnegative integers.
The approximants $[n/n]$, $n\in I$, converge uniformly on every regular compactum of $D_s$ exactly when
\begin{equation}\label{eq:R3}
\supp E_t\cap D_s\subseteq\supp P(F_a)\quad\text{for every cluster point }t\text{ of }(a_{2n})_{n\in I}.
\end{equation}
A BGW subsequence on $D_s$ exists exactly when the inclusion holds for some $t\in\T$.
The full diagonal converges uniformly on every regular compactum of $D_s$ exactly when $H_q$ has no pole in $D_s$.
For $F_a=H_q$ a BGW subsequence on $D_s$ exists exactly when the pole set of $H_q$ in $D_s$ is mapped onto itself by a reflection in a line through $0$.
\end{theorem}

The last sentence is the form in which Section~\ref{se:angles} uses the theorem.
We record it with the subsequence that realizes it in Corollary~\ref{r:co:reflect}.

Convergence in capacity is meant as in Subsection~\ref{su:capprelim}.

\begin{theorem}[Local and global convergence]\label{th:R3}
Assume~\eqref{eq:aassume}.
There are two infinite index sets $I_1,I_2$ with the following property.
Every point of $\DD$ that is not a pole of $F_a$ has a neighborhood on which $[n/n]$ converges uniformly to $F_a$ along $I_1$ or along $I_2$.
The full diagonal converges to $F_a$ in capacity on each compact subset of $\DD$.
Finally, with $\zeta$ running over the zeros of $B_{2n}$ counted with multiplicity,
\begin{equation}\label{eq:R4}
\frac1n\sum_{B_{2n}(\zeta)=0}\delta_\zeta\Longrightarrow\frac{d\phi}{2\pi}\qquad(z=e^{i\phi})
\end{equation}
weakly on $\C$, where the right side is normalized arclength measure on $\T$.
\end{theorem}

\begin{theorem}[Varying the head]\label{th:R4}
Assume~\eqref{eq:aassume}, fix $0<s\le1$, and suppose that $H_q$ has a pole in $D_s$.
Fix all coefficients except $a_2$.
For planar almost every $a_2\ne0$ there is no BGW subsequence on $D_s$.
\end{theorem}

Let $G_q(z)=\sum_{k\ge0}q^{k^2}z^k/(q;q)_k$, where $(q;q)_k=\prod_{j=1}^k(1-q^j)$.
This is the series whose quotient $G_q(z)/G_q(qz)$ represents $H_q$ when $G_q$ has positive radius of convergence.

\begin{theorem}[An interval of failure]\label{th:R5}
Let $\theta$ be irrational with $|\theta-1/12|<10^{-12}$.
Then $H_q$ has exactly two poles in $D_{17/20}$.
Both are simple, they have distinct moduli, and they are not collinear with $0$.
There is no BGW subsequence on $D_{17/20}$, hence none on $\DD$.
The interval contains angles at which $G_q$ has radius of convergence zero.
On $D_{3/5}$ the function $H_q$ has exactly one pole $p_*$, which is simple, and the phase $t=q^{-2}\bar p_*/p_*$ gives a BGW subsequence on $D_{3/5}$.
\end{theorem}

For example $a_j=q^je^{0.35i\sqrt j}$ satisfies~\eqref{eq:aassume}.
Indeed $\sqrt{j+1}-\sqrt j\to0$.
The accumulated phase drift $0.35\sqrt j$ is unbounded, and the successive phase increments have divergent sum.
The theorems still apply, because the hypothesis is used only for a fixed number of consecutive steps at a time.

For the exact fraction $H_q$, Lubinsky's Theorem~2.4 gives the limits of the convergents along a phase $q^m\to t$ inside the disk of convergence of $G_q$~\cite{Lubinsky03}.
The common factor there is $G_{\bar q}(qtz)=\overline{G_q(\overline{qtz})}$, whose zero divisor in that disk is $E_t$, so Theorem~\ref{th:R1} agrees with his result there.
His Theorem~2.6 shows that the unscaled convergents can grow outside that disk, which is why we normalize by the scalars $g_m$ of~\eqref{eq:R18}.
Buslaev's Lemma~2 gives limits of the unscaled numerators on the whole disk at special indices when $G_q$ has radius less than one~\cite{Buslaev03}, a precedent for whole-disk arguments beyond the series disk.
Theorem~\ref{th:R1} adds the two divisors at every cluster phase, for perturbed coefficients satisfying only~\eqref{eq:aassume}.
Theorem~\ref{th:R5} uses the rational angle $1/12$ only as a reference point, unlike the periodic fractions of Buslaev and Buslaeva~\cite{BuslaevBuslaeva}.
Our proofs do not use the convergence theorems of these papers.

\subsection{The Pad\'e pair of the continued fraction}\label{su:pair}

We use Euclidean norms on $\C^2$, the matrices of Subsection~\ref{su:Mproducts}, and
\[
U_m=M(a_1z)\cdots M(a_mz),\qquad V_m=\binom{A_m}{B_m}=U_me,
\]
with empty products equal to the identity.

\begin{lemma}\label{r:le:pair}
Assume that $a_j\ne0$ and $\sup_j|a_j|<\infty$.
\begin{enumerate}
\item The convergents $A_m/B_m$ converge uniformly on $|z|\le\rho_0=1/(8\sup_j|a_j|)$ to a holomorphic function $F_a$ with $F_a(0)=1$.
\item With $V_{-1}=(1,0)^T$ and $V_0=e$ one has $V_m=V_{m-1}+a_mzV_{m-2}$ and
\begin{equation}\label{eq:R6}
\det(V_m,V_{m-1})=(-1)^{m-1}z^m\prod_{j=1}^ma_j.
\end{equation}
\item For every $n\ge0$, $A_{2n}/B_{2n}$ is the $[n/n]$ Pad\'e approximant of $F_a$.
The pair $(A_{2n},B_{2n})$ is coprime, and
\begin{equation}\label{eq:R7}
B_{2n}(0)=1,\qquad[z^n]B_{2n}=\prod_{j=1}^na_{2j}\ne0.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $|z|\le\rho_0$ and $|x|\le|z|\sup_j|a_j|\le1/8$.
If $|w-1|\le1/2$ then $|w|\ge1/2$, so $|x/w|\le1/4$.
Hence $w\mapsto1+x/w$ maps the disk $|w-1|\le1/2$ into itself.
Its derivative $-x/w^2$ has modulus at most $(1/8)/(1/4)=1/2$ there.
The coordinate of $V_m$ is the image of $1$ under the composition of the maps $w\mapsto1+a_jz/w$, $j=1,\dots,m$.
Changing the innermost input within the disk changes the output by at most $2^{-m}$.
So the coordinates form a Cauchy sequence, uniformly on $|z|\le\rho_0$.
They are finite, so $B_m\ne0$ there.
The limit $F_a$ is holomorphic as a uniform limit of holomorphic functions, and $F_a(0)=1$.
The same argument applies to every tail of the fraction.

(2) By Lemma~\ref{le:Mprod}(a), $V_m=V_{m-1}+a_mzV_{m-2}$.
So $\det(V_m,V_{m-1})=-a_mz\det(V_{m-1},V_{m-2})$, with $\det(V_0,V_{-1})=-1$.

(3) Since $V_m$ is the first column of $U_mM(0)$, Lemma~\ref{le:Mprod}(a) shows that $A_m$ is the sum of $\prod_{j\in S}a_jz$ over $S\subseteq\{1,\dots,m\}$ without two consecutive elements, and $B_m$ the same over $S\subseteq\{2,\dots,m\}$.
For $m=2n$ both have degree at most $n$, and the only admissible $S\subseteq\{2,\dots,2n\}$ with $n$ elements is $\{2,4,\dots,2n\}$, which gives~\eqref{eq:R7}.
By~\eqref{eq:R6}, $A_{k+1}/B_{k+1}-A_k/B_k=(-1)^kz^{k+1}a_1\cdots a_{k+1}/(B_{k+1}B_k)$, so with part~(1), $F_a-A_m/B_m=O(z^{m+1})$.
Hence $A_{2n}/B_{2n}$ is the $[n/n]$ approximant, and a common zero of $A_m,B_m$ would be a zero of $\det(V_m,V_{m-1})$, hence $0$, where both equal one.
\end{proof}

\subsection{Products along a rotation}\label{r:su:products}

This subsection collects four facts about the products
\[
L_{p,N}(u)=M(pu)M(p^2u)\cdots M(p^Nu)\qquad(|p|=1).
\]

\begin{lemma}\label{r:le:product}
Let $p_N\in\T$ with $p_N\to q$, where $q$ is an irrational rotation.
Then
\[
\max_{0\le l\le N}\ \sup_{|u|\le1}\|L_{p_N,l}(u)\|\le\exp(o(N))\qquad(N\to\infty).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{le:Mprod}, each coefficient of each entry is, up to a unimodular factor, a coefficient of $\prod_{j=1}^b(1+p_N^jX)$ for some $b\le N$.
For $|X|=\sigma<1$, $\log|\prod_j(1+p_N^jX)|=\Re\sum_k(-1)^{k+1}k^{-1}X^k\sum_{j\le b}p_N^{jk}$, and the inner sum is at most $2/|1-p_N^k|\le4/|1-q^k|$ for large $N$.
Splitting at $k=K$ with $\sigma^K/(1-\sigma)<\varepsilon$ bounds the logarithm by $\varepsilon N+C_{K,\sigma}$, and Cauchy's estimate gives the norm bound $2(N+1)\sigma^{-N}e^{\varepsilon N+C_{K,\sigma}}$.
Let $\varepsilon\to0$ and $\sigma\to1$.
\end{proof}

\begin{lemma}\label{r:le:periodic}
Let $w$ be a primitive root of unity of order $N$ and $L=L_{w,N}$.
Then
\begin{equation}\label{r:eq:periodic}
\operatorname{tr}L(u)=1,\qquad\det L(u)=-u^N,\qquad\lambda_\pm(u)=\frac{1\pm\sqrt{1+4u^N}}2.
\end{equation}
On $|4u^N|<1$, with the square root of positive real part, the eigenline $X(u)$ of $\lambda_+(u)$ is a holomorphic map into $\mathbb P^1$, and $X(0)=[e]$.
\end{lemma}

\begin{proof}
Since $w^{N+1}=w$, $L(wu)$ is a cyclic permutation of the factors of $L(u)$, so $\operatorname{tr}L$ is a polynomial in $u^N$ of degree less than $N$ in $u$ by Lemma~\ref{le:Mprod}(a), hence equal to $\operatorname{tr}M(0)=1$.
Also $\det L=(-u)^Nw^{N(N+1)/2}=-u^N$ in both parities.
For $|4u^N|<1$ the eigenvalues are distinct, the spectral projector $(L-\lambda_-I)/(\lambda_+-\lambda_-)$ is holomorphic of rank one, and $M(0)e=e$.
\end{proof}

On $\mathbb P^1$ we use the chordal metric $d([x],[y])=|\det(x,y)|/(\|x\|\,\|y\|)$.
Unit representatives can be chosen with $\|x-y\|\le2d([x],[y])$, since for $\langle x,y\rangle=a\ge0$ one has $d^2=1-a^2$ and $\|x-y\|^2=2-2a$.

\begin{lemma}\label{r:le:lines}
Let $T,S$ be $2\times2$ matrices and $x,y$ unit vectors.
\begin{enumerate}
\item If $Tx,Ty\ne0$ then $d([Tx],[Ty])=|\det T|\,d([x],[y])/(\|Tx\|\,\|Ty\|)$.
\item If $Tx,Sx\ne0$ then $d([Tx],[Sx])\le\|T-S\|/\|Tx\|$.
\item In the situation of Lemma~\ref{r:le:periodic}, if $\lambda_+(v)\ne\lambda_-(u)$ then
\[
d(X(u),X(v))\le\frac{\|L(u)-L(v)\|}{|\lambda_+(v)-\lambda_-(u)|}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\det(Tx,Ty)=\det T\det(x,y)$.
(2) $\det(Tx,Sx)=\det((T-S)x,Sx)$.
(3) For unit vectors $x\in X(u)$ and $y\in X(v)$, triangularizing $L(u)$ in a basis starting with $x$ gives $\lambda_-(u)\det(x,y)=\det(x,L(u)y)=\lambda_+(v)\det(x,y)+\det(x,(L(u)-L(v))y)$.
\end{proof}

The next lemma produces an invariant line for a product of fixed length and identifies it with a continued fraction.

\begin{lemma}\label{r:le:continuation}
Let $0<\rho<1$, $N\ge1$ and $p\in\T$.
Let $X$ be a continuous map from $|u|\le\rho$ to $\mathbb P^1$, holomorphic for $|u|<\rho$, with $X(0)=[e]$.
Put $T(u)=L_{p,N}(u)$.
Suppose that there are $h>0$ and $\kappa<1$ such that for every $|u|\le\rho$ and all unit vectors $y,y'$ with $d([y],X(p^Nu))\le h$ and $d([y'],X(p^Nu))\le h$:
\begin{enumerate}
\item $T(u)y\ne0$ and $d([T(u)y],X(u))\le h$.
\item $d([T(u)y],[T(u)y'])\le\kappa\,d([y],[y'])$.
\end{enumerate}
Then there is a continuous map $Y$ from $|u|\le\rho$ to $\mathbb P^1$ with $d(Y(u),X(u))\le h$ and $Y(u)=[T(u)Y(p^Nu)]$.
It is holomorphic for $|u|<\rho$, and $Y(0)=[e]$.
Its coordinate is a meromorphic function on $D_\rho$ that agrees near $0$ with $H_p=F_{(p^j)}$.
In particular $H_p$ extends meromorphically to $D_\rho$, and its poles are the points where $Y=[e_1]$, with $e_1=(1,0)^T$.
\end{lemma}

\begin{proof}
The iterates $Y_0=X$, $Y_{k+1}(u)=[T(u)Y_k(p^Nu)]$ stay within $h$ of $X$ by (1) and converge uniformly by (2).
Each $Y_k$ is holomorphic, since $T(u)y_k(p^Nu)$ is a zero-free holomorphic lift, so the limit $Y$ is holomorphic in affine charts, and $Y(0)=[e]$ since $M(0)e=e$.
Iterating the invariance gives $Y(u)=[L_{p,kN}(u)Y(p^{kN}u)]$.
For $|u|$ small the coordinate of $Y(p^{kN}u)$ lies in $|w-1|\le1/2$, and the maps $w\mapsto1+p^ju/w$, $j\le kN$, contract that disk by a factor $1/2$ for $|u|\le1/8$, as in the proof of Lemma~\ref{r:le:pair}(1).
So the coordinate of $Y$ differs from the convergent of length $kN$ of $H_p$ by at most $2^{-kN}$, and equals $H_p$ near $0$.
\end{proof}

\subsection{Meromorphy of the reference fraction}\label{r:su:mero}

Buslaev proved that $H_q$ is meromorphic in $\DD$ for every irrational $\theta$~\cite{Buslaev03}.
We include a proof, because its comparison argument is reused in Subsection~\ref{r:su:R5}.

\begin{proposition}\label{r:pr:mero}
For every irrational $\theta$ the function $H_q$ is meromorphic in $\DD$, and in $\DD$
\begin{equation}\label{r:eq:fe}
H_q(u)=1+\frac{qu}{H_q(qu)},\qquad H_{\bar q}(u)=\overline{H_q(\bar u)},\qquad Z(H_q)=qP_q.
\end{equation}
\end{proposition}

\begin{proof}
Suppose first that $\liminf_j|1-q^j|^{1/j}=1$.
Then $f=\exp\sum_jz^j/(j(1-q^j))$ is holomorphic in $\DD$ with $[z^k]f=1/(q;q)_k$ by~\eqref{eq:qexp}, so $G_q=\sum_kq^{k^2}z^k/(q;q)_k$ converges in $\DD$ and $G_q(z)-G_q(qz)=qzG_q(q^2z)$.
The quotient $\varphi(u)=G_q(u)/G_q(qu)$ is meromorphic in $\DD$ with $\varphi(u)=1+qu/\varphi(qu)$, and the contraction argument of Lemma~\ref{r:le:continuation} gives $\varphi=H_q$ near $0$.

Otherwise there is $c>0$ with $|1-q^j|\le e^{-2cj}$ for infinitely many $j$.
Reducing the nearest fraction with denominator $j$ to lowest terms gives roots of unity $w$ of unbounded orders $N\le j$ with $|q-w|\le e^{-cN}$.
Fix $0<r<1$ and work on $|u|\le r$ with $L=L_{w,N}$, $T=L_{q,N}$ and the eigenline $X$ of Lemma~\ref{r:le:periodic}.
By Lemma~\ref{r:le:product} and Cauchy's estimate, $\|L\|+\|L'\|\le e^{o(N)}$.
Telescoping,
\[
T(u)-L(u)=\sum_{i=1}^NL_{w,i-1}(u)\bigl(M(q^iu)-M(w^iu)\bigr)L_{q,N-i}(q^iu),
\]
so $\|T-L\|\le e^{-cN+o(N)}$.
Since $|q^N-1|\le N|q-w|$, $\lambda_+\to1$ and $\lambda_-\to0$, Lemma~\ref{r:le:lines}(3) gives $d(X(q^Nu),X(u))\le e^{-cN+o(N)}$.
We verify Lemma~\ref{r:le:continuation} with $\rho=r$, $p=q$, $h=e^{-cN/2}$ and $N$ large.
If $d([y],X(q^Nu))\le h$, choose $x\in X(u)$ with $\|y-x\|\le4h$.
Then $\|Ty\|\ge|\lambda_+(u)|-e^{-cN+o(N)}-4he^{o(N)}>1/2$, and likewise for $x$.
Since $|\det T|\le r^N$, Lemma~\ref{r:le:lines}(1) gives the Lipschitz constant $4r^N<1$, and Lemma~\ref{r:le:lines}(2) gives $d([Ty],X(u))\le8r^Nh+2\|T-L\|<h$.
So $H_q$ is meromorphic in $D_r$ for every $r<1$.

The functional equation holds between germs, since deleting the first step of the fraction gives $H_q(qu)$, and extends by the identity theorem.
Conjugating the coefficients gives the second identity, and the first shows that $u\ne0$ is a pole of order $b$ exactly when $qu$ is a zero of order $b$, while $H_q(0)=1$.
\end{proof}

\subsection{Two reference lines and one scalar}\label{su:lines}

This subsection compares the products $U_m$ with the reference fraction.
The reference fraction supplies a holomorphic column, invariant under multiplication by $M(qu)$ from the left, and a holomorphic row, invariant from the right.
The two lines are transverse everywhere.
In the frame they define, long products along the actual coefficients are nearly diagonal with a dominant first entry.
A graph transform then makes them exactly triangular, and a single zero-free scalar normalizes the whole matrix.

Fix $0<R<R'<1$.

\begin{lemma}\label{r:le:frame}
There are a holomorphic column $c(u)$ and a holomorphic row $\ell(u)$ on $|u|\le R'$, with $c(0)=e$ and $\ell(0)=(1,0)$, with the following properties.
\begin{enumerate}
\item Neither vanishes as a vector, and the coordinate of $c$ is $H_q(u)$.
\item $(\ell_1+\ell_2)/\ell_1=H_{\bar q}(qu)$ and $\ell(u)c(u)=1$.
\item The matrix $R_0(u)=\bigl[c(u),(-\ell_2(u),\ell_1(u))^T\bigr]$ has determinant one, its inverse has first row $\ell(u)$, and
\begin{equation}\label{r:eq:diag}
R_0(u)^{-1}M(qu)R_0(qu)=\operatorname{diag}(\alpha(u),\beta(u)),\qquad\alpha(0)=1,\quad\alpha\ne0,\quad\beta(u)=-qu/\alpha(u).
\end{equation}
\item Put $\alpha_l(u)=\prod_{i=0}^{l-1}\alpha(q^iu)$ and $\beta_l(u)=\prod_{i=0}^{l-1}\beta(q^iu)$. Then, as $l\to\infty$,
\begin{equation}\label{r:eq:gap}
\sup_{|u|\le R}\bigl|\log|\alpha_l(u)|\bigr|=o(l),\qquad\sup_{|u|\le R}|\beta_l(u)/\alpha_l(u)|\le R^le^{o(l)}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $R'<R''<1$ such that $H_q$ has no pole on $|u|=R''$.
Let $\pi(u)$ be the polynomial with zeros exactly at the poles of $H_q$ in $|u|<R''$, with their orders.
Put $c=(\pi H_q,\pi)^T/\pi(0)$.
At a pole of $H_q$ the first entry is nonzero, and elsewhere the second is nonzero.
So $c$ has no vector zero, and $c(0)=e$ since $H_q(0)=1$.
In the same way choose a holomorphic pair $(f,g)$ without common zeros with $f/g=H_{\bar q}(qu)$ and $g(0)=1$, and put $\ell=(g,f-g)$.
Then $(\ell_1+\ell_2)/\ell_1=f/g$, $\ell$ has no vector zero, and $\ell(0)=(1,0)$.

The coordinate of $M(qu)c(qu)$ is $1+qu/H_q(qu)=H_q(u)$ by~\eqref{r:eq:fe}.
So $\det(M(qu)c(qu),c(u))$ vanishes on an open set, hence identically.
The vector $M(qu)c(qu)$ is nonzero for $u\ne0$, since $M(qu)$ is invertible, and equals $M(0)e=e$ at $u=0$.
Dividing locally by a nonzero component of $c$ gives $M(qu)c(qu)=\alpha(u)c(u)$ with $\alpha$ holomorphic and zero-free, $\alpha(0)=1$.
For rows, $(\ell_1,\ell_2)M(x)=(\ell_1+\ell_2,x\ell_1)$, so right multiplication by $M(x)$ sends the row coordinate $w=(\ell_1+\ell_2)/\ell_1$ to $1+x/w$.
The functional equation for $H_{\bar q}$ at the point $q^2u$ reads $H_{\bar q}(q^2u)=1+qu/H_{\bar q}(qu)$.
So $\ell(u)M(qu)$ has the coordinate of $\ell(qu)$.
As before, $\ell(u)M(qu)=\mu(u)\ell(qu)$ with $\mu$ holomorphic and zero-free, $\mu(0)=1$.

Put $\varkappa(u)=\ell(u)c(u)$.
Then $\ell(u)M(qu)c(qu)$ equals both $\mu(u)\varkappa(qu)$ and $\alpha(u)\varkappa(u)$.
So $\varkappa(u)=0$ exactly when $\varkappa(qu)=0$.
If $\varkappa(u_0)=0$ with $u_0\ne0$, then $\varkappa$ vanishes on the orbit $q^ku_0$, $k\ge0$, which is dense in the circle $|u|=|u_0|$.
Then $\varkappa$ vanishes on that circle and hence identically, contradicting $\varkappa(0)=(1,0)e=1$.
So $\varkappa$ has no zeros, and we replace $\ell$ by $\ell/\varkappa$.
The properties already proved remain true, and now $\ell c=1$.

The determinant of $R_0$ is $c_1\ell_1+c_2\ell_2=1$.
So $R_0^{-1}=\bigl(\begin{smallmatrix}\ell_1&\ell_2\\-c_2&c_1\end{smallmatrix}\bigr)$, whose first row is $\ell$.
The first column of $R_0(u)^{-1}M(qu)R_0(qu)$ is $R_0(u)^{-1}\alpha(u)c(u)=\alpha(u)e_1$.
Its first row is $\mu(u)\ell(qu)R_0(qu)=\mu(u)e_1^T$.
Hence the matrix is diagonal and $\mu=\alpha$.
Its determinant is $\det M(qu)=-qu$, which gives $\beta$.

For part~(4), $\alpha$ has a holomorphic logarithm $\lambda$ on $|u|\le R'$ with $\lambda(0)=0$.
Given $\varepsilon>0$, a Taylor polynomial $P(u)=\sum_{k=1}^KP_ku^k$ satisfies $|\lambda-P|\le\varepsilon$ on $|u|\le R$.
Then
\[
\Bigl|\sum_{i=0}^{l-1}P(q^iu)\Bigr|\le\sum_{k=1}^K|P_k|\,\Bigl|\sum_{i=0}^{l-1}q^{ik}\Bigr|\le\sum_{k=1}^K\frac{2|P_k|}{|1-q^k|},
\]
which is independent of $l$.
Hence $|\log|\alpha_l(u)||\le|\sum_{i<l}\lambda(q^iu)|\le C_\varepsilon+\varepsilon l$.
Finally $|\beta_l/\alpha_l|=|u|^l/|\alpha_l|^2$, which gives the second bound.
\end{proof}

The next proposition is the comparison on which the proofs of Theorems~\ref{th:R1}--\ref{th:R3} rest.
No sum of the perturbations $a_{j+1}/a_j-q$ is assumed finite.
Errors far from the end of the product lose their influence on its last row.

\begin{proposition}\label{r:pr:scalar}
Assume~\eqref{eq:aassume} and fix $0<r<1$.
Choose $r<R<R'<1$ and the frame of Lemma~\ref{r:le:frame}.
There are a holomorphic column $W$ on $|z|\le r$ without vector zeros, and, for all large $m$, zero-free holomorphic functions $g_m$ on $|z|\le r$, with $W(0)=e$ and $g_m(0)=1$, such that
\begin{equation}\label{eq:R18}
\frac{U_m(z)}{g_m(z)}=W(z)\,\ell(a_mz)+o(1)
\end{equation}
uniformly on $|z|\le r$ in matrix norm, as $m\to\infty$.
\end{proposition}

\begin{proof}
Put $u_j=a_jz$.
Since $|a_j|\to1$, there is $J_0$ with $|u_j|\le R$ for $j\ge J_0$ and $|z|\le r$.
For $j\ge J_0$ and $l\ge0$ put
\[
K_{j,l}=\frac{R_0(u_j)^{-1}M(u_{j+1})\cdots M(u_{j+l})R_0(u_{j+l})}{\alpha_l(u_j)}.
\]
Applying~\eqref{r:eq:diag} at the points $q^iu$, $0\le i<l$, gives
\[
R_0(u)^{-1}M(qu)\cdots M(q^lu)R_0(q^lu)=\operatorname{diag}(\alpha_l(u),\beta_l(u)).
\]
For each fixed $i$, $u_{j+i}-q^iu_j=z(a_{j+i}-q^ia_j)\to0$ uniformly on $|z|\le r$, by~\eqref{eq:aassume}.
The frame is uniformly continuous on $|u|\le R$, and $|\alpha_l|$ is bounded below there for each fixed $l$.
Hence for every fixed $k$, uniformly on $|z|\le r$ and $0\le l\le k$,
\begin{equation}\label{r:eq:blocks}
K_{j,l}=\operatorname{diag}\bigl(1,\beta_l(u_j)/\alpha_l(u_j)\bigr)+o(1)\qquad(j\to\infty).
\end{equation}

By~\eqref{r:eq:gap}, choose $k$ with $|\beta_k/\alpha_k|\le1/8$ on $|u|\le R$.
By~\eqref{r:eq:blocks}, choose $J\ge J_0$ so large that for $j_b=J+bk$, $b\ge0$,
\[
K_b:=K_{j_b,k}=\begin{pmatrix}\mu_b&x_b\\y_b&\nu_b\end{pmatrix},\qquad|\mu_b-1|,\ |x_b|,\ |y_b|\le\frac1{32},\qquad|\nu_b|\le\frac5{32}.
\]
Moreover $\mu_b-1$, $x_b$ and $y_b$ tend to zero uniformly as $b\to\infty$.
At $z=0$ all $u_j$ vanish, and $R_0(0)^{-1}M(0)R_0(0)=\operatorname{diag}(1,0)$.
So $K_b(0)=\operatorname{diag}(1,0)$.

The matrix $K_b$ sends $(1,\varphi)^T$ to $(\mu_b+x_b\varphi,y_b+\nu_b\varphi)^T$.
In the second-over-first coordinate it acts by
\[
f_b(\varphi)=\frac{y_b+\nu_b\varphi}{\mu_b+x_b\varphi}.
\]
For $|\varphi|\le1/4$ the denominator has modulus at least $1-\frac1{32}-\frac1{32}\cdot\frac14=\frac{123}{128}$.
The numerator has modulus at most $\frac1{32}+\frac5{32}\cdot\frac14=\frac9{128}$.
So $f_b$ maps $|\varphi|\le1/4$ into itself.
Its derivative is $\det K_b/(\mu_b+x_b\varphi)^2$, and
\[
\frac{|\det K_b|}{|\mu_b+x_b\varphi|^2}\le\frac{(33/32)(5/32)+(1/32)^2}{(123/128)^2}<\frac12.
\]
So $f_b$ is $\frac12$-Lipschitz there.
The functions $f_b\circ f_{b+1}\circ\cdots\circ f_{N-1}(0)$ are holomorphic in $z$ and converge uniformly as $N\to\infty$.
Indeed, changing the innermost input within the disk changes the output by at most $2^{-(N-b)}/2$.
Call the limits $\varphi_b$.
They are holomorphic on $|z|<r$, continuous on $|z|\le r$, and satisfy $\varphi_b=f_b(\varphi_{b+1})$ and $|\varphi_b|\le1/4$.
From $|\varphi_b|\le|f_b(0)|+|\varphi_{b+1}|/2$ we get $\sup|\varphi_b|\le2\sup_{i\ge b}\sup|f_i(0)|$, which tends to zero because $f_i(0)=y_i/\mu_i$.
At $z=0$ every $f_b$ is identically zero, so $\varphi_b(0)=0$.

Put $S_b=\bigl(\begin{smallmatrix}1&0\\\varphi_b&1\end{smallmatrix}\bigr)$ and $\gamma_b=\mu_b+x_b\varphi_{b+1}$.
Then $|\gamma_b|\ge123/128$ and $\gamma_b(0)=1$.
Direct multiplication, using $y_b+\nu_b\varphi_{b+1}=\gamma_b\varphi_b$, gives the exact identity
\begin{equation}\label{r:eq:triang}
\gamma_b^{-1}S_b^{-1}K_bS_{b+1}=\begin{pmatrix}1&v_b\\0&\rho_b\end{pmatrix},\qquad v_b=\frac{x_b}{\gamma_b}\to0,\qquad\rho_b=\frac{\det K_b}{\gamma_b^2},\quad|\rho_b|<\frac12.
\end{equation}
The product of these triangular matrices for $b=0,\dots,N-1$, in increasing order, is
\[
\Pi_N=\begin{pmatrix}1&\tau_N\\0&\rho_0\cdots\rho_{N-1}\end{pmatrix},\qquad\tau_N=\sum_{b=0}^{N-1}v_b\prod_{b<i<N}\rho_i.
\]
So $|\tau_N|\le\sum_{b<N}2^{-(N-1-b)}\sup|v_b|$, which tends to zero after splitting the sum at a fixed large $b$.
The lower right entry has modulus at most $2^{-N}$.
Hence $\Pi_N\to e_1e_1^T$ uniformly on $|z|\le r$.

Let $m=j_N+l$ with $0\le l<k$.
In the product $R_0(u_J)^{-1}M(u_{J+1})\cdots M(u_{j_N})R_0(u_{j_N})$ insert $R_0(u_{j_b})R_0(u_{j_b})^{-1}$ at the end of each block of length $k$.
This shows that the product equals $\prod_{b=0}^{N-1}\alpha_k(u_{j_b})K_b$.
By~\eqref{r:eq:triang}, $\prod_{b=0}^{N-1}K_b=\bigl(\prod_b\gamma_b\bigr)S_0\Pi_NS_N^{-1}$.
Hence
\[
U_m=U_JR_0(u_J)\Bigl(\prod_{b=0}^{N-1}\alpha_k(u_{j_b})\gamma_b\Bigr)\alpha_l(u_{j_N})\,S_0\Pi_NS_N^{-1}K_{j_N,l}R_0(u_m)^{-1}.
\]
Put
\begin{equation}\label{r:eq:gm}
g_m=\alpha_l(u_{j_N})\prod_{b=0}^{N-1}\alpha_k(u_{j_b})\gamma_b,\qquad W=U_JR_0(u_J)S_0e_1.
\end{equation}
These are holomorphic, $g_m$ is zero-free and $g_m(0)=1$.
The column $W$ has no zero for $z\ne0$, since $U_JR_0(u_J)S_0$ is invertible there.
At $z=0$, $W(0)=M(0)^Je=e$.
The matrices $S_N^{-1}$, $K_{j_N,l}$ and $R_0(u_m)^{-1}$ are bounded uniformly in $N$, $l<k$ and $|z|\le r$.
Moreover $S_N^{-1}\to I$, and by~\eqref{r:eq:blocks} the first row of $K_{j_N,l}$ tends to $e_1^T$ uniformly for $l<k$.
Since $\Pi_N-e_1e_1^T\to0$,
\[
\frac{U_m}{g_m}=W\,e_1^TR_0(u_m)^{-1}+o(1)=W\,\ell(u_m)+o(1).
\]
This proves~\eqref{eq:R18} for all large $m$.
\end{proof}

No division by a component of $W$ or by the pairing of $\ell(a_mz)$ with a column has occurred.
This is what allows collisions between true poles and extra zeros.

\subsection{Proofs of Theorems~\ref{th:R1}--\ref{th:R4}}\label{su:Rproofs}

\begin{proof}[Proof of Theorem~\ref{th:R1}]
Lemma~\ref{r:le:pair} gives the germ $F_a$ and the identification of the diagonal with coprime pairs of full degree.
Fix $0<r<1$ and apply Proposition~\ref{r:pr:scalar}.
Along indices with $a_m\to t$, $\ell(a_mz)\to\ell(tz)$ uniformly on $|z|\le r$.
Multiplying~\eqref{eq:R18} by $e$ gives
\begin{equation}\label{r:eq:limit}
\frac1{g_m}\binom{A_m}{B_m}\longrightarrow\binom{W_1}{W_2}b_t,\qquad b_t(z)=\ell(tz)e=\ell_1(tz)+\ell_2(tz),
\end{equation}
uniformly on $|z|\le r$.
Both components of the limit equal one at $z=0$.
Near $0$ the quotients $A_m/B_m$ tend to $F_a$ by Lemma~\ref{r:le:pair}, and by~\eqref{r:eq:limit} they tend to $W_1/W_2$.
Since $(a_m)$ is bounded, some subsequence has a limit phase, so $W_1/W_2=F_a$ near $0$.
Hence $F_a$ extends meromorphically to $D_r$.
The extensions for different $r$ agree near $0$, so $F_a$ is meromorphic in $\DD$.
Since $W$ has no vector zero, the zero divisors of $W_1$ and $W_2$ on $D_r$ are $Z(F_a)$ and $P(F_a)$.

The row $\ell$ has no vector zero, so $\ell_1+\ell_2$ and $\ell_1$ have no common zero.
Hence the zero divisor of $b_t$ is that of $H_{\bar q}(qtz)$ by Lemma~\ref{r:le:frame}(2).
By~\eqref{r:eq:fe}, $Z(H_{\bar q})=\overline{Z(H_q)}=\bar q\,\overline{P_q}$.
So the zero divisor of $b_t$ on $D_r$ is $(qt)^{-1}\bar q\,\overline{P_q}=q^{-2}t^{-1}\overline{P_q}=E_t$.
This accounts for both factors $q^{-1}$ in~\eqref{eq:Et}.
The zero divisors of the limits in~\eqref{r:eq:limit} are therefore $Z(F_a)+E_t$ and $P(F_a)+E_t$, with orders added where the factors vanish together.

Let $\Omega$ be a Jordan domain with closure in $D_r$ whose boundary misses the zeros of the limit $W_2b_t$.
Surround the finitely many zeros of $W_2b_t$ in $\Omega$ by disjoint small circles inside $\Omega$.
On the compact set $\overline\Omega$ minus the open disks, $|W_2b_t|$ is bounded below by a positive constant.
By uniform convergence and since $g_m$ has no zeros, $B_m$ has no zeros there for large $m$.
Rouch\'e's theorem on each small circle gives the exact counts.
The same argument applies to $A_m$.
This proves~\eqref{eq:R2} and the exact counts, without any regularity of $\partial\Omega$.
Since $r<1$ is arbitrary, the statements hold in $\DD$.

On a compact set $K\subset D_r$ that misses $\supp(P(F_a)+E_t)$, the limit $W_2b_t$ is bounded below.
So $A_m/B_m=(A_m/g_m)/(B_m/g_m)\to W_1/W_2=F_a$ uniformly on $K$.
Let $z_0\in\supp E_t$ be a point that is not a pole of $F_a$, and let $\Delta$ be a closed disk about $z_0$ on which $F_a$ is holomorphic.
Since $W_2b_t$ vanishes at $z_0$, Rouch\'e's theorem gives a zero of $B_m$ in $\Delta$ for all large $m$ along the indices.
By Lemma~\ref{r:le:pair}(2) it is not a zero of $A_m$, so $A_m/B_m$ has a pole in $\Delta$.
Thus $\sup_\Delta|A_m/B_m-F_a|=\infty$ for all large $m$, and uniform convergence fails on $\Delta$.
\end{proof}

The numerator counts show that the extra zeros and poles approach the same points.
They remain uncanceled at every finite length, by the coprimality in Lemma~\ref{r:le:pair}.

\begin{lemma}\label{r:le:cluster}
Under~\eqref{eq:aassume}, every point of $\T$ is a cluster point of $(a_{2n})_{n\ge1}$.
\end{lemma}

\begin{proof}
The set $C$ of cluster points is a nonempty compact subset of $\T$, because $|a_j|\to1$.
If $a_{2n}\to t$ along some indices, then $a_{2n+2}=a_{2n}(a_{2n+1}/a_{2n})(a_{2n+2}/a_{2n+1})\to tq^2$ along the same indices.
So $q^2C\subseteq C$.
Since $q^2$ is an irrational rotation, every forward orbit $tq^{2k}$ is dense in $\T$.
As $C$ is closed, $C=\T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:R2}]
Suppose that~\eqref{eq:R3} fails for a cluster point $t$ of $(a_{2n})_{n\in I}$.
Then there is a point $z_0\in\supp E_t\cap D_s$ that is not a pole of $F_a$.
Choose a closed disk $\Delta\subset D_s$ about $z_0$ that contains no pole of $F_a$.
It is a regular compactum.
Along indices $n\in I$ with $a_{2n}\to t$, Theorem~\ref{th:R1} shows that uniform convergence fails on $\Delta$.

Conversely, suppose that~\eqref{eq:R3} holds and that convergence fails on some regular compactum $K\subset D_s$.
Then there are $\varepsilon>0$ and an infinite set $I'\subseteq I$ with $\sup_K|A_{2n}/B_{2n}-F_a|\ge\varepsilon$ for $n\in I'$, where the supremum may be infinite.
Pass to a further infinite subset along which $a_{2n}\to t$.
The phase $t$ is a cluster point of $(a_{2n})_{n\in I}$.
The set $K$ misses $\supp P(F_a)$, and by~\eqref{eq:R3} it then misses $\supp E_t\cap D_s$.
So $K$ misses $\supp(P(F_a)+E_t)$, and Theorem~\ref{th:R1} gives uniform convergence on $K$ along the subset.
This is a contradiction.

If the inclusion holds for some $t\in\T$, Lemma~\ref{r:le:cluster} gives an infinite set $I$ with $a_{2n}\to t$ along $I$.
Then $t$ is the only cluster point of $(a_{2n})_{n\in I}$, and $I$ gives a BGW subsequence.
Conversely, any cluster point of a BGW subsequence satisfies the inclusion.

For the full diagonal every $t\in\T$ is a cluster point, by Lemma~\ref{r:le:cluster}.
If $H_q$ has no pole in $D_s$, then $\supp E_t\cap D_s$ is empty for every $t$, and~\eqref{eq:R3} holds.
If $H_q$ has a pole $p\in D_s$, the points $q^{-2}t^{-1}\bar p$, $t\in\T$, fill the circle $|z|=|p|$ inside $D_s$.
The function $F_a$ has only finitely many poles on this circle.
So some $t$ violates~\eqref{eq:R3}, and the full diagonal fails.

Finally let $F_a=H_q$ and $S=\supp P_q\cap D_s$.
The map $\sigma_t(z)=q^{-2}t^{-1}\bar z$ preserves moduli, and $\supp E_t\cap D_s=\sigma_t(S)$.
On each circle $|z|=\varrho<s$ the set $S$ is finite, and $\sigma_t$ maps the circle injectively to itself.
So $\sigma_t(S)\subseteq S$ holds exactly when $\sigma_t(S)=S$.
As $t$ runs over $\T$, the maps $\sigma_t$ run over all reflections $z\mapsto b\bar z$, $b\in\T$, in lines through $0$.
No matching of orders is needed, because the true poles are excluded from the regular compacta.
\end{proof}

We record the form of Theorem~\ref{th:R2} used in Section~\ref{se:angles}.

\begin{corollary}[Reflection criterion]\label{r:co:reflect}
Let $\theta$ be irrational, $0<s\le1$, and let $S$ be the set of poles of $H_q$ in $D_s$.
A BGW subsequence for $H_q$ on $D_s$ exists if and only if there is $b\in\T$ with $\{b\bar z:z\in S\}=S$.
In that case every infinite set $I$ with $q^{2n}\to q^{-2}b^{-1}$ along $n\in I$ gives such a subsequence $[n/n]_{H_q}$, $n\in I$.
\end{corollary}

\begin{proof}
For $F_a=H_q$ we have $a_{2n}=q^{2n}$.
The reflection $z\mapsto b\bar z$ equals $\sigma_t$ with $t=q^{-2}b^{-1}$.
So the corollary is the last part of Theorem~\ref{th:R2} together with the first part applied to an index set whose only cluster point is $t$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:R3}]
Fix $t_1\in\T$.
A point of $\supp E_{t_1}$ has the form $q^{-2}t_1^{-1}\bar p_1$ with $p_1\in\supp P_q$, and similarly for $t_2$.
Two such points coincide only if $t_2=t_1\bar p_2/\bar p_1$.
Since $\supp P_q$ is countable, we can choose $t_2$ outside this countable set.
Then $\supp E_{t_1}\cap\supp E_{t_2}=\emptyset$.
By Lemma~\ref{r:le:cluster} choose infinite sets $I_1,I_2$ with $a_{2n}\to t_i$ along $I_i$.
Let $z_0\in \DD$ be a point that is not a pole of $F_a$.
For some $i$ the point $z_0$ is not in $\supp E_{t_i}$.
The support of $P(F_a)+E_{t_i}$ is discrete in $\DD$, so a closed disk about $z_0$ misses it.
Theorem~\ref{th:R1} gives uniform convergence on that disk along $I_i$.

For capacity, fix a compact $K\subset \DD$ and $\varepsilon>0$, and let $\mathcal E_n$ be the set of $z\in K$ with $|[n/n](z)-F_a(z)|>\varepsilon$.
Suppose that the capacity of $\mathcal E_n$ does not tend to zero.
Then there are $\eta>0$ and an infinite set of $n$ with $\capa(\mathcal E_n)\ge\eta$.
Pass to a further infinite set along which $a_{2n}\to t$.
Choose $r<1$ with $K\subset D_r$.
Only finitely many points $z_1,\dots,z_b$ of $\supp(P(F_a)+E_t)$ lie in $\overline{D_r}$.
Fix $0<\delta<1/2$.
Theorem~\ref{th:R1} gives uniform convergence on $K$ minus the open disks of radius $\delta$ about the $z_i$.
So $\mathcal E_n$ lies in the union $U_\delta$ of these disks for large $n$.
If $b=0$, then $\mathcal E_n$ is empty for large $n$, and otherwise $\capa(\mathcal E_n)\le2(2\delta)^{1/b}$ by Lemma~\ref{le:cap}(b), which tends to zero with $\delta$.
This contradicts $\capa(\mathcal E_n)\ge\eta$.
So the full diagonal converges in capacity on $K$.

For~\eqref{eq:R4} let $Q=B_{2n}$ and $c_n=[z^n]Q$.
Fix $\varepsilon>0$.
By Lemma~\ref{r:le:product} with $p_N=q$, fix $k$ with $\sup_{|u|\le1}\|L_{q,k}(u)\|\le e^{\varepsilon k}$.
Put $\tilde a_j=a_j/|a_j|$.
For each fixed $i$, $a_{j+i}-q^i\tilde a_j\to0$ by~\eqref{eq:aassume}.
So for $|z|\le1$ the block $M(a_{j+1}z)\cdots M(a_{j+k}z)$ differs by $o(1)$ from $L_{q,k}(\tilde a_jz)$ as $j\to\infty$.
Hence every late block of length $k$ has norm at most $e^{2\varepsilon k}$ on $|z|\le1$.
Split $U_{2n}$ into a fixed initial product, about $2n/k$ late blocks, and a final product of fewer than $k$ factors.
Since $\|M(x)\|\le2$ for $|x|\le1$ and $\sup_j|a_j|<\infty$, the first and last pieces are bounded independently of $n$.
So $\log\sup_{|z|=1}\|U_{2n}(z)\|\le C_\varepsilon+4\varepsilon n$.
As $\varepsilon$ is arbitrary and $|Q|\le\|U_{2n}\|\,\|e\|$,
\begin{equation}\label{r:eq:haarbounds}
\log\|Q\|_{\T}=o(n),\qquad\log|c_n|=\sum_{j=1}^n\log|a_{2j}|=o(n),
\end{equation}
using~\eqref{eq:R7} and $\log|a_j|\to0$.

Write the zeros of $Q$ as $\zeta_j=r_je^{i\phi_j}$, $j=1,\dots,n$, with multiplicity.
By~\eqref{eq:R7}, $Q$ has exactly $n$ zeros, none at $0$.
Let $m_n$ be the mean of $\log|Q|$ on $\T$.
Jensen's formula applied to $Q=\prod_j(1-z/\zeta_j)$ and to $Q=c_n\prod_j(z-\zeta_j)$ gives
\[
0\le\sum_j\log^+\frac1{r_j}=m_n=\log|c_n|+\sum_j\log^+r_j\le\log\|Q\|_\T.
\]
With~\eqref{r:eq:haarbounds} this gives $\sum_j|\log r_j|=o(n)$.
Moreover $\int|\log|Q||\,dx/2\pi=2\int\log^+|Q|\,dx/2\pi-m_n\le2\log^+\|Q\|_\T=o(n)$.
For $k\ge1$ the Fourier coefficient of $\log|Q(e^{ix})|$ is
\[
\int_0^{2\pi}\log|Q(e^{ix})|\,e^{-ikx}\frac{dx}{2\pi}=-\frac1{2k}\sum_je^{-k|\log r_j|}e^{-ik\phi_j}.
\]
For a zero with $r_j\ne1$ this follows from the expansion $\log|1-\varrho e^{iy}|=-\Re\sum_{k\ge1}\varrho^ke^{iky}/k$ for $\varrho<1$, after writing $1-e^{ix}/\zeta_j$ as $1-\varrho e^{i(x-\phi_j)}$ with $\varrho=1/r_j$ when $r_j>1$, and as $-(e^{ix}/\zeta_j)(1-r_je^{i(\phi_j-x)})$ when $r_j<1$.
For $r_j=1$ let $\varrho\uparrow1$.
Since $|1-\varrho e^{iy}|^2=(1-\varrho)^2+4\varrho\sin^2(y/2)$, the functions $\log|1-\varrho e^{iy}|$ for $\varrho\ge1/2$ have an integrable majorant, and dominated convergence applies.
The left side has modulus at most $\int|\log|Q||\,dx/2\pi=o(n)$.
Removing the weights changes the sum by at most $\sum_j(1-e^{-k|\log r_j|})\le k\sum_j|\log r_j|=o(n)$.
Hence $n^{-1}\sum_je^{-ik\phi_j}\to0$ for every integer $k\ne0$, the case $k<0$ following by conjugation.
By Weyl's criterion the measures $n^{-1}\sum_j\delta_{e^{i\phi_j}}$ converge weakly to $d\phi/2\pi$.
For $\eta>0$ the proportion of zeros with $|\log r_j|>\eta$ is at most $(\eta n)^{-1}\sum_j|\log r_j|\to0$.
A bounded continuous function on $\C$ is uniformly continuous on the annulus $e^{-\eta}\le|z|\le e^\eta$.
So the measures in~\eqref{eq:R4} have the same weak limit as their angular projections.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:R4}]
Let $T_3$ be the germ of $1+a_3z/(1+a_4z/(1+\cdots))$.
Its coefficients satisfy~\eqref{eq:aassume}, so $T_3$ is meromorphic in $\DD$ by Theorem~\ref{th:R1}.
It does not depend on $a_2$, and $T_3(0)=1$.
The identity of germs
\begin{equation}\label{r:eq:head}
F_a=1+\frac{a_1zT_3}{T_3+a_2z}
\end{equation}
extends to $\DD$.
Let $z\ne0$ be a point of $\DD$.
If $T_3$ has a pole at $z$, then $T_3/(T_3+a_2z)=1/(1+a_2z/T_3)$ is holomorphic at $z$ with value one, so $z$ is not a pole of $F_a$.
If $T_3$ is holomorphic at $z$, then $z$ is a pole of $F_a$ exactly when $T_3(z)+a_2z=0$.
Indeed, then $T_3(z)=-a_2z\ne0$, so the numerator $a_1zT_3$ does not vanish at $z$.
The denominator $T_3+a_2z$ is not identically zero, since it equals one at $0$.
So the poles of $F_a$ in $\DD\setminus\{0\}$ are the points $z$ where $T_3$ is holomorphic and $a_2=\Phi(z)$, with $\Phi(z)=-T_3(z)/z$.

Let $p\in D_s$ be a pole of $H_q$ and let $\Gamma$ be the circle $|z|=|p|$.
Suppose a BGW subsequence on $D_s$ exists.
By Theorem~\ref{th:R2} there is $t\in\T$ with~\eqref{eq:R3}.
The point $q^{-2}t^{-1}\bar p$ lies in $\supp E_t\cap\Gamma$, so $F_a$ has a pole on $\Gamma$.
Hence $a_2\in\Phi(\Gamma')$, where $\Gamma'$ is $\Gamma$ minus the finitely many poles of $T_3$ on it.
Neither $\Gamma$ nor $\Phi$ depends on $a_2$.
The set $\Gamma'$ is a countable union of compact arcs on which $\Phi$ is smooth, hence Lipschitz.
Cover such an arc of length $\lambda$ by $N$ subarcs of length $\lambda/N$.
If $\Phi$ has Lipschitz constant $C$ on the arc, the image lies in $N$ disks of radius $C\lambda/N$, of total area $\pi C^2\lambda^2/N$.
So each image has planar measure zero, and so has $\Phi(\Gamma')$.
Changing one coefficient preserves~\eqref{eq:aassume}.
This proves the theorem.
\end{proof}

By~\eqref{r:eq:head}, changing only the coefficient $a_1\ne0$ leaves the poles of $F_a$ and their orders unchanged.
This is why the theorem varies $a_2$.

\subsection{An interval of failure near the angle $1/12$}\label{r:su:R5}

This subsection proves Theorem~\ref{th:R5}.
At the rational angle $1/12$ the product of twelve consecutive matrices has trace one, so its two eigenvalues stay apart on $D_{17/20}$.
The leading eigenline is horizontal exactly at two points, which we locate in explicit rational disks.
Lemma~\ref{r:le:continuation} then continues this line to every angle within $10^{-12}$ of $1/12$, with an error so small that the count of horizontal points does not change.
The argument controls each block of twelve factors at its own starting phase.
It never compares a long orbit of the irrational rotation with the periodic orbit.

\emph{Computer-assisted steps.}
The coefficient table~\eqref{r:eq:table} is an exact computation in $\mathbb Q(\sqrt3,i)$.
The rational inequalities in Table~\ref{r:tab:disks}, the two Taylor sums~\eqref{r:eq:taylor} and the product bound~\eqref{r:eq:outer} are finite computations with rational numbers.
They were verified independently in exact rational arithmetic and in ball arithmetic at 256 bits, by the scripts \texttt{r5\_ball.py} and \texttt{r5\_rational.py}, which accompany the manuscript in \texttt{anc/} (Subsection~\ref{su:computer}).
All other steps are proved in the text.

Let $\omega=e^{2\pi i/12}=(\sqrt3+i)/2$ and $r=17/20$.
Write
\[
L=L_{\omega,12}=\begin{pmatrix}L_{11}&L_{12}\\L_{21}&L_{22}\end{pmatrix}.
\]
By Lemma~\ref{r:le:periodic}, $\operatorname{tr}L=1$ and $\det L=-u^{12}$, so $L_{22}=1-L_{11}$.
On $|u|\le r$ we have $r^{12}<0.143$.
Put $\varpi=1+4u^{12}$.
Then $\Re\varpi\ge1-4r^{12}>0.428$ and $|\varpi|\le1.572$, so the principal square root satisfies $\Re\sqrt\varpi=\sqrt{(|\varpi|+\Re\varpi)/2}\ge\sqrt{\Re\varpi}>0.64$.
Hence
\begin{equation}\label{r:eq:gap12}
\Re\lambda_+>0.82,\qquad\Re\lambda_-<0.18,\qquad|\lambda_+|<2,\qquad|\lambda_+(u)-\lambda_-(v)|>0.64
\end{equation}
for all $u,v$ in the closed disk $|u|\le r$.
This gap holds at every argument, in particular at the rotated starting points of all blocks.

Starting with the column $(1,0)^T$ and replacing $(\xi,\eta)$ by $(\xi+\omega^ju\eta,\xi)$ for $j=12,11,\dots,1$ computes the first column $(L_{11},L_{21})^T$.
With $s_0=\sqrt3$ the result is
\begin{equation}\label{r:eq:table}
\begin{array}{c|c|c}
k&[u^k]L_{11}&[u^k]\,2L_{21}\\\hline
0&1&2\\
1&-1&-2-s_0-i\\
2&1+s_0&3+3s_0+(3+s_0)i\\
3&-3-2s_0&-6-4s_0-(6+4s_0)i\\
4&5+3s_0&5+3s_0+(9+5s_0)i\\
5&-4-2s_0&-2-(4+2s_0)i\\
6&1&0
\end{array}
\end{equation}
So $L_{21}$ is a polynomial of degree five, with leading coefficient of modulus $\frac12|2+(4+2\sqrt3)i|>3$.

For $v\in\C$ write $|v|_1=|\Re v|+|\Im v|$.
Let $c_\iota=(x_\iota+iy_\iota)/10^6$ for $\iota=1,\dots,5$ and $\delta=10^{-3}$.
Table~\ref{r:tab:disks} lists the centers and certified strict bounds.

\begin{table}[ht]
\centering
\begin{tabular}{c|r|r|c|c|c|c}
$\iota$&$x_\iota$&$y_\iota$&$10^5|L_{21}(c_\iota)|_1$&derivative&$\Re L_{11}(c_\iota)$&$|u|$ on the disk\\\hline
1&$-222129$&$-459697$&$<1$&$\Re L_{21}'(c_1)>6$&$<1/20$&$(0.50,0.52)$\\
2&$37479$&$509174$&$<1$&$\Re L_{21}'(c_2)>5$&$>19/20$&$(0.50,0.52)$\\
3&$756430$&$286771$&$<1$&$\Im L_{21}'(c_3)>2$&$>19/20$&$(0.80,0.81)$\\
4&$511702$&$-626566$&$<1$&$-\Im L_{21}'(c_4)>3$&$<1/20$&$(0.80,0.81)$\\
5&$1465555$&$-392694$&$<1$&$-\Re L_{21}'(c_5)>10$&not used&$(1.51,1.53)$
\end{tabular}
\caption{Centers of the five disks $|u-c_\iota|\le\delta$ and certified bounds at the centers.}\label{r:tab:disks}
\end{table}

In each real or imaginary part of $L_{11}(c_\iota)$, $L_{21}(c_\iota)$ and $L_{21}'(c_\iota)$, the number $\sqrt3$ occurs linearly.
Each bound in the table is checked at the two endpoints $1732050807/10^9$ and $1732050808/10^9$, which bracket $\sqrt3$.
The last column is checked by squaring.
The closed disks are pairwise disjoint and lie in $|u|<8/5$.
Write $C_k=[u^k]L_{21}$ and $A_k=[u^k]L_{11}$.
From~\eqref{r:eq:table},
\begin{equation}\label{r:eq:taylor}
\sum_{k=2}^5\binom k2|C_k|_1\Bigl(\frac85\Bigr)^{k-2}<500,\qquad\sum_{k=1}^6k|A_k|_1<110.
\end{equation}

\begin{lemma}\label{r:le:disks}
The five roots of $L_{21}$ are simple, and the $\iota$-th disk contains exactly one of them.
On each circle $|u-c_\iota|=\delta$ one has $|L_{21}(u)|>10^{-3}$, and on $|u|=r$ one has
\begin{equation}\label{r:eq:outer}
|L_{21}(u)|>3(0.33)^2(0.04)^2(0.66)>3\cdot10^{-4}.
\end{equation}
At the roots in the disks $1$ and $4$ the eigenvalue $L_{11}$ of $L$ equals $\lambda_-$, and at the roots in the disks $2$ and $3$ it equals $\lambda_+$.
\end{lemma}

\begin{proof}
For $|u-c_\iota|\le\delta$, Taylor's formula with integral remainder gives
\[
|L_{21}(u)-L_{21}(c_\iota)-L_{21}'(c_\iota)(u-c_\iota)|\le\frac{\delta^2}2\max_{|v|\le8/5}|L_{21}''(v)|\le500\delta^2,
\]
by the first sum in~\eqref{r:eq:taylor}.
So on the circle $|u-c_\iota|=\delta$,
\[
|L_{21}(u)-L_{21}'(c_\iota)(u-c_\iota)|<10^{-5}+500\delta^2=0.00051<2\delta\le|L_{21}'(c_\iota)|\,\delta.
\]
By Rouch\'e's theorem $L_{21}$ has exactly one zero in the disk, and it is simple.
Five disjoint disks account for all five roots.
Also $|L_{21}(u)|>2\delta-0.00051>10^{-3}$ on the circle.
On $|u|=r$, factor $L_{21}=C_5\prod_\iota(u-\zeta_\iota)$.
The distance from $u$ to the roots in disks $1,2$ is at least $0.85-0.52=0.33$, to those in disks $3,4$ at least $0.85-0.81=0.04$, and to the root in disk $5$ at least $1.51-0.85=0.66$.
With $|C_5|>3$ this gives~\eqref{r:eq:outer}.
At a root of $L_{21}$ the matrix $L$ is upper triangular, so $L_{11}$ and $L_{22}=1-L_{11}$ are its eigenvalues.
On the four inner disks the second sum in~\eqref{r:eq:taylor} gives $|L_{11}(u)-L_{11}(c_\iota)|<110\delta=0.11$, since these disks lie in $|u|<1$.
So $\Re L_{11}<0.16$ at the roots in disks $1$ and $4$, and $\Re L_{11}>0.84$ at those in disks $2$ and $3$.
Comparison with~\eqref{r:eq:gap12} identifies the eigenvalue.
\end{proof}

Let $X$ be the eigenline of $\lambda_+$ on $|u|\le r$, from Lemma~\ref{r:le:periodic}, and let $E=[e_1]$.
The line $X(u)$ equals $E$ exactly when $e_1$ is an eigenvector for $\lambda_+$, that is, when $L_{21}(u)=0$ and $L_{11}(u)=\lambda_+(u)$.
By Lemma~\ref{r:le:disks} this happens exactly at the roots $\zeta_2,\zeta_3$ in disks $2$ and $3$.
Near such a root the vector $(\lambda_+-L_{22},L_{21})^T$ spans $X$.
Its first entry equals $2L_{11}-1$ at the root, which has real part above $0.68$.
So the ratio of the second entry of $X$ to the first is $L_{21}/(\lambda_+-L_{22})$ near the root, and it has a simple zero there.
The disks $2$ and $3$ lie in different annuli.
In disk $2$ the real part is below $0.039$ and the imaginary part above $0.508$.
In disk $3$ the real part is above $0.755$ and the imaginary part below $0.288$.
All these coordinates are positive.
Since $0.039\cdot0.288<0.508\cdot0.755$, two points chosen in the disks $2$ and $3$ have different arguments.

\begin{lemma}\label{r:le:continue12}
Let $p=e^{2\pi i\vartheta}$ with $|\vartheta-1/12|\le10^{-12}$, and $h=10^{-6}$.
The hypotheses of Lemma~\ref{r:le:continuation} hold with $\rho=r$, $N=12$, this $p$, the line $X$ above, this $h$, and $\kappa=1/4$.
The resulting line $Y_p$ satisfies $d(Y_p,X)\le h$ on $|u|\le r$, depends continuously on $(p,u)$, and equals $X$ at $p=\omega$.
\end{lemma}

\begin{proof}
Put $T=L_{p,12}$.
By~\eqref{r:eq:table} the sums of the absolute values of the coefficients of $L_{11}$ and $L_{21}$ are below $31$ and $50$, and that of $L_{22}=1-L_{11}$ is below $32$.
Each entry of $L$ is a sum of monomials of the form $\omega^eu^d$.
Replacing every factor by $M(1)$ counts these monomials.
Since $M(1)^{12}=\bigl(\begin{smallmatrix}233&144\\144&89\end{smallmatrix}\bigr)$, the entry $L_{12}$ has at most $144$ monomials, and there are $610$ monomials in total.
Hence, on $|u|\le r<1$,
\[
\|L\|\le\Bigl(31^2+50^2+32^2+144^2\Bigr)^{1/2}<200.
\]
Each monomial has $d\le6$ and $e\le1+2+\dots+12=78$.
The same monomials with $p$ in place of $\omega$ give $T$, and $|p^e-\omega^e|\le e|p-\omega|$.
Since $|p-\omega|\le2\pi\cdot10^{-12}<7\cdot10^{-12}$,
\[
\|L'\|\le6\cdot610<4000,\qquad\|T-L\|\le78\cdot610\cdot|p-\omega|<0.34h.
\]
By Lemma~\ref{r:le:lines}(3),~\eqref{r:eq:gap12} and $|p^{12}-1|=|p^{12}-\omega^{12}|\le12|p-\omega|$,
\[
d(X(p^{12}u),X(u))\le\frac{4000\cdot12\cdot7\cdot10^{-12}}{0.64}<0.6h.
\]
Let $y$ be a unit vector with $d([y],X(p^{12}u))\le h$.
Then $d([y],X(u))<1.6h$.
Choose a unit vector $x$ on $X(u)$ with $\|y-x\|<3.2h$.
Then
\[
\|Ty\|\ge\|Lx\|-\|T-L\|-\|T\|\cdot3.2h\ge0.82-0.34h-201\cdot3.2h>0.8,
\]
and the same bound holds for $x$.
Since $|\det T|=|u|^{12}<0.143$, Lemma~\ref{r:le:lines}(1) gives a Lipschitz constant below $0.143/0.8^2<1/4$ on such vectors.
By Lemma~\ref{r:le:lines}(2),
\[
d([Ty],X(u))\le d([Ty],[Tx])+d([Tx],[Lx])<\frac{1.6h}4+\frac{0.34h}{0.8}<h.
\]
This verifies the hypotheses of Lemma~\ref{r:le:continuation}.
All bounds hold at every $u$ in the closed disk, in particular at $p^{12k}u$ for every $k$.
The iterates $Y_k$ in the proof of Lemma~\ref{r:le:continuation} depend continuously on $(p,u)$, and the contraction constant is uniform in $p$.
So the limit $Y_p(u)$ is jointly continuous.
At $p=\omega$ we have $X(\omega^{12}u)=X(u)$ and $T=L$, so $Y_0=X$ is fixed and $Y_\omega=X$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:R5}]
Let $\Gamma_2$ and $\Gamma_3$ be the circles $|u-c_2|=\delta$ and $|u-c_3|=\delta$, and let $\Gamma_0$ be the circle $|u|=r$.
On these three circles, $X$ stays away from $E$.
Indeed, let $x$ be a unit vector on $X(u)$ and write $e_1=\langle e_1,x\rangle x+w$ with $w\perp x$.
Then $\|w\|=d(E,X(u))$, and $(L-\lambda_+I)e_1=(L-\lambda_+I)w$ has second entry $L_{21}$.
So by Lemma~\ref{r:le:disks} and~\eqref{r:eq:gap12},
\[
d(E,X(u))\ge\frac{|L_{21}(u)|}{\|L(u)\|+|\lambda_+(u)|}>\frac{3\cdot10^{-4}}{202}>h\qquad(u\in\Gamma_0\cup\Gamma_2\cup\Gamma_3).
\]
By Lemma~\ref{r:le:continue12}, $Y_p\ne E$ on the three circles for every $p$ in the closed arc $\vartheta\in[1/12-10^{-12},1/12+10^{-12}]$.

For such $p$ let $\nu_i(p)$ be the number of points inside $\Gamma_i$ where $Y_p=E$, counted with order.
The order at a point is the order of the zero of the holomorphic ratio of the second entry to the first, in a local lift.
This number is finite.
Indeed, the points with $Y_p=E$ are isolated, since $Y_p(0)=[e]\ne E$, and they stay away from the circle.
Surround them by disjoint closed disks inside $\Gamma_i$ on which the first entry of a lift does not vanish.
For $p'$ close to $p$, joint continuity puts $Y_{p'}$ uniformly close to $Y_p$.
On the small disks the ratios converge uniformly, and Rouch\'e's theorem preserves the counts.
On the compact complement $Y_p$ stays a positive distance from $E$, and so does $Y_{p'}$.
So each $\nu_i$ is locally constant, hence constant on the arc.
At $p=\omega$ the line is $X$, and the discussion after Lemma~\ref{r:le:disks} gives $\nu_2=\nu_3=1$ and $\nu_0=2$.

Now let $\theta$ be irrational with $|\theta-1/12|<10^{-12}$ and $p=q$.
By Lemma~\ref{r:le:continuation} the poles of $H_q$ in $D_r$ are the points where $Y_q=E$, with the same orders.
So $H_q$ has exactly two poles in $D_{17/20}$, one simple pole in each of the disks $2$ and $3$.
They have different moduli, because the two disks lie in disjoint annuli.
They are not collinear with $0$, because their arguments differ and both lie in the open first quadrant.
A reflection in a line through $0$ preserves moduli, so it cannot exchange the two poles.
It fixes a nonzero point only if the point lies on the line, so it cannot fix both.
By Corollary~\ref{r:co:reflect} there is no BGW subsequence on $D_{17/20}$.
A BGW subsequence on $\DD$ would be one on $D_{17/20}$, so there is none on $\DD$.

The disk $D_{3/5}$ contains the pole $p_*$ in disk $2$ and not the one in disk $3$.
So the pole set of $H_q$ in $D_{3/5}$ is $\{p_*\}$, and $p_*$ is simple.
The reflection $z\mapsto b\bar z$ with $b=p_*/\bar p_*$ fixes $p_*$.
By Corollary~\ref{r:co:reflect} the phase $t=q^{-2}b^{-1}=q^{-2}\bar p_*/p_*$ gives a BGW subsequence on $D_{3/5}$.

It remains to exhibit angles in the interval at which $G_q$ has radius of convergence zero.
Put $b_1=14$, $b_{i+1}=10^{3b_i}$, and
\[
\theta=\frac1{12}+\sum_{i\ge1}10^{-b_i},\qquad N_i=12\cdot10^{b_i}.
\]
Then $0<\theta-1/12<2\cdot10^{-14}$.
Let $\theta_i$ be the truncation after $i$ terms.
It is a rational number with denominator dividing $N_i$, and $0<\theta-\theta_i\le2\cdot10^{-b_{i+1}}$.
If $\theta=a/d$ were rational, then $\theta\ne\theta_i$ would force $|\theta-\theta_i|\ge1/(dN_i)$, which is false for large $i$.
So $\theta$ is irrational.
Since $N_i\theta_i\in\mathbb Z$,
\[
|1-q^{N_i}|\le2\pi N_i(\theta-\theta_i)\le4\pi N_i10^{-b_{i+1}}<e^{-N_i^2}
\]
for large $i$.
As every factor of $(q;q)_{N_i}$ has modulus at most $2$, we get $|(q;q)_{N_i}|\le2^{N_i-1}e^{-N_i^2}$.
So the coefficient of $z^{N_i}$ in $G_q$ has modulus at least $2^{1-N_i}e^{N_i^2}$, and $G_q$ has radius of convergence zero.
\end{proof}

\begin{remark}\label{r:re:collision}
Theorem~\ref{th:R5} exhibits a collision inside the class of Theorem~\ref{th:R1}.
At the phase $t=q^{-2}\bar p_*/p_*$ the extra divisor $E_t$ contains $p_*$ with order one.
So along indices with $q^{2n}\to t$ the limiting divisors at $p_*$ have one zero of $A_{2n}$ and two zeros of $B_{2n}$.
Every finite pair is coprime by Lemma~\ref{r:le:pair}.
Without the factor $q^{-2}$ in~\eqref{eq:Et} the extra point would lie at $q^2p_*\ne p_*$.
\end{remark}
\section{The Rogers--Ramanujan angles}\label{se:angles}

This section applies Theorems~\ref{th:R1}--\ref{th:R3} to $H_q=1+qz/(1+q^2z/(1+\cdots))$ with $q=e^{2\pi i\theta}$ and $\theta$ irrational.
Lubinsky proved that at one special angle $H_q$ has no BGW subsequence on $\DD$~\cite{Lubinsky03}, and his Problem~8.3 asks how general this is.
Subsection~\ref{su:reflect} turns Theorem~\ref{th:R2} into a statement about the pole set and constructs a pair of holomorphic functions $X,W$ that separates the poles from their reflected partners.
Subsection~\ref{su:radii} gives two formulas for the largest admissible radius $s_*(\theta)$, Subsection~\ref{su:series} treats Lubinsky's angle and the series zeros, Subsections~\ref{su:near}--\ref{g:su:close} treat angles near rationals, and Subsections~\ref{su:ae} and~\ref{su:16} show that no irrational angle admits a BGW subsequence on $\DD$.

Let $\mathcal P_q$ be the set of poles of $H_q$ in $\DD$, without orders, and $m_p\ge1$ the order of $p\in\mathcal P_q$.
For $b\in\T$ the map $\rho_b(z)=b\bar z$ is the reflection in a line through $0$, and every such reflection arises in this way.
A set $S$ is \emph{reflection symmetric} if $\rho_b(S)=S$ for some $b\in\T$.
Each $\rho_b$ preserves moduli, and multiplication by $q$ preserves reflection symmetry, since $\rho_b(qS)=q\rho_{bq^{-2}}(S)$.

\subsection{The pole set and the reflection test}\label{su:reflect}

\begin{lemma}\label{g:lm:fe}
Let $\theta$ be irrational.
\begin{enumerate}
\item The function $H_q$ is meromorphic in $\DD$, $H_q(0)=1$, and $H_q(z)H_q(qz)=H_q(qz)+qz$ in $\DD$.
\item Let $F$ be holomorphic near $0$ with $F(0)=1$ and $F(z)F(qz)=F(qz)+qz$ near $0$. Then $F=H_q$ near $0$.
\item $H_{\bar q}(z)=\overline{H_q(\bar z)}$ in $\DD$. In particular the poles of $H_{\bar q}$ in $\DD$ are the points of $\overline{\mathcal P_q}$, with the same orders.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) and (3) are Proposition~\ref{r:pr:mero}.
(2) Comparing coefficients gives $F_n=q\mathbf 1_{n=1}-\sum_{i=1}^{n-1}F_iF_{n-i}q^{n-i}$, which determines $F$ from $F_0=1$.
\end{proof}

\begin{lemma}\label{g:lm:quarter}
$H_q$ has no pole in $D_{1/4}$.
\end{lemma}

\begin{proof}
This is due to Lubinsky~\cite[Theorem~2.2]{Lubinsky03}.
For $|z|\le\rho<1/4$ the maps $w\mapsto1+q^jz/w$ send $\{|w-1|\le1/2\}$ into itself with Lipschitz constant $4\rho<1$, so the truncations converge uniformly on $|z|\le\rho$.
\end{proof}

For $0<s\le1$ let $\Sigma_s=\{b\in\T:\ b\,\overline{\mathcal P_q\cap D_s}=\mathcal P_q\cap D_s\}$.
Each circle $|z|=\rho<1$ meets $\mathcal P_q$ in a finite set.

\begin{lemma}\label{g:lm:count}
Let $0<s\le1$ and $b\in\T$.
If $b\,\overline{\mathcal P_q\cap D_s}\subseteq\mathcal P_q\cap D_s$, then equality holds, so $b\in\Sigma_s$.
\end{lemma}

\begin{proof}
$\rho_b$ maps each finite set $\mathcal P_q\cap\{|z|=\rho\}$, $\rho<s$, injectively into itself, hence onto itself.
\end{proof}

\begin{definition}\label{g:df:sstar}
For irrational $\theta$ put $s_*(\theta)=\sup\{s\in(0,1]:\Sigma_s\ne\emptyset\}$.
\end{definition}

\begin{lemma}\label{g:lm:sstar}
Let $\theta$ be irrational.
\begin{enumerate}
\item $\Sigma_s$ is a closed subset of $\T$, and $\Sigma_s\subseteq\Sigma_{s'}$ for $s'<s$.
\item For $0<s\le1$ a BGW subsequence exists on $D_s$ exactly when $\Sigma_s\ne\emptyset$.
\item $\Sigma_s\ne\emptyset$ exactly when $s\le s_*(\theta)$. In particular $s_*(\theta)\ge1/4$.
\item If $s_*(\theta)<1$, then $s_*(\theta)$ is the modulus of a pole of $H_q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $b_k\in\Sigma_s$ tend to $b$, then $b\bar p$ is a limit of points of the finite set $\mathcal P_q\cap\{|z|=|p|\}$, so Lemma~\ref{g:lm:count} gives $b\in\Sigma_s$.
Monotonicity holds since $\rho_b$ preserves $D_{s'}$.
(2) By Theorem~\ref{th:R2} the condition is $\supp E_t\cap D_s\subseteq\mathcal P_q$ for some $t$, and $\supp E_t=\rho_b(\mathcal P_q)$ with $b=q^{-2}t^{-1}$ running over $\T$. Apply Lemma~\ref{g:lm:count}.
(3) By (1) the admissible $s$ form an initial segment.
If $s_*=1$, compactness gives a common point $b$ of the closed sets $\Sigma_s$, $s<1$, and $b\in\Sigma_1$ by Lemma~\ref{g:lm:count}.
If $s_*<1$, let $a$ be the largest pole modulus below $s_*$ (or $0$) and $b'$ the smallest pole modulus at least $s_*$ (or $1$).
Then $\Sigma_s$ is constant on $(a,b']$, nonempty below $s_*$ and empty above, so $b'=s_*<1$ is a pole modulus and $\Sigma_{s_*}\ne\emptyset$.
This also proves (4).
Finally $\Sigma_s=\T$ for $s\le1/4$ by Lemma~\ref{g:lm:quarter}.
\end{proof}

So a BGW subsequence on $D_s$ exists exactly when $s\le s_*(\theta)$, and Theorem~\ref{th:16} shows $s_*(\theta)<1$.

\medskip
\noindent\emph{An exact pair of holomorphic functions.}
Put
\begin{equation}\label{g:eq:Q}
\mathcal Q_q=q^{-1}\overline{\mathcal P_q},
\end{equation}
with the orders of the points of $\overline{\mathcal P_q}$ carried along.

\begin{lemma}\label{g:lm:lines}
Let $0<R<1$.
There are holomorphic maps $c=(c_1,c_2)^t:D_R\to\C^2$ and $\ell=(\ell_1,\ell_2):D_R\to\C^2$ with the following properties.
\begin{enumerate}
\item Neither $c$ nor $\ell$ vanishes at any point of $D_R$.
We have $c_1/c_2=H_q$ and $(\ell_1+\ell_2)/\ell_1=H_{\bar q}(qu)$ as meromorphic functions, and $c(0)=e$, $\ell(0)=(1,0)$.
\item The zeros of $c_2$ in $D_R$ are the poles of $H_q$ in $D_R$, with the same orders. The zeros of $\ell_1$ in $D_R$ are the points of $\mathcal Q_q\cap D_R$, with their orders.
\item There are holomorphic functions $\kappa,\mu$ on $D_R$ without zeros such that
\[
M(qu)c(qu)=\kappa(u)c(u),\qquad \ell(u)M(qu)=\mu(u)\ell(qu).
\]
\item The pairing $\ell(u)c(u)$ has no zero in $D_R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Take the column $c=(\pi_cH_q,\pi_c)^T/\pi_c(0)$ and the row $\ell=(\pi_\ell,\pi_\ell(K-1))/\pi_\ell(0)$ of the proof of Lemma~\ref{r:le:frame}, before the normalization $\ell c=1$, where $K(u)=H_{\bar q}(qu)$ and $\pi_c,\pi_\ell$ are the polynomials of the poles of $H_q$ and $K$ in $D_R$.
Parts (1), (3) and (4) are proved there.
The zeros of $c_2$ are the poles of $H_q$, and those of $\ell_1$ are the poles of $K$, which are the points of $q^{-1}\overline{\mathcal P_q}$ by Lemma~\ref{g:lm:fe}(3).
\end{proof}

\begin{proposition}\label{g:pr:projector}
There are holomorphic functions $X,W$ in $\DD$ with $X(0)=W(0)=1$ such that
\begin{equation}\label{eq:projector}
P(z)=\begin{pmatrix}X(z)&zW(z/q)\\W(z)&1-X(z)\end{pmatrix}
\end{equation}
satisfies $P(z)^2=P(z)$ and
\begin{equation}\label{g:eq:transport}
P(z)M(qz)=M(qz)P(qz)\qquad(z\in \DD).
\end{equation}
Moreover $W(z)=X(z)+X(qz)-1$ and $X(qz)-X(z)=zW(z/q)-qzW(qz)$.
\end{proposition}

\begin{proof}
On $D_R$ put $P_R=c\,\ell/(\ell c)$, with $c,\ell$ from Lemma~\ref{g:lm:lines}.
Two holomorphic columns without zeros with the same coordinate differ by a zero-free holomorphic factor, and likewise for rows, so $P_R$ does not depend on the lifts and the $P_R$ define a holomorphic $P$ on $\DD$.
It is an idempotent of trace one with $P(0)=e(1,0)$.
By Lemma~\ref{g:lm:lines}(3), $P(z)M(qz)=c(z)\mu(z)\ell(qz)/\varpi(z)$ and $M(qz)P(qz)=\kappa(z)c(z)\ell(qz)/\varpi(qz)$ with $\varpi=\ell c$, and these agree because $\kappa(z)\varpi(z)=\mu(z)\varpi(qz)$.
Writing $P=\bigl(\begin{smallmatrix}X&Y\\W&1-X\end{smallmatrix}\bigr)$ and comparing the entries of~\eqref{g:eq:transport} gives $Y(qz)=qzW(z)$, $W=X+X(qz)-1$ and $X(z)+zW(z/q)=X(qz)+qzW(qz)$.
\end{proof}

Write $g(b,n)=\genfrac{[}{]}{0pt}{}{b}{n}_q$, so that~\eqref{eq:qbinom} reads $[u^n]\prod_{j=1}^b(1+uq^j)=q^{n(n+1)/2}g(b,n)$.

\begin{proposition}\label{g:pr:coefficients}
Put $X_0=W_0=1$.
For $n\ge1$ the Taylor coefficients of $X$ and $W$ are
\begin{equation}\label{eq:XW}
X_n=(-1)^nq^{-n^2}[u^n]\prod_{j=1}^{2n-1}(1+uq^j),\qquad W_n=(-1)^nq^{-n^2}[u^n]\prod_{j=1}^{2n}(1+uq^j).
\end{equation}
In particular $X_n,W_n\in\mathbb Z[q,q^{-1}]$.
\end{proposition}

\begin{proof}
The two relations of Proposition~\ref{g:pr:projector} give $W_n=(1+q^n)X_n$ and $(q^n-1)X_n=(q^{1-n}-q^n)W_{n-1}$, which determine all coefficients since $q^n\ne1$.
By~\eqref{eq:qbinom} the right sides of~\eqref{eq:XW} are $(-1)^nq^{-n(n-1)/2}g(2n-1,n)$ and $(-1)^nq^{-n(n-1)/2}g(2n,n)$.
They satisfy the first relation since $g(2n,n)/g(2n-1,n)=(1-q^{2n})/(1-q^n)$, and the second since the factor $j=n$ of $g(2n-1,n)$ is $(1-q^{2n-1})/(1-q^n)$ and the exponents of $q$ match, $1-n-(n-1)^2+n(n-1)/2=-n(n-1)/2$.
\end{proof}

The formula has no division by $1-q^n$, which is why $X$ and $W$ can be used at every irrational angle.

\begin{proposition}\label{g:pr:zeros}
Let $\mathcal Q_q=q^{-1}\overline{\mathcal P_q}$ as in~\eqref{g:eq:Q}.
Then $\mathcal P_q\cap\mathcal Q_q=\emptyset$.
The divisor of $W$ in $\DD$ is the sum of the divisor $\sum m_p[p]$ of $H_q$ on $\mathcal P_q$ and the divisor of $\mathcal Q_q$ with the orders carried along.
Moreover
\begin{equation}\label{eq:Qq}
X=1\ \text{on }\mathcal P_q,\qquad X=0\ \text{on }\mathcal Q_q.
\end{equation}
\end{proposition}

\begin{proof}
With $\varpi=\ell c$ zero-free, $X=c_1\ell_1/\varpi$, $1-X=c_2\ell_2/\varpi$ and $W=c_2\ell_1/\varpi$.
A common zero of $c_2$ and $\ell_1$ would give $\varpi=0$, and Lemma~\ref{g:lm:lines}(2) gives the divisors.
\end{proof}

\begin{corollary}\label{g:co:test}
Let $0<s\le1$ and $b\in\T$.
Then $\rho_b$ preserves $\mathcal P_q\cap D_s$ exactly when multiplication by $q^{-1}/b$ maps $\mathcal P_q\cap D_s$ onto $\mathcal Q_q\cap D_s$.
\end{corollary}

\begin{proof}
Multiplication by $q^{-1}/b$ maps $S=\mathcal P_q\cap D_s$ onto $q^{-1}\bar S=\mathcal Q_q\cap D_s$ exactly when $b^{-1}S=\bar S$, that is $S=b\bar S$.
\end{proof}

So a BGW subsequence exists on $D_s$ exactly when some rotation of $\mathcal P_q\cap D_s$ equals $\mathcal Q_q\cap D_s$, the part of the zero set of $W$ where $X=0$.

\subsection{The admissible radii}\label{su:radii}

Both formulas start from the meromorphic function $\Psi(z)=-zX(z)W'(z)/W(z)$, with $p_j=[z^j]\Psi$.
In this subsection poles of $H_q$ are denoted by $\pi$.

\begin{lemma}\label{g:lm:Psi}
The function $\Psi$ is meromorphic in $\DD$ and $\Psi(0)=0$.
Its poles are exactly the points of $\mathcal P_q$.
They are simple, with principal part $-m_\pi\pi/(z-\pi)$ at $\pi\in\mathcal P_q$.
The numbers $p_j$ are integer polynomials in $q$ and $q^{-1}$, and $p_0=0$.
For $0<R<1$ with no pole of modulus $R$ and every $n\ge0$,
\begin{equation}\label{g:eq:prony}
p_n=\sum_{\pi\in\mathcal P_q,\ |\pi|<R}m_\pi\pi^{-n}+O_R(R^{-n}),
\end{equation}
where the points $\pi$ in the sum are distinct.
\end{lemma}

\begin{proof}
At $\pi\in\mathcal P_q$, $W$ has a zero of order $m_\pi$ and $X(\pi)=1$, which gives the principal part.
At points of $\mathcal Q_q$, $X=0$ cancels the simple pole of $W'/W$.
Integrality follows from Proposition~\ref{g:pr:coefficients} and $W_0=1$, and~\eqref{g:eq:prony} from Cauchy's estimate after subtracting the principal parts $m_\pi/(1-z/\pi)$.
\end{proof}

For $b\in\T$ and $Y\in\{X,W\}$ put $A_{n,Y}(b)=\sum_{j=0}^np_{n-j}Y_jb^j$, the $n$th coefficient of $\Psi(z)Y(bz)$, and
\[
M_N(q)=\min_{|b|=1}\max\bigl(\{1\}\cup\{|A_{n,Y}(b)|:0\le n\le N,\ Y=X,W\}\bigr).
\]
For an integer $l\ge1$ let
\[
K_l(q)=\sum_j\Bigl|[u^j]\prod_{a=1}^l(1+uq^a)\Bigr|,\qquad\beta_l=K_l(q)^{2/l}.
\]
For rational $0<r<R<1$ with $\beta_lR<1$ put
\[
\Gamma_l=\frac{2^l}{1-\beta_lR},\qquad J_l=\frac{2^l\beta_lR}{(1-\beta_lR)^2},\qquad
U_l(r,R)=\bigl(\max(1,J_l)\Gamma_l^3\bigr)^{(R+r)/(R-r)}.
\]
For integers $l,N\ge1$ let $O(r,R,l,N)$ be the set of angles $\theta\in\mathbb R/\mathbb Z$ such that $\beta_lR<1$ and $r^NM_N(q)>U_l(r,R)$.
Since $K_l$ and $M_N$ are continuous in $q\in\T$, each $O(r,R,l,N)$ is open and defined by finite inequalities.

\begin{theorem}[Angle-only formula]\label{th:formula}
Let $\theta$ be irrational.
\begin{enumerate}
\item For $0<s\le1$ a BGW subsequence exists on $D_s$ exactly when $s\le s_*(\theta)$.
\item The limit in
\begin{equation}\label{eq:sstar}
s_*(\theta)=\lim_{N\to\infty}M_N(q)^{-1/N}
\end{equation}
exists and equals $s_*(\theta)$.
\item For $0<s\le1$ there is no BGW subsequence on $D_s$ exactly when $\theta\in O_s=\bigcup O(r,R,l,N)$, the union over rational $0<r<R<s$ and integers $l,N\ge1$.
\end{enumerate}
\end{theorem}

Part~(3) says that the failure set on $D_s$, intersected with the irrational angles, is a countable union of explicit open sets.

\begin{lemma}\label{g:lm:good}
Let $0<s\le1$ and $b\in\T$.
The two functions $\Psi(z)X(bz)$ and $\Psi(z)W(bz)$ are both holomorphic in $D_s$ exactly when $\bar q\bar b\in\Sigma_s$.
\end{lemma}

\begin{proof}
By Lemma~\ref{g:lm:Psi} the products are holomorphic in $D_s$ exactly when $X(b\pi)=W(b\pi)=0$ for all $\pi\in\mathcal P_q\cap D_s$, which by Proposition~\ref{g:pr:zeros} means $b\pi\in\mathcal Q_q$, that is $\eta\bar\pi\in\mathcal P_q$ with $\eta=\bar q\bar b$.
Lemma~\ref{g:lm:count} concludes.
\end{proof}

\begin{lemma}\label{g:lm:blocks}
Let $l\ge1$.
\begin{enumerate}
\item $K_l(q)^{1/l}\to1$ as $l\to\infty$, for every irrational $\theta$.
\item $|X_n|,|W_n|\le2^l\beta_l^n$ for all $n\ge0$.
\item If $\beta_lR<1$ then $|X|,|W|\le\Gamma_l$ and $|zW'|\le J_l$ on $|z|\le R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $1\le K_l\le(l+1)\max_{|u|=1}|P_l|$ with $P_l=\prod_{a\le l}(1+uq^a)$.
For $\psi_m=\max(\log|1+e^{2\pi ix}|,-m)$, Weyl's theorem gives $l^{-1}\log\max|P_l|\le l^{-1}\sup_x\sum_{a\le l}\psi_m(x+a\theta)\to\int\psi_m$, and $\int\psi_m\downarrow\int\log|1+e^{2\pi ix}|\,dx=0$.
(2) Split the $2n-1$ or $2n$ factors in~\eqref{eq:XW} into at most $2n/l$ blocks of $l$ consecutive factors, each with coefficient norm $K_l$, and a remainder with norm at most $2^{l-1}$. The coefficient norm is submultiplicative.
(3) follows from (2).
\end{proof}

\begin{lemma}\label{g:lm:obstruction}
Let $0<r<R<1$ be rational and $l\ge1$ with $\beta_lR<1$.
Suppose $b\in\T$ is such that $\Psi(z)X(bz)$ and $\Psi(z)W(bz)$ are holomorphic in a neighborhood of $|z|\le R$.
Then $|A_{n,Y}(b)|\le U_l(r,R)r^{-n}$ for all $n\ge0$.
Consequently $r^NM_N(q)\le U_l(r,R)$ for all $N$.
\end{lemma}

\begin{proof}
For $g=\Psi(z)Y(bz)$, on $|z|=R$ we have $\log^+|g|\le\log^+|X|+\log^+|zW'|+\log^+|Y(bz)|+\log^+(1/|W|)$.
The mean of $\log^+(1/|W|)$ is at most that of $\log^+|W|$, because $\log|W|$ is subharmonic with $\log|W(0)|=0$.
So Lemma~\ref{g:lm:blocks}(3) bounds the mean of $\log^+|g|$ by $\log(\max(1,J_l)\Gamma_l^3)$.
The Poisson kernel bound $(R+r)/(R-r)$ gives $|g|\le U_l(r,R)$ on $|z|\le r$, and Cauchy's estimate gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:formula}]
Part~(1) is Lemma~\ref{g:lm:sstar}(2),(3).

\emph{Upper bound.}
For $0<r<s<s_*$ take $\eta\in\Sigma_s$ and $b=\bar q\bar\eta$. By Lemma~\ref{g:lm:good} and Cauchy's estimate $M_N\le\max(1,C_r)r^{-N}$.
So $\limsup M_N^{1/N}\le1/s_*$, and if $s_*=1$ the limit is $1$ since $M_N\ge1$.

\emph{Lower bound.}
Let $s_*<1$, a pole modulus by Lemma~\ref{g:lm:sstar}(4).
Choose $R$ between $s_*$ and the next pole modulus, so that $\mathcal P_q\cap D_R=\{\pi_1,\dots,\pi_k\}$ consists of the poles of modulus at most $s_*$, with orders $m_i$.
Since $\Sigma_R=\emptyset$, Lemma~\ref{g:lm:good} shows that $\Phi(b)=\max_{i,Y}|m_iY(b\pi_i)|$ is positive on $\T$, hence at least some $c>0$.
Subtracting the principal parts, uniformly in $b\in\T$,
\[
A_{n,Y}(b)=\sum_{i=1}^km_iY(b\pi_i)\pi_i^{-n}+O(R^{-n}).
\]
For $N\ge k-1$ apply the inverse of the Vandermonde matrix $(\pi_i^{j})_{0\le j<k,\,i\le k}$ to $(A_{N-j,Y}(b))_{j<k}$.
Choosing $(i_0,Y_0)$ with $|m_{i_0}Y_0(b\pi_{i_0})|=\Phi(b)$ gives $\max_{n\le N}|A_{n,Y_0}(b)|\ge c's_*^{-N}$ for $N\ge N_0$ and all $b$, so $\liminf M_N^{1/N}\ge1/s_*$.

\emph{Part~(3).}
If there is no BGW subsequence on $D_s$, then $s_*<s$. Choose rationals $s_*<r<R<s$, $l$ with $\beta_lR<1$ by Lemma~\ref{g:lm:blocks}(1), and $N$ with $r^NM_N>U_l(r,R)$ by part~(2).
Conversely, if $\theta\in O(r,R,l,N)$ with $R<s$ and $\eta\in\Sigma_s$, then Lemmas~\ref{g:lm:good} and~\ref{g:lm:obstruction} give $r^NM_N\le U_l(r,R)$, a contradiction.
\end{proof}

The second formula uses singular values and finitely many limiting coefficients.
Let $\mathcal H_n=[8^{-i-j}p_{n+i+j}]_{0\le i,j<n}$ and let $\sigma_1\ge\sigma_2\ge\cdots$ be the singular values of a matrix.
For $k\ge1$ put
\begin{equation}\label{g:eq:h}
h_k=\lim_{n\to\infty}\max\bigl(1,\ \sigma_k(\mathcal H_n)^{1/n}\bigr).
\end{equation}
We call $k$ a \emph{strict drop} if $h_k>h_{k+1}$.
Order the points of $\mathcal P_q$ as $\pi^{(1)},\pi^{(2)},\dots$ with $|\pi^{(1)}|\le|\pi^{(2)}|\le\cdots$, ties in any order, and put $\lambda_j=1/\pi^{(j)}$.
For a strict drop $k$ and large $n$ consider
\begin{equation}\label{g:eq:hankel}
\sum_{j=0}^{k-1}u_{n,j}\,p_{n+i+j}=-p_{n+i+k},\qquad0\le i<k,
\end{equation}
and put $a_l=\lim_{n\to\infty}u_{n,k-l}$ for $1\le l\le k$.
Let $S=\{l\le k:a_l\ne0\}$, $d=\gcd S$, choose integers $v_l$ with $\sum_{l\in S}lv_l=d$, and put $U=\prod_{l\in S}(a_l/\bar a_l)^{v_l}$.
The test at $k$ is
\begin{equation}\label{g:eq:test}
a_l/\bar a_l=U^{l/d}\qquad\text{for all }l\in S.
\end{equation}

\begin{theorem}[Singular-value formula]\label{g:th:sv}
Let $\theta$ be irrational.
\begin{enumerate}
\item The limit $h_k$ exists for every $k\ge1$. It equals $1/|\pi^{(k)}|$ if $\mathcal P_q$ has at least $k$ points, and $1$ otherwise.
\item At every strict drop $k$ the system~\eqref{g:eq:hankel} has a unique solution for all large $n$, and the limits $a_l$ exist. They are the coefficients of the polynomial $\prod_{j\le k}(x-\lambda_j)=x^k+a_1x^{k-1}+\cdots+a_k$. In particular $a_k\ne0$.
\item The truth of~\eqref{g:eq:test} does not depend on the choice of the $v_l$. It holds exactly when the set $\{\pi^{(1)},\dots,\pi^{(k)}\}$ is reflection symmetric.
\item The endpoint is
\begin{equation}\label{g:eq:inf}
s_*(\theta)=\inf\Bigl(\{1\}\cup\{1/h_k:\ k\in F\}\Bigr),
\end{equation}
where $F$ is the set of strict drops $k$ at which the test fails.
If $s_*(\theta)<1$, the infimum is attained, and a BGW subsequence exists on $D_{s_*(\theta)}$.
\end{enumerate}
\end{theorem}

A strict drop is the end of a complete shell of poles of equal modulus, which is why the formula groups ties: two poles of equal modulus can always be exchanged by one reflection.

\begin{proof}
By Lemma~\ref{g:lm:quarter} all poles have modulus at least $1/4$.
For $R>1/4$ with no pole of modulus $R$, $p_m=\sum_\nu m_\nu\lambda_\nu^m+E_m$ with $|E_m|\le CR^{-m}$, the sum over the $K$ poles in $D_R$.
So $\mathcal H_n=\sum_\nu m_\nu\lambda_\nu^nv_\nu v_\nu^t+\mathcal E_n$ with $v_\nu=((\lambda_\nu/8)^i)_{i<n}$ of norm at most $2$ and $\|\mathcal E_n\|\le C'R^{-n}$, since $8R>2$.

(1) If $\mathcal P_q$ has a $k$th point, removing the first $k-1$ rank-one terms gives $\sigma_k(\mathcal H_n)\le C|\lambda_k|^n$ for $R>|\pi^{(k)}|$.
For $R$ just above $|\pi^{(k)}|$, the compression of $\mathcal H_n$ to its first $K$ rows and columns is $VD_nV^t+\mathcal E_n'$ with an invertible Vandermonde matrix $V$ independent of $n$, so $\sigma_k(\mathcal H_n)\ge\sigma_K(\mathcal H_n)\ge c|\lambda_k|^n$.
If there are fewer than $k$ points, $\sigma_k(\mathcal H_n)\le C'R^{-n}$ for every $R<1$.

(2) At a strict drop take $R$ with $K=k$.
Then $\mathcal G_n=(p_{n+i+j})_{i,j<k}=V_0D_nV_0^t+O(R^{-n})$ is invertible with $\|\mathcal G_n^{-1}\|\le C|\lambda_k|^{-n}$, and the coefficient vector of $\Phi(x)=\prod_{\nu\le k}(x-\lambda_\nu)$ solves~\eqref{g:eq:hankel} up to $O(R^{-n})$, so $u_n\to(\varphi_0,\dots,\varphi_{k-1})$.

(3) For $c\in\T$ the polynomial with root set $c\bar\Lambda$ is $x^k+\sum_lc^l\bar a_lx^{k-l}$, so $c\bar\Lambda=\Lambda$ exactly when $a_l/\bar a_l=c^l$ for $l\in S$.
Such $c$ exists exactly when~\eqref{g:eq:test} holds, for any choice of the $v_l$: necessity from $c^d=U$, sufficiency by taking a $d$th root of $U$.
Since $1/(b\bar\pi)=\bar b\bar\lambda$, this is reflection symmetry of $\{\pi^{(1)},\dots,\pi^{(k)}\}$.

(4) For a strict drop $k$ and $s$ between $|\pi^{(k)}|$ and the next pole modulus (or $1$), $\Sigma_s\ne\emptyset$ exactly when the test holds at $k$.
If $k\in F$, monotonicity gives $\Sigma_s=\emptyset$ for all $s>|\pi^{(k)}|$, so $s_*\le|\pi^{(k)}|$.
Conversely, for $s\le m=\inf(\{1\}\cup\{|\pi^{(k)}|:k\in F\})$ with $s<1$, $\mathcal P_q\cap D_s$ is empty or the first $k$ points for a strict drop $k\notin F$, so $\Sigma_s\ne\emptyset$.
If $m<1$ the infimum is attained by discreteness, and the same argument at $s=m$ gives a BGW subsequence on $D_{s_*}$.
\end{proof}

\subsection{Lubinsky's angle and the series question}\label{su:series}

Put
\[
G_q(z)=\sum_{k\ge0}\frac{q^{k^2}z^k}{(q;q)_k},\qquad R(q)=\liminf_{n\to\infty}|1-q^n|^{1/n}\le1.
\]
The formula for the radius of convergence is due to Lubinsky~\cite[Theorem~2.2 and Lemma~6.2]{Lubinsky03}.

\begin{lemma}\label{g:lm:series}
Let $\theta$ be irrational.
\begin{enumerate}
\item The formal power series $f(z)=\exp\bigl(\sum_{n\ge1}z^n/(n(1-q^n))\bigr)$ has coefficients $[z^j]f=1/(q;q)_j$.
\item The series $G_q$ has radius of convergence $R(q)$, including the case $R(q)=0$.
\item The relation $G_q(z)=G_q(qz)+qzG_q(q^2z)$ holds as formal power series, and so in $D_{R(q)}$ if $R(q)>0$.
\item If $R(q)>0$, then $G_q(z)$ and $G_q(qz)$ have no common zero in $D_{R(q)}$, and $H_q(z)=G_q(z)/G_q(qz)$ in $D_{R(q)}$. In particular the zeros of $G_q$ in $D_{R(q)}$, with orders, are the points $qp$ with $p\in\mathcal P_q\cap D_{R(q)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is~\eqref{eq:qexp}.
(2) The coefficients of $G_q$ and $f$ have equal moduli.
The formal logarithm has radius $R(q)$ and the exponential of its absolute series majorizes $f$, so the radius $\rho$ satisfies $\rho\ge R(q)$.
If $\rho>0$, then $f(qz)=(1-z)f(z)$ and the density of the orbits $q^kz_0$ show that $f$ has no zero in $D_\rho$, so $\log f$ is holomorphic there and $R(q)\ge\rho$.
(3) Both sides have the coefficient $q^{k^2}/(q;q)_{k-1}$ at $z^k$.
(4) A common zero $z_0\ne0$ would give zeros at all $q^kz_0$ by (3).
The reduced quotient $F=G_q(z)/G_q(qz)$ satisfies $F(z)F(qz)=F(qz)+qz$, so $F=H_q$ by Lemma~\ref{g:lm:fe}(2).
\end{proof}

Lubinsky found the angle, the two centers and the asymmetry~\cite[Theorem~1.1 and Section~7]{Lubinsky03}.
The proof below uses only coefficient inequalities.
Each finite inequality is stated where it is used.
All of them were verified in exact integer and rational arithmetic, with every modulus of a Gaussian rational bounded from above by a rational number, by the ancillary script \texttt{lubinsky\_rational.py}, and independently in ball arithmetic by \texttt{lubinsky\_ball.py} (Subsection~\ref{su:computer}).

\begin{theorem}[Lubinsky's angle]\label{th:Lubangle}
For $\theta=2/(99+\sqrt5)$ the series $G_q$ has precisely two zeros in $|z|<0.46$, both simple.
Write them $\zeta_1,\zeta_2$ in order of increasing modulus.
Then $|\zeta_j-c_j|<1/2000$ with $c_1=(-299076+145052i)/10^6$ and $c_2=(-269527+306036i)/10^6$.
In particular $s_*(\theta)=|\zeta_2|$, and the zero set of $G_q$ in the whole series disk has no reflection symmetry.
\end{theorem}

\begin{proof}
Write $r=46/100$ and $s=9/10$.

\emph{Step 1: the angle.}
Since $1/\theta=50+(\sqrt5-1)/2$, $\theta=[0;50,1,1,1,\dots]$, with convergent denominators $d_0=1$, $d_1=50$, $d_2=51$ and $d_{j+1}\le51d_j$.
By the classical facts $\|n\theta\|\ge\|d_j\theta\|$ for $n<d_{j+1}$ and $1/(d_j+d_{j+1})<\|d_j\theta\|<1/d_{j+1}$~\cite{Khinchin}, $n\|n\theta\|>1/52$ for all $n\ge1$.
With $4\|x\|\le|1-e^{2\pi ix}|\le2\pi\|x\|$ this gives $|1-q^n|>1/(13n)$, so $R(q)=1$ and $Z(G_q)=q\mathcal P_q$ in $\DD$ by Lemma~\ref{g:lm:series}.
Also $1/51<\theta<1/50$ and $49\theta<0.97$.

\emph{Step 2: the coefficients.}
By Lemma~\ref{g:lm:series}(1) and Cauchy's estimate, $|(q;q)_j|^{-1}\le s^{-j}e^{\Sigma}$ with $\Sigma=\sum_{n\ge1}s^n/(n|1-q^n|)$.
We claim $\Sigma<14$.
For $n\le12$, $\pi n\theta<0.76$ and $\sin x\ge0.9x$ there give $1/(n|1-q^n|)<9.1/n^2$.
For $13\le n\le25$, $|1-q^n|\ge4n\theta>1$.
For $26\le n\le49$, $\|n\theta\|\ge1-49\theta>0.03$, so $n|1-q^n|>3$.
For $n\ge50$, $n|1-q^n|>1/13$.
Hence
\[
\Sigma<9.1(1.31)+\frac{s^{13}}{13(1-s)}+\frac{s^{26}}{3(1-s)}+\frac{13s^{50}}{1-s}<14,
\]
using $\sum_{n\ge1}s^n/n^2<1.31$ (summing to $n=80$ and bounding the tail geometrically). The right side is $13.002\ldots$.
With $e^{14}<2.72^{14}$, the coefficients $\gamma_j=r^jq^{j^2}/(q;q)_j$ of $G_q(rx)$ satisfy
\[
\sum_{j>40}|\gamma_j|\le\frac{2.72^{14}(r/s)^{41}}{1-r/s}<4\cdot10^{-6}.
\]

\emph{Step 3: a polynomial approximation.}
Let
\[
w=\frac{9923058351781826+1238108616855953\,i}{10^{16}},
\]
so that $|q-w|<2\cdot10^{-16}$, checked by enclosing $\sqrt5$, $\pi$ and the sine and cosine of $4\pi/(99+\sqrt5)$ by rationals.
Put $d_0=1$, and for $1\le j\le40$ let $d_j$ be $rw^{2j-1}d_{j-1}/(1-w^j)$ with each coordinate rounded to the nearest multiple of $10^{-12}$, upward at ties, and $f_0(x)=\sum_{j=0}^{40}d_jx^j$.
Exact computation gives $|d_j|<10$.
Since $(1-q^j)\gamma_j=rq^{2j-1}\gamma_{j-1}$, the errors $\varepsilon_j=|\gamma_j-d_j|$ satisfy $|1-q^j|\varepsilon_j\le r\varepsilon_{j-1}+|\rho_j|$ with $\rho_j=(1-q^j)d_j-rq^{2j-1}d_{j-1}$.
The rounding contributes $|(1-w^j)\delta_j|<1.5\cdot10^{-12}$, since each coordinate of $\delta_j$ is at most $5\cdot10^{-13}$, and replacing $w$ by $q$ costs less than $2\cdot10^{-13}$, since $|q^l-w^l|\le l(1+2\cdot10^{-16})^{l-1}2\cdot10^{-16}$ for $l\le80$.
So $|\rho_j|<2\cdot10^{-12}$.
Also $|1-q^j|\ge2\sin(\pi/51)>0.12$ for $j\le3$ and $|1-q^j|\ge2\sin(4\pi/51)>0.46$ for $4\le j\le40$, since $\|j\theta\|\ge4/51$ there.
So $\varepsilon_j\le4\varepsilon_{j-1}+1.7\cdot10^{-11}$ for $j\le3$ and $\varepsilon_j\le\varepsilon_{j-1}+4.4\cdot10^{-12}$ for $4\le j\le40$, hence $\varepsilon_j<10^{-9}$, and
\begin{equation}\label{g:eq:approx}
\sup_{|x|\le1}|G_q(rx)-f_0(x)|\le\sum_{j=1}^{40}\varepsilon_j+\sum_{j>40}|\gamma_j|<10^{-5}.
\end{equation}

\emph{Step 4: counting zeros.}
For $F$ holomorphic near $|x|\le1$ define $F^\sharp(x^2)=F(x)F(-x)$.
Then $F^\sharp$ and $F$ have the same number of zeros in the open unit disk, since $F(x)F(-x)$ has twice as many as each.
Let $F_0(x)=G_q(rx)$, $F_{j+1}=F_j^\sharp$, and $f_{j+1}=f_j^\sharp$ the exact polynomials of degree at most $40$ with Gaussian rational coefficients.
Exact rational arithmetic gives
\[
\|f_0\|_1<42,\quad\|f_1\|_1<13,\quad\|f_2\|_1<15,\quad\|f_3\|_1<68,\quad\|f_4\|_1<2170,\qquad|[x^2]f_4|>1290.
\]
With $E_j=\sup_{|x|\le1}|F_j-f_j|$ we have $E_{j+1}\le E_j(2\|f_j\|_1+E_j)$, so $E_1<8.5\cdot10^{-4}$, $E_2<0.023$, $E_3<0.7$ and $E_4<100$.
On $|x|=1$, $|F_4(x)-[x^2]f_4\,x^2|<100+2170-1290=980<1290$, so Rouch\'e's theorem gives exactly two zeros of $F_4$, hence of $G_q$ in $|z|<0.46$.

\emph{Step 5: isolating the zeros.}
Let $p(z)=f_0(z/r)$, so $|G_q-p|<10^{-5}$ on $|z|\le r$.
Exact rational arithmetic gives, for $i=1,2$, $|p(c_i)|<10^{-5}$, $|p'(c_i)|>1.3$, $|c_i|+\frac1{2000}<0.409$, and $\sum_{k=2}^{40}k(k-1)|d_k|(0.409)^{k-2}r^{-k}<2000$, which bounds $|p''|$ on $|z|\le0.409$.
Let $\ell_i(z)=p(c_i)+p'(c_i)(z-c_i)$ and $\rho=1/2000$.
On $|z-c_i|=\rho$ we have $|p-\ell_i|<1000\rho^2=2.5\cdot10^{-4}$ by Taylor's formula and the strict bound on $|p''|$, so $|G_q-\ell_i|<2.6\cdot10^{-4}$.
On the same circle $|\ell_i|>1.3\rho-10^{-5}=6.4\cdot10^{-4}$, by the strict bounds at the center.
By Rouch\'e's theorem each disk contains exactly one zero, simple, since $\ell_i$ has its zero within $10^{-5}/1.3<\rho$ of $c_i$.
The moduli satisfy $|c_1|\in(0.3323,0.3325)$ and $|c_2|\in(0.4078,0.4079)$, so the disks lie in disjoint annuli.
For $z$ in the disk about $c_i$ the quotient $\Im z/(-\Re z)$ lies in $[0.4825,0.4875]$ for $i=1$ and in $[1.1315,1.1395]$ for $i=2$, checked in exact rational arithmetic, so $\zeta_1,\zeta_2$ lie on no common line through $0$.

By Lemma~\ref{g:lm:series}(4), $\mathcal P_q\cap D_{0.46}=\{\zeta_1/q,\zeta_2/q\}$.
A reflection preserving two points of distinct moduli must fix both, which forces them onto one line through $0$.
So $\Sigma_s\ne\emptyset$ exactly for $s\le|\zeta_2|$, $s_*(\theta)=|\zeta_2|$ by Lemma~\ref{g:lm:sstar}(3), and the zero set of $G_q$ in $\DD$ has no reflection symmetry.
\end{proof}

\begin{theorem}[Scope of the series question]\label{th:series}
Let $\theta$ be irrational with $R(q)>0$.
\begin{enumerate}
\item The zero set of $G_q$ in the open series disk $D_{R(q)}$ has no reflection symmetry exactly when $R(q)>s_*(\theta)$.
\item There is an irrational $\theta$ with $R(q)=1/8$.
For it the series disk contains no zero of $G_q$, and the zero set is therefore symmetric.
In particular universal asymmetry on the series disk for positive $R(q)$ is false.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By Lemma~\ref{g:lm:series}(4) the zero set is $q(\mathcal P_q\cap D_{R(q)})$, which is symmetric exactly when $\Sigma_{R(q)}\ne\emptyset$, that is $R(q)\le s_*(\theta)$.
(2) Let $\theta=[0;a_1,a_2,\dots]$ with $a_1=2$ and $a_{j+1}=8^{d_j}$, $d_j$ the convergent denominators.
Then $|1-q^{d_j}|<2\pi/d_{j+1}\le2\pi/(8^{d_j}d_j)$, so $R(q)\le1/8$.
For $d_j\le n<d_{j+1}$, $|1-q^n|\ge4\|d_j\theta\|>4/((8^{d_j}+2)d_j)$, so $|1-q^n|^{1/n}$ is at least a quantity tending to $1/8$, and $R(q)=1/8$.
By Lemmas~\ref{g:lm:quarter} and~\ref{g:lm:series}(4), $G_q$ has no zero in $D_{1/8}$.
\end{proof}

Subsection~\ref{e:su:83} uses this theorem with Theorem~\ref{th:16} to state the exact scope of Lubinsky's Problem~8.3(ii).
\subsection{Near a rational angle}\label{su:near}

At a rational angle the fraction is periodic and its limit is algebraic with square-root branch points.
Lubinsky described this branch and showed that poles accumulate near the branch points as the angle tends to a rational number~\cite[Theorems~2.1 and~2.3]{Lubinsky03}, and Buslaev and Buslaeva studied the periodic fraction~\cite{BuslaevBuslaeva}.
This subsection locates the poles on the scale $|\epsilon|^{2/3}$, where $\epsilon$ is the distance to the rational angle, attaches to each zero of $W$ the label of Proposition~\ref{g:pr:zeros}, and deduces the size of $s_*(\theta)$ (Theorem~\ref{th:rational}).
The estimates also apply when the order of the root of unity grows, which is used in Subsection~\ref{g:su:close}.

\medskip
\noindent\emph{Notation.}
Throughout, $\omega$ is a primitive root of unity of order $m\ge1$, $r_m=4^{-1/m}$, $q=\omega e^{i\epsilon}$ with $\epsilon$ real and nonzero and $q$ not a root of unity, $\sigma=\operatorname{sign}\epsilon$ and $\tau=(m^2|\epsilon|)^{1/3}$.
A \emph{branch point} is a number $a$ with $a^m=-1/4$, and for it we use the coordinate
\begin{equation}\label{g:eq:coord}
z=a\,e^{\tau^2v/m},\qquad\text{so that}\qquad |z|=r_me^{\tau^2\Re v/m},\qquad -z^m=\tfrac14e^{\tau^2v}.
\end{equation}
Let $T_j(z)=M(\omega z)\cdots M(\omega^jz)$, $T_0=I$,
\[
L(z)=T_m(z)=\begin{pmatrix}A&B\\C&D_0\end{pmatrix},\qquad
L_q(z)=M(qz)M(q^2z)\cdots M(q^mz)=\begin{pmatrix}A_q&B_q\\C_q&D_q\end{pmatrix},
\]
$h(z)=\frac14+z^m$, $N=L-\frac12I$ and $w=A-\frac12$.
Iterating~\eqref{g:eq:transport} $m$ times gives
\begin{equation}\label{g:eq:period}
P(z)L_q(z)=L_q(z)P(q^mz)\qquad(z\in \DD).
\end{equation}
We write $\Delta Y(z)=Y(q^mz)-Y(z)$ and $U(z)=zW(z/q)$ for the upper right entry of $P$.

\begin{lemma}\label{g:lm:period}
\begin{enumerate}
\item Let $v_1,\dots,v_k\in\C$. The first column of $M(v_1)\cdots M(v_k)$ is $(\alpha_k,\gamma_k)^t$. Here $\alpha_k$ is the sum of $\prod_{j\in S}v_j$ over all sets $S\subseteq\{1,\dots,k-1\}$ that contain no two consecutive integers, and $\gamma_k$ is the same sum over $S\subseteq\{2,\dots,k-1\}$, with $\gamma_0=0$. The second column is $v_k$ times the first column of $M(v_1)\cdots M(v_{k-1})$.
\item $\det L=-z^m$ and $\operatorname{tr}L=1$. Also $A(0)=C(0)=1$, $\deg A\le\lfloor m/2\rfloor$ and $\deg C\le\lfloor(m-1)/2\rfloor$. For $m\ge2$ every entry of $L$ has degree less than $m$.
\item $L(z)T_j(z)=T_j(z)L(\omega^jz)$ for $0\le j\le m$.
\item $N^2=hI$.
\item For $0\le d<m$ we have $W_d(\omega)=[z^d]C$ and $X_d(\omega)=[z^d]A$, where $W_d(\omega),X_d(\omega)$ are the Laurent polynomials~\eqref{eq:XW} evaluated at $q=\omega$.
\item $C(z)=w(z)+w(\omega z)$ and $B(z)=zC(z/\omega)$.
\item $A$ has real coefficients, and $[z]A=-1$ if $m\ge2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is Lemma~\ref{le:Mprod}(a).
(2) $\det L=(-1)^m\omega^{m(m+1)/2}z^m=-z^m$ in both parities.
The degree bounds follow from (1).
The identity $L(\omega z)=M(\omega z)^{-1}L(z)M(\omega z)$ shows that $\operatorname{tr}L$ is a polynomial in $z^m$, of degree less than $m$ for $m\ge2$, hence equal to $\operatorname{tr}L(0)=1$. For $m=1$, $L=M(z)$.
(3) Conjugation by $T_j$ moves the first $j$ factors to the end.
(4) By (2) and Cayley--Hamilton, $L^2-L-z^mI=0$.
(5) The identities $P^2=P$, $\operatorname{tr}P=1$, \eqref{g:eq:transport}, $W(z)=X(z)+X(qz)-1$ and $U(z)=zW(z/q)$ become identities between Laurent polynomials in $q$ coefficientwise, valid on a dense set of $\T$, hence at $q=\omega$.
The resulting formal matrix $P_\omega$ is an idempotent of trace one commuting with $L$, which has distinct eigenvalues over formal Laurent series.
So it is a spectral projector, and $P_\omega(0)=L(0)$ selects
\begin{equation}\label{g:eq:Pomega}
P_\omega=\Pi_+=\tfrac12I+\bigl(L-\tfrac12I\bigr)(1+4z^m)^{-1/2}.
\end{equation}
Since $(1+4z^m)^{-1/2}=1+O(z^m)$, the coefficients below $z^m$ agree with those of $L$.
(6) With $g=(1+4z^m)^{-1/2}$, $g(\omega z)=g(z)$, the entries of $P_\omega$ are $\frac12+wg$, $Cg$ and $Bg$, and the two relations at $q=\omega$ give (6).
(7) By~\eqref{eq:XW}, $X_d(\omega)=(-1)^d\omega^{-d^2}\sum_S\omega^{\Sigma S}$ over the $d$-subsets of $\{1,\dots,2d-1\}$, and the involution $j\mapsto2d-j$ shows $\overline{X_d(\omega)}=X_d(\omega)$. Also $X_1(\omega)=-1$.
\end{proof}

The local scaling limit is governed by
\[
J(v)=\frac1{\sqrt\pi}\int_0^\infty x^{-1/2}e^{-x^3/12+vx}\,dx ,
\]
and $-\alpha_1>-\alpha_2>\cdots$ denote the zeros of $\Ai$, which are negative real and infinitely many~\cite[\S9.9]{DLMF}.

\begin{lemma}\label{g:lm:airy}
\begin{enumerate}
\item With $\rho=e^{2\pi i/3}$ there is $c_0>0$ with $J(v)=c_0\operatorname{Ai}(\rho v)\operatorname{Ai}(\bar\rho v)$.
\item The zeros of $J$ are simple. They are the points $\alpha_ke^{i\pi/3}$ and $\alpha_ke^{-i\pi/3}$, $k\ge1$. They lie on two rays $\Gamma_+=\{\alpha_ke^{i\pi/3}\}$ and $\Gamma_-=\overline{\Gamma_+}$. The points of one ray have the distinct real parts $\alpha_k/2$.
\item There is $\kappa\ne0$ with $J'=\kappa$ at every zero in $\Gamma_+$ and $J'=-\kappa$ at every zero in $\Gamma_-$.
\item For every $K$ the functions $J,J',J''$ are bounded on $|\Re v|\le K$, and $|J'(v)|\le C_K/(1+|\Im v|)$ there.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Integration by parts gives $J'''=4vJ'+2J$, and the product $\Phi=fg$ of two solutions of $u''=vu$, such as $\Ai(\rho v)$ and $\Ai(\bar\rho v)$~\cite[\S9.2]{DLMF}, satisfies the same equation.
The substitution $s=x^3/12$ gives $J^{(j)}(0)=12^{(j+1/2)/3}\Gamma((j+1/2)/3)/(3\sqrt\pi)$.
With $\lambda=-\Ai'(0)/\Ai(0)=3^{1/3}\Gamma(2/3)/\Gamma(1/3)$~\cite[(9.2.3), (9.2.4)]{DLMF}, the duplication and reflection formulas give $J'(0)/J(0)=\lambda=\Phi'(0)/\Phi(0)$ and $J''(0)/J(0)=2\lambda^2=\Phi''(0)/\Phi(0)$.
(2) The zeros of $\Ai$ are simple, and the two families are disjoint.
(3) The Wronskian $\mathcal W=fg'-f'g$ is a nonzero constant~\cite[(9.2.9)]{DLMF}, and $J'=\mp c_0\mathcal W$ at the zeros of $f$, respectively $g$.
(4) Each derivative is an absolutely convergent integral on the strip, and integrating $e^{vx}=v^{-1}\frac d{dx}e^{vx}$ by parts gives the bound on $J'$.
\end{proof}

\medskip
\noindent\emph{A uniform hypothesis.}
We consider sequences of pairs $(\omega,q)$ along which $\tau\to0$ and $\sigma$ is constant, with $m$ fixed or tending to infinity, and put $H=\log(1/\tau)$.
The letter $S$ denotes a positive quantity, possibly changing from one occurrence to the next, with $\log S=o(H)$.
Products of boundedly many such quantities, and fixed powers of $m$ and $H$ times them, are again of this form, and $S\tau^\beta\to0$ for fixed $\beta>0$.
We use the hypothesis
\begin{quote}
(P) $m\le S$, and every product $\prod_{j=j_0+1}^{j_0+k}(1+u\,p^j)$ with $p\in\{\omega,q\}$, $j_0\ge0$ and $1\le k\le2m$ has modulus at most $S$ for $|u|\le1$.
\end{quote}
If $m$ is fixed, (P) holds with $S=4^m$.

\begin{lemma}\label{g:lm:conseq}
Assume (P).
\begin{enumerate}
\item The entries of $L$, $L_q$ and of every product of at most $2m$ consecutive matrices $M(p^jz)$, $p\in\{\omega,q\}$, are polynomials of degree at most $2m$ with coefficients bounded by $S$. They and their derivatives are bounded by $S$ on $|z|\le1$.
\item $|X_d(\omega)|,|W_d(\omega)|\le S$ for $0\le d<m$.
\item $\|L_q(z)-L(z)\|\le S\tau^3$ for $|z|\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{le:Mprod}(b) each coefficient is, up to a unimodular factor, a coefficient of a product of fewer than $2m$ consecutive factors $1+Xp^j$, bounded by $S$ by Cauchy's estimate and (P).
(2) is the same remark for~\eqref{eq:XW}.
(3) Telescoping $L_q-L$ over the $m$ factors, each difference $\|M(q^iz)-M(\omega^iz)\|\le m|\epsilon|$ is multiplied by partial products bounded by $S$, which gives $Sm^2|\epsilon|=S\tau^3$.
\end{proof}

For $Y\in\{X,W\}$ put $h=1$ if $Y=X$ and $h=0$ if $Y=W$, and for $n=km+d$ with $k\ge0$, $0\le d<m$,
\[
g_{k,d}(Y)=(-1)^k4^{-k}Y_n(q),\qquad b_d(W)=W_d(\omega),\qquad b_d(X)=X_d(\omega)-\tfrac12\mathbf 1_{d=0}.
\]

\begin{lemma}\label{g:lm:coef}
Assume (P).
There is an absolute constant $c_1>0$ such that for all $k\ge0$ and $0\le d<m$
\begin{equation}\label{g:eq:coefbound}
|g_{k,d}(Y)|\le\frac S{\sqrt{k+1}}\exp\bigl\{Sk\tau^3-c_1k\min(k^2\tau^6,1)\bigr\}.
\end{equation}
Uniformly for $\tau^{-1}\le k\le\tau^{-2}H^{1/2}$ and $0\le d<m$,
\begin{equation}\label{g:eq:coefmiddle}
g_{k,d}(Y)=\frac1{\sqrt{\pi k}}\Bigl(b_d(Y)e^{-(k\tau^2)^3/12}+O(S\tau^{1/2})\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
\emph{The integral.}
With $\tilde\Pi_n(u)=\prod_{j=1}^{2n-h}(1+u\omega^je^{i\epsilon(j-n-1/2)})$,
\begin{equation}\label{g:eq:Yint}
Y_n=(-1)^n\omega^{-n^2}e^{i\epsilon n/2}\int_0^{2\pi}e^{-in\varphi}\tilde\Pi_n(e^{i\varphi})\,\frac{d\varphi}{2\pi}.
\end{equation}

\emph{Blocks.}
For $k\ge1$ put $\mathcal N=2k$, or $\mathcal N=2k-1$ when $h=1$ and $d=0$, and group the factors with $lm<j\le lm+m$, $l<\mathcal N$, into blocks.
Fewer than $2m$ residual factors remain.
With $b_l=ml+m/2-n$ and $\prod_{i=1}^m(1+x\omega^i)=1-(-x)^m$, replacing the phases in block $l$ by $e^{i\epsilon b_l}$ gives $\beta_l(u)=1-(-u)^me^{im\epsilon b_l}$, at a cost of at most $S\tau^3$ on $|u|\le1$ by (P).
For $|u|=1$ write $-(-u)^m=e^{iy}$, $\xi_l=y+m\epsilon b_l$ and $\delta_l=\operatorname{dist}(\xi_l,2\pi\mathbb Z)$.
Each block is then at most $2\exp(S\tau^3-\delta_l^2/8)$, and the $\xi_l$ form an arithmetic progression with difference $\sigma\tau^3$.

\emph{Spread.}
For $\mathcal N\ge2$ and $0<p\le1/2$ every progression $\xi_l=\xi_0+lp$, $l<\mathcal N$, satisfies
\begin{equation}\label{g:eq:spread}
\sum_l\delta_l^2\ge\frac{\mathcal N}{256}\min(\mathcal N^2p^2,1).
\end{equation}
If $\mathcal Np\le1$, summing $(j-l)^2p^2\le2(\delta_j^2+\delta_l^2)$ over pairs gives $\sum\delta_l^2\ge p^2\mathcal N^3/32$.
Otherwise apply this to at least $\mathcal N/(2G)$ disjoint groups of $G=\lfloor1/p\rfloor$ indices.

\emph{Proof of~\eqref{g:eq:coefbound}.}
For $k=0$ use (P).
For $k\ge1$ split $\sum\delta_l^2/8$ into two halves.
The first gives the factor $\exp(-c\mathcal N\min(\mathcal N^2\tau^6,1))$ by~\eqref{g:eq:spread}.
The second, by H\"older's inequality and the invariance of the normalized measure under $\varphi\mapsto m\varphi$, has integral at most $2/\sqrt{\pi\mathcal N}$.
With $4^{-k}2^{\mathcal N}\le1$ this proves~\eqref{g:eq:coefbound}.

\emph{Proof of~\eqref{g:eq:coefmiddle}.}
Let $\tau^{-1}\le k\le\tau^{-2}H^{1/2}$, so $k\tau^3\le\tau H^{1/2}$ and $|m\epsilon b_l|\le3k\tau^3$.
Divide the circle into the $m$ arcs $u=u_0e^{iy/m}$, $|y|<\pi$, about the centers $(-u_0)^m=-1$.
Where $|y|\ge H/\sqrt k$ we have $\delta_l\ge|y|/2$, and these parts contribute $4^kk^{-1/2}O(\tau)$, since $e^{-H^2/64}=\tau^{H/64}$.
Where $|y|\le H/\sqrt k$, each block is $\beta_l(1+O(S\tau^3))$, and $\log\frac{1+e^{i\xi}}2=\frac{i\xi}2-\frac{\xi^2}8+O(|\xi|^3)$.
Using $|m\epsilon\sum b_l|\le2k\tau^3$ and $\sum b_l^2=m^2(2k^3/3+O(k^2))$, the integrand there equals
\[
2^{\mathcal N}u_0^{-n}e^{-ky^2/4-(k\tau^2)^3/12}\bigl(\rho_0(u_0)+O(S(\tau^{1/2}+|y|))\bigr),
\]
with $\rho_0(u)=\prod_{i=1}^{r}(1+u\omega^i)$ over the $r$ residual factors.
We integrate with $\int e^{-ky^2/4}dy/2\pi=(\pi k)^{-1/2}$ and $\int|y|e^{-ky^2/4}dy=O(1/k)$.
The exponents of $u^{-d}\rho_0$ lie in $(-m,m)$, so the average of $u_0^{-n}\rho_0(u_0)$ over the centers is $(-1)^{(m+1)k}[u^d]\prod_{i=1}^{2d-h}(1+u\omega^i)$, or $(-1)^{(m+1)k}$ in the exceptional case.
Comparison with~\eqref{eq:XW} at $q=\omega$ gives~\eqref{g:eq:coefmiddle}, and in the exceptional case $2^{\mathcal N}=4^k/2$ produces $b_0(X)=\frac12$.
\end{proof}

Put $B_W=C$ and $B_X=A-\frac12$.

\begin{lemma}\label{g:lm:window}
Assume (P) and fix $K>0$. Let $Y\in\{X,W\}$.
\begin{enumerate}
\item Uniformly over branch points $a$ and over $v$ with $|\Re v|\le K$ and $|\Im v|\le2\tau^{-1/2}$, the point $z$ of~\eqref{g:eq:coord} satisfies
\[
\tau Y(z)=B_Y(a)J(v)+O(S\tau^{1/2}).
\]
\item If moreover $|\Im v|\le\tau^{-1/2}$, then $\Delta Y(z)=i\sigma B_Y(a)J'(v)+O(S\tau^{1/2})$.
\item If $|m\log(|z|/r_m)|\le K\tau^2$ and $\alpha=\arg(-z^m)\in(-\pi,\pi]$ is nonzero, then $|\Delta Y(z)|\le S(\tau^{1/2}+\tau^2/|\alpha|)$.
\item If $|z|=r_me^{-b}$ with $mb\ge\tau^2$, then $|\Delta Y(z)|\le S\bigl(\tau^3+(\tau^2/(mb))^{3/2}\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
With $x=k\tau^2$, $\tau Y(z)=\tau\sum_{k,d}g_{k,d}a^de^{(x+d\tau^2/m)v}$.
(1) The range $k<\tau^{-1}$ contributes $O(S\tau^{1/2})$ by~\eqref{g:eq:coefbound}.
The range $k>\tau^{-2}H^{1/2}$ contributes $O(\tau)$, since the exponent is at most $-cH^{3/2}+C_K$ or $-c_1k/2+K$.
The errors in~\eqref{g:eq:coefmiddle} contribute $O(S\tau^{1/2})$, since $e^{KH^{1/2}}$ is of the form $S$.
In the main terms $|e^{d\tau^2v/m}-1|=O(\tau^{3/2})$, and $\sum_{d<m}b_d(Y)a^d=B_Y(a)$ by Lemma~\ref{g:lm:period}(2),(5).
The remaining Riemann sum $\sum_k\tau^2\phi(k\tau^2)$, $\phi(x)=(\pi x)^{-1/2}e^{vx-x^3/12}$, differs from $J(v)=\int_0^\infty\phi$ by $O(\tau^{1/2})$.
(2) Apply Cauchy's estimate to the error of (1) on a slightly larger strip, use $q^mz=ae^{\tau^2(v+i\sigma\tau)/m}$, and Lemma~\ref{g:lm:airy}(4) for $J''$.
(3) Here $\Delta Y(z)=\sum_d|z|^de^{id\psi}\sum_kg_{k,d}e^{xv}e^{ik\alpha}(q^{mn}-1)$ with real $v$ and $q^{mn}-1=i\sigma\tau x+O(\tau^3+\tau^2x^2)$.
The ranges and errors contribute $O(S\tau^{1/2})$ as in (1), and summation by parts with $\varphi(x)=\pi^{-1/2}x^{1/2}e^{xv-x^3/12}$, of bounded supremum and variation, bounds the main term by $S\tau^2/|\alpha|$.
(4) $|g_{k,d}|e^{-kmb}\le S(k+1)^{-1/2}e^{-kmb/2}$ and $|q^{mn}-1|\le\tau^3(k+1)$ give $S\tau^3(1+(mb)^{-3/2})$.
\end{proof}

\begin{lemma}\label{g:lm:label}
\begin{enumerate}
\item At every zero $z$ of $W$ in $\DD$,
\begin{equation}\label{g:eq:label}
C_q(z)\bigl(1-2X(z)\bigr)=C_q(z)\Delta X(z)+D_q(z)\Delta W(z),
\end{equation}
and $1-2X(z)=-1$ if $z\in\mathcal P_q$, $1-2X(z)=1$ if $z\in\mathcal Q_q$.
\item Assume (P) and fix $K$. Let $a$ be a branch point with $|C(a)|\ge\tau^{1/8}/2$, and let $z$ be a zero of $W$ with coordinate $v$ as in~\eqref{g:eq:coord}, $|\Re v|\le K$, $|\Im v|\le\tau^{-1/2}$. Then
\[
1-2X(z)=\tfrac12i\sigma J'(v)+O(S\tau^{3/8}),\qquad |J(v)|\le S\tau^{3/8}.
\]
\item Assume (P) and fix $K$. Every zero $z$ of $W$ with $|m\log(|z|/r_m)|\le K\tau^2$ and $\alpha=\arg(-z^m)\ne0$ satisfies $|C_q(z)|\le S(\tau^{1/2}+\tau^2/|\alpha|)$. Every zero $z$ of $W$ with $|z|=r_me^{-b}$ and $mb\ge\tau^2$ satisfies $|C_q(z)|\le S(\tau^3+(\tau^2/(mb))^{3/2})$.
\item We have $\tfrac12i\kappa\in\{1,-1\}$. Let $\Gamma_f$ be the ray among $\Gamma_\pm$ on which $\frac12i\sigma J'=-1$, and $\Gamma_r$ the other ray. Assume (P), and let $\varrho_0>0$ be less than half the distance between any two zeros of $J$. For every zero $w_0$ of $J$, for all small $\tau$ and uniformly over branch points $a$ with $|C(a)|\ge\tau^{1/8}$, the function $W$ has exactly one zero with coordinate $v$ in $|v-w_0|<\varrho_0$. It is simple, $v\to w_0$ uniformly in $a$, and the zero lies in $\mathcal P_q$ if $w_0\in\Gamma_f$ and in $\mathcal Q_q$ if $w_0\in\Gamma_r$.
\end{enumerate}
\end{lemma}

We call the zeros on $\Gamma_f$ \emph{forward} and those on $\Gamma_r$ \emph{reverse}.

\begin{proof}
(1) Compare the lower left entries of~\eqref{g:eq:period}, $WA_q+(1-X)C_q=C_qX(q^mz)+D_qW(q^mz)$, at a zero of $W$, and use~\eqref{eq:Qq}.
(2) By Lemma~\ref{g:lm:conseq}, $C_q(z)=C(a)+O(S\tau^{3/2})$ and $D_q(z)=D_0(a)+O(S\tau^{3/2})$.
Lemma~\ref{g:lm:window}(2) with $A+D_0=1$ turns the right side of~\eqref{g:eq:label} into $\frac12i\sigma J'(v)C(a)+O(S\tau^{1/2})$, and Lemma~\ref{g:lm:window}(1) gives the bound on $J$.
(3) Since $|1-2X|=1$, \eqref{g:eq:label} bounds $|C_q|$ by $S(|\Delta X|+|\Delta W|)$, and Lemma~\ref{g:lm:window}(3),(4) apply.
(4) For $m=1$, (P) holds and $C=1$, and Rouch\'e's theorem with Lemma~\ref{g:lm:window}(1) gives a zero near each zero $w_0$ of $J$, where (2) gives $1-2X\to\pm\frac12i\sigma\kappa$.
Both signs of $\sigma$ occur, so $\frac12i\kappa\in\{1,-1\}$.
In general $\tau W(z)/C(a)=J(v)+O(S\tau^{3/8})$ on $|v-w_0|\le\varrho_0$, so Rouch\'e's theorem gives exactly one simple zero, uniformly in $a$, and (2) with Lemma~\ref{g:lm:airy}(3) gives its exact label for small $\tau$.
\end{proof}

\begin{lemma}\label{g:lm:twopoles}
Assume (P).
Let $w_1,w_2$ be the two forward zeros of $J$ of smallest modulus.
For a branch point $a$ with $|C(a)|\ge\tau^{1/8}$ let $p_{a,1},p_{a,2}$ be the zeros of $W$ from Lemma~\ref{g:lm:label}(4) with coordinates near $w_1,w_2$.
For all small $\tau$ the following holds for every such $a$ and every $\beta\in\T$ with $|C(\beta a)|\ge\tau^{1/8}$: the points $\beta p_{a,1}$ and $\beta p_{a,2}$ do not both lie in $\mathcal Q_q$.
\end{lemma}

\begin{proof}
Suppose the contrary along a subsequence, and write $p_j=ae^{\tau^2v_j/m}$ with $v_j\to w_j$ and $z_j=\beta p_j\in\mathcal Q_q$.
Then $|C_q(z_j)|\ge\tau^{1/8}/2$, so Lemma~\ref{g:lm:label}(3) gives $|\arg(-z_j^m)|\le S\tau^{15/8}\le\tau^{3/2}$.
Since the arguments of $z_1,z_2$ differ by $O(\tau^2/m)$, $z_j=a'e^{\tau^2v_j'/m}$ for one branch point $a'$, with $\Re v_j'=\Re v_j$, $|\Im v_j'|\le\tau^{-1/2}$ and $|C(a')|\ge\tau^{1/8}/2$.
Comparing $\beta=(a'/a)e^{\tau^2(v_j'-v_j)/m}$ for $j=1,2$ gives $v_j'=v_j+i\gamma$ with the same real $\gamma$.
By Lemma~\ref{g:lm:label}(2) at $a'$, $\frac12i\sigma J'(v_j')=1+O(S\tau^{3/8})$ and $J(v_j')\to0$, so $\gamma$ stays bounded by Lemma~\ref{g:lm:airy}(4).
In the limit $w_j+i\gamma_0\in\Gamma_r$ has the real part of $w_j$, so $w_j+i\gamma_0=\bar w_j$ and $\gamma_0=-2\Im w_1=-2\Im w_2$, contradicting $|w_1|\ne|w_2|$.
\end{proof}

\begin{lemma}\label{g:lm:bad}
Let $a$ be a branch point with $C(a)=0$.
Then $m=4$ and $\omega=\pm i$.
For $\omega=i$ there is exactly one such point, $a_0=(1-i)/2$, and for $\omega=-i$ exactly one, $\bar a_0$.
\end{lemma}

\begin{proof}
Let $\mathbb K=\mathbb Q(\omega)$.
The conjugates of $a$ over $\mathbb K$ are $\zeta a$ with $\zeta^m=1$, so $\mathbb K(a)/\mathbb K$ is Galois, with group of some order $n$ embedded in the $m$th roots of unity.
With $l=m/n$, $\omega^la$ is conjugate to $a$ and $a^n\in\mathbb K$.
Then $2^{2/l}$ lies in a cyclotomic field, and $\mathbb Q(2^{2/l})=\mathbb Q(2^{1/\nu})$, $\nu=l/\gcd(l,2)$, is Galois over $\mathbb Q$ only for $\nu\le2$ by Eisenstein's criterion, so $l\in\{1,2,4\}$.
By Lemma~\ref{g:lm:period}(4), $N(a)^2=0$, and differentiating $N^2=hI$ gives $N(a)\ne0$.
Since $C(a)=0$ and $\det N(a)=0$, also $w(a)=0$, so the eigenline of $L(a)$ is spanned by $e_1$, and by conjugation the same holds at $\omega^la$.
By Lemma~\ref{g:lm:period}(3), $T_l(a)$ maps one eigenline onto the other, so the lower left entry of $T_l(a)$ vanishes.
It equals $1$ for $l=1,2$ and $1+\omega^2(1+\omega)a$ for $l=4$, so $l=4$ and $|1+\omega|=4^{1/m}$.
Then all conjugates of $\beta=2+\omega+\omega^{-1}$ are positive roots of $x^m=16$, so $\omega+\omega^{-1}\in\mathbb Q$ and $\varphi(m)\le2$, which with $4\mid m$ forces $m=4$.
For $\omega=i$, $C=1-(1+i)z$ has the single zero $a_0=(1-i)/2$.
\end{proof}

At a fixed order the position of a pole determines that of its neighbor in the next window to second order.
Near a point where $h=0$ and $w\ne0$ let
\[
f(z)=-\frac{\operatorname{atanh}\bigl(\sqrt{h(z)}/w(z)\bigr)}{\operatorname{atanh}\bigl(2\sqrt{h(z)}\bigr)},
\]
expanded in powers of $h$, and $Df(z)=zf'(z)$.
At a branch point $x$ with $w(x)\ne0$, expanding $\log(-f)=-\log(2w)+h(\frac1{3w^2}-\frac43)+O(h^2)$ and using $xh'(x)=-m/4$ gives
\begin{equation}\label{g:eq:fvalues}
f(x)=-\frac1{2w(x)},\qquad\frac{Df(x)}{f(x)}=-\frac{xw'(x)}{w(x)}-\frac m{12}\Bigl(\frac1{w(x)^2}-4\Bigr).
\end{equation}

\begin{lemma}\label{g:lm:gap}
Let $m$ be fixed, and let $a$ be a branch point with $C(a)\ne0$, $C(\omega a)\ne0$ and $w(\omega a)\ne0$.
Let $w_0\in\Gamma_f$, and let $p_a$ and $p_{\omega a}$ be the forward poles of Lemma~\ref{g:lm:label}(4) near $a$ and $\omega a$ with coordinates tending to $w_0$.
Then, as $\epsilon\to0$ with fixed sign,
\begin{equation}\label{g:eq:gap}
\log\frac{p_{\omega a}}{\omega p_a}=i\epsilon\Bigl\{1+mf(\omega a)+\tau^2w_0\,Df(\omega a)+o(\tau^2)\Bigr\},
\end{equation}
with the principal logarithm.
\end{lemma}

\begin{proof}
Put $p=p_a=ae^{\tau^2v_p/m}$ and $P_s=P(pe^{im\epsilon s})$.
Since $X(p)=1$ and $W(p)=0$, the first column of $P_0$ is $e_1$, and the upper left entries of~\eqref{g:eq:period} with Lemma~\ref{g:lm:window}(2) show that $U(p)$, hence $P_0$, is bounded.
For $|s|\le1/\tau$ the coordinate $v_p+i\sigma\tau s$ stays bounded, so $P_s=O(1/\tau)$ by Lemma~\ref{g:lm:window}(1).
Cauchy's estimate then gives $P_s=\mathcal T(s)+O(\tau^4)$ for bounded $s$, with $\mathcal T$ the Taylor polynomial of degree four.
Let $u=\operatorname{atanh}(2\sqrt{h(p)})$ and $\mathcal J=N(p)u/\sqrt{h(p)}$.
Since $(N/\sqrt h)^2=I$, $e^{\mathcal J}=2L(p)/\sqrt{1-4h(p)}$.
For $s=0,\dots,4$, iterating~\eqref{g:eq:period} with $L_q=L(p)+O(|\epsilon|)$ gives $P_s=e^{-s\mathcal J}P_0e^{s\mathcal J}+O(\tau^3)$.
Since $h(p)=O(\tau^2)$, the right side is a polynomial of degree four in $s$ up to $O(\tau^4)$, and Lagrange interpolation gives
\begin{equation}\label{g:eq:interp}
P_s=e^{-s\mathcal J}P_0e^{s\mathcal J}+O(\tau^3)\qquad\text{uniformly for bounded }s.
\end{equation}
For $V_s=e^{-s\mathcal J}e_1$ we get $P_sV_s=V_s+O(\tau^3)$.
By Lemma~\ref{g:lm:period}(6) the difference of the components of $V_s$ is $\cosh(su)+w(\omega p)\sinh(su)/\sqrt{h(p)}$, which vanishes at $s=f(\omega p)$ with derivative tending to $2w(\omega a)\ne0$.
Rouch\'e's theorem gives $s_*=f(\omega p)+O(\tau^3)$ at which the image of $P$ has equal components, so $H_q(z)=1$ at $z=pe^{im\epsilon s_*}$, and $qz$ is a pole of $H_q$ by Lemma~\ref{g:lm:fe}(1).
Its coordinate about $\omega a$ tends to $w_0$, so $qz=p_{\omega a}$ by Lemma~\ref{g:lm:label}(4), and $\log(p_{\omega a}/(\omega p_a))=i\epsilon(1+ms_*)$.
Finally $f(\omega p)=f(\omega a)+(\tau^2v_p/m)Df(\omega a)+O(\tau^4)$.
\end{proof}

\begin{theorem}[Near a rational angle]\label{th:rational}
Let $\omega$ be a primitive root of unity of order $m$, let $r_m=4^{-1/m}$, and let $q=\omega e^{i\epsilon}$ with $\epsilon$ real tend to $\omega$ through points of infinite order.
\begin{enumerate}
\item If $m\ge2$, then
\[
\limsup_{\epsilon\to0}\frac{\log(s_*(\theta)/r_m)}{|\epsilon|^{2/3}}\le\frac{m^{1/3}\alpha_1}2.
\]
More precisely, for all small $\epsilon$ no reflection maps every pole of the first forward group into $\mathcal P_q$. This group consists of one pole near each branch point $a$ with $C(a)\ne0$, namely the pole with coordinate near the forward zero of $J$ of smallest modulus.
\item If $m\ge2$ and $C$ has no zero in $|z|\le r_m$, the limit exists and equals $m^{1/3}\alpha_1/2$.
\item If $m=1$, the limit exists and equals $\alpha_2/2$.
\item $C$ vanishes at a branch point only if $\omega=\pm i$, and then at exactly one branch point.
\end{enumerate}
\end{theorem}

Here $C$ is the lower left entry of $L(z)=M(\omega z)\cdots M(\omega^mz)$.
Part~(1) gives $s_*(\theta)<r_m\exp(K|\epsilon|^{2/3})$ for every $K>m^{1/3}\alpha_1/2$ and small $\epsilon$, and $s_*(-\theta)=s_*(\theta)$ by Lemma~\ref{g:lm:fe}(3).

\begin{proof}
Part~(4) is Lemma~\ref{g:lm:bad}.
For fixed $m$, (P) holds and $\tau^2/m=m^{1/3}|\epsilon|^{2/3}$, and we treat sequences of fixed sign.
Let $w_0$ be the forward zero of $J$ of smallest modulus, so $\Re w_0=\alpha_1/2$, let $G$ be the set of branch points with $C(a)\ne0$, and let $p_a$ be the forward pole near $a\in G$ with coordinate $v_a\to w_0$.

\emph{Part~(1).}
Suppose that $b\bar p_a\in\mathcal P_q$ for all $a\in G$ along a sequence, with $b\to b_0$.
The points $b_0\bar a$, $a\in G$, are $|G|\ge m-1$ distinct points, and $C$ has at most $(m-1)/2<m-1$ zeros by Lemma~\ref{g:lm:period}(2), so some $a_1\in G$ has $C(b_0\bar a_1)\ne0$.
Lemma~\ref{g:lm:label}(3) then gives $(b_0\bar a_1)^m=-1/4$, so $b_0^m=1$ and $a\mapsto b_0\bar a$ permutes the branch points.
Writing $b=b_0e^{i\tau^2\gamma/m}$ with $\gamma\to\gamma_0$, each $z_a=b\bar p_a$ has coordinate tending to $\bar w_0+i\gamma_0$ about $b_0\bar a$.
If $b_0\bar a\in G$, Lemma~\ref{g:lm:label}(2) forces $\bar w_0+i\gamma_0=w_0$, so $\gamma_0=2\Im w_0$ and $z_a=p_{b_0\bar a}$ by uniqueness.

Suppose $\omega\ne\pm i$.
Then $G$ contains every branch point, and $w(a)^2=-aC(a/\omega)C(a)\ne0$ by Lemma~\ref{g:lm:period}(4),(6).
For a branch point $x$ put $\ell(x)=\log(p_x/(\omega p_{x/\omega}))$ and $y=\omega b_0\bar x$.
From $b\bar p_x=p_{b_0\bar x}$ we get $\overline{\ell(x)}=-\ell(y)$, and Lemma~\ref{g:lm:gap} at $x/\omega$ and $y/\omega$ gives, on a subsequence with constant permutation, $f(y)=\overline{f(x)}$ and $\bar w_0\overline{Df(x)}=w_0Df(y)$.
By~\eqref{g:eq:fvalues} and Lemma~\ref{g:lm:period}(7), $w(\omega b_0\bar x)=w(\bar x)$ at every branch point.
The polynomial $w(\omega b_0z)-w(z)$ has degree less than $m$ and $m$ zeros, so it vanishes, and $[z]w=-1$ gives $\omega b_0=1$ and $y=\bar x$.
Then $(\bar w_0-w_0)\overline{Df(x)}=0$, so $Df=0$ at every branch point.
By~\eqref{g:eq:fvalues} the polynomial $\mathcal Q(z)=-zw'(z)w(z)+\frac m3w(z)^2-\frac m{12}$, of degree at most $m$, vanishes at the $m$ branch points and at $0$.
But $[z]\mathcal Q=\frac12-\frac m3\ne0$, a contradiction.

Suppose $\omega=i$. The case $-i$ follows by conjugation.
Here $m=4$, $w=\frac12-z+z^2$, $C=1-(1+i)z$ and $G=\{a_1,a_2,a_3\}$ with $a_j=i^ja_0$.
If $b_0\bar a=a_0$ for some $a\in G$, consider the upper right entries of~\eqref{g:eq:period} at the pole $z_a$, $B_q+(D_q-A_q)U=A_q\Delta U-B_q\Delta X$.
Using $B(a_0)=a_0C(a_3)\ne0$, $w(a_0)=0$, $U=O(1/\tau)$ and Lemma~\ref{g:lm:window}(2) at $z/q$, they tend to $B(a_0)=\frac12i\sigma B(a_0)J'(w_0)$, which contradicts $w_0\in\Gamma_f$.
So $a\mapsto b_0\bar a$ fixes $a_0$, hence $b_0=-i$, and it exchanges $a_1,a_3$ and fixes $a_2$.
As before $\overline{\ell(a_2)}=-\ell(a_3)$ with $a_3=\bar a_2$, Lemma~\ref{g:lm:gap} applies at $a_1,a_2$, and the second-order terms give $(\bar w_0-w_0)\overline{Df(a_2)}=0$.
But~\eqref{g:eq:fvalues} with $w(a_2)=1-i$ and $w'(a_2)=-2+i$ gives $Df(a_2)=-i/6\ne0$.

So for $s>\max_{a\in G}|p_a|$ we have $\Sigma_s=\emptyset$, and $s_*(\theta)\le r_m\exp(m^{1/3}|\epsilon|^{2/3}(\alpha_1/2+o(1)))$.

\emph{A localization.}
Assume that $C$ has no zero in $|z|\le r_m$, and let $K'$ be real and $\delta>0$.
For small $\epsilon$ every zero $z$ of $W$ with $m\log(|z|/r_m)\le K'\tau^2$ has a coordinate within $\varrho_0$ of a zero of $J$ with real part at most $K'+\delta$.
Indeed $|C_q|$ is bounded below near $|z|\le r_m$, so Lemma~\ref{g:lm:label}(3) bounds $m\log(|z|/r_m)/\tau^2$ from below and bounds $\arg(-z^m)/\tau^2$, and by Lemma~\ref{g:lm:label}(2) the limits of the coordinates are zeros of $J$.

\emph{Part~(2).}
All zeros of $J$ have real part at least $\alpha_1/2$, so the localization with $K'=\alpha_1/2-2\delta$ gives $\mathcal P_q\cap D_s=\emptyset$ for $s=r_m\exp(m^{1/3}|\epsilon|^{2/3}(\alpha_1/2-2\delta))$.

\emph{Part~(3).}
Let $m=1$, $a=-1/4$ and $C=1$, and let $p_1,p_2$ be the poles near the first two forward zeros.
For $s>\max|p_j|$ and $b\in\Sigma_s$ we would have $\beta p_j\in\mathcal Q_q$ for $\beta=q^{-1}\bar b$, which Lemma~\ref{g:lm:twopoles} excludes, so $s_*(\theta)\le\frac14\exp(|\epsilon|^{2/3}(\alpha_2/2+o(1)))$.
The localization with $K'=\alpha_2/2-2\delta$ and Lemma~\ref{g:lm:label}(4) show that $\mathcal P_q\cap D_s=\{p_1\}$ for $s=\frac14\exp(|\epsilon|^{2/3}(\alpha_2/2-2\delta))$, a set fixed by a reflection.
\end{proof}

\subsection{The universal radius}\label{su:quarter}

\begin{theorem}[The universal radius]\label{th:quarter}
The largest $s$ such that a BGW subsequence exists on $D_s$ for every irrational angle is $s=1/4$.
For every $s>1/4$ there are irrational angles $\theta$, arbitrarily close to $0$, with no BGW subsequence on $D_s$.
\end{theorem}

\begin{proof}
By Lemma~\ref{g:lm:sstar} a BGW subsequence on $D_s$ exists exactly when $s\le s_*(\theta)$, and $s_*(\theta)\ge1/4$.
By Theorem~\ref{th:rational}(3), $s_*(\theta)\to1/4$ as $\theta\to0$ through irrational numbers.
\end{proof}

\subsection{Angles exponentially close to rationals}\label{g:su:close}

Here the order of the root of unity grows.
For angles with $R(q)<1$, and for some with $R(q)=1$, every reflection misses a definite number of poles in thin annuli tending to $\T$.

\begin{theorem}\label{th:Rlt1}
Let $\theta$ be irrational with $R(q)<1$, including $R(q)=0$.
There are $c>0$, primitive roots of unity $\omega$ of orders $m\to\infty$ and real numbers $\epsilon$ of one sign, with $q=\omega e^{i\epsilon}$ and $0<|\epsilon|\le e^{-cm}$, with the following property.
Put $\tau=(m^2|\epsilon|)^{1/3}$ and fix $K>\alpha_2/2+1$.
For all sufficiently large $m$ in the sequence and every $b\in\T$, at least $m/12$ distinct poles $p$ of $H_q$ with $|m\log(|p|/r_m)|\le K\tau^2$ satisfy $b\bar p\notin\mathcal P_q$.
\end{theorem}

The annuli tend to $\T$, so for these angles every reflection misses infinitely many poles.
Theorem~\ref{th:16} proves this for every irrational angle, and Theorem~\ref{th:Rlt1} adds a uniform lower bound of $m/12$ missed poles in each stated annulus.
With Theorem~\ref{th:series}(2) it gives angles at which the series disk contains no zero of $G_q$ while the poles of $H_q$ in $\DD$ are far from symmetric.

\begin{corollary}\label{co:cf}
Let $\theta=[a_0;a_1,a_2,\dots]$ with convergents $p_n/d_n$.
Suppose that along a subsequence of $n$
\begin{equation}\label{g:eq:cf}
\frac{\log a_{n+1}}{(1+\sum_{j\le n}a_j)\log(2d_n)}\to\infty.
\end{equation}
Along a further subsequence put $\omega=e^{2\pi ip_n/d_n}$, $m=d_n$ and $\epsilon=2\pi(\theta-p_n/d_n)$, with $\epsilon$ of one sign.
With $\tau=(m^2|\epsilon|)^{1/3}$, for every fixed $K>\alpha_2/2+1$ and all sufficiently large $m$ in this subsequence, every $b\in\T$ misses at least $m/12$ distinct poles $p$ in $|m\log(|p|/r_m)|\le K\tau^2$, in the sense that $b\bar p\notin\mathcal P_q$.
There are angles with $R(q)=1$ that satisfy~\eqref{g:eq:cf}.
\end{corollary}

\begin{lemma}\label{g:lm:expP}
Let $\theta$ be irrational, and let $(\omega,\epsilon)$ run through a sequence with $q=\omega e^{i\epsilon}$, $m\to\infty$ and $0<|\epsilon|\le e^{-cm}$ for some $c>0$.
Then (P) holds.
\end{lemma}

\begin{proof}
Here $m=O(H)$, so $e^{o(m)}$ is of the form $S$.
For $|u|=\varrho<1$ expand $\log(1+up^j)$ and sum the geometric series over $j$ for each frequency $s\le s_0$, using $p^s\to e^{2\pi is\theta}\ne1$.
This bounds $\log|\prod(1+up^j)|$ by $C(s_0,\theta)+2m\varrho^{s_0}/(1-\varrho)$, and Cauchy's estimate with $\varrho\to1$ gives the bound $e^{o(m)}$ on $|u|\le1$.
\end{proof}

\begin{lemma}\label{g:lm:grid}
Assume (P).
Call a point $z$ with $|z|=r_m$ \emph{good} if $|C(z)|\ge\tau^{1/8}$.
For small $\tau$, every grid $\{\omega^jz:0\le j<m\}$ on $|z|=r_m$ contains at least $m/3$ good points, and the grid of branch points contains at least $3m/4$ good points.
\end{lemma}

\begin{proof}
On $|z|=r_m$, $N_0=L-\frac12I$ satisfies $N_0N_0'+N_0'N_0=mz^{m-1}I$ with $|mz^{m-1}|\ge m/4$ and $\|N_0'\|\le S$, so $\|N_0\|\ge1/S$.
For a traceless $N=\bigl(\begin{smallmatrix}\alpha&\beta\\\gamma&-\alpha\end{smallmatrix}\bigr)$, $\det(x,Nx)=\gamma x_1^2-2\alpha x_1x_2-\beta x_2^2$.
With $x_j=T_j(z)e_1$, Lemma~\ref{g:lm:period}(3) gives $\det(x_j,N_0(z)x_j)=\det T_j\cdot C(\omega^jz)$ with $|\det T_j|\le1$.
For $j=0,1,2$ the map $(\alpha,\beta,\gamma)\mapsto(\det(x_j,Nx_j))_j$ has determinant $-2\omega z$ and bounded entries, so three consecutive bad points would give $\|N_0(z)\|\le C\tau^{1/8}$.
At a branch point $N_0(a)x=\lambda\mathbf u\det(\mathbf u,x)$ with $|\lambda|\ge1/S$.
If $a$ and $\omega^ja$ were both bad for some $j\le3$, then $|\det(x_0,x_j)|\le S\tau^{1/16}$, while $\det(x_0,x_1)=\det(x_0,x_2)=1$ and $|\det(x_0,x_3)|=|1+\omega^2a|\ge1-r_m\ge1/S$.
So bad branch points are at least four steps apart.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:Rlt1}]
Since $R(q)<1$, there are $c'>0$ and infinitely many $j$ with $\|j\theta\|\le e^{-c'j}$.
Reducing the nearest fraction with denominator $j$ to lowest terms $p/m$ gives $\omega=e^{2\pi ip/m}$ and $\epsilon=2\pi(\theta-p/m)$ with $0<|\epsilon|\le e^{-c'm}$ and $m\to\infty$.
Pass to one sign and apply Lemma~\ref{g:lm:expP}.
For each branch point with $|C(a)|\ge\tau^{1/8}$, Lemma~\ref{g:lm:label}(4) gives poles $p_{a,1},p_{a,2}$ near the first two forward zeros, in the annulus for large $m$, and distinct for different $a$.
For $b\in\T$ put $\beta=q^{-1}\bar b$, so that $b\bar p\in\mathcal P_q$ iff $\beta p\in\mathcal Q_q$.
By Lemma~\ref{g:lm:grid}, at least $\frac34m+\frac13m-m=\frac m{12}$ branch points have $|C(a)|,|C(\beta a)|\ge\tau^{1/8}$, and for each of them Lemma~\ref{g:lm:twopoles} gives a missed pole.
\end{proof}

\begin{lemma}\label{g:lm:discP}
Let $\theta$ satisfy~\eqref{g:eq:cf} along a subsequence, and let $\omega=e^{2\pi ip_n/d_n}$, $m=d_n$ and $q=\omega e^{i\epsilon}$ along it.
Then $\tau\to0$, $H=\frac13\log a_{n+1}+O(1)$, and (P) holds.
\end{lemma}

\begin{proof}
The classical bounds $1/(d_n(d_n+d_{n+1}))<|\theta-p_n/d_n|<1/(d_nd_{n+1})$~\cite{Khinchin} give $2\pi/(a_{n+1}+2)<\tau^3<2\pi/a_{n+1}$, so $(1+\sum_{j\le n}a_j)\log(2m)=o(H)$.
Let $\vartheta\in\{\theta,p_n/d_n\}$ and $x_i=x_0+i\vartheta$ modulo $1$.
For $d_j$ consecutive indices the points lie within $1/d_j$ of $d_j$ equally spaced points, and a block of $k\le2m$ indices splits into at most $2+\sum_{j\le n}a_j$ such sub-blocks.
So the discrepancy $\mathcal F(x)=\#\{i:x_i\in[0,x)\}-kx$ satisfies $|\mathcal F|\le3(2+\sum a_j)$.
The function $\upsilon(x)=\max(\log|1+e^{2\pi ix}|,-\log(2m))$ has total variation $2\log(4m)$ and $0\le\int\upsilon\le1/(4m)$, and integration by parts gives $\sum_i\upsilon(x_i)\le\frac12+6\log(4m)(2+\sum a_j)=o(H)$.
With the maximum principle this is (P).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:cf}]
By Lemma~\ref{g:lm:discP}, (P) holds, and the proof of Theorem~\ref{th:Rlt1} after the verification of (P) applies.
For an example with $R(q)=1$, start with $a_1=1$, append partial quotients $1$ until $(1+\sum_{j\le n}a_j)\log(2d_n)<d_n^{1/4}$, put $a_{n+1}=\lceil e^{\sqrt{d_n}}\rceil$, and repeat.
For $d_n\le j<d_{n+1}$, $|1-q^j|\ge4\|d_n\theta\|>4/((a_{n+1}+2)d_n)$, and $\log((a_{n+1}+2)d_n)/d_n\to0$, so $R(q)=1$.
\end{proof}
\subsection{Normality and the characteristic of $H_q$}\label{su:ae}

This subsection prepares the proof that no irrational angle admits a BGW subsequence on $\DD$.
The link between Pad\'e selection and function theory is the following.
If some reflection matched all but finitely many poles of $H_q$, then $H_q$ would be a normal function on $\DD$, and its Nevanlinna characteristic would grow more slowly than $\log\frac1{1-r}$.
We prove this implication in Proposition~\ref{pr:ae}.
We also prove two facts that hold at every irrational angle.
The transfer products of the continued fraction are unbounded at every point of the unit circle (Lemma~\ref{e:lm:unbounded}).
When the series $G_q$ has radius one, the characteristic is unbounded (Proposition~\ref{e:pr:Tlarge}).
Theorem~\ref{th:16} then shows that $H_q$ is never normal.

Throughout, $\theta$ is irrational, $q=e^{2\pi i\theta}$ and $f=H_q$.
We write $e(x)=e^{2\pi ix}$ and $M(v)=\begin{pmatrix}1&v\\1&0\end{pmatrix}$, so that $M(v)\cdot w=1+v/w$ as a M\"obius map.
The spherical derivative of a meromorphic function $g$ is $g^\#=|g'|/(1+|g|^2)$, computed in the reciprocal chart at a pole.
For $0<r<1$ put
\[
\mathcal A(r)=\frac1\pi\int_{|z|<r}(f^\#)^2\,dA,\qquad \mathcal T(r)=\int_0^r\mathcal A(\rho)\,\frac{d\rho}{\rho}.
\]
Here $\mathcal A(r)$ is the spherical area of $f(D_r)$ divided by the area of the sphere, counted with multiplicity, and $\mathcal T$ is the Ahlfors--Shimizu characteristic.
We call $f$ \emph{normal} if $\sup_{z\in \DD}(1-|z|)f^\#(z)<\infty$.
For $s\in\C$ and $n\ge0$ we use the transfer products
\begin{equation}\label{e:eq:Ln}
L_n(s)=M(s)M(qs)\cdots M(q^{n-1}s),\qquad L_0=I.
\end{equation}
By Lemma~\ref{g:lm:fe}(1), $f(z)=M(qz)\cdot f(qz)$, and hence $f(z)=L_n(qz)\cdot f(q^nz)$ for $z\in \DD$ and $n\ge0$.
The determinant of $L_n(s)$ is $\prod_{j=0}^{n-1}(-q^js)$.
For $|s|=1$ it has modulus one, and then $\|L_n(s)^{-1}\|=\|L_n(s)\|$ in the operator norm.

\subsubsection{Unbounded transfer products}

\begin{lemma}\label{e:lm:unbounded}
For every $s$ with $|s|=1$ the norms $\|L_n(s)\|$, $n\ge0$, are unbounded.
\end{lemma}

\begin{proof}
Suppose that $\|L_n(s)\|\le B$ for all $n$.
Then also $\|L_n(s)^{-1}\|\le B$.
For $j,k\ge0$ we have $L_k(q^js)=L_j(s)^{-1}L_{j+k}(s)$, so $\|L_k(q^js)\|\le B^2$.
The points $q^js$ are dense in $\T$ and $L_k$ is continuous.
Hence $\|L_k(u)\|\le B^2$ for all $k\ge0$ and all $|u|=1$.

Let $c_n(z)$ be the upper left entry of $L_n(qz)=M(qz)M(q^2z)\cdots M(q^nz)$.
By Lemma~\ref{le:Mprod} and~\eqref{eq:qbinom}, with $g(b,n)$ the Gaussian binomial, for $n\ge2k$,
\[
[z^k]c_n=q^{k(k-1)/2}\,q^{k(k+1)/2}g(n-k,k)=\frac{q^{k^2}}{(q;q)_k}\,\Pi_k(q^n),\qquad \Pi_k(X)=\prod_{h=0}^{k-1}\bigl(1-q^{-k-h}X\bigr).
\]
The polynomial $\Pi_k$ has constant term $1$.

Fix $K\ge0$.
By Parseval on $|z|=1$, for every $n\ge2K$,
\[
\sum_{k=0}^K\frac{|\Pi_k(q^n)|^2}{|(q;q)_k|^2}\le\int_0^{2\pi}|c_n(e^{i\varphi})|^2\frac{d\varphi}{2\pi}\le B^4.
\]
Average over $2K\le n<2K+N$ and let $N\to\infty$.
Since $q^n$ is equidistributed on $\T$, the average of $|\Pi_k(q^n)|^2$ tends to $\int_\T|\Pi_k|^2\,|dX|/2\pi$.
By Parseval this integral is at least the square of the constant coefficient, which is $1$.
Hence $\sum_{k\le K}|(q;q)_k|^{-2}\le B^4$ for every $K$.

Therefore $E(z)=\sum_{k\ge0}z^k/(q;q)_k$ belongs to the Hardy space $H^2$.
By~\eqref{eq:qexp} and the proof of Lemma~\ref{g:lm:series}, $E(qz)=(1-z)E(z)$ in $\DD$, $E$ has no zero in $\DD$, and $\log E(z)=\sum_{n\ge1}z^n/(n(1-q^n))$.
Put $u=\log|E|$.
It is harmonic in $\DD$ with $u(0)=0$.
Since $\log^+x\le x^2/2$, the circle means of $u^+$ are bounded by $\frac12\|E\|_{H^2}^2$.
The circle means of $u$ vanish, so the circle means of $|u|=2u^+-u$ are bounded.
Hence $u$ is the Poisson integral of a finite signed measure $\mu$ on $\T$.
The function $v(z)=\log|1-z|$ is the Poisson integral of the integrable function $\log|1-e^{i\varphi}|$.
The relation $u(qz)-u(z)=v(z)$ and the uniqueness of the representing measure show that the rotation of $\mu$ by $q$ minus $\mu$ is absolutely continuous.
Rotation preserves the Lebesgue decomposition, so the singular part $\mu_s$ of $\mu$ is invariant under rotation by $q$.
Its Fourier coefficients satisfy $\hat\mu_s(k)(q^k-1)=0$, so $\hat\mu_s(k)=0$ for $k\ne0$.
Thus $\mu_s$ is a multiple of Lebesgue measure, and since it is singular, $\mu_s=0$.
So $\mu=h\,d\varphi$ with $h\in L^1(\T)$.
Comparing $u=\Re\log E$ with the Poisson expansion gives $\hat h(k)=1/(2k(1-q^k))$ for $k\ge1$.
Let $d$ run through the denominators of the continued-fraction convergents of $\theta$.
Then $\|d\theta\|<1/d$, so $|1-q^d|\le2\pi/d$ and $|\hat h(d)|\ge1/(4\pi)$.
This contradicts the Riemann--Lebesgue lemma.
\end{proof}

\subsubsection{A local area estimate}

The next lemma says that a normal $H_q$ has small spherical area on most small boxes near the circle.
It is stated uniformly over a compact set of angles, because the proof of Theorem~\ref{th:16} applies it to a family of angles at once.

\begin{lemma}\label{e:lm:area}
Let $\mathcal K\subset\R/\mathbb Z$ be a compact set of irrational angles and let $C<\infty$.
Suppose that $(1-|z|)H_{e(\vartheta)}^\#(z)\le C$ for all $\vartheta\in\mathcal K$ and $z\in \DD$.
For every $\epsilon>0$ there is $\Lambda<\infty$ with the following property.
Let $\vartheta\in\mathcal K$ and $f=H_{e(\vartheta)}$, let $I\subset\R$ be an interval and let $0<a<b\le\min(1,|I|)$ with $b/a\ge\Lambda$.
Then
\begin{equation}\label{e:eq:area}
\frac1{|I|}\int_I\int_a^b\bigl(\tau e^{-\tau}f^\#(e^{-\tau+ix})\bigr)^2\,\frac{d\tau}{\tau}\,dx\le\epsilon\log\frac ba.
\end{equation}
\end{lemma}

\begin{proof}
Suppose not.
Then there are $\epsilon>0$, angles $\vartheta_j\in\mathcal K$, intervals $I_j$ and numbers $a_j<b_j$ with $b_j/a_j\to\infty$ for which~\eqref{e:eq:area} fails.
After extraction $\vartheta_j\to\vartheta_*\in\mathcal K$.
Write $f_j=H_{e(\vartheta_j)}$ and $q_j=e(\vartheta_j)$, $q_*=e(\vartheta_*)$.

Let $x$ be uniform on $I_j$ and let $\tau$ be independent of $x$ with density $1/(\tau\log(b_j/a_j))$ on $[a_j,b_j]$.
Put $\xi=e^{ix}$ and define the random meromorphic function
\[
F(w)=f_j(\xi e^{i\tau w}),\qquad \Im w>0.
\]
Write $y=\Im w$.
Then $|\xi e^{i\tau w}|=e^{-\tau y}$ and $F^\#(w)=\tau e^{-\tau y}f_j^\#(\xi e^{i\tau w})$.
The hypothesis and $\sigma/(e^\sigma-1)\le1$ for $\sigma>0$ give
\[
yF^\#(w)\le C\,\frac{\tau y\,e^{-\tau y}}{1-e^{-\tau y}}\le C.
\]
At $w=i$ we have $F^\#(i)=\tau e^{-\tau}f_j^\#(e^{-\tau+ix})$.
So the left side of~\eqref{e:eq:area} divided by $\log(b_j/a_j)$ is exactly the expectation of $F^\#(i)^2$, and it is at least $\epsilon$.

Let $\mathcal N$ be the set of meromorphic functions $F$ on the upper half-plane, the constant $\infty$ included, with $(\Im w)F^\#(w)\le C$.
By Marty's theorem it is compact for locally uniform convergence in the spherical metric.
Spherical derivatives converge locally uniformly under this convergence, as one sees in holomorphic charts.
The laws of $(\xi,\tau,F)$ live on the compact space $\T\times[0,1]\times\mathcal N$.
Pass to a weakly convergent subsequence with limit law $\mu$.
Since $F\mapsto F^\#(i)^2$ is continuous and bounded by $C^2$, we get $\mathbb E_\mu F^\#(i)^2\ge\epsilon$.
Since $\mathbb E\tau\le b_j/\log(b_j/a_j)\le1/\log(b_j/a_j)$, we have $\tau=0$ $\mu$-almost surely.

\emph{Invariance.}
Let $d>0$ and $h\in\R$, and put $A_{d,h}(F)(w)=F(dw+h)$.
We claim that $\mu$ is invariant under $(\xi,\tau,F)\mapsto(\xi,\tau,A_{d,h}F)$.
Indeed $A_{d,h}F$ is the function built from $x'=x+\tau h$ and $\tau'=d\tau$ with base $e^{ix}$.
The law of $\tau'$ differs from that of $\tau$ in total variation by at most $2|\log d|/\log(b_j/a_j)$.
Given $\tau$, the law of $x'$ differs from that of $x$ by at most $\tau|h|/|I_j|$, whose mean is at most $|h|b_j/(|I_j|\log(b_j/a_j))\le|h|/\log(b_j/a_j)$.
The recorded base $e^{ix}$ differs from $e^{ix'}$ by at most $\tau|h|$, which tends to zero in probability.
These estimates show that for every bounded continuous $\Phi$ the expectations of $\Phi(\xi,\tau,A_{d,h}F)$ and $\Phi(\xi,\tau,F)$ differ by $o(1)$.
This proves the claim.

\emph{Transport.}
Fix $n\ge0$.
The identity $f_j(z)=L_n(q_jz)\cdot f_j(q_j^nz)$ gives
\[
L_n(q_j\xi e^{i\tau w})^{-1}\cdot F(w)=f_j(q_j^n\xi e^{i\tau w}).
\]
The right side has the same form as $F$ with the base $q_j^n\xi$, so it obeys the bound $(\Im w)(\cdot)^\#\le C$.
The set of $(\vartheta,\xi,\tau,F)$ with $(\Im w)\bigl(L_n(e(\vartheta)\xi e^{i\tau w})^{-1}\cdot F\bigr)^\#(w)\le C$ for all $w$ is closed.
So this bound holds $\mu$-almost surely with $\vartheta=\vartheta_*$.
Since $\tau=0$ almost surely, we obtain, for all $n$ simultaneously,
\begin{equation}\label{e:eq:34}
(\Im w)\bigl(L_n(q_*\xi)^{-1}\cdot F\bigr)^\#(w)\le C\qquad\mu\text{-almost surely}.
\end{equation}

\emph{Conditioning on the base.}
Disintegrate $\mu$ over $\xi$ into conditional laws $\mu_\xi$ on $\mathcal N$.
The maps $A_{d,h}$ do not change $\xi$.
By uniqueness of disintegration, for almost every $\xi$ the law $\mu_\xi$ is invariant under $A_{d,h}$ for all rational $d>0$ and $h$.
By continuity of the action it is then invariant for all $d>0$ and $h\in\R$.
Also~\eqref{e:eq:34} holds $\mu_\xi$-almost surely for all $n$.
Fix such a base $\xi$.

Let $V\in GL_2(\C)$ and put $\phi_V([v])=\log(\|Vv\|/\|v\|)$ on the sphere.
It is smooth and bounded.
The group of maps $w\mapsto dw+h$ acts transitively on the upper half-plane.
By invariance, the law of $F(w)$ under $\mu_\xi$ does not depend on $w$.
So $\Phi_V(w)=\mathbb E_{\mu_\xi}\phi_V(F(w))$ is constant.
If $v(w)$ is a local holomorphic lift of $F$ without zeros, then $\Delta\log\|v\|=2(F^\#)^2$ and $\Delta\log\|Vv\|=2((V\cdot F)^\#)^2$.
Integrating $\Phi_V$ against $\Delta\psi$ for $\psi\in C_c^\infty$ and using Fubini gives
\[
\mathbb E_{\mu_\xi}\bigl((V\cdot F)^\#(w)\bigr)^2=\mathbb E_{\mu_\xi}\bigl(F^\#(w)\bigr)^2\quad\text{for every }w,
\]
since both sides are continuous in $w$.

By Lemma~\ref{e:lm:unbounded} there are $n_k\to\infty$ with $\|L_{n_k}(q_*\xi)\|\to\infty$.
Put $V_k=L_{n_k}(q_*\xi)^{-1}$.
Then $\|V_k\|\to\infty$ and $|\det V_k|=1$.
After extraction $V_k/\|V_k\|$ tends to a matrix of rank one.
So the M\"obius maps $V_k$ converge to a constant, with derivatives tending to zero, locally uniformly off one point $\kappa$ of the sphere.
For nonconstant $F$ the set $F^{-1}(\kappa)$ is discrete, so $(V_k\cdot F)^\#(w)\to0$ for $w$ off a discrete set.
For constant $F$ all these derivatives vanish.
By~\eqref{e:eq:34} the functions $(V_k\cdot F)^\#(w)^2$ are bounded by $C^2/(\Im w)^2$.
Dominated convergence on a compact disk $B$ in the upper half-plane gives $\int_B\mathbb E_{\mu_\xi}(F^\#)^2\,dA=0$.
Hence $\mathbb E_{\mu_\xi}F^\#(i)^2=0$.
This holds for almost every $\xi$, so $\mathbb E_\mu F^\#(i)^2=0$, a contradiction.
\end{proof}

\begin{corollary}\label{e:co:Tsmall}
Under the hypothesis of Lemma~\ref{e:lm:area}, $\mathcal T(r)/\log\frac1{1-r}\to0$ as $r\to1$, uniformly over the angles in $\mathcal K$.
\end{corollary}

\begin{proof}
Write $r=e^{-a}$.
Exchanging the order of integration in the definition of $\mathcal T$ gives
\[
\mathcal T(e^{-a})=\frac1\pi\int_{|z|<r}f^\#(z)^2\log\frac r{|z|}\,dA=\frac1\pi\int_0^{2\pi}\int_a^\infty(\tau-a)e^{-2\tau}f^\#(e^{-\tau+ix})^2\,d\tau\,dx.
\]
For $\tau\ge1$ the hypothesis gives $f^\#\le C/(1-e^{-1})$, so this part is bounded by a constant depending on $C$.
For $a\le\tau\le1$ we use $(\tau-a)e^{-2\tau}f^\#(\cdot)^2\le(\tau e^{-\tau}f^\#(\cdot))^2/\tau$.
Lemma~\ref{e:lm:area} with $I=[0,2\pi]$ and $b=1$ bounds this part by $2\epsilon\log(1/a)$ for all small $a$.
Finally $\log(1/a)=\log\frac1{1-r}+O(1)$.
\end{proof}

\subsubsection{The characteristic when the series has radius one}

When $R(q)=1$ the series $G_q$ supplies a global lift of $f$, and the characteristic can be computed from it.

\begin{lemma}\label{e:lm:jensen}
Let $0<r<1$ and let $c$ be a holomorphic map from a neighborhood of $\overline{D_r}$ to $\C^2$ without zeros, with $c_1/c_2=f$.
Then
\[
\mathcal T(r)=\int_0^{2\pi}\log\|c(re^{ix})\|\,\frac{dx}{2\pi}-\log\|c(0)\|.
\]
Suppose $R(q)=1$.
Then $c(z)=(G_q(z),G_q(qz))^t$ is such a lift on all of $\DD$, so
\begin{equation}\label{e:eq:32}
\mathcal T(r)=\int_0^{2\pi}\log\sqrt{|G_q(re^{ix})|^2+|G_q(qre^{ix})|^2}\,\frac{dx}{2\pi}-\tfrac12\log2.
\end{equation}
Moreover, with the projector $P$ of Proposition~\ref{g:pr:projector},
\begin{equation}\label{e:eq:Pmean}
\Bigl|\int_0^{2\pi}\log\|P(re^{ix})\|\,\frac{dx}{2\pi}-2\mathcal T(r)\Bigr|\le2.
\end{equation}
\end{lemma}

\begin{proof}
Write $\log\|c\|=\log|c_2|+\frac12\log(1+|f|^2)$ where $c_2\ne0$.
Then $\Delta\log\|c\|=2(f^\#)^2$, first off the zeros of $c_2$ and then everywhere by symmetry in the two entries.
By Green's formula the derivative in $\rho$ of the circle mean of $\log\|c\|$ at radius $\rho$ equals $\frac1{2\pi\rho}\int_{|z|<\rho}2(f^\#)^2dA=\mathcal A(\rho)/\rho$.
Integration from $0$ to $r$ gives the first formula.

If $R(q)=1$, Lemma~\ref{g:lm:series}(4) shows that $G_q(z)$ and $G_q(qz)$ have no common zero in $\DD$ and that their quotient is $f$.
Since $c(0)=(1,1)^t$, this gives~\eqref{e:eq:32}.

For~\eqref{e:eq:Pmean} write $G^*(z)=\overline{G_q(\bar z)}=G_{\bar q}(z)$.
Let $\ell$ be the row $\ell(z)=(G^*(z),G^*(qz)-G^*(z))$.
Lemma~\ref{g:lm:series}(3) gives $M(qz)c(qz)=c(z)$.
The same lemma for $\bar q$ at the point $q^2z$ gives $G^*(q^2z)=G^*(qz)+qzG^*(z)$, which is $\ell(z)M(qz)=\ell(qz)$.
Hence $\ell(z)c(z)=\ell(z)M(qz)c(qz)=\ell(qz)c(qz)$.
The function $\ell c$ is constant on circles about $0$, so it equals its value $1$ at $0$.
The row $\ell$ has no zero and $(\ell_1+\ell_2)/\ell_1=G^*(qz)/G^*(z)=H_{\bar q}(qz)$.
So $P=c\,\ell$ by the uniqueness statement in the proof of Proposition~\ref{g:pr:projector}.
A matrix of rank one has norm $\|c\|\,\|\ell\|$.
Now $\ell(z)=N\tilde c(qz)$ with $\tilde c(u)=(G^*(u),G^*(\bar qu))^t$ and
\[
N=\begin{pmatrix}0&1\\1&-1\end{pmatrix}.
\]
The map $\tilde c$ is the lift of $H_{\bar q}$ built from $G_{\bar q}$.
Since $H_{\bar q}(z)=\overline{H_q(\bar z)}$, the function $H_{\bar q}$ has the same characteristic as $f$.
Both $N$ and $N^{-1}$ have norm $(1+\sqrt5)/2$.
By the first part, the circle mean of $\log\|\ell\|$ is $\mathcal T(r)+\frac12\log2$ up to an error of at most $\log\frac{1+\sqrt5}2$.
Adding the circle mean $\mathcal T(r)+\frac12\log2$ of $\log\|c\|$ gives~\eqref{e:eq:Pmean}, since $\log2+\log\frac{1+\sqrt5}2<2$.
\end{proof}

\begin{proposition}\label{e:pr:Tlarge}
If $R(q)=1$, then for $1/2\le r<1$,
\[
e^{4\mathcal T(r)}\ge\frac1{2e^4}\log\frac1{2(1-r)}.
\]
In particular $\mathcal T$ is unbounded.
\end{proposition}

\begin{proof}
\emph{A determinant of modulus one.}
For $n\ge1$ and a power series $\phi$ with $\phi(0)=1$, let $\Phi_n[\phi]$ be the linear map that sends a pair of polynomials $(P_0,Q_0)$, each of degree less than $n$, to the first $2n$ Taylor coefficients of $P_0\phi+Q_0$.
We claim that $|\det\Phi_n[f(q^kz)]|=1$ in the monomial bases, for every $k\ge0$.
We prove a slightly more general statement by induction on the total number of unknowns.
Let the degree bounds be $\deg P_0<\alpha$ and $\deg Q_0<\beta$ with $\beta\in\{\alpha,\alpha+1\}$, and take $\alpha+\beta$ output coefficients of $P_0f(q^kz)+Q_0$.
Multiply the output by $f(q^{k+1}z)$ in the ring of truncated power series.
This multiplication is unipotent triangular, since $f(q^{k+1}\cdot0)=1$.
By Lemma~\ref{g:lm:fe}(1) at $q^kz$ the new output is
\[
(P_0f(q^kz)+Q_0)f(q^{k+1}z)=(P_0+Q_0)f(q^{k+1}z)+q^{k+1}zP_0.
\]
The change of unknowns $(P_0,Q_0)\mapsto(S,P_0)$ with $S=P_0+Q_0$ has determinant $\pm1$, because $\alpha\le\beta$.
The constant output coefficient equals the constant coefficient $S(0)$.
Expanding the determinant along this row removes $S(0)$ and the constant output.
Write $S-S(0)=zS_1$ and divide the remaining output by $z$.
We obtain the first $\alpha+\beta-1$ coefficients of $S_1f(q^{k+1}z)+q^{k+1}P_0$, with $\deg S_1<\beta-1$ and $\deg P_0<\alpha$.
Replacing $P_0$ by $q^{k+1}P_0$ multiplies the determinant by a number of modulus one.
The new degree bounds are $(\beta-1,\alpha)$, again of the allowed form.
The induction ends with no unknowns, which proves the claim.

\emph{Radial scaling.}
Replacing $\phi(z)$ by $\phi(rz)$ conjugates $\Phi_n$ by diagonal scalings.
The output coefficient $j$ is multiplied by $r^j$ and the input coefficient $i$ of each polynomial by $r^{-i}$.
So $|\det\Phi_n[f(rz)]|=r^{\sum_{j<2n}j-2\sum_{i<n}i}=r^{n^2}$.

\emph{An outer normalization.}
Let $V(z)=(G_q(rz),G_q(qrz))^t$.
It has no zero on $\overline \DD$, so $\log\|V\|$ is real analytic on $\T$.
Let $O$ be the outer function with $|O|=\|V\|$ on $\T$ and $O(0)>0$, and put $v=V/O=\sum_{j\ge0}v_jz^j$.
Both $O$ and $v$ extend holomorphically across $\T$.
Since $\|v\|=1$ on $\T$, Parseval gives $\sum_j\|v_j\|^2=1$.
The circle mean of $\partial_\rho\log\|v\|$ at $\rho=1$ equals half the derivative of $\sum_j\|v_j\|^2\rho^{2j}$ at $\rho=1$, which is $\sum_jj\|v_j\|^2$.
By the divergence theorem it also equals $\frac1{2\pi}\int_D\Delta\log\|v\|\,dA=\frac1{2\pi}\int_D2r^2f^\#(rz)^2\,dA=\mathcal A(r)$.
So
\[
\sum_{j\ge0}\|v_j\|^2=1,\qquad\sum_{j\ge0}j\|v_j\|^2=\mathcal A(r).
\]
By~\eqref{e:eq:32}, $O(0)=\exp(\mathcal T(r)+\frac12\log2)$.

\emph{Hadamard's inequality.}
Consider the map sending $(P_0,Q_0)$ to the first $2n$ coefficients of $P_0v^{(1)}+Q_0v^{(2)}$, where the superscripts denote the components.
Since $v^{(1)}=v^{(2)}f(rz)$, it is $\Phi_n[f(rz)]$ followed by multiplication by $v^{(2)}$ in the truncated ring.
This multiplication is triangular with diagonal entries $v^{(2)}(0)=1/O(0)$.
So the determinant of the new map has modulus $r^{n^2}\exp(-2n(\mathcal T(r)+\frac12\log2))$.
The row of output index $j$ has squared norm $\sum_{m=j-n+1}^{j}\|v_m\|^2\le1$, with $v_m=0$ for $m<0$.
For the last $n$ rows the sum of the squared norms is at most $\sum_m\min(m,n)\|v_m\|^2\le\mathcal A(r)$, because index $m$ occurs in at most $m$ of these rows.
Hadamard's inequality and the inequality of arithmetic and geometric means give
\[
r^{n^2}e^{-2n(\mathcal T(r)+\frac12\log2)}\le\Bigl(\frac{\mathcal A(r)}n\Bigr)^{n/2},\qquad\text{that is}\qquad\mathcal A(r)e^{4\mathcal T(r)}\ge\frac n4r^{2n}.
\]

\emph{Integration.}
Take $n=\lfloor1/(1-r)\rfloor$ with $r\ge1/2$.
Then $n\ge1/(2(1-r))$ and $2n\log r\ge-2n(1-r)/r\ge-4$.
Since $\mathcal T'(r)=\mathcal A(r)/r$,
\[
\frac d{dr}e^{4\mathcal T(r)}=\frac4re^{4\mathcal T(r)}\mathcal A(r)\ge\frac1{2e^4(1-r)}.
\]
Integration from $1/2$ to $r$ gives the assertion, since $e^{4\mathcal T(1/2)}\ge0$.
\end{proof}

\subsubsection{Reflections force normality}

We now prove the implication stated at the beginning of the subsection.
Recall from Subsection~\ref{su:reflect} that $\mathcal P_q$ is the pole set of $H_q$ in $\DD$ and that $\rho_b(z)=b\bar z$ for $b\in\T$.

\begin{proposition}\label{pr:ae}
Let $\theta$ be irrational and $b\in\T$.
Suppose that the symmetric difference of $\mathcal P_q$ and $\rho_b(\mathcal P_q)$ is finite.
Then $f=H_q$ is normal, and $\mathcal T(r)=o(\log\frac1{1-r})$ as $r\to1$.
\end{proposition}

The second conclusion follows from the first by Corollary~\ref{e:co:Tsmall} with $\mathcal K=\{\theta\}$.
For the first we need a fact about the orbits of the transfer products.
Put $a_n(s)=L_n(s)\cdot\infty$.

\begin{lemma}\label{e:lm:gaps}
Let $s\ne0$ and let $Y$ be a finite subset of the sphere.
The set of $n\ge0$ with $a_n(s)\in Y$ has density zero.
\end{lemma}

\begin{proof}
It suffices to treat $Y=\{y\}$.
We have $a_{n+d}(s)=L_n(s)L_d(q^ns)\cdot\infty$.
So $a_{n+d}(s)=a_n(s)$ exactly when $L_d(q^ns)\cdot\infty=\infty$, that is, when the lower left entry of $L_d(q^ns)$ vanishes.
This entry is a polynomial in $q^ns$ with constant term $1$, because $M(0)^d=M(0)$.
It has finitely many roots, and the points $q^ns$ are distinct.
So for fixed $d\ge1$ only finitely many $n$ satisfy $a_{n+d}(s)=a_n(s)$.
Hence, for each $K$, two indices $n<n'$ with $a_n(s)=a_{n'}(s)=y$ eventually satisfy $n'-n>K$.
The upper density is at most $1/K$ for every $K$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:ae}]
Put $c=\bar b$ and $g(z)=1-\overline{f(b\bar z)}$.
A short computation with Lemma~\ref{g:lm:fe}(1) at the point $b\bar q\bar z$ gives
\[
f(qz)=\frac{qz}{f(z)-1},\qquad g(qz)=\frac{cz}{g(z)-1}\qquad(z\in \DD\setminus\{0\}),
\]
as identities of maps to the sphere.
Equivalently $f(z)=M(qz)\cdot f(qz)$ and $g(z)=M(cz)\cdot g(qz)$.
The pole set of $g$ is $\rho_b(\mathcal P_q)$.
Choose $\rho_0<1$ larger than the moduli of all points of the symmetric difference, and let $\mathcal U=\{\rho_0<|z|<1\}$.
Then $f$ and $g$ have the same poles in $\mathcal U$, and $\mathcal U$ is invariant under multiplication by $q$.
Since $L_n(qz)$ and $L_n(cz)$ are invertible for $z\ne0$, we obtain for $z\in\mathcal U$ and $n\ge0$
\begin{equation}\label{e:eq:33}
f(z)=a_n(qz)\iff q^nz\in\mathcal P_q\iff g(z)=a_n(cz).
\end{equation}

First suppose $c=q$.
Then $f$ and $g$ satisfy the same transport.
If $f(z_0)=g(z_0)$ for some $z_0\ne0$, the transport gives $f=g$ at all points $q^kz_0$, $k\ge0$.
These accumulate in $\DD$, so $f=g$.
This is impossible, since $f(0)=1$ and $g(0)=0$.
So $f$ and $g$ have no common pole, and therefore $\mathcal P_q\cap\mathcal U=\emptyset$.

Now suppose that $f$ is not normal.
Since $g^\#(z)=f^\#(b\bar z)$, the function $D_0=\max(f^\#,g^\#)$ satisfies $\sup(1-|z|)D_0(z)=\infty$.
Take $z_j$ with $(1-|z_j|)D_0(z_j)\to\infty$.
Since $D_0$ is bounded on compact subsets of $\DD$, $|z_j|\to1$.
Put $r_j=(1-|z_j|)/2$ and maximize the continuous function $(r_j-|z-z_j|)D_0(z)$ over $|z-z_j|\le r_j$.
Let $w_j$ be a maximizer, $\lambda_j=1/D_0(w_j)$ and $\delta_j=r_j-|w_j-z_j|$.
Then $\delta_j/\lambda_j\ge r_jD_0(z_j)\to\infty$.
For $|u|\le L$ and large $j$, the point $w_j+\lambda_ju$ lies in the disk with distance at least $\delta_j/2$ from its boundary, so $D_0(w_j+\lambda_ju)\le2D_0(w_j)$.
Hence the functions $f_j(u)=f(w_j+\lambda_ju)$ and $g_j(u)=g(w_j+\lambda_ju)$ have spherical derivatives at most $2$ on $|u|\le L$, and the larger of the two at $u=0$ equals $1$.
After extraction, $w_j\to\xi\in\T$ and $f_j\to F$, $g_j\to G$ locally uniformly on $\C$ in the spherical metric.
At least one of $F,G$ is nonconstant.

Suppose $F$ is nonconstant and $F(u_0)=a_n(q\xi)$.
The targets $a_n(q(w_j+\lambda_ju))$ are holomorphic maps to the sphere converging locally uniformly to the constant $a_n(q\xi)$.
By Hurwitz's theorem in a chart there are $u_j\to u_0$ with $f_j(u_j)=a_n(q(w_j+\lambda_ju_j))$.
For large $j$ the point $w_j+\lambda_ju_j$ lies in $\mathcal U$.
By~\eqref{e:eq:33}, $g_j(u_j)=a_n(c(w_j+\lambda_ju_j))$, and in the limit $G(u_0)=a_n(c\xi)$.
By Picard's theorem $F$ omits at most two values.
By Lemma~\ref{e:lm:gaps} the set $N_F$ of indices $n$ for which $a_n(q\xi)$ is a value of $F$ has density one.
If $G$ were a constant $\gamma$, then $a_n(c\xi)=\gamma$ for all $n\in N_F$, which contradicts Lemma~\ref{e:lm:gaps}.
So $G$ is nonconstant, and by symmetry the same holds with the roles exchanged.
Applying Hurwitz's theorem in both directions shows that $F^{-1}(a_n(q\xi))=G^{-1}(a_n(c\xi))$ for every $n$.

By Lemma~\ref{e:lm:gaps} we can choose six indices in $N_F$, one after another, such that the six values $a_n(q\xi)$ are distinct and the six values $a_n(c\xi)$ are distinct.
Then $F$ and $G$ share six pairs of values, ignoring multiplicities.
By the theorem of Czubiak and Gundersen~\cite{CzubiakGundersen}, in the form stated by Li and Yang~\cite[Theorem~D]{LiYang}, $G=S\circ F$ for a M\"obius transformation $S$.
Evaluating at a preimage shows that $S(a_n(q\xi))=a_n(c\xi)$ for every $n\in N_F$.

A set of density one contains four consecutive integers $n,\dots,n+3$.
We may also avoid the at most two indices with $q^{n+2}\xi=-1$ or $q^{n+1}c\xi=-1$.
Put $s_1=q^nq\xi$ and $s_2=q^nc\xi$.
Since $a_{n+i}(s)=L_n(s)L_i(q^ns)\cdot\infty$, the M\"obius map $S'=L_n(c\xi)^{-1}SL_n(q\xi)$ sends the list
\[
\infty,\quad1,\quad1+s_1,\quad1+\frac{s_1}{1+qs_1}
\]
to the same list with $s_2$ in place of $s_1$.
In the coordinate $(w-1)/s_1$ on the source and $(w-1)/s_2$ on the target, the first three entries become $\infty,0,1$ on both sides.
So $S'$ is the identity in these coordinates, and the last entries give $1/(1+qs_1)=1/(1+qs_2)$.
Hence $s_1=s_2$, that is, $c=q$.
But then $\mathcal P_q\cap\mathcal U=\emptyset$, while the Hurwitz argument produced points $q^nz\in\mathcal P_q\cap\mathcal U$.
This contradiction proves that $f$ is normal.
\end{proof}
\subsection{Every irrational angle}\label{su:16}

This subsection proves that $H_q$ is never normal.
By Proposition~\ref{pr:ae} this excludes every reflection symmetry of the pole set, even up to finitely many exceptions, and so it excludes BGW subsequences on the full disk at every irrational angle.

\begin{theorem}\label{th:16}
Let $\theta$ be irrational and $q=e^{2\pi i\theta}$.
\begin{enumerate}
\item $\sup_{z\in \DD}(1-|z|)H_q^\#(z)=\infty$.
\item For every $b\in\T$ the set $\mathcal P_q\setminus b\overline{\mathcal P_q}$ is infinite.
Thus every reflection in a line through $0$ misses infinitely many distinct poles of $H_q$.
\item No subsequence of the diagonal Pad\'e approximants of $H_q$ converges uniformly on every compact subset of $\DD$ that omits the poles of $H_q$.
\item For $0<s\le1$ a BGW subsequence on $D_s$ exists exactly when $s\le s_*(\theta)$, and $s_*(\theta)<1$. The number $s_*(\theta)$ is given by Theorem~\ref{th:formula}.
\item If $R(q)>0$, the zero set of $G_q$ in $D_{R(q)}$ has no reflection symmetry exactly when $R(q)>s_*(\theta)$.
\end{enumerate}
\end{theorem}

Part~(5) is Theorem~\ref{th:series}(1), restated here because together with part~(4) it completes the classification.
The deduction of parts (2)--(4) from part~(1) is short, and we give it first.

\begin{proof}[Proof of parts (2)--(5) from part (1)]
(2) Let $b\in\T$ and suppose $\mathcal P_q\setminus\rho_b(\mathcal P_q)$ is finite.
Since $\rho_b$ is an involution, $\rho_b(\mathcal P_q)\setminus\mathcal P_q=\rho_b\bigl(\mathcal P_q\setminus\rho_b(\mathcal P_q)\bigr)$ is finite too.
So the symmetric difference is finite, and Proposition~\ref{pr:ae} shows that $H_q$ is normal.
This contradicts part~(1).
(3) By Lemma~\ref{g:lm:sstar}(2) with $s=1$, a BGW subsequence on $\DD$ exists exactly when $\rho_b(\mathcal P_q)=\mathcal P_q$ for some $b\in\T$.
Part~(2) excludes this.
(4) Lemma~\ref{g:lm:sstar}(3) shows that the admissible radii are the $s$ with $0<s\le s_*(\theta)$.
Part~(3) says that $s=1$ is not admissible, so $s_*(\theta)<1$.
(5) This is Theorem~\ref{th:series}(1).
\end{proof}

The rest of the subsection proves part~(1).
The obstruction used in Proposition~\ref{pr:ae} and in~\cite{Lubinsky03} needs some arithmetic gain from the angle, which may be absent when the continued-fraction digits of $\theta$ are bounded.
We therefore argue differently.
The function $H_q$ and its reflected partner give two holomorphic lines that are transported by the matrices $M(e(x+\theta))$ in the coordinate $z=e(x)$.
We change the two periods $1$ and $\theta$ of this transport by an explicit entire matrix (Lemma~\ref{e:lm:period}).
This passes normality, with a uniform bound, to every tail of the continued fraction of $\theta$ (Lemma~\ref{e:lm:tails}).
Unbounded digits are excluded at once.
For bounded digits we build a stationary random walk through the tails and show, with an entropy computation, that normality would produce an analytic family of probability measures on the sphere that is transported along the real axis.
Lemma~\ref{e:lm:prob} shows that no such family exists.

\subsubsection{The two lines and their transport}

Let $t\in\R$ be irrational and write $q_t=e(t)$.
Let $\mathbb H=\{\Im x>0\}$.
For $x\in\mathbb H$ let $\mathcal L_t(x)$ be the unordered pair consisting of the image and the kernel of the projector $P(e(x))$ of Proposition~\ref{g:pr:projector} for the angle $t$.
In affine coordinates these lines are
\[
f_t(x)=H_{q_t}(e(x)),\qquad k_t(x)=1-H_{\bar q_t}(q_te(x)).
\]
By Lemma~\ref{g:lm:lines}(4) the two lines are distinct at every point.
Both are holomorphic maps from $\mathbb H$ to the sphere, $1$-periodic, and by Proposition~\ref{g:pr:projector} each satisfies
\begin{equation}\label{e:eq:45}
l(x)=M(e(x+t))\cdot l(x+t)\qquad(x\in\mathbb H).
\end{equation}
For lines $v,w$ with lifts $\tilde v,\tilde w$ put $[v,w]=|\det(\tilde v,\tilde w)|/(\|\tilde v\|\|\tilde w\|)$, the sine of the angle between them.
The separation of the pair is measured by
\[
U_t(x)=-\log[f_t(x),k_t(x)]=\log\|P(e(x))\|\ge0.
\]
The equality holds because $P=c\ell/(\ell c)$ has norm $\|c\|\|\ell\|/|\ell c|$, while a lift of the kernel is $(-\ell_2,\ell_1)^t$ and $\det(c,(-\ell_2,\ell_1)^t)=\ell c$.

\begin{lemma}\label{e:lm:families}
Let $y>0$ and let $\mathcal F$ assign to each $x$ with $\Im x=y$ a finite nonempty set $\mathcal F(x)$ of points of the sphere.
Suppose that $\mathcal F(x+1)=\mathcal F(x)$ and $\mathcal F(x)=M(e(x+t))\cdot\mathcal F(x+t)$, and that near each point $\mathcal F$ is given by finitely many continuous functions with distinct values.
Then $\mathcal F(x)\subseteq\{f_t(x),k_t(x)\}$ for every $x$.
\end{lemma}

\begin{proof}
Write $\rho=e^{-2\pi y}$ and work on the circle $\Im x=y$ modulo $1$.
Fix $R$ with $\rho<R<1$ and lifts $c,\ell$ on $D_R$ as in Lemma~\ref{g:lm:lines}, with $M(q_tz)c(q_tz)=\kappa(z)c(z)$.
Let $\alpha(x)=|\kappa(e(x))|\,\|c(e(x))\|/\|c(e(x+t))\|$.
This is the factor by which $M(e(x+t))$ stretches a unit vector on $f_t(x+t)$.
Its logarithm is continuous on the circle.
Its mean is $0$, because $\log|\kappa|$ is harmonic on $D_R$ with $\kappa(0)=1$, and the two norm terms have equal means.
Since rotation by $t$ is uniquely ergodic, the averages $\frac1n\sum_{i<n}\log\alpha(x+it)$ tend to $0$ uniformly.

Let $u_f(x),u_k(x)$ be unit vectors on $f_t(x),k_t(x)$ and let $\tau(x)=|\det(u_f(x),u_k(x))|=[f_t(x),k_t(x)]$.
It is continuous and positive on the circle.
In these bases $M(e(x+t))$ is diagonal with entries of moduli $\alpha(x)$ and $\beta(x)$, and comparing determinants gives $\alpha(x)\beta(x)\tau(x)=\rho\,\tau(x+t)$.
Let $P_n(x)=M(e(x+t))\cdots M(e(x+nt))$, which maps the lines at $x+nt$ to those at $x$.
For a line $g\ne f_t(x)$ write $g=[u_f(x)+\gamma u_k(x)]$ and put $|\gamma|=\gamma(x,g)\in(0,\infty]$.
Then $\gamma(x,P_n(x)\cdot g)=\lambda_n(x)\gamma(x+nt,g)$, where
\[
\lambda_n(x)=\prod_{i<n}\frac{\beta(x+it)}{\alpha(x+it)}=\rho^n\frac{\tau(x+nt)}{\tau(x)}\prod_{i<n}\alpha(x+it)^{-2}=\rho^ne^{o(n)}
\]
uniformly in $x$.

Suppose that $\mathcal F(x_0)$ contains a line $g_0\notin\{f_t(x_0),k_t(x_0)\}$.
Let $m(x)=\min\{\gamma(x,g):g\in\mathcal F(x),\ g\ne f_t(x)\}$.
Then $m(x_0)<\infty$.
The transport $P_n(x_0-nt)$ maps $\mathcal F(x_0)$ bijectively onto $\mathcal F(x_0-nt)$ and fixes the two lines, so $m(x_0-nt)\le\lambda_n(x_0-nt)\,\gamma(x_0,g_0)\to0$.
Take a return $x_0-n_it\to x$ for an arbitrary point $x$ of the circle.
Lines of $\mathcal F(x_0-n_it)$ other than $f_t$ approach $f_t(x)$.
By continuity and local distinctness of $\mathcal F$, this forces $f_t(x)\in\mathcal F(x)$.
So $f_t(x)\in\mathcal F(x)$ for all $x$.
Near each point the continuous branch of $\mathcal F$ through $f_t(x)$ is therefore $f_t$ itself, and the other branches stay away from $f_t$.
Hence $m$ is lower semicontinuous and positive, and by compactness $m\ge m_0>0$.
This contradicts $m(x_0-nt)\to0$.
\end{proof}

\subsubsection{The real axis}

The next lemma says that the two lines do not continue across the real axis.
Buslaev proved that the unit circle is the natural boundary of $H_q$ for every irrational angle~\cite{Buslaev03}.
That theorem gives the lemma directly.
We also record a proof from the results above.

\begin{lemma}\label{e:lm:noncont}
Neither $f_t$ nor $k_t$ extends, as a holomorphic map to the sphere, to a neighborhood in $\C$ of a point of $\R$.
\end{lemma}

\begin{proof}
Suppose $f_t$ extends across a real interval $J$.
By~\eqref{e:eq:45} it also extends across $J+t$ and $J-t$, because $M(e(x))$ is invertible for real $x$.
Finitely many translates $J+nt$ cover $\R$ modulo $1$, and the extensions agree on overlaps by the identity theorem.
So $H_{q_t}$ extends meromorphically to a neighborhood of $\overline \DD$.
Then it has finitely many poles in $\DD$, and $H_{q_t}^\#$ is bounded on $\overline \DD$.
If $R(q_t)<1$, Theorem~\ref{th:Rlt1} gives infinitely many poles, a contradiction.
If $R(q_t)=1$, boundedness of $H_{q_t}^\#$ makes $\mathcal A$ bounded and $\mathcal A(\rho)=O(\rho^2)$ near $0$, so $\mathcal T$ is bounded.
This contradicts Proposition~\ref{e:pr:Tlarge}.
The line $k_t$ is obtained from $H_{\bar q_t}$ by the rotation $z\mapsto q_tz$, complex conjugation of the variable and the M\"obius map $w\mapsto1-w$, so the same argument applies to it.
\end{proof}

\begin{lemma}\label{e:lm:realfamily}
There is no nonempty finite family of lines on $\R$, invariant as in Lemma~\ref{e:lm:families} and $1$-periodic, that near each real point is given by finitely many holomorphic maps to the sphere with distinct values.
\end{lemma}

\begin{proof}
By compactness and the identity theorem, the local branches extend to a strip $|\Im x|<\epsilon$, still with distinct values and still permuted by~\eqref{e:eq:45}.
On each circle $\Im x=y$ with $0<y<\epsilon$, Lemma~\ref{e:lm:families} shows that every branch takes values in $\{f_t,k_t\}$.
By continuity and the identity theorem some branch coincides with $f_t$ or with $k_t$ on the upper part of the strip near a real point.
Then that line extends across the real axis, contrary to Lemma~\ref{e:lm:noncont}.
\end{proof}

For the angle $t$ we write
\begin{equation}\label{e:eq:LnL}
L_n(s)=M(s)M(q_ts)\cdots M(q_t^{n-1}s),
\end{equation}
as in~\eqref{e:eq:Ln}, so that $P_n(x)=L_n(e(x+t))$ in the notation of the proof of Lemma~\ref{e:lm:families}.

\begin{lemma}\label{e:lm:prob}
There is no measurable field $x\mapsto\nu(x)$ of probability measures on the sphere, defined for almost every real $x$, with the following properties.
It is $1$-periodic.
It satisfies $\nu(x)=M(e(x+t))_*\nu(x+t)$ for almost every $x$.
On some open interval it agrees almost everywhere with $J(x)_*\nu_0$, where $\nu_0$ is a fixed probability measure and $J$ is a holomorphic invertible matrix function on a neighborhood of the interval.
\end{lemma}

\begin{proof}
Let $I_0$ be the interval.
On $I_0-nt$ the transport gives $\nu=\bigl(P_n(x)J(x+nt)\bigr)_*\nu_0$ almost everywhere, with $P_n$ as in the proof of Lemma~\ref{e:lm:families}.
This is a continuous field.
Finitely many of these intervals cover $\R$ modulo $1$.
On overlaps the continuous representatives agree almost everywhere, hence everywhere.
We obtain a continuous field $\tilde\nu$ that equals $\nu$ almost everywhere, satisfies the transport everywhere, and near each real point has the form $J_i(x)_*\nu_0$ with $J_i$ holomorphic and invertible.

If $\nu_0$ has at most two support points, the supports of $\tilde\nu(x)$ form a family as in Lemma~\ref{e:lm:realfamily}, which is impossible.

Suppose $\nu_0$ has at least three support points.
Fix a real $x_0$ and write $\tilde\nu(x_0)=J_0{}_*\nu_0$.
The transport gives $\tilde\nu(x_0)=L_n(e(x_0+t))_*\tilde\nu(x_0+nt)$, with $L_n$ as in~\eqref{e:eq:LnL}.
By Lemma~\ref{e:lm:unbounded} there are $n_k\to\infty$ with $\|L_{n_k}(e(x_0+t))\|\to\infty$.
After extraction $x_0+n_kt\to x_*$ modulo $1$, and near $x_*$ we have $\tilde\nu=J_*{}_*\nu_0$ with $J_*$ continuous and invertible.
Put $V_k=J_0^{-1}L_{n_k}(e(x_0+t))J_*(x_0+n_kt)$.
Then $V_k{}_*\nu_0=\nu_0$, $\|V_k\|\to\infty$, and $|\det V_k|$ is bounded above and below.
After extraction $V_k/\|V_k\|$ tends to a matrix of rank one, with kernel point $\kappa$ and image point $p$.
The maps $V_k$ converge to $p$ locally uniformly off $\kappa$.
So the mass of $\nu_0$ off $\kappa$ is carried to $p$ in the limit, and the possible atom at $\kappa$ goes to a limit point $p'$ of $V_k\cdot\kappa$.
The weak limit of $V_k{}_*\nu_0=\nu_0$ is therefore supported on $\{p,p'\}$, a contradiction.
\end{proof}

\subsubsection{Changing the periods}

The two periods of the transport are $1$ (periodicity) and $t$ (equation~\eqref{e:eq:45}).
The next lemma provides an entire matrix that exchanges the roles of the periods $1$ and $a$.
Its entries are integrals of Faddeev's quantum dilogarithm in scaled variables.
State integrals of this kind and their relation to $q$-series at the two modular partners $q$ and $\tilde q$ are studied by Garoufalidis and Kashaev~\cite{GaroufalidisKashaev} and by Garoufalidis and Wheeler~\cite{GaroufalidisWheeler}.
We derive the identities and bounds that we need.
For a matrix $X$ we write $X^*$ for its conjugate transpose.

\begin{lemma}\label{e:lm:period}
For $0<a\le1$ there are entire matrix functions $C_a(x)$ with everywhere nonzero determinant, depending continuously on $a$ locally uniformly in $x$, such that
\begin{equation}\label{e:eq:46}
C_a(x)=M(e(x+a))\,C_a(x+a),\qquad C_a(x)=C_a(x+1)\,M(e(x/a)),\qquad C_a(0)^*C_a(0)=I.
\end{equation}
For every $L<\infty$,
\begin{equation}\label{e:eq:47}
\sup_{0<a\le1,\ |w|\le L}\bigl(\|C_a(aw)\|+\|C_a(aw)^{-1}\|\bigr)<\infty.
\end{equation}
\end{lemma}

\begin{proof}
\emph{The kernel.}
For $-1-a<\Re s<0$ and $0<\delta<1$ put
\[
K_a(s)=\exp\int_{\R+i\delta}\frac{e^{(2s+1+a)v}}{4\sinh(av)\sinh v}\,\frac{dv}v.
\]
As $\Re v\to+\infty$ the integrand is $O(e^{2\Re s\,\Re v})$, and as $\Re v\to-\infty$ it is $O(e^{(2\Re s+2+2a)\Re v})$.
So the integral converges absolutely and locally uniformly in $s$.
The integrand has no pole with $0<\Im v<\pi$, so the integral does not depend on $\delta$.

We claim that
\begin{equation}\label{e:eq:48}
K_a(s-a)=(1-e(s))K_a(s),\qquad K_a(s-1)=(1-e(s/a))K_a(s).
\end{equation}
For the first identity, on the common strip the difference of the two exponents is
\[
\int_{\R+i\delta}\frac{e^{(2s+1)v}\bigl(e^{-av}-e^{av}\bigr)}{4v\sinh(av)\sinh v}\,dv=-\int_{\R+i\delta}\frac{e^{(2s+1)v}}{2v\sinh v}\,dv.
\]
For $\Im s>0$ the integrand decays in the upper half-plane, and we close the contour upwards through the heights $\pi(N+\frac12)$.
The residue at $v=i\pi n$, $n\ge1$, is $-e^{2\pi ins}e^{i\pi n}(-1)^n/(2\pi in)=-e(ns)/(2\pi in)$.
So the difference is $-\sum_{n\ge1}e(ns)/n=\log(1-e(s))$, and the identity follows by exponentiation and analytic continuation.
For the second identity the difference is $-\int e^{(2s+a)v}/(2v\sinh(av))\,dv$, and the substitution $v\mapsto v/a$ reduces it to the first computation with $s/a$ in place of $s$.
The identities~\eqref{e:eq:48} continue $K_a$ meromorphically to $\C$.
The relation $K_a(s+a)=K_a(s)/(1-e(s+a))$ shows that all poles lie at the points $m+na\ge0$ with integers $m,n\ge0$.
The point $0$ is a simple pole, with residue $K_a(-a)/(-2\pi i)\ne0$.
No poles arise to the left, since $K_a(s-a)=(1-e(s))K_a(s)$.

\emph{Growth.}
Write $s=u+iv_0$ and $h=(1+a)/2$.
Moving the line of integration to $\R-i\delta$ crosses the triple pole at $v=0$.
Since $\sinh(av)\sinh v=av^2(1+(a^2+1)v^2/6+\dots)$, the residue there is $\bigl(2(s+h)^2-(a^2+1)/6\bigr)/(4a)$.
On either line, $|\sinh(av)|^{-1}\le C_\delta(1+1/(a|v|))e^{-a|\Re v|}$.
Hence, for $u$ in a closed substrip of $(-1-a,0)$ of width $a$ centered at $-h$, and uniformly for $a$ in compact subsets of $(0,1]$,
\begin{equation}\label{e:eq:49}
\begin{aligned}
\log K_a(s)&=O\bigl(a^{-1}e^{-2\delta v_0}\bigr)&&(v_0\to+\infty),\\
\log K_a(s)&=-\frac{\pi i(s+h)^2}a+ic_a+O\bigl(a^{-1}e^{2\delta v_0}\bigr)&&(v_0\to-\infty),
\end{aligned}
\end{equation}
with $c_a=\pi(a^2+1)/(12a)$ real.
For $a\le1/4$ the same holds uniformly in $a$ for $-3/4\le u\le-1/4$.
We extend~\eqref{e:eq:49} to all $u$ by the first identity in~\eqref{e:eq:48}.
For $|v_0|\ge1$ we have $\log(1-e(s))=O(e^{-2\pi v_0})$ if $v_0>0$, and $\log(1-e(s))=2\pi is+\pi i+O(e^{-2\pi|v_0|})$ if $v_0<0$.
The main term in~\eqref{e:eq:49} changes under $s\mapsto s-a$ by exactly $2\pi is+\pi i$.
So~\eqref{e:eq:49} holds for every $u$, with an additional error $O\bigl((1+|u|)e^{-2\pi|v_0|}/a\bigr)$.

\emph{The matrix.}
Let $\Gamma$ be a contour from $\infty e^{-3\pi i/4}$ to $\infty e^{\pi i/4}$, with slope $1$ outside a compact set, crossing the real axis once in $(-1,0)$.
Put
\begin{equation}\label{e:eq:50}
d_a(x)=\int_\Gamma e\Bigl(\frac{s^2+xs}a\Bigr)K_a(s)\,ds,\qquad B_a(x)=\begin{pmatrix}d_a(x)&e(x/a)d_a(x+1)\\ d_a(x+a)&e(x/a)d_a(x+a+1)\end{pmatrix}.
\end{equation}
On the ray $s=\sigma(1+i)$ we have $|e(s^2/a)|=e^{-4\pi\sigma^2/a}$.
By~\eqref{e:eq:49}, $|K_a(s)|$ is bounded as $\sigma\to+\infty$ and is $e^{2\pi\sigma^2/a+O(|\sigma|)}$ as $\sigma\to-\infty$.
So the integrand decays like $e^{-2\pi\sigma^2/a+O(|\sigma|(1+|x|))}$, and $d_a$ is entire and continuous in $a$.
Since $K_a(s-a)=(1-e(s))K_a(s)$,
\[
d_a(x)-d_a(x+a)=\int_\Gamma e\Bigl(\frac{s^2+xs}a\Bigr)K_a(s-a)\,ds=e(x+a)\int_{\Gamma-a}e\Bigl(\frac{\sigma^2+(x+2a)\sigma}a\Bigr)K_a(\sigma)\,d\sigma,
\]
after the substitution $s=\sigma+a$.
The contours $\Gamma$ and $\Gamma-a$ both cross the real axis to the left of $0$, so no pole lies between them, and the ends decay.
Hence $d_a(x)-d_a(x+a)=e(x+a)d_a(x+2a)$.
In the same way the second identity in~\eqref{e:eq:48} gives $d_a(x)-d_a(x+1)=e((x+1)/a)d_a(x+2)$.
Multiplying out shows that $B_a$ satisfies the two matrix equations in~\eqref{e:eq:46}.
For instance the upper left entry of $M(e(x+a))B_a(x+a)$ is $d_a(x+a)+e(x+a)d_a(x+2a)=d_a(x)$, and the upper left entry of $B_a(x+1)M(e(x/a))$ is $d_a(x+1)+e((x+1)/a)d_a(x+2)=d_a(x)$.
The other entries are checked in the same way.

The function $d_a$ is not identically zero.
For $x=iy$ with $y>0$, move $\Gamma$ to the upward vertical line $\Re s=u$ with $0<u<\min(a,h)$.
The only pole crossed is $s=0$, so $d_a(iy)$ equals the integral over the vertical line minus $2\pi i$ times the residue $K_a(-a)/(-2\pi i)$.
On the vertical line, $|e(iys/a)|=e^{-2\pi uy/a}$, and by~\eqref{e:eq:49} the rest of the integrand decays like $e^{-4\pi uv_0/a}$ upwards and like $e^{-2\pi(h-u)|v_0|/a}$ downwards.
So the vertical integral tends to $0$ as $y\to\infty$, while the residue term is a nonzero constant.

\emph{Normalization.}
Let $a$ be irrational and put $D(x)=\operatorname{diag}(1,e(x))$ and $E(x)=D(x/a)$.
Consider the entire matrix function
\[
Z(x)=E(x)^{-1}B_a(-\bar x)^*D(x)B_a(x).
\]
From the first equation in~\eqref{e:eq:46} at the point $-\bar x-a$ we get $B_a(-\overline{x+a})^*=B_a(-\bar x)^*M(e(x))^t$.
Together with $D(x)M(e(x+a))=M(e(x))^tD(x+a)$ and $E(x+a)=E(x)$ this gives $Z(x+a)=Z(x)$.
From the second equation at $-\bar x-1$ we get $B_a(-\overline{x+1})^*=M(e((x+1)/a))^tB_a(-\bar x)^*$.
Together with $M(e((x+1)/a))^tE(x)=E(x+1)M(e(x/a))$ and $D(x+1)=D(x)$ this gives
\[
Z(x+1)=M(e(x/a))\,Z(x)\,M(e(x/a))^{-1}.
\]
So $\operatorname{tr}Z$ and $\det Z$ are entire functions with the two periods $1$ and $a$.
Since $a$ is irrational, they are constant.

Suppose $Z$ is not a scalar matrix and let $\lambda$ be an eigenvalue.
A nonzero row of $Z-\lambda I$ defines a holomorphic line $\ell(x)$ on $\C$, after cancelling common zeros, and it equals the kernel of $Z(x)-\lambda I$ wherever this matrix has rank one.
The two relations show that $\ell$ is $a$-periodic and that $\ell(x+1)=M(e(x/a))\cdot\ell(x)$.
In the variable $w=x/a$ the line is $1$-periodic and satisfies $\ell(w+1/a)=M(e(w))\cdot\ell(w)$, which is~\eqref{e:eq:45} for the irrational angle $-1/a$.
This contradicts Lemma~\ref{e:lm:realfamily}.
So $Z=\kappa_aI$ is a constant scalar matrix.
By continuity in $a$ this also holds for rational $a$.

At $x=0$ we have $Z(0)=B_a(0)^*B_a(0)$, so $\kappa_a\ge0$.
If $\kappa_a=0$, let $B_j\ne0$ be the first nonzero Taylor coefficient of $B_a$ at $0$.
The coefficient of $x^{2j}$ in $Z$ is $(-1)^jB_j^*B_j$, which then vanishes.
This is impossible, so $\kappa_a>0$.
Put $C_a=B_a/\sqrt{\kappa_a}$.
It satisfies~\eqref{e:eq:46}, and $Z=\kappa_aI$ shows that $\det C_a$ never vanishes and that
\begin{equation}\label{e:eq:51}
C_a(aw)^{-1}=D(w)^{-1}C_a(-a\bar w)^*D(aw).
\end{equation}

\emph{The uniform estimate.}
For $a$ in a compact subset of $(0,1]$, the bound~\eqref{e:eq:47} follows from continuity.
It remains to treat $a\to0$.
We first show that on compact subsets of $-1<\Re s<0$,
\begin{equation}\label{e:eq:52}
K_a(s)=\exp\bigl(L(s)/a\bigr)(1-e(s))^{-1/2}(1+O(a)),\qquad L(s)=\frac{\operatorname{Li}_2(e(s))}{2\pi i}.
\end{equation}
Here $\operatorname{Li}_2$ is the principal branch, which is holomorphic at the points $e(s)$ since these avoid $[1,\infty)$.
We have $e^{w}/\sinh w=1/w+1+O(|w|)$ uniformly for $w=av$ on the line of integration, for small $|w|$ by Taylor expansion and for $|w|\ge1$ because both sides are bounded there.
The term $1/(av)$ contributes $a^{-1}\int e^{(2s+1)v}/(4v^2\sinh v)\,dv$.
Its derivative in $s$ is $\int e^{(2s+1)v}/(2v\sinh v)\,dv=-\log(1-e(s))$, by the residue computation above, and it tends to $0$ as $\Im s\to+\infty$.
Since $L'(s)=-\log(1-e(s))$ and $L$ tends to $0$ there too, this term is $L(s)/a$.
The constant term $1$ contributes half the same derivative, which is $-\frac12\log(1-e(s))$.
The remainder is $O(a)\int|e^{(2s+1)v}/(4\sinh v)|\,|dv|=O(a)$.
The same expansion holds in a neighborhood of each compact subinterval of the positive imaginary axis in the $s$-plane.
To see this, bend the positive end of the $v$-contour upwards along a ray of small angle $\phi$, starting at a point with positive real part.
On this ray the term $-2\Im s\,\Im v$ in the real part of the exponent gives exponential decay also for slightly positive $\Re s$, the ray stays away from the poles of $1/\sinh(av)$, and the bound on $e^w/\sinh w$ persists.

For $j=0,1$ the integral $d_a(aw+j)$ has the phase $\Phi_j(s)/a$, where
\[
\Phi_j(s)=2\pi i(s^2+js)+L(s),\qquad\Phi_j'(s)=4\pi is+2\pi ij-\log(1-e(s)).
\]
Let $\varphi=(1+\sqrt5)/2$ and $\alpha=\log\varphi/(2\pi)$, and put $s_0=i\alpha$, $s_1=-\frac12-i\alpha$.
Since $e(s_0)=1/\varphi$, $1-1/\varphi=1/\varphi^2$, $e(s_1)=-\varphi$ and $1+\varphi=\varphi^2$, we get $\Phi_j'(s_j)=0$.
Also $\Re\Phi_j(s_j)=0$, because $s_j^2+js_j$ is real and $\operatorname{Li}_2$ is real at $1/\varphi$ and at $-\varphi$.
Finally $\Phi_j''(s_j)=2\pi i\bigl(2+e(s_j)/(1-e(s_j))\bigr)$, which is $2\pi i(2+\varphi)$ for $j=0$ and $2\pi i(2-1/\varphi)$ for $j=1$.
Both are positive imaginary numbers.

Write $s=u+iv$ and $s_j=u_j+iv_j$, so $u_0=0$, $v_0=\alpha$, $u_1=-\frac12$, $v_1=-\alpha$.
On the line $u=u_j$ the real part of $2\pi i(s^2+js)$ is $-2\pi v(2u+j)=0$.
For $j=1$, $e(s)$ is negative real on this line, so $\Re L(s)=\Im\operatorname{Li}_2(e(s))/(2\pi)=0$.
For $j=0$ and $v>0$, $e(s)\in(0,1)$ and again $\Re\Phi_0=0$.
For $j=0$, $v<0$, approached from $u<0$, the point $e(s)$ approaches $(1,\infty)$ from below, and $\Re\Phi_0=\pi v<0$.
The derivative of $\Re\Phi_j$ in the direction of $u$ is $\Re\Phi_j'(s)=-4\pi v-\log|1-e(s)|$.
On $u=-\frac12$ it equals $-4\pi v-\log(1+e^{-2\pi v})$, which is strictly decreasing in $v$ and vanishes at $v_1$.
On $u=0$, $v>0$, it equals $-4\pi v-\log(1-e^{-2\pi v})$, which is strictly decreasing and vanishes at $v_0$.
For $u\in(-1/6,0)$ and $v\le0$ we have $|1-e(s)|<e^{2\pi|v|}$, because $|1-Re^{i\psi}|<R$ when $R\ge1$ and $\cos\psi>1/2$.
So the derivative exceeds $-2\pi v\ge0$ there, and it tends to $+\infty$ as $s\to0$.

On a large interval $-V\le v\le V$ take the contour
\[
u=u_j+\epsilon\max\bigl(-1,\min(1,v-v_j)\bigr)
\]
with a small fixed $\epsilon>0$.
The signs of the derivative just found show that $\Re\Phi_j<0$ on this contour except at $s_j$.
Near $s_j$ the contour is the line $s=s_j+(\epsilon+i)\sigma$, and $\Re\bigl(\frac12\Phi_j''(s_j)(\epsilon+i)^2\bigr)=-\epsilon|\Phi_j''(s_j)|<0$ gives a negative quadratic bound.
Away from $s_j$ the strict sign holds by compactness.
The portion with $u>0$ for $j=0$ lies near the positive imaginary axis, where~\eqref{e:eq:52} holds.
From the two endpoints continue along rays of slope $1$. No pole lies between this contour and $\Gamma$, since both cross the real axis in $(-1,0)$, so the integral is unchanged.
For $v\ge V$ the modulus of the integrand is $\exp\bigl(-2\pi(2u+j)v/a+O(|s|(1+|w|))\bigr)$ up to the error in~\eqref{e:eq:49}, and $2u+j\ge2\epsilon$ there.
For $v\le-V$ it is $\exp\bigl(-2\pi(u+j-h)v/a+O(|s|(1+|w|))\bigr)$, and $u+j-h\le-\epsilon$ there, since $u_j+j-h$ equals $-h$ for $j=0$ and $-a/2$ for $j=1$.
After increasing $V$, the tails are exponentially small in $1/a$, uniformly for $|w|\le L$.
On the finite contour we use~\eqref{e:eq:52}, the substitution $s=s_j+(\epsilon+i)\sqrt a\,\sigma$ near $s_j$, and dominated convergence.
This gives, uniformly for $|w|\le L$,
\begin{equation}\label{e:eq:53}
d_a(aw+j)=\sqrt a\,\exp\bigl(\Phi_j(s_j)/a\bigr)\bigl(\gamma_je(ws_j)+o(1)\bigr),
\end{equation}
where $\gamma_j=(1-e(s_j))^{-1/2}(\epsilon+i)\int_\R\exp\bigl(\frac12\Phi_j''(s_j)(\epsilon+i)^2\sigma^2\bigr)d\sigma\ne0$.
Since $|\exp(\Phi_j(s_j)/a)|=1$, all entries of $B_a(aw)$ are $O_L(\sqrt a)$.
Also $\kappa_a=|d_a(0)|^2+|d_a(a)|^2\ge|d_a(0)|^2\ge c\,a$.
So $\|C_a(aw)\|=O_L(1)$, and~\eqref{e:eq:51} gives the same bound for the inverse.
This proves~\eqref{e:eq:47}.
\end{proof}

\subsubsection{Passing normality to the tails}

For irrational $0<a<1$ put $a'=\{1/a\}$, and for $\sigma\in\{1,-1\}$ put $C_{a,1}(x)=C_a(x)$ and $C_{a,-1}(x)=\overline{C_a(-\bar x)}$.

\begin{lemma}\label{e:lm:transfer}
For irrational $0<a<1$ and $\sigma\in\{1,-1\}$,
\begin{equation}\label{e:eq:54}
\mathcal L_{\sigma a}(x)=C_{a,\sigma}(x)\cdot\mathcal L_{-\sigma a'}(x/a)\qquad(x\in\mathbb H).
\end{equation}
\end{lemma}

\begin{proof}
Let $\sigma=1$ and let $l$ be one of the lines of $\mathcal L_{-a'}$.
Since $-a'\equiv-1/a$ modulo $1$ and $l$ is $1$-periodic,~\eqref{e:eq:45} for $l$ reads $l(w+1/a)=M(e(w))\cdot l(w)$.
Put $m(x)=C_a(x)\cdot l(x/a)$.
The second equation in~\eqref{e:eq:46} gives $m(x+1)=C_a(x+1)M(e(x/a))\cdot l(x/a)=m(x)$.
The first equation and the periodicity of $l$ give $m(x)=M(e(x+a))\cdot m(x+a)$.
So the two lines $m$ obtained from $\mathcal L_{-a'}$ are distinct, $1$-periodic, holomorphic on $\mathbb H$ and satisfy~\eqref{e:eq:45} for the angle $a$.
By Lemma~\ref{e:lm:families}, applied to each of them on every circle $\Im x=y$, each takes values in $\{f_a,k_a\}$.
Since $f_a$ and $k_a$ are distinct at every point, continuity shows that each of them equals $f_a$ or $k_a$ on $\mathbb H$.
They are distinct, so they are the two lines of $\mathcal L_a$.
For $\sigma=-1$ note that $\mathcal L_{-s}(x)=\overline{\mathcal L_s(-\bar x)}$, since $H_{\bar q}(z)=\overline{H_q(\bar z)}$.
Apply the case $\sigma=1$ at $-\bar x$ and conjugate.
\end{proof}

Write the fractional part of $\theta$ as $a_0$ and put $a_{j+1}=a_j'$.
These are the tails of the continued fraction of $\theta$.
Let $\sigma_j=(-1)^j$ and $\rho_{j,n}=\prod_{i=j}^{n-1}a_i$, with the empty product equal to $1$.
Since $a_j=1/(m+a_{j+1})$ with an integer $m\ge1$, any two consecutive tails satisfy $a_ja_{j+1}\le1/2$.
Iterating~\eqref{e:eq:54} gives
\begin{equation}\label{e:eq:chain}
\mathcal L_{\theta}(\rho_{0,n}w)=\Bigl(\prod_{j=0}^{n-1}C_{a_j,\sigma_j}(\rho_{j,n}w)\Bigr)\cdot\mathcal L_{\sigma_na_n}(w),
\end{equation}
with the factors ordered from left to right by increasing $j$.

\begin{lemma}\label{e:lm:tails}
Suppose $H_q$ is normal.
Then there is $C'$ such that for every $n$ both lines of $\mathcal L_{\sigma_na_n}$ satisfy
\begin{equation}\label{e:eq:55}
y\,l^\#(x+iy)\le C'\qquad(0\le x\le1,\ 0<y\le1),
\end{equation}
where $l^\#$ is the spherical derivative in the variable $x+iy$.
Moreover the digits of the continued fraction of $\theta$ are bounded.
\end{lemma}

\begin{proof}
For $l=f_\theta$ the spherical derivative in $x$ is $2\pi|z|H_q^\#(z)$ with $z=e(x+iy)$.
Normality and $2\pi y/(e^{2\pi y}-1)\le1$ give $y\,l^\#\le C$ on $\mathbb H$.
The same holds for $k_\theta$, because $H_{\bar q}^\#(z)=H_q^\#(\bar z)$ and $w\mapsto1-w$ is bi-Lipschitz on the sphere.

By~\eqref{e:eq:47} and Cauchy's estimate, $\|C_{a,\sigma}(aw)-C_{a,\sigma}(0)\|\le C_L|w|$ for $|w|\le L$, and similarly for the inverse.
The matrix $C_{a,\sigma}(0)$ is unitary.
Since $C_{a_j,\sigma_j}(\rho_{j,n}w)=C_{a_j,\sigma_j}(a_j\rho_{j+1,n}w)$, each factor in~\eqref{e:eq:chain} and its inverse have norm at most $1+C_L\rho_{j+1,n}|w|$.
Because $a_ja_{j+1}\le1/2$, the sum $\sum_j\rho_{j+1,n}$ is bounded by $4$.
So the product and its inverse are bounded on $|w|\le L$ uniformly in $n$, and by Cauchy's estimate so are their derivatives.
A matrix function with these bounds changes spherical derivatives by at most a bounded factor plus a bounded additive term.
The original lines at $\rho_{0,n}w$ have spherical derivative in $w$ at most $C/\Im w$, since the factor $\rho_{0,n}$ from the chain rule cancels against the height $\rho_{0,n}\Im w$.
This gives~\eqref{e:eq:55} with $L=2$.
The lines are separated at each point, so the labeling of the unordered pair is locally constant and causes no loss.

On $|z|\le1/4$ every function $H_{q'}$ with $|q'|=1$ satisfies $|H_{q'}-1|\le1/2$.
Indeed the recursion $H_{q'}(z)-1=q'z/H_{q'}(q'z)$ shows that the Taylor coefficients of $H_{q'}-1$ are dominated in modulus by those of the solution $\eta$ of $\eta=z/(1-\eta)$, $\eta(0)=0$, and $\eta(1/4)=1/2$.
Together with~\eqref{e:eq:55} on the annulus $e^{-2\pi}\le|z|<1$, this shows that the functions $H_{e(\sigma_na_n)}$ form a normal family on $\DD$.

If the digits are unbounded, then $a_n\to0$ along a subsequence.
Extract a further subsequence along which $H_{e(\sigma_na_n)}$ converges locally uniformly in the spherical metric to a function $F$ on $\DD$.
Near $0$ the convergence is uniform and holomorphic, so $F(0)=1$ and, passing to the limit in $F_n(z)F_n(q_nz)=F_n(q_nz)+q_nz$ with $q_n\to1$, we get $F(F-1)=z$.
Then $(2F-1)^2=1+4z$ on $\DD$.
The left side is the square of a meromorphic function, so its zeros have even order, but $1+4z$ has a simple zero at $-1/4$.
This contradiction shows that the digits are bounded.
\end{proof}

\subsubsection{A stationary walk through the tails}

From now on assume that $H_q$ is normal.
By Lemma~\ref{e:lm:tails} the digits of $\theta$ lie in a finite set $\{1,\dots,B\}$.
Let $\Omega=\{1,\dots,B\}^{\mathbb Z}\times\{1,-1\}$ with the map $T$ that shifts the digit sequence and changes the sign.
For $\omega=((\omega_i)_{i\in\mathbb Z},\sigma)$ put $a(\omega)=[0;\omega_1,\omega_2,\dots]$ and $t(\omega)=\sigma a(\omega)$.
Then $a(T\omega)=a(\omega)'$, and $a$ is continuous.
There are constants $0<\underline a\le\overline a<1$ with $\underline a\le a(\omega)\le\overline a$ on $\Omega$, and every $a(\omega)$ is irrational.

Extend the digit sequence of $\theta$ arbitrarily to negative indices and attach the sign $1$.
Let $m$ be a weak limit of the averages of the point masses at the first $N$ iterates of this point under $T$.
It is a $T$-invariant probability measure, supported on limits of iterates.
At the $n$-th iterate the angle is $\sigma_na_n$.

\begin{lemma}\label{e:lm:support}
There is $C''$ such that $(1-|z|)H_{e(t(\omega))}^\#(z)\le C''$ for all $z\in \DD$ and all $\omega$ in the support of $m$, and~\eqref{e:eq:55} holds for both lines of $\mathcal L_{t(\omega)}$.
Moreover
\begin{equation}\label{e:eq:56}
\int_0^1U_{t(\omega)}(x+iy)\,dx=o\bigl(\log(1/y)\bigr)\qquad(y\downarrow0),
\end{equation}
uniformly for $\omega$ in the support of $m$.
\end{lemma}

\begin{proof}
For the iterates the first bound follows from~\eqref{e:eq:55}, $1-|z|\le2\pi y$, and the bound on $|z|\le e^{-2\pi}$ from the proof of Lemma~\ref{e:lm:tails}.
If iterates converge to $\omega$, a subsequence of the functions converges by normality, and the limit is $H_{e(t(\omega))}$ by the recursion at $0$ and Lemma~\ref{g:lm:fe}(2).
So the bounds pass to the support.
The set $\mathcal K=\{t(\omega)\}$ over the support is a compact set of irrational angles.
All these angles have digits bounded by $B$, so $\|nt(\omega)\|\ge c/n$ for $n\ge1$, and hence $R(e(t(\omega)))=1$.
By~\eqref{e:eq:Pmean}, the left side of~\eqref{e:eq:56} is $2\mathcal T(e^{-2\pi y})+O(1)$ for the angle $t(\omega)$.
Corollary~\ref{e:co:Tsmall} gives~\eqref{e:eq:56}.
\end{proof}

The expanding maps $F_\omega x=\{x/a(\omega)\}$ on $[0,1)$ drive the walk.
Split $[0,1)$ into $I_0(\omega)=[0,a(\omega))$ and $I_1(\omega)=[a(\omega),1)$.
A \emph{branch} at $\omega$ is a maximal interval on which $x\mapsto x/a(\omega)-k$ is defined with a fixed integer $k$ and lands in a fixed $I_i(T\omega)$.
The full intervals $[ka,(k+1)a)$ map onto $[0,1)$, and the last partial interval $[\lfloor1/a\rfloor a,1)$ maps onto $[0,a(T\omega))=I_0(T\omega)$.
So every branch maps onto one of the two intervals at $T\omega$.

Given $\omega$ and a state $i\in\{0,1\}$, choose a branch inside $I_i(\omega)$ with probability equal to its length divided by $|I_i(\omega)|$, and move to $T\omega$ and the state of the image interval.
The transition probabilities depend continuously on $\omega$.
Cesàro averages of $m\otimes\delta_0$ under this transition converge along a subsequence to a stationary law with first marginal $m$.
We use the stationary two-sided Markov process with this law.
Its states are $(\omega_j,i_j)$ with $\omega_j=T^j\omega$, and its branches are $\beta_j$.
From state $0$ both states are reached with probability at least $\min(\underline a,1-\overline a)$, and from state $1$ state $0$ is reached with probability at least $\underline a^2$.
So every two-step transition between states has probability bounded below.

The future branches $\beta_1,\beta_2,\dots$ determine nested intervals of lengths at most $\overline a^n$, and hence a point $x_0\in I_{i_0}(\omega)$ with $F_{\omega_{j-1}}x_{j-1}=x_j$.
The probability of the first $n$ future branches given the past is the product of the relative lengths, which telescopes to the length of the corresponding subinterval divided by $|I_{i_0}(\omega)|$.
So, given the \emph{past} $\mathcal P$ (the sequence $\omega$, the present state, and all earlier branches and states), $x_0$ is uniform on $I_{i_0}(\omega)$.
Given $\omega$ alone, $x_0$ has a density bounded above and below by positive constants.

\subsubsection{The exponent of the inverse branches}

Normalize $C_{a(\omega),\sigma(\omega)}(x)$ by a holomorphic square root of its determinant to obtain an entire matrix $A_\omega(x)$ of determinant one.
By Lemma~\ref{e:lm:period} and compactness, $A_\omega$, its inverse and its derivative are bounded on compact sets uniformly in $\omega$.
For a path of the walk put
\[
p_n=\prod_{i=1}^na(\omega_{-i}),\qquad D_n(w)=A_{\omega_{-n}}(x_{-n}+p_nw),\qquad R_n(w)=D_n(w)\cdots D_1(w),\quad R_0=I.
\]
The inverse branch sends $x_{-n+1}+p_{n-1}w$ to $x_{-n}+p_nw$.
So~\eqref{e:eq:54} and periodicity give
\begin{equation}\label{e:eq:57}
\mathcal L_{t(\omega_{-n})}(x_{-n}+p_nw)=R_n(w)\cdot\mathcal L_{t(\omega)}(x_0+w)\qquad(w\in\mathbb H).
\end{equation}
Also $\underline a^n\le p_n\le\overline a^n$ and $\|D_n(w)-D_n(0)\|\le C_L\overline a^n$ for $|w|\le L$.

The functions $\log\|R_n(0)\|$ form a subadditive cocycle over the stationary process run backwards, with bounded increments.
By Kingman's subadditive ergodic theorem~\cite{Kingman68},
\begin{equation}\label{e:eq:58}
\frac1n\log\|R_n(0)\|\to\lambda\ge0
\end{equation}
almost surely, where $\lambda$ is an invariant random variable.
No ergodicity is needed.

\begin{lemma}\label{e:lm:exponent}
$\lambda=0$ almost surely.
\end{lemma}

\begin{proof}
Fix a path with $\lambda>0$ and write $R_n=R_n(0)$.
Let $s_n$ be a unit vector most contracted by $R_n$, so $\|R_ns_n\|=\|R_n\|^{-1}$.
Since $\|R_{n+1}s_{n+1}\|=\|R_{n+1}\|^{-1}$ and the steps are bounded with bounded inverses, $\|R_ns_{n+1}\|\le C\|R_n\|^{-1}$.
Expanding $s_{n+1}$ in the singular basis of $R_n$ shows that its component orthogonal to $s_n$ is at most $C\|R_n\|^{-2}$.
Summing, $s_n$ converges to a unit vector $v_-$ at distance $e^{-2\lambda n+o(n)}$, and $\|R_nv_-\|=e^{-\lambda n+o(n)}$.
Let $v_+$ be a unit vector orthogonal to $v_-$.
Since $\det R_n=1$, $\|R_nv_+\|=e^{\lambda n+o(n)}$.
Let $\ell$ be the covector with $\ell(v_+)=1$ and $\ell(v_-)=0$.
The covector $\ell R_n^{-1}$ takes the values $1$ and $0$ on $R_nv_+$ and $R_nv_-$, so its norm is $\|R_nv_-\|/|\det(R_nv_+,R_nv_-)|=\|R_nv_-\|$.
Expanding $R_nR_j^{-1}$ in the columns $R_nv_\pm$ and the rows $\ell R_j^{-1}$ and its dual gives
\begin{equation}\label{e:eq:59}
\|\ell R_n^{-1}\|=e^{-\lambda n+o(n)},\qquad\|R_nR_j^{-1}\|\le C_\epsilon e^{\lambda(n-j)+\epsilon(n+j)}\quad(0\le j\le n).
\end{equation}

Next, $\|R_n(w)\|\le C_{L,\epsilon}e^{(\lambda+\epsilon)n}$ on $|w|\le L$ for small $\epsilon>0$.
Indeed, by telescoping,
\[
R_n(w)=R_n+\sum_{j=1}^nR_nR_j^{-1}\bigl(D_j(w)-D_j(0)\bigr)R_{j-1}(w).
\]
Put $N_j=e^{-(\lambda+\epsilon)j}\sup_{|w|\le L}\|R_j(w)\|$.
By~\eqref{e:eq:59} with $\epsilon/2$, the $j$-th term contributes at most $c_jN_{j-1}$ to $N_n$, with $c_j\le C(\overline ae^{2\epsilon})^j$.
For small $\epsilon$ these numbers are summable, and $N_n\le C+\sum_{j\le n}c_jN_{j-1}$ gives $N_n\le C\prod_j(1+c_j)$.

Hence $\ell R_n^{-1}R_n(w)$ converges locally uniformly to a holomorphic covector $r(w)$ with $r(0)=\ell$, because its increments $\ell R_n^{-1}(D_n(w)-D_n(0))R_{n-1}(w)$ are summable by~\eqref{e:eq:59}.
Near $0$ the kernel of $r$ is a holomorphic line, defined also for real $w$.
Neither line of $\mathcal L_{t(\omega)}(x_0+w)$ coincides with it on an upper half-neighborhood of $0$, by Lemma~\ref{e:lm:noncont}.
So for all small $y>0$ outside a discrete set, both unit lifts $v$ of the lines at $x_0+iy$ satisfy $r(iy)v\ne0$.
For such $v$, $\|R_n(iy)v\|\ge|\ell R_n^{-1}R_n(iy)v|/\|\ell R_n^{-1}\|\ge e^{\lambda n-o(n)}$.
Since $\det R_n(iy)=1$, the images of the two lifts satisfy $[R_n(iy)v_1,R_n(iy)v_2]=[v_1,v_2]/(\|R_n(iy)v_1\|\,\|R_n(iy)v_2\|)$.
By~\eqref{e:eq:57},
\begin{equation}\label{e:eq:60}
\liminf_{n\to\infty}\frac1nU_{t(\omega_{-n})}(x_{-n}+ip_ny)\ge2\lambda
\end{equation}
for $y$ in a set of positive length in $(0,1)$.

On the other hand, given the sequence $\omega$, the number $p_n$ is fixed and $x_{-n}$ has a bounded density, by stationarity.
By~\eqref{e:eq:56},
\[
\mathbb E\bigl[U_{t(\omega_{-n})}(x_{-n}+ip_ny)\,\big|\,\omega\bigr]\le C\,\varepsilon(p_ny)\log\frac1{p_ny},
\]
where $\varepsilon(\eta)\to0$ as $\eta\to0$.
Since $\log\frac1{p_ny}\le n\log\frac1{\underline a}+\log\frac1y$ and $p_ny\le\overline a^n$, the expectation of $\frac1n\int_0^1U_{t(\omega_{-n})}(x_{-n}+ip_ny)\,dy$ tends to $0$.
By Fatou's lemma and~\eqref{e:eq:60}, the set of paths with $\lambda>0$ has probability zero.
\end{proof}

\subsubsection{Coordinates determined by the past}

On a path with $\lambda=0$, the products $R_n(0)^{-1}R_n(w)$ converge locally uniformly to an entire matrix function of determinant one, together with their inverses.
Indeed $R_n(0)^{-1}R_n(w)=\bigl(I+E_n(w)\bigr)R_{n-1}(0)^{-1}R_{n-1}(w)$ with $E_n=R_{n-1}^{-1}D_n(0)^{-1}(D_n(w)-D_n(0))R_{n-1}$, and $\|E_n(w)\|\le C_L\overline a^ne^{o(n)}$ is summable.

For a past $\mathcal P$ let $R_{n,\mathcal P}(u)$ be the product along its inverse branches started at the point $u$ of the present interval, continued to complex $u$ by the affine formulas for the branches.
In the notation above it equals $R_n(u-x_0)$, but it depends only on $\mathcal P$.
Let $u_*$ be the midpoint of the present interval and put
\begin{equation}\label{e:eq:61}
J_{\mathcal P}(u)=\lim_{n\to\infty}R_{n,\mathcal P}(u_*)^{-1}R_{n,\mathcal P}(u).
\end{equation}
For almost every past the limit exists locally uniformly, as the quotient of two of the limits just proved.
It is a measurable family of entire matrices of determinant one.

Let $c$ be the next branch, let $\mathcal P'$ be the past after one step, and let $u'=u/a(\omega)-k$ on the branch.
Then $R_{n+1,\mathcal P'}(u')=R_{n,\mathcal P}(u)A_\omega(u)$.
Comparing this identity at two points of the branch and passing to the limit shows that
\begin{equation}\label{e:eq:62}
J_{\mathcal P}(u)\,A_\omega(u)\,J_{\mathcal P'}(u')^{-1}=Q(\mathcal P,c)
\end{equation}
does not depend on $u$.
For almost every past these relations hold for all finite extensions of positive probability, since there are countably many of them.

\subsubsection{A boundary field and the entropy argument}

For $\omega$ and real $x$ let $\nu^{(N)}_{\omega,x}$ be the average over $0<\varsigma<N$, with measure $d\varsigma/N$, of the probability measure that gives mass $\frac12$ to each line of $\mathcal L_{t(\omega)}(x+ie^{-\varsigma})$.
Take a weak limit of the measures $\nu^{(N)}_{\omega,x}\,m(d\omega)\,dx$ on $\Omega\times[0,1)\times\widehat\C$, and disintegrate it over the unchanged marginal $m(d\omega)\,dx$ as $\nu_{\omega,x}$.
We claim that, for almost every $(\omega,x)$,
\begin{equation}\label{e:eq:63}
\nu_{\omega,x}=M(e(x+t(\omega)))_*\nu_{\omega,x+t(\omega)},\qquad\nu_{\omega,x}=A_\omega(x)_*\nu_{T\omega,F_\omega x}.
\end{equation}
The first identity follows from~\eqref{e:eq:45}, the invariance of $dx$ under translation, and the uniform convergence of $M(e(x+iy+t))$ to $M(e(x+t))$ as $y\to0$.
For the second, use~\eqref{e:eq:54} at height $e^{-\varsigma}$.
Dividing the height by $a(\omega)$ shifts the averaging window by $\log a(\omega)$, which costs at most $2\log(1/\underline a)/N$ against test functions of norm one.
Replacing $A_\omega(x+ie^{-\varsigma})$ by $A_\omega(x)$ costs $o(1)$ after discarding a bounded initial part of the window.
On each branch change variables to $(T\omega,x/a(\omega)-k)$.
This map is invertible given the branch, its Jacobian factor is $a(\omega)$, $m$ is $T$-invariant, and the branch boundaries have measure zero.
The transformed test functions are continuous off sets of measure zero, so the weak limit passes through, and disintegration gives the second identity.
Both identities also hold almost surely along the walk, because the conditional law of $x_0$ given $\omega$ is equivalent to Lebesgue measure.

Adjoin to the walk a random line $\Lambda_0$ whose conditional law given the whole path is $\nu_{\omega,x_0}$, and put $\Lambda_j=A_{\omega_{j-1}}(x_{j-1})^{-1}\cdots A_{\omega_0}(x_0)^{-1}\cdot\Lambda_0$ for $j\ge0$, with the corresponding formula for $j<0$.
By~\eqref{e:eq:63} this is a stationary extension.
Put $W=J_{\mathcal P}(x_0)\cdot\Lambda_0$.
By~\eqref{e:eq:62}, the coordinate after one step is $Q(\mathcal P,c)^{-1}\cdot W$, with a matrix determined by the past and the next branch.

\begin{lemma}\label{e:lm:entropy}
For almost every past in a set of positive probability, $W$ is independent of all future branches given the past.
\end{lemma}

\begin{proof}
Choose $K$ so that the past event
\[
\mathcal E=\Bigl\{\max_{0\le u\le1}\max\bigl(\|J_{\mathcal P}(u)\|,\|J_{\mathcal P}(u)^{-1}\|\bigr)\le K\Bigr\}
\]
has positive probability.
We work with the conditional law on $\mathcal E$ and the first-return map to $\mathcal E$.
This map preserves the conditional law, and the return time $\tau$ is integrable with $\mathbb E_{\mathcal E}\tau\le1/\Pr(\mathcal E)$, by the disjointness of the levels of the tower over $\mathcal E$.

Write $H$ for Shannon entropy with natural logarithms and $I$ for conditional mutual information.
Let $Y_1,Y_2,\dots$ be the successive words of branches between returns, each including the step that reaches the return.
Each $Y_i$ takes countably many values and $H(Y_1)<\infty$, because the alphabet of branches is finite and the word length has finite mean.
Let $\mathcal P_j$ and $W_j$ be the past and the coordinate at the $j$-th return, and $n_j$ the number of steps up to it, with $\mathcal P_0=\mathcal P$, $W_0=W$, $n_0=0$.
Up to null sets, $\sigma(\mathcal P_j)=\sigma(\mathcal P,Y_1,\dots,Y_j)$, since the past is updated deterministically by each branch and the earlier returns can be read off backwards from $\mathcal P_j$.

By~\eqref{e:eq:62}, $W_j=V_jW$ with a matrix $V_j$ of determinant one determined by $\mathcal P_j$.
We claim that $\mathbb E_{\mathcal E}\log\|V_j\|=o(j)$.
On $\mathcal E$ the charts at the two ends cost at most $2\log K$, so $\log\|V_j\|\le2\log K+\log\|S_{n_j}\|$ with $S_n=A_{\omega_{n-1}}(x_{n-1})^{-1}\cdots A_{\omega_0}(x_0)^{-1}$.
For matrices of determinant one $\|S^{-1}\|=\|S\|$, so by stationarity $\log\|S_n\|$ has the same law as $\log\|R_n(0)\|$.
Kingman's theorem applied in the forward direction, Lemma~\ref{e:lm:exponent} and bounded convergence show that $\frac1n\log\|S_n\|\to0$ almost surely.
So $\log\|V_j\|/n_j\to0$ almost surely and is bounded.
The variables $n_j/j$ are averages of identically distributed integrable return times, hence uniformly integrable.
This proves the claim.

Let $\mathcal D_l$ be the partition of the sphere into the intersections with dyadic cubes of side $2^{-l}$ in the unit-sphere model, and write $[W]_l$ for the cell of $W$.
A matrix $V$ of determinant one and its inverse act on the sphere with Lipschitz constant at most $\|V\|^2$ in the chordal metric.
So the image of a cell meets at most $C(1+\|V\|^2)^3$ cells, and each of $[VW]_l$ and $[W]_l$ has conditional entropy at most $C'+C'\log(1+\|V\|)$ given the other and $V$.
By stationarity of the return map, $H([W]_l\mid\mathcal P)=H([W_j]_l\mid\mathcal P_j)$.
Therefore
\begin{align*}
I([W]_l;Y_1,\dots,Y_j\mid\mathcal P)&=H([W]_l\mid\mathcal P)-H([W]_l\mid\mathcal P_j)\\
&=H([W_j]_l\mid\mathcal P_j)-H([W]_l\mid\mathcal P_j)\le C'+C'\,\mathbb E_{\mathcal E}\log(1+\|V_j\|).
\end{align*}
The bound is $C'+o(j)$ and does not depend on $l$.
Letting $l\to\infty$ at fixed $j$, the left side increases to $I(W;Y_1,\dots,Y_j\mid\mathcal P)$, by martingale convergence for the finitely many values of a truncated word tuple and the finite entropy of the tail.
By the chain rule and stationarity,
\[
I(W;Y_1,\dots,Y_j\mid\mathcal P)=\sum_{i=0}^{j-1}I(W;Y_{i+1}\mid\mathcal P_i)=\sum_{i=0}^{j-1}I(W_i;Y_{i+1}\mid\mathcal P_i)=j\,I(W;Y_1\mid\mathcal P),
\]
since given $\mathcal P_i$ the variables $W$ and $W_i$ determine each other.
Hence $I(W;Y_1\mid\mathcal P)=0$, and then the information about every finite tuple of words vanishes.
Zero relative entropy means equality of conditional laws, so $W$ is conditionally independent of every finite tuple of future words given the past, and by increasing $\sigma$-fields of the whole future.
\end{proof}

\subsubsection{End of the proof of Theorem~\ref{th:16}}

Suppose $H_q$ is normal.
By Lemma~\ref{e:lm:tails} the digits are bounded, and the construction above applies.
Given the past, the future branches determine $x_0$.
Given the whole path, the law of $W$ is $J_{\mathcal P}(x_0)_*\nu_{\omega,x_0}$.
By Lemma~\ref{e:lm:entropy} and the conditional uniformity of $x_0$, for almost every past in $\mathcal E$ there is a probability measure $\nu_{\mathcal P}$ with
\begin{equation}\label{e:eq:66}
\nu_{\omega,u}=\bigl(J_{\mathcal P}(u)^{-1}\bigr)_*\nu_{\mathcal P}\quad\text{for almost every }u\text{ in the present interval}.
\end{equation}
The law of $\omega$ restricted to $\mathcal E$ is absolutely continuous with respect to $m$.
So we can choose such a past for which the first identity in~\eqref{e:eq:63} holds for almost every real $x$ at its sequence $\omega$.
The present interval has positive length, and $J_{\mathcal P}^{-1}$ is entire and invertible.
The field $x\mapsto\nu_{\omega,x}$ therefore contradicts Lemma~\ref{e:lm:prob} for the angle $t(\omega)$.
Hence $H_q$ is not normal, which is part~(1).
This completes the proof of Theorem~\ref{th:16}.

\subsection{The scope of Lubinsky's Problem 8.3(ii)}\label{e:su:83}

Lubinsky's Problem 8.3(ii) asks whether the asymmetry property (7.1) of~\cite{Lubinsky03} holds for every $q$ in its class~\cite[Section~8]{Lubinsky03}.
Property (7.1) says that the zero set of the series $G_q$ has no reflection symmetry.
It is introduced in Section~7 of~\cite{Lubinsky03} under the standing assumption $R(q)=1$, while part (i) of the problem is formulated for $R(q)>0$.
The problem therefore admits two readings, and the results above settle both.

On the meromorphic reading, the question is whether the pole set of $H_q$ in $\DD$ has no reflection symmetry for every irrational angle.
Theorem~\ref{th:16}(2) proves this, in the stronger form that every reflection misses infinitely many poles.
When $R(q)=1$ it is literally (7.1), because $G_q(z)$ and $G_q(qz)$ have no common zero in $\DD$ by Lemma~\ref{g:lm:series}(4), so the zeros of $G_q$ are the points $qp$ with $p\in\mathcal P_q$.

On the literal reading with $R(q)>0$, the question concerns the zeros of $G_q$ in its disk of convergence $D_{R(q)}$, and the universal assertion is false.
Lubinsky's Theorem 2.2(b) gives angles with $0<R(q)<1/4$, and Theorem~\ref{th:series}(2) gives an explicit angle with $R(q)=1/8$.
For such angles $H_q$ is holomorphic in $D_{1/4}$ by Lemma~\ref{g:lm:quarter}, and Lemma~\ref{g:lm:series}(4) shows that $G_q$ has no zero in $D_{R(q)}$.
The empty zero set is symmetric.
The exact condition on the series disk is $R(q)>s_*(\theta)$, by Theorem~\ref{th:16}(5).
\section{A counterexample to Conjecture 6.12}\label{se:capacity}

This section constructs germs, holomorphic on a neighborhood of the closed unit disk, for which no subsequence of the diagonal converges in capacity on all compact subsets of the disk.
The main construction, Theorem~\ref{th:C}, has two real sites.
At every large degree the approximant has a number of poles proportional to the degree in a fixed compact subset of the disk, and the error is exponentially large on a set of area bounded below.
Theorem~\ref{th:D} classifies all subseries of this germ.
It shows that the singular set and the domain of continuation do not decide the question.
Subsection~\ref{su:jet} restates the question through finite Taylor jets.
Proposition~\ref{q:pr-Cpert} shows that the area and error estimates survive the addition of a rational function, and Subsection~\ref{su:cat} uses this to show that failure is dense while success is generic.
Subsection~\ref{q:su-three} gives a second family of examples with the same stability.
Section~\ref{se:smalldisks} turns to disks about the origin.

\subsection{Background}\label{su:capbackground}

We use the definitions of Subsection~\ref{su:padeprelim}: a solution at index $n$ is a pair $(P,Q)\ne(0,0)$ with $\deg P,\deg Q\le n$ and
\begin{equation}\label{q:eq-pade}
Q(z)\sum_{j=0}^{2n}c_jz^j-P(z)=O(z^{2n+1}),
\end{equation}
for the germ $g=\sum c_jz^j$, and $[n/n]_g$ is the common rational function in lowest terms.
Capacity and convergence in capacity or area are as in Subsection~\ref{su:capprelim}.

The germs of this section continue analytically to the complement of two closed disks outside the unit disk, and the two boundary circles are natural boundaries.
A polar set contains no circle, so the convergence theorems recalled in Subsection~\ref{su:needed} do not apply.

Aptekarev, Buslaev, Mart\'inez-Finkelshtein and Suetin state as Conjecture 6.12 of~\cite{ABMS} that a function meromorphic in the unit disk and regular at the origin has a subsequence of its diagonal that converges in capacity on every compact subset of the disk.
Lubinsky's Problem 8.2(I) asks the same whole-disk question, and then asks separately whether convergence holds on some smaller disk about the origin~\cite{Lubinsky03}.
The question goes back to Stahl, see~\cite[Section~8]{Lubinsky03}.
Earlier divergence theorems do not decide the whole-disk question.
Lubinsky's divergence theorem for a prescribed sequence of indices gives divergence on a set of positive measure, but its growth requirement on the indices forces gaps and excludes consecutive large diagonals~\cite{Lubinsky83}.
Rakhmanov's bad subsequence is local, and his explicit disk example uses a sequence with $n_{k-1}/n_k\to0$~\cite{Rakhmanov}.
His truncation of the Laurent expansion of a rational function is a precursor of the blocks used below.
Lubinsky also proved that the error is geometrically small on circles of positive measure in radius below $1/2$, at every large degree~\cite{Lubinsky00}.
The circles depend on the degree.
The failure sets below lie near the unit circle, so both statements can hold for the same germ.

\subsection{The counterexample}\label{su:C}

Fix the constants
\begin{equation}\label{q:eq-C-const}
r=2^{-23},\qquad h=\frac1{16},\qquad M=32^3,\qquad \lambda=\frac1M .
\end{equation}
For integers $i\ge0$ put
\begin{equation}\label{q:eq-C-sites}
a_i=(-1)^i(1+3r),\qquad b_i=(-1)^i\Bigl(\frac{15}{16}-r\Bigr),\qquad m_i=32^{2i},\qquad L_i=32^{2i+3}=Mm_i .
\end{equation}
Then $a_i-b_i=(-1)^i(h+4r)$ and $4r/h=2^{-17}=1/(4M)$.
Write $t=1/z$ and define, for $i\ge0$,
\begin{equation}\label{eq:Fi}
J_i(t)=\Bigl(\frac{4r}{t-a_i}\Bigr)^{m_i},\qquad
F_i(t)=(4r)^{m_i}\sum_{k=m_i}^{L_i}\binom{k-1}{m_i-1}\frac{(a_i-b_i)^{k-m_i}}{(t-b_i)^k},
\end{equation}
\begin{equation}\label{q:eq-C-f}
F(t)=\sum_{i\ge0}F_i(t),\qquad f(z)=F(1/z),\qquad f(0)=0 .
\end{equation}
The function $F_i$ is the truncation at $k=L_i$ of the Laurent expansion of $J_i$ about $b_i$ (Lemma~\ref{q:le-C-block}).
We call $J_i$ the phantom of the block $F_i$.
Its pole $a_i$ corresponds to the point $1/a_i$ of the disk.

\begin{theorem}\label{th:C}
The function $f$ of~\eqref{q:eq-C-f} is a real power series, holomorphic in $|z|<1/(1-r)$.
There are a compact set $K\subset\DD$ and constants $c>0$ and $C_0<\infty$ such that for every sufficiently large $n$ the following holds.
The approximant $[n/n]_f$ has at least $n/8192$ poles in $K$, counted with multiplicity, and
\[
\operatorname{area}\bigl\{z\in K:\ |[n/n]_f(z)-f(z)|\ge(8/5)^{n/8192}-C_0\bigr\}\ge c .
\]
Both conclusions hold also for $f(z)+e^{1+z}$.
For this function every diagonal entry has full degree and exact contact.
\end{theorem}

\begin{corollary}\label{co:C}
No subsequence of the diagonal Pad\'e approximants of $f$ converges in capacity, or in area, on $K$.
The same holds for $f+e^{1+z}$.
Hence Conjecture 6.12 of~\cite{ABMS} is false, and the whole-disk part of Lubinsky's Problem 8.2(I) has a negative answer.
\end{corollary}

\begin{proof}
The proof of Theorem~\ref{th:C} produces for every large $n$ a compact set $E_n\subset K$ of area at least $c$ on which the error is at least $(8/5)^{n/8192}-C_0$ and the approximant is finite.
Lemma~\ref{le:cap}(a) gives $\capa(E_n)\ge e^{-\pi/(2c)}$.
Fix $\epsilon>0$.
For large $n$ the set where the error is at least $\epsilon$ contains $E_n$.
So its area and its capacity are bounded below at every large $n$, and no subsequence converges.
\end{proof}

Lubinsky's Problem~8.4 in~\cite{Lubinsky03} asks to show that a particular function analytic in $\DD$, built from $H_q$ at his angle, has no diagonal subsequence that converges uniformly on compact subsets of $\DD$.
Its purpose is a counterexample analytic in the disk.
Buslaev's algebraic function gives one for local uniform convergence~\cite{Buslaev02}.
For the capacity question the function $f$ of Theorem~\ref{th:C} is already holomorphic on a neighborhood of $\overline\DD$.
So for that question a counterexample built from $H_q$ is no longer needed, and Problem~8.4 is moot there.
Problem~8.4 itself, for Lubinsky's function, is not treated in this paper.

The proof of Theorem~\ref{th:C} occupies Subsections~\ref{q:su-prelim} to~\ref{q:su-Cproof}.
Here is the idea.
The two signs of $i$ give two real directions.
A block $F_i$ first looks, to a finite Taylor table, like the pole of order $m_i$ at $a_i$.
Much later the table reveals that the block is truncated.
At either moment of change the table also shows an undisturbed phantom of the opposite sign.
The question is whether the Pad\'e quotient can cancel that phantom during the change.
An exact identity expresses the quotient through a polynomial with two short groups of powers.
An interpolation estimate shows that the two groups cannot cancel.
The phantom therefore survives, with its poles and with a large error on a set of positive area.

\subsection{Pad\'e pairs at infinity}\label{q:su-prelim}

The proof works in the variable $t=1/z$.

\begin{lemma}\label{q:le-pade}
Let $G(t)=\sum_{\ell\ge0}\gamma_\ell t^{-\ell-1}$ converge for large $|t|$, let $\Lambda(x^\ell)=\gamma_\ell$, and let $\Delta^{(s)}_m=\det(\gamma_{a+b+s})_{0\le a,b<m}$ for $s\in\{0,1\}$.
Assume $\Delta^{(s)}_m\ne0$ for all $m\ge1$ and $s\in\{0,1\}$, and fix $n\ge0$.
\begin{enumerate}
\item[(a)] There is a unique monic polynomial $q$ of degree $n$ with $\Lambda(x^kq)=0$ for $0\le k<n$.
\item[(b)] Let $p$ be the polynomial part of $qG$ at infinity.
Then $\deg p\le n-1$, $q(0)\ne0$, $\gcd(p,q)=1$, and $qG-p=\Lambda(x^nq)t^{-n-1}+O(t^{-n-2})$ with $\Lambda(x^nq)=\Delta^{(0)}_{n+1}/\Delta^{(0)}_n\ne0$.
\item[(c)] For $g(z)=c_0+G(1/z)$ put $Q(z)=z^nq(1/z)$ and $P(z)=c_0Q(z)+z^np(1/z)$.
Then $P/Q=[n/n]_g$ in lowest terms, $Q(0)=1$, $\deg Q=n$, and the contact is exact.
If $\det(\gamma_{a+b-1})_{0\le a,b\le n}\ne0$ with $\gamma_{-1}=c_0$, then $\deg P=n$.
\end{enumerate}
\end{lemma}

\begin{proof}
With $u_0=c_0$ and $u_{\ell+1}=\gamma_\ell$ the determinants $\Delta^{(0)}_m$, $\Delta^{(1)}_m$ are the Hankel determinants $\Delta_m$, $\Delta_m[X]$ of the diagonal, and $q$ is the polynomial $p$ of Lemma~\ref{le:hankel}.
The coefficient of $t^{-\ell-1}$ in $qG$ is $\Lambda(x^\ell q)$, and Lemma~\ref{le:hankel}(a)--(d) give all assertions after the substitution $t=1/z$.
\end{proof}

\subsection{What the Taylor table sees}\label{su:table}

This subsection describes the blocks and the order in which the Taylor table of $f$ sees their parts.

\begin{lemma}\label{q:le-C-block}
Let $i\ge0$ and write $m=m_i$, $L=L_i$, $a=a_i$, $b=b_i$.
\begin{enumerate}
\item[(a)] For $|t-b|\ge h$,
\[
(4r)^m\sum_{k=m}^{L}\binom{k-1}{m-1}\frac{|a-b|^{k-m}}{|t-b|^k}\le\Bigl(\frac{e^{5/4}}4\Bigr)^{m}.
\]
In particular $|F_i(t)|\le(e^{5/4}/4)^{m_i}$ there.
\item[(b)] For $|t-b|>h+4r$ one has $J_i(t)=(4r)^m\sum_{k\ge m}\binom{k-1}{m-1}(a-b)^{k-m}(t-b)^{-k}$.
Hence $F_i=O(t^{-m})$ and $F_i-J_i=O(t^{-L-1})$ as $t\to\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each term is at most $(4r/h)^m\binom{k-1}{m-1}(1+4r/h)^{k-m}$, since $|a-b|=h+4r$.
Bound $(1+4r/h)^{k-m}$ by $(1+1/(4M))^{Mm}\le e^{m/4}$.
The hockey-stick identity gives $\sum_{k=m}^{Mm}\binom{k-1}{m-1}=\binom{Mm}m\le(eM)^m$.
So the sum is at most $(4M)^{-m}e^{m/4}(eM)^m=(e^{5/4}/4)^m$.

(b) Put $\eta=(a-b)/(t-b)$, so $|\eta|<1$.
The binomial series gives $(1-\eta)^{-m}=\sum_{j\ge0}\binom{m+j-1}{j}\eta^j$.
Since $J_i(t)=(4r)^m(t-b)^{-m}(1-\eta)^{-m}$, the expansion follows with $k=m+j$.
So $F_i$ is its partial sum through $k=L$.
Every term of $F_i$ is $O(t^{-k})$ with $k\ge m$.
The omitted terms of $J_i$ are $O(t^{-k})$ with $k\ge L+1$, and their sum converges uniformly for large $|t|$.
\end{proof}

Since $|b_i|+h=1-r$, part (a) holds for every $i$ on $|t|\ge1-r$.
Also $e^{5/4}/4<0.88$ and $m_i\ge1$, so
\begin{equation}\label{q:eq-C-sum}
\sum_{i\ge0}\Bigl(\frac{e^{5/4}}4\Bigr)^{m_i}<0.88+\sum_{i\ge1}0.88^{1024i}=0.88+\frac{0.88^{1024}}{1-0.88^{1024}}<1 .
\end{equation}
So the series for $F$ converges normally on $|t|\ge1-r$, including $t=\infty$, and $f$ is holomorphic in $|z|<1/(1-r)$.
The coefficients of $f$ are real because all $a_i$ and $b_i$ are real.
More precisely, the series $\sum_iF_i$ converges normally outside the two closed disks $|t-b_0|\le h$ and $|t-b_1|\le h$, since each $F_i$ is holomorphic off $b_i$.
So $F$ is holomorphic there, with $|F|<1$ wherever $|t-b_0|\ge h$ and $|t-b_1|\ge h$.

\medskip
\noindent\emph{The changes.}
For $j\ge0$ define the change at scale $32^j$, a function $C_j$ holomorphic for $|t|\ge2$, together with a linear polynomial $y_j$:
\begin{equation}\label{q:eq-changes}
\begin{array}{lll}
j=2i\ (i\ge0): & C_j=J_i, & y_j=t-a_i,\\
j=2i+3\ (i\ge0): & C_j=F_i-J_i, & y_j=t-b_i,\\
j=1: & C_1=0. &
\end{array}
\end{equation}
At $j=2i$ the block $i$ starts and $C_j=O(t^{-32^j})$.
At $j=2i+3$ the block $i$ is replaced and $C_j=O(t^{-32^j-1})$, by Lemma~\ref{q:le-C-block}(b).
Since $\sum_jC_j=\sum_i(J_i+(F_i-J_i))$, the changes add up to $F$.
Let $S_j=\sum_{k<j}C_k$.
It is a rational function.
Block $i$ is called completed before scale $32^j$ if $2i+3<j$, and active before scale $32^j$ if $2i<j\le2i+3$.
Then
\begin{equation}\label{q:eq-Sj}
S_j=\sum_{\text{completed}}F_i+\sum_{\text{active}}J_i .
\end{equation}
Let $V_j$ be the monic polynomial $\prod_{\text{completed}}(t-b_i)^{L_i}\prod_{\text{active}}(t-a_i)^{m_i}$ and put $U_j=S_jV_j$, a polynomial.
Let $d_j=\deg V_j$.
Each exponent in $V_j$ is $32^k$ for a different $k<j$, so
\begin{equation}\label{q:eq-dj}
d_j\le\sum_{k<j}32^k<\frac{32^j}{31}.
\end{equation}

\begin{lemma}\label{q:le-table}
Let $j\ge2$ and $L=32^j$.
\begin{enumerate}
\item[(a)] The Laurent coefficients at infinity of $F-S_j-C_j$ vanish for all powers $t^{-s}$ with $s<32L$.
\item[(b)] There is a polynomial $Y_j$ with $\deg Y_j\le d_j$ and $C_j=Y_j/(V_jy_j^L)$.
Its leading coefficient has modulus at least $(4r)^{L+1}$.
\item[(c)] Put $v=i-1$ if $j=2i$ and $v=i+1$ if $j=2i+3$.
Then the block $v$ is active before scale $L$, and $a_v$ has the sign opposite to the center of $y_j$.
Moreover $m_v=L/32^2$ if $j$ is even and $m_v=L/32$ if $j$ is odd.
The other terms of~\eqref{q:eq-Sj} are completed blocks and, if $j$ is odd, the phantom $J_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have $F-S_{j+1}=\sum_{k>j}C_k$.
This equals the sum of $F_i$ over blocks with $2i>j$ and of $F_i-J_i$ over the finitely many blocks with $2i\le j<2i+3$.
The first sum converges normally on $|t|\ge1-r$.
Each term on the right is holomorphic near infinity and is $O(t^{-32^{j+1}})$, by Lemma~\ref{q:le-C-block}(b).
So all Laurent coefficients of $F-S_{j+1}=F-S_j-C_j$ of the powers $t^{-s}$, $s<32^{j+1}=32L$, vanish.

(b) If $j=2i$, then $C_j=(4r)^L/y_j^L$, and $Y_j=(4r)^LV_j$ has the stated properties.
If $j=2i+3$, then $L=L_i$ and the block $i$ is active before scale $L$.
So $(t-a_i)^{m_i}$ divides $V_j$.
Write $C_j=N_i/((t-a_i)^{m_i}(t-b_i)^{L})$ with a polynomial $N_i$.
Since $C_j=O(t^{-L-1})$, $\deg N_i\le m_i-1$.
Put $Y_j=N_iV_j/(t-a_i)^{m_i}$, a polynomial of degree at most $d_j-1$.
The expansion of Lemma~\ref{q:le-C-block}(b) gives $C_j=-(4r)^{m_i}\binom{L}{m_i-1}(a_i-b_i)^{L+1-m_i}t^{-L-1}+O(t^{-L-2})$.
So the leading coefficient of $Y_j$ has modulus $(4r)^{m_i}\binom L{m_i-1}(h+4r)^{L+1-m_i}\ge(4r)^{L+1}$.

(c) If $j=2i$, a block $k$ is active before scale $32^{2i}$ exactly when $2k<2i\le2k+3$, that is $k=i-1$.
If $j=2i+3$, the condition $2k<2i+3\le2k+3$ gives $k\in\{i,i+1\}$.
In both cases $v$ and $i$ have opposite parity, so $a_v$ and the center $a_i$ or $b_i$ of $y_j$ have opposite signs.
Finally $m_{i-1}=32^{2i-2}=L/32^2$ and $m_{i+1}=32^{2i+2}=32^{j-1}$.
\end{proof}

\noindent\emph{The annulus about the surviving phantom.}
In the situation of Lemma~\ref{q:le-table} put $a=a_v$ and
\begin{equation}\label{q:eq-ann}
\mathcal A=\{t:\ r/2\le|t-a|\le5r/2\}.
\end{equation}

\begin{lemma}\label{q:le-ann}
On the disk $|t-a|\le5r/2$ one has $|t-b_k|\ge h$ for every $k$, $|F|<1$, and $|y_j|>30h$.
On $\mathcal A$,
\[
|J_v|\ge(8/5)^{m_v},\qquad |S_j-J_v|<2,\qquad |C_j|\le30^{-L}.
\]
\end{lemma}

\begin{proof}
If $b_k$ has the sign of $a$, then $|t-b_k|\ge|a-b_k|-5r/2=h+3r/2>h$.
Otherwise $|t-b_k|>1$.
So $|F|<1$ by Lemma~\ref{q:le-C-block}(a) and~\eqref{q:eq-C-sum}.
The center of $y_j$ has the sign opposite to $a$ and modulus at least $15/16-r$.
So $|y_j|\ge1+3r+15/16-r-5r/2>1.9>30h$.
On $\mathcal A$ we have $|J_v|=(4r/|t-a|)^{m_v}\ge(8/5)^{m_v}$.
The completed blocks in $S_j$ have total modulus less than one by Lemma~\ref{q:le-C-block}(a) and~\eqref{q:eq-C-sum}.
If $j$ is odd, the phantom $J_i$ has center of the opposite sign, so $|t-a_i|>2$ and $|J_i|<1$.
This gives $|S_j-J_v|<2$.
If $j$ is even, $|C_j|=(4r/|y_j|)^L\le30^{-L}$.
If $j=2i+3$, write $m=m_i$.
The term of $F_i$ with $k=L$, evaluated at $|t-b_i|=|y_j|$, equals its value at $|t-b_i|=h$ times $(h/|y_j|)^L$.
So it is at most $(h/|y_j|)^L$ by Lemma~\ref{q:le-C-block}(a).
The omitted terms $k>L$ of the expansion of $J_i$ have successive ratios
\[
\frac{k}{k-m+1}\cdot\frac{h+4r}{|y_j|}\le\frac{2(h+4r)}{30h}<\frac12,
\]
since $k\ge L\ge2m$.
Summing the geometric tail gives $|C_j|\le(h/|y_j|)^L<30^{-L}$.
\end{proof}

\subsection{The transition}\label{q:su-transition}

For large $n$ choose $j$ with
\begin{equation}\label{q:eq-scale}
L/4\le n<8L,\qquad L=32^j .
\end{equation}
The intervals $[32^j/4,8\cdot32^j)$, $j\ge0$, partition $[1/4,\infty)$, so $j$ is unique, and $j\ge2$ for $n\ge256$.
Write $U=U_j$, $V=V_j$, $d=d_j$, $C=C_j$, $Y=Y_j$ and $y=y_j$.
By~\eqref{q:eq-dj} and~\eqref{q:eq-scale}, $d<L/31\le4n/31<n$.

Let $(P,Q)$ be any solution of~\eqref{q:eq-pade} for $f$ at index $n$.
Put $p(t)=t^nP(1/t)$ and $q(t)=t^nQ(1/t)$.
Then $p/q=[n/n]_f(1/t)$, and $q\ne0$.
Since $f(1/t)=F(t)$, \eqref{q:eq-pade} gives $qF-p=O(t^{-n-1})$.
Define
\begin{equation}\label{q:eq-TA}
T=pV-qU,\qquad A=qY-y^LT,\qquad \Delta=qY=A+y^LT .
\end{equation}

\begin{lemma}\label{q:le-transition}
\begin{enumerate}
\item[(a)] $\deg T\le n+d-L$ and $\deg A\le L+d-n-1$, where a negative bound means that the polynomial is zero.
\item[(b)] As rational functions,
\begin{equation}\label{q:eq-identity}
\frac pq=\frac UV+C\,\frac{y^LT}{\Delta}.
\end{equation}
\item[(c)] If $T=0$ then $p/q=U/V$.
If $A=0$ then $p/q=U/V+C$.
\item[(d)] If $A\ne0$ and $T\ne0$, then $\Delta$, written as a polynomial in $y$, has its exponents in two disjoint intervals that contain at most $2d+1$ integers altogether, all at most $L+2d$.
The terms with exponents in the lower interval form $A$, and the terms in the upper interval form $y^LT$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{q:le-table}(a), $F=U/V+C+O(t^{-32L})$.
Since $2n+1<32L$, multiplication by $q$ gives
\begin{equation}\label{q:eq-contact-t}
q\Bigl(\frac UV+C\Bigr)-p=O(t^{-n-1}).
\end{equation}
(a) Multiply~\eqref{q:eq-contact-t} by $V$.
Then $T=qVC+O(t^{d-n-1})$, and $d-n-1<0$.
Here $qVC=qY/y^L$ is $O(t^{n+d-L})$.
So the polynomial $T$ equals the polynomial part of $qY/y^L$, of degree at most $n+d-L$.
Multiply~\eqref{q:eq-contact-t} by $Vy^L$.
Then $qUy^L+qY-pVy^L=O(t^{L+d-n-1})$.
The left side is $qY-y^LT=A$, a polynomial.
So $\deg A\le L+d-n-1$.

(b) We have $p/q-U/V=T/(qV)$.
Also $C\,y^LT/\Delta=(Y/(Vy^L))\,y^LT/(qY)=T/(qV)$.
Here $Y\ne0$ by Lemma~\ref{q:le-table}(b).

(c) If $T=0$ the identity gives $p/q=U/V$.
If $A=0$ then $\Delta=y^LT$, and the identity gives $p/q=U/V+C$.

(d) A polynomial in $t$ of degree $D$ is a polynomial in $y$ of degree $D$.
The exponents of $A$ lie in $[0,L+d-n-1]$ and those of $y^LT$ lie in $[L,n+d]$.
These intervals are disjoint since $d<n$.
Both are nonempty, so $n\le L+d-1$ and $n\ge L-d$.
They contain $(L+d-n)+(n+d-L+1)=2d+1$ integers altogether.
The largest is $n+d\le L+2d-1$.
\end{proof}

\subsection{Two lower bounds for polynomials}\label{q:su-lower}

The identity~\eqref{q:eq-identity} is useful only where $\Delta$ is not small.
The next two lemmas give a lower bound for a polynomial with few exponents at one point, and spread a lower bound at one point to whole circles.

\begin{lemma}\label{q:le-interp}
Let $L\ge30$, $l=\lfloor L/15\rfloor$ and $1<|y_0|<21/10$.
Let $\Delta(y)=\sum_{u=0}^{l}c_u(y/y_0)^{\nu_u}$ with distinct integers $0\le\nu_0<\dots<\nu_l\le2L$ and $\sum_u|c_u|=1$.
Put $\theta=r/(5l)$.
Then $|y_0e^{i\kappa\theta}-y_0|<r/2$ for $0\le\kappa\le l$, and $|\Delta(y_0e^{i\kappa\theta})|\ge4^{-L}$ for some such $\kappa$.
\end{lemma}

\begin{proof}
First, $|y_0e^{i\kappa\theta}-y_0|\le|y_0|\,l\theta<21r/50<r/2$.
Put $x_u=e^{i\nu_u\theta}$ and $\sigma_\kappa=\Delta(y_0e^{i\kappa\theta})=\sum_uc_ux_u^\kappa$.
Since $l\ge L/30$, we have $\theta\le6r/L$, so $|\nu_u-\nu_w|\theta\le12r<\pi$.
The inequality $|\sin x|\ge2|x|/\pi$ for $|x|\le\pi/2$ gives
\[
|x_u-x_w|=2|\sin((\nu_u-\nu_w)\theta/2)|\ge\frac2\pi|\nu_u-\nu_w|\theta\ge\frac{\theta|u-w|}2 .
\]
Let $\ell_u(x)=\prod_{w\ne u}(x-x_w)/(x_u-x_w)=\sum_\kappa\ell_{u,\kappa}x^\kappa$, of degree $l$.
The numerator has coefficients of absolute sum at most $\prod_{w\ne u}(1+|x_w|)=2^l$.
The denominator has modulus at least $(\theta/2)^lu!(l-u)!$.
So $\sum_\kappa|\ell_{u,\kappa}|\le(4/\theta)^l/(u!(l-u)!)$.
Since $\ell_u(x_w)=\delta_{uw}$, we have $\sum_\kappa\ell_{u,\kappa}\sigma_\kappa=c_u$.
Summing over $u$,
\[
1=\sum_u|c_u|\le\max_\kappa|\sigma_\kappa|\cdot\Bigl(\frac4\theta\Bigr)^l\sum_{u=0}^l\frac1{u!(l-u)!}=\max_\kappa|\sigma_\kappa|\cdot\frac{(8/\theta)^l}{l!}.
\]
Now $(8/\theta)^l/l!=(40l/r)^l/l!\le(40e/r)^l$, since $l^l\le e^ll!$.
As $40e<128$ and $r=2^{-23}$, this is at most $2^{30l}\le2^{2L}=4^L$.
\end{proof}

\begin{lemma}\label{q:le-circles}
Let $a\in\C$, let $H$ be a polynomial of degree $D'\ge1$, and let $t_*$ satisfy $|t_*-a|\le r/2$ and $H(t_*)\ne0$.
Let $\Theta>D'\log6$ and put $\mu=1-D'\log30/(\Theta+D'\log5)$, so $0<\mu<1$.
Let $\Lambda$ be the set of $u\in[r/2,5r/2]$ with
\[
\min_{|t-a|=u}|H(t)|\ge e^{-\Theta}|H(t_*)|.
\]
Then $\Lambda$ is closed and has length at least $\frac\pi2\,\mu\sin(\mu\pi/4)\,r$.
\end{lemma}

\begin{proof}
The minimum of $|H|$ on the circle $|t-a|=u$ is continuous in $u$, so $\Lambda$ is closed.
Write $H(t)/H(t_*)=\prod_w(t-w)/(t_*-w)$ over the roots $w$ of $H$ with multiplicity.
Let $R_w=|a-w|$.
For $|t-a|=u$ we have $|t_*-w|\le R_w+r/2$ and $|t-w|\ge|u-R_w|$.
So for every $t$ on the circle,
\[
\log\Bigl|\frac{H(t_*)}{H(t)}\Bigr|\le\sum_wg_w(u),\qquad g_w(u)=\log\frac{R_w+r/2}{|u-R_w|}.
\]
Take $u=r(3/2+\cos\phi)$ with $\phi$ uniformly distributed on $[0,\pi]$.
Then $u$ runs through $[r/2,5r/2]$.
Since $|u-R_w|\le u+R_w\le5(R_w+r/2)$, we have $g_w\ge-\log5$.

We claim that the mean of $g_w$ is at most $\log6$.
Suppose first $R_w\le5r/2$.
The quantity $2(u-R_w)/r$ times $e^{i\phi}$ equals $\Pi(e^{i\phi})$ with $\Pi(\zeta)=\zeta^2+(3-2R_w/r)\zeta+1$.
This monic quadratic has real coefficients, so $|\Pi(e^{-i\phi})|=|\Pi(e^{i\phi})|$.
So the mean of $\log|\Pi(e^{i\phi})|$ over $[0,\pi]$ equals its mean over the full circle, which is $\sum\log\max(1,|\zeta_k|)\ge0$ over the roots $\zeta_k$ of $\Pi$, by Jensen's formula.
Hence the mean of $\log|u-R_w|$ is at least $\log(r/2)$, and the mean of $g_w$ is at most $\log(3r)-\log(r/2)=\log6$.
Suppose next $R_w>5r/2$.
For fixed $u\le5r/2$ the function $R\mapsto(R+r/2)/(R-u)$ is decreasing on $R>u$.
So $g_w(u)$ is at most its value with $R_w$ replaced by $5r/2$, whose mean is at most $\log6$ by the first case.

Let $X=\sum_w(g_w+\log5)\ge0$.
Its mean is at most $D'\log30$.
By Markov's inequality, $X\le\Theta+D'\log5$ fails with probability at most $D'\log30/(\Theta+D'\log5)=1-\mu$.
So $\sum_wg_w(u)\le\Theta$ on a set of $\phi$ of measure at least $\mu\pi$.
For such $u$ the minimum over the circle is at least $e^{-\Theta}|H(t_*)|$, so $u\in\Lambda$.
Removing the intervals $\phi<\mu\pi/4$ and $\phi>\pi-\mu\pi/4$ leaves a set of measure at least $\mu\pi/2$ on which $\sin\phi\ge\sin(\mu\pi/4)$.
Since $du=r\sin\phi\,d\phi$, the corresponding set of radii has length at least $r\sin(\mu\pi/4)\,\mu\pi/2$.
\end{proof}

We use Lemma~\ref{q:le-circles} twice.
For $D'\le16L/15$ and $\Theta=L\log7$, the quantity $\mu$ is at least
\begin{equation}\label{q:eq-mu0}
\mu_0=1-\frac{(16/15)\log30}{\log7+(16/15)\log5}>0,
\end{equation}
since $\mu$ decreases in $D'$ and $(16/15)\log6<\log7$.
For $D'\le9L$ and $\Theta=9L\log7$, it is at least $\mu_1=1-\log30/\log35>0$.
Put $c_0=\frac\pi2\min(\mu_0\sin(\mu_0\pi/4),\mu_1\sin(\mu_1\pi/4))$.

\subsection{Proof of Theorem~\ref{th:C}}\label{q:su-Cproof}

Let
\[
K=\{1/t:\ |t-a_0|\le5r/2\ \text{or}\ |t-a_1|\le5r/2\}.
\]
These disks lie in $|t|>1$, so $K$ is a compact subset of $\DD$.
Put $c=\pi c_0r^2/16$ and $C_0=4+2e^2$.
Holomorphy and reality of $f$ were shown after Lemma~\ref{q:le-C-block}.

\medskip
\noindent\emph{The germ $f$.}
Let $n\ge256$ be large and choose $j$ and $L$ by~\eqref{q:eq-scale}.
Let $v$ and $a=a_v$ be as in Lemma~\ref{q:le-table}(c), and let $\mathcal A$ be the annulus~\eqref{q:eq-ann}.
We claim that there is a closed set $\Lambda_n\subset[r/2,5r/2]$ of length at least $c_0r$ such that, on every circle $|t-a|=u$ with $u\in\Lambda_n$, the rational function $p/q$ has no pole and
\begin{equation}\label{q:eq-C-close}
\Bigl|\frac pq-\frac UV\Bigr|\le\Bigl(\frac{28\cdot1.01}{30}\Bigr)^L .
\end{equation}

If $T=0$ or $A=0$, Lemma~\ref{q:le-transition}(c) gives $p/q=U/V$ or $p/q=U/V+C$.
In this case take $\Lambda_n=[r/2,5r/2]$.
The rational function $p/q$ has no pole on $\mathcal A$, since $U/V$ and $C$ have none there, and~\eqref{q:eq-C-close} follows from Lemma~\ref{q:le-ann}.

Suppose now $A\ne0$ and $T\ne0$.
Let $y_0=y(a)$.
The center of $y$ is $a_i$ or $b_i$ with the sign opposite to $a$, so $1<|y_0|\le2+6r<21/10$.
Write $\Delta=\kappa\sum_\nu c_\nu(y/y_0)^\nu$ with $\kappa>0$ and $\sum|c_\nu|=1$.
By Lemma~\ref{q:le-transition}(d) there are at most $2d+1$ exponents, all in $[0,2L]$.
Since $2d<2L/31\le\lfloor L/15\rfloor$ for $L\ge465$, we can pad the exponents with zero coefficients to $l+1$ distinct exponents, $l=\lfloor L/15\rfloor$.
For $|t-a|\le5r/2$ we have $y/y_0=1+(t-a)/y_0$, so $|y/y_0|\le1+(5r/2)/|y_0|<1+3r$.
Hence each of the two groups $A/\kappa$ and $y^LT/\kappa$ has modulus at most $(1+3r)^{2L}\le(1.01)^L$ there.
Lemma~\ref{q:le-interp} gives $t_*$ with $|t_*-a|<r/2$ and $|\Delta(t_*)|\ge4^{-L}\kappa$.
The degree of $\Delta$ in $t$ is at most $L+2d\le16L/15$.
Lemma~\ref{q:le-circles} with $\Theta=L\log7$ gives a closed set $\Lambda_n$ of length at least $c_0r$ with $|\Delta|\ge28^{-L}\kappa$ on the corresponding circles.
There $q\ne0$, since $\Delta=qY$, and~\eqref{q:eq-identity} together with Lemma~\ref{q:le-ann} gives
\[
\Bigl|\frac pq-\frac UV\Bigr|\le|C|\,\frac{|y^LT|}{|\Delta|}\le30^{-L}\,\frac{(1.01)^L\kappa}{28^{-L}\kappa}.
\]
This proves the claim.

Now let $u\in\Lambda_n$ and $|t-a|=u$.
By Lemma~\ref{q:le-ann} and~\eqref{q:eq-C-close}, for large $n$,
\begin{equation}\label{q:eq-C-J}
\Bigl|\frac pq-J_v\Bigr|<3,\qquad\Bigl|\frac pq-F\Bigr|\ge(8/5)^{m_v}-4 .
\end{equation}
Lemma~\ref{q:le-table}(c) and~\eqref{q:eq-scale} give $m_v\ge L/1024>n/8192$.
So the error is at least $(8/5)^{n/8192}-C_0$ on the union $G_n$ of these circles.
The set $G_n$ is compact, and its area is $2\pi\int_{\Lambda_n}u\,du\ge\pi c_0r^2$.
Let $E_n=\{1/t:t\in G_n\}\subset K$.
Inversion has area Jacobian $|t|^{-4}\ge1/16$ on $|t|<2$.
So $\operatorname{area}(E_n)\ge c$.
For $z=1/t\in E_n$ the error $[n/n]_f(z)-f(z)$ equals $p(t)/q(t)-F(t)$.
This proves the area statement.

For the poles, fix one circle $\Gamma$ of $G_n$.
On $\Gamma$, $|p/q-J_v|<3<(8/5)^{m_v}\le|J_v|$.
So $p/q$ has no zero or pole on $\Gamma$, and by the argument principle its winding number around $0$ along $\Gamma$ equals that of $J_v$, which is $-m_v$.
Hence the reduced rational function $p/q$ has at least $m_v$ more poles than zeros inside $\Gamma$, counted with multiplicity.
These poles lie in $|t-a|<5r/2$.
A pole of $p/q$ at $t_0\neq0$ is a pole of $[n/n]_f$ of the same order at $1/t_0$.
So $[n/n]_f$ has at least $m_v>n/8192$ poles in $K$.

\medskip
\noindent\emph{Normalization for $g=f+e^{1+z}$.}
The Taylor coefficients of $f$ are rational.
Indeed only the finitely many blocks with $m_i\le s$ contribute to the coefficient of $z^s$, by Lemma~\ref{q:le-C-block}(b), and all $a_i$, $b_i$ and $r$ are rational.
Write $g(z)=c_0+\sum_{\ell\ge0}\gamma_\ell z^{\ell+1}$.
Then $c_0=e$ and $\gamma_\ell=\alpha_\ell+e/(\ell+1)!$ with rational $\alpha_\ell$.
Put $\gamma_{-1}=c_0$, $\alpha_{-1}=0$ and $\beta_\ell=1/(\ell+1)!$ for $\ell\ge-1$, so $\gamma_\ell=\alpha_\ell+e\beta_\ell$ for $\ell\ge-1$.
Let $s\in\{-1,0,1\}$ and $m\ge1$.
The determinant $\det(\gamma_{a+b+s})_{0\le a,b<m}$ is the value at $X=e$ of the polynomial $\Phi(X)=\det(\alpha_{a+b+s}+\beta_{a+b+s}X)$ with rational coefficients.
The coefficient of $X^m$ in $\Phi$ is $\det\bigl(1/(a+b+s+1)!\bigr)_{0\le a,b<m}$.
Multiply row $a$ by $(a+m+s)!$.
The entry in column $b$ becomes $(a+m+s)(a+m+s-1)\cdots(a+b+s+2)$, a monic polynomial in $a$ of degree $m-1-b$.
Column operations reduce the matrix of these values at $a=0,\dots,m-1$ to the Vandermonde matrix $(a^{m-1-b})$, whose determinant is nonzero.
So $\Phi$ is a nonzero polynomial with rational coefficients.
Since $e$ is transcendental, $\Phi(e)\ne0$.
Lemma~\ref{q:le-pade} now shows that every diagonal entry of $g$ has full degree and exact contact.

\medskip
\noindent\emph{Estimates for $g$.}
Let $n$, $j$, $L$, $v$, $a$, $U$, $V$, $d$, $C$, $Y$ and $y$ be as before.
Let $(P,Q)$ be the solution of~\eqref{q:eq-pade} for $g$ at $n$ whose denominator has coefficients of absolute sum $\|Q\|_1=1$.
Write $p,q$ for the reversed polynomials and $G(t)=g(1/t)=F(t)+e\,e^{1/t}$.
Then $qG-p=O(t^{-n-1})$.
Put $\beta=\lfloor L/1024\rfloor$ and
\[
\tilde V=t^\beta V,\qquad \tilde U=t^\beta U+eV\sum_{k=0}^\beta\frac{t^{\beta-k}}{k!},\qquad \tilde Y=t^\beta Y,\qquad E(t)=e\sum_{k>\beta}\frac{t^{-k}}{k!}.
\]
Let $\tilde d=d+\beta$.
Then $\tilde U/\tilde V=U/V+e\sum_{k\le\beta}t^{-k}/k!$, $C=\tilde Y/(\tilde Vy^L)$, $\deg\tilde Y\le\tilde d$ and
\begin{equation}\label{q:eq-dtilde}
2\tilde d\le2L\Bigl(\frac1{31}+\frac1{1024}\Bigr)<\Bigl\lfloor\frac L{15}\Bigr\rfloor
\end{equation}
for large $L$.
Also $\tilde d<n$.
Define $T=p\tilde V-q\tilde U$, $A=q\tilde Y-y^LT$ and $\Delta=q\tilde Y=A+y^LT$.
The proof of Lemma~\ref{q:le-transition}(b) gives
\begin{equation}\label{q:eq-identity-g}
\frac pq=\frac{\tilde U}{\tilde V}+C\,\frac{y^LT}{\Delta}.
\end{equation}

Let $T_0$ be the sum of the terms of $T$ of degree at most $n+\tilde d-L$, and $A_0$ the sum of the terms of $A$ of degree at most $L+\tilde d-n-1$.
A negative bound gives zero.
Write $\|\cdot\|_1$ for the sum of the absolute values of the coefficients in $t$.
We claim that
\begin{equation}\label{q:eq-negl}
\|T-T_0\|_1+\|A-A_0\|_1\le\eta_L,\qquad \eta_L=e^{-L\log L/2048}
\end{equation}
for large $L$.
Write $G=\tilde U/\tilde V+C+E+R_1$ with $R_1=F-U/V-C=O(t^{-32L})$.
Then
\[
T=q\tilde VC+q\tilde VE+q\tilde VR_1-\tilde V(qG-p).
\]
The last two terms are $O(t^{n+\tilde d-32L})$ and $O(t^{\tilde d-n-1})$, of negative order.
The polynomial part of $q\tilde VC=q\tilde Y/y^L$ has degree at most $n+\tilde d-L$.
So $T-T_0$ consists of the terms of the polynomial part of $q\tilde VE$ of degree above $n+\tilde d-L$.
Since $\|q\|_1=1$ and all roots of $V$ have modulus less than $2$, $\|q\tilde V\|_1\le3^d$.
The coefficient of $t^\sigma$, $\sigma\ge0$, in $q\tilde VE$ is $e\sum_{k>\beta}(q\tilde V)_{\sigma+k}/k!$.
Summing over $\sigma\ge0$ gives $\|T-T_0\|_1\le3^d\,e\sum_{k>\beta}1/k!\le2e\,3^d/(\beta+1)!$.
Similarly
\[
A=\tilde Vy^L(q(\tilde U/\tilde V+C)-p)=\tilde Vy^L(qG-p)-q\tilde Vy^LE-q\tilde Vy^LR_1 .
\]
The first and last terms are $O(t^{L+\tilde d-n-1})$, since $2n+1\le31L$.
So $A-A_0$ consists of terms of $-q\tilde Vy^LE$, and $\|A-A_0\|_1\le2e\,3^{d+L}/(\beta+1)!$, since $\|y^L\|_1\le3^L$.
As $d<L/31$ and $(\beta+1)!\ge(L/(1024e))^{L/1024}$, both bounds are below $\eta_L/2$ for large $L$.

Put $\Delta_0=A_0+y^LT_0$.
Then $\|\Delta-\Delta_0\|_1\le(1+3^L)\eta_L$, and $\Delta-\Delta_0$ has degree at most $n+\tilde d\le9L$.
On $|t-a|\le5r/2$ we have $|t|<2$, so
\begin{equation}\label{q:eq-sup-negl}
|\Delta-\Delta_0|\le2^{9L}(1+3^L)\eta_L,\qquad |y^L(T-T_0)|\le3^{L}2^{9L}\eta_L,\qquad |A-A_0|\le2^{9L}\eta_L
\end{equation}
there, since $|y|\le|y(a)|+5r/2<3$ on that disk.
All three bounds are $e^{-L\log L/4096}$ for large $L$.

Next, a lower bound.
For a polynomial $\Pi$ let $\mathcal M(\Pi)$ be the geometric mean of $|\Pi|$ on the unit circle.
Jensen's formula gives $\mathcal M(\Pi)=|\mathrm{lead}(\Pi)|\prod\max(1,|w|)$ over the roots $w$, and $\mathcal M(\Pi)\le\|\Pi\|_1$.
If $q=\mathrm{lead}(q)\prod(t-w)$ then $\|q\|_1\le|\mathrm{lead}(q)|\prod(1+|w|)\le2^n\mathcal M(q)$.
So $\mathcal M(q)\ge2^{-n}$.
By Lemma~\ref{q:le-table}(b), $\mathcal M(\tilde Y)\ge|\mathrm{lead}(\tilde Y)|\ge(4r)^{L+1}$.
Hence
\[
\|\Delta\|_1\ge\mathcal M(q)\mathcal M(\tilde Y)\ge2^{-8L}(4r)^{L+1},\qquad \|\Delta_0\|_1\ge2^{-8L-1}(4r)^{L+1}
\]
for large $L$.

Suppose first that $A_0\ne0$ and $T_0\ne0$.
The argument of Lemma~\ref{q:le-transition}(d) shows that the exponents of $\Delta_0$ in $y$ lie in two disjoint intervals with at most $2\tilde d+1\le\lfloor L/15\rfloor+1$ integers altogether, all at most $L+2\tilde d\le16L/15$.
Write $\Delta_0=\kappa\sum_\nu c_\nu(y/y_0)^\nu$ with $\sum|c_\nu|=1$.
Changing the variable from $t$ to $s=y/y_0=(t-a)/y_0+1$ changes the coefficient sum of a polynomial of degree $D\le9L$ by a factor between $4^{-D}$ and $5^D$, since the coefficient sums of the affine substitutions $t=a-y_0+y_0s$ and $s=(t-a+y_0)/y_0$ are less than $4$ and $5$, respectively.
So $\kappa\ge e^{-C_1L}$ for a constant $C_1$.
As before, Lemmas~\ref{q:le-interp} and~\ref{q:le-circles} give a closed set $\Lambda_n$ of length at least $c_0r$ such that $|\Delta_0|\ge28^{-L}\kappa$ on the corresponding circles.
There, by~\eqref{q:eq-sup-negl} and $\kappa\ge e^{-C_1L}$, $|\Delta|\ge28^{-L}\kappa(1-o(1))$ and $|y^LT|\le((1.01)^L+o(1))\kappa$.
So~\eqref{q:eq-identity-g} gives $|p/q-\tilde U/\tilde V|\le2(28\cdot1.01/30)^L$ for large $L$.

Suppose next that $A_0=0$ or $T_0=0$.
Then $\Delta_0$ is a single group of degree at most $9L$.
Let $\varpi$ be the maximum of $|\Delta_0|$ on $|t-a|\le r/2$.
Cauchy's estimates give the coefficients of $\Delta_0$ in powers of $t-a$ modulus at most $\varpi(2/r)^k$.
Expanding back in powers of $t$ costs a factor $(1+|a|)^k\le3^k$.
So $\|\Delta_0\|_1\le(9L+1)(6/r)^{9L}\varpi$, and $\varpi\ge e^{-C_2L}$ for a constant $C_2$.
Choose $t_*$ with $|t_*-a|\le r/2$ and $|\Delta_0(t_*)|=\varpi$.
If $\Delta_0$ is constant, take $\Lambda_n=[r/2,5r/2]$.
Otherwise Lemma~\ref{q:le-circles} with $\Theta=9L\log7$ gives a closed set $\Lambda_n$ of length at least $c_0r$ such that $|\Delta_0|\ge7^{-9L}e^{-C_2L}$ on the corresponding circles.
By~\eqref{q:eq-sup-negl}, $|\Delta|\ge e^{-C_3L}$ there.
If $T_0=0$, then $|y^LT|=|y^L(T-T_0)|\le e^{-L\log L/4096}$, so $|y^LT/\Delta|=o(1)$.
If $A_0=0$, then $y^LT=\Delta-A=\Delta-(A-A_0)$, so $|y^LT/\Delta|\le1+o(1)$.
In both cases~\eqref{q:eq-identity-g} gives $|p/q-\tilde U/\tilde V|\le2\cdot30^{-L}$ for large $L$.

In every case $q\ne0$ on the selected circles, since $\Delta=q\tilde Y\ne0$ there.
On these circles $|\tilde U/\tilde V-U/V|\le e\sum_{k\ge0}|t|^{-k}/k!\le e^2$ and $|G|\le|F|+e^{1+1/|t|}<1+e^2$.
With Lemma~\ref{q:le-ann} this gives, for large $n$,
\[
\Bigl|\frac pq-J_v\Bigr|<3+e^2,\qquad \Bigl|\frac pq-G\Bigr|\ge(8/5)^{m_v}-4-2e^2 .
\]
The area and pole arguments for $f$ now apply word for word, with $3+e^2$ in place of $3$.
This completes the proof of Theorem~\ref{th:C}.
\qed

\medskip
All numerical inequalities in this proof are elementary: $e^{5/4}<4$, $e^{5/4}/4<0.88$, $40e<128$, $(1+3r)^2\le1.01$, $(16/15)\log6<\log7$, $28\cdot1.01<30$ and $2/31+2/1024<1/15$.

\medskip
The area and error estimates survive the addition of a rational function with algebraic coefficients.
This stability gives the density of failure in Theorem~\ref{th:cat}.
The summand $e^{1+z}$ again provides normality.
The rational summand is absorbed exactly into the rational function $\tilde U/\tilde V$ of the proof, at the cost of a fixed number of degrees.

\begin{proposition}\label{q:pr-Cpert}
Let $R=X_1/X_2$ be a rational function, with $X_1,X_2$ polynomials with algebraic coefficients and $X_2(0)\ne0$.
Let $\eta\ne0$ be algebraic, and put $g=R+\eta\,(f+e^{1+z})$ with $f$ as in~\eqref{q:eq-C-f}.
Then every diagonal entry of $g$ has full degree and exact contact.
Let $K$ and $c$ be as in the proof of Theorem~\ref{th:C}.
For every sufficiently large $n$, depending on $R$ and $\eta$, there is a compact set $E_n\subset K$ of area at least $c$ on which $g$ and $[n/n]_g$ are finite and
\[
|[n/n]_g(z)-g(z)|\ge|\eta|\bigl((8/5)^{n/8192}-5\bigr).
\]
\end{proposition}

\begin{proof}
If $(P,Q)$ solves~\eqref{q:eq-pade} for a germ $g'$, then $(\eta P,Q)$ solves it for $\eta g'$.
So $[n/n]_{\eta g'}=\eta[n/n]_{g'}$, and normality is unchanged.
Replacing $g$ by $g/\eta$ and $R$ by $R/\eta$, we may assume $\eta=1$.

\emph{Normalization.}
Write $g(z)=c_0+\sum_{\ell\ge0}\gamma_\ell z^{\ell+1}$ and $\gamma_{-1}=c_0$.
The Taylor coefficients of $R$ are algebraic and those of $f$ are rational, and $f(0)=0$.
So $\gamma_\ell=\alpha_\ell+e\beta_\ell$ for $\ell\ge-1$, with $\beta_\ell=1/(\ell+1)!$ as in the proof of Theorem~\ref{th:C} and algebraic $\alpha_\ell$, where $\alpha_{-1}=R(0)$.
For $s\in\{-1,0,1\}$ and $m\ge1$ the determinant $\det(\gamma_{a+b+s})_{0\le a,b<m}$ is $\Phi(e)$ for a polynomial $\Phi$ with algebraic coefficients.
Its coefficient of $X^m$ is $\det(1/(a+b+s+1)!)_{0\le a,b<m}$, which is nonzero by the Vandermonde reduction in the proof of Theorem~\ref{th:C}.
Since $e$ is transcendental, it is not a root of a nonzero polynomial with algebraic coefficients, so $\Phi(e)\ne0$.
Lemma~\ref{q:le-pade} gives full degree and exact contact.

\emph{The rational summand.}
Let $N=\max(\deg X_1,\deg X_2)$ and $\hat X_k(t)=t^NX_k(1/t)$ for $k=1,2$.
Then $R(1/t)=\hat X_1(t)/\hat X_2(t)$, $\deg\hat X_2=N$, and the leading coefficient of $\hat X_2$ is $X_2(0)$.
Let $n$, $j$, $L$, $v$, $a$, $U$, $V$, $d$, $C$, $Y$, $y$ and $\beta$ be as in the part of the proof of Theorem~\ref{th:C} headed \emph{Estimates for $g$}.
Let $(P,Q)$ be the solution of~\eqref{q:eq-pade} for $g$ at $n$ with $\|Q\|_1=1$, let $p,q$ be the reversed polynomials, and let $G(t)=g(1/t)=F(t)+e\,e^{1/t}+R(1/t)$.
Then $qG-p=O(t^{-n-1})$.
Put
\[
\tilde V=t^\beta V\hat X_2,\qquad
\tilde U=t^\beta U\hat X_2+eV\hat X_2\sum_{k=0}^\beta\frac{t^{\beta-k}}{k!}+t^\beta V\hat X_1,\qquad
\tilde Y=t^\beta Y\hat X_2,
\]
and $\tilde d=d+\beta+N$.
Then $\tilde U/\tilde V=U/V+e\sum_{k\le\beta}t^{-k}/k!+R(1/t)$, $C=\tilde Y/(\tilde Vy^L)$, $\deg\tilde V=\tilde d$ and $\deg\tilde Y\le\tilde d$.
Since $\tilde d\le L(1/31+1/1024)+N$ and $2/31+2/1024<1/15$, for sufficiently large $L$ we have $2\tilde d<\lfloor L/15\rfloor$ and $\tilde d<n$.

\emph{The estimates.}
With these definitions the part of the proof of Theorem~\ref{th:C} headed \emph{Estimates for $g$} applies, from the definition of $T$, $A$ and $\Delta$ to the bounds for $|p/q-\tilde U/\tilde V|$, with two changes.
The identity $G=\tilde U/\tilde V+C+E+R_1$ used there holds as before, as an identity of Laurent series at infinity.
First, all roots of $V$ have modulus less than $2$, so $\|q\tilde V\|_1\le3^d\|\hat X_2\|_1$.
The bounds for $\|T-T_0\|_1$ and $\|A-A_0\|_1$ acquire the factor $\|\hat X_2\|_1$, and~\eqref{q:eq-negl} still holds for large $L$.
Second, the leading coefficient of $\tilde Y$ is that of $Y$ times $X_2(0)$.
So the lower bounds for $\|\Delta\|_1$ and $\|\Delta_0\|_1$ acquire the factor $|X_2(0)|$, and the constants $C_1$, $C_2$ and $C_3$ there now depend on $R$.
The degree bound $\deg(\Delta-\Delta_0)\le n+\tilde d\le9L$ holds in all cases. If both $A_0$ and $T_0$ are nonzero, the exponents lie in two disjoint intervals containing at most $2\tilde d+1\le\lfloor L/15\rfloor+1$ integers, all at most $16L/15$. If one group is zero, use the degree-$9L$ argument of the proof of Theorem~\ref{th:C}.
So for large $n$ there is a closed set $\Lambda_n\subset[r/2,5r/2]$ of length at least $c_0r$ with the following property.
On every circle $|t-a|=u$ with $u\in\Lambda_n$ we have $\Delta=q\tilde Y\ne0$, so $q(t)\ne0$ and $\hat X_2(t)\ne0$, and
\[
\Bigl|\frac pq-\frac{\tilde U}{\tilde V}\Bigr|\le2\Bigl(\frac{28\cdot1.01}{30}\Bigr)^L<1 .
\]

\emph{The error.}
On such a circle $|t|>1$, and $G-\tilde U/\tilde V=F-U/V+E$ with $E=e\sum_{k>\beta}t^{-k}/k!$, so $|E|\le2e/(\beta+1)!<1$.
Since $U/V=S_j$, Lemma~\ref{q:le-ann} gives $|F-U/V|\ge|J_v|-|S_j-J_v|-|F|>(8/5)^{m_v}-3$.
Hence $|p/q-G|>(8/5)^{m_v}-5\ge(8/5)^{n/8192}-5$, since $m_v\ge L/1024>n/8192$ by Lemma~\ref{q:le-table}(c) and~\eqref{q:eq-scale}.
Let $G_n$ be the union of these circles and $E_n=\{1/t:t\in G_n\}$.
As in the proof of Theorem~\ref{th:C}, $E_n\subset K$ is compact and has area at least $c$.
For $z=1/t\in E_n$ the value $g(z)=G(t)$ is finite, since $f$ is holomorphic on $K$ and $X_2(z)=t^{-N}\hat X_2(t)\ne0$.
Also $Q(z)=z^nq(t)\ne0$, so $[n/n]_g(z)=p(t)/q(t)$ is finite, and the error is $p(t)/q(t)-G(t)$.
\end{proof}

\subsection{No criterion from the singular set}\label{su:D}

For a set $I\subseteq\{0,1,2,\dots\}$ of block indices put
\[
F_I(t)=\sum_{i\in I}F_i(t),\qquad f_I(z)=F_I(1/z).
\]
By Lemma~\ref{q:le-C-block}(a) and~\eqref{q:eq-C-sum}, $f_I$ is holomorphic in $|z|<1/(1-r)$.
Define $\rho_*=(h+4r)/A_*$, where
\begin{equation}\label{q:eq-Kconst}
A_*^{-1}=\Bigl(\frac{4r}{h+4r}\Bigr)^\lambda\lambda^{-\lambda}(1-\lambda)^{-(1-\lambda)} .
\end{equation}
We show below that $\rho_*<h$.
Let $\mathcal D_\pm$ be the closed disks in the $z$-plane that are the images of $\{|t-b_0|\le\rho_*\}$ and $\{|t-b_1|\le\rho_*\}$ under $z=1/t$.
They lie in $|z|>1$, since $|b_i|+\rho_*<1$.

\begin{theorem}\label{th:D}
Let $I\subseteq\{0,1,2,\dots\}$ and let $g$ be $f_I$ or $f_I+e^{1+z}$.
\begin{enumerate}
\item[(a)] A subsequence of the diagonal Pad\'e approximants of $g$ that converges in capacity on every compact subset of $\DD$ exists if and only if infinitely many blocks are omitted, that is, the complement of $I$ is infinite.
If the complement of $I$ is infinite and $g=f_I$, a subsequence converges uniformly on the closed unit disk.
If $g=f_I+e^{1+z}$, every diagonal entry of $g$ has full degree and exact contact, for every $I$.
\item[(b)] Suppose that $I$ contains infinitely many even and infinitely many odd indices.
Then $f_I$ continues analytically to the complement of $\mathcal D_+\cup\mathcal D_-$ on the Riemann sphere, $f_I+e^{1+z}$ continues analytically to the complement of $\mathcal D_+\cup\mathcal D_-$ in $\C$, and the two boundary circles are natural boundaries of both functions.
These circles do not depend on $I$.
\end{enumerate}
\end{theorem}

In particular $I=\{0,1,2,\dots\}$ and $I=\{0,3,6,\dots\}$ give germs with the same maximal domain of continuation and the same natural boundaries.
The first has no subsequence converging in capacity on all compact subsets of $\DD$, and the second has a subsequence converging uniformly on $\overline\DD$.
So no criterion whose only input is the singular set or the maximal domain of continuation can decide whether such a subsequence exists.
The ordering of the Taylor data distinguishes the two germs.

\begin{proof}[Proof of (a)]
The normalization statement for $f_I+e^{1+z}$ has the proof given for $f+e^{1+z}$ in Subsection~\ref{q:su-Cproof}.
That proof used only that the Taylor coefficients of the block sum are rational.

Suppose that only finitely many blocks are omitted.
Let $i_0$ exceed every omitted index.
For large $n$ the scale $L=32^j$ of~\eqref{q:eq-scale} has $j\ge2i_0+4$.
Then the change $C_j$ and the surviving phantom $J_v$ of Lemma~\ref{q:le-table} belong to retained blocks.
Replace $S_j$, $U_j$ and $V_j$ by the sums and products over retained blocks only.
This can only lower $d_j$.
Lemmas~\ref{q:le-table}, \ref{q:le-ann} and~\ref{q:le-transition} and the proof in Subsection~\ref{q:su-Cproof} then apply without change, for $f_I$ and for $f_I+e^{1+z}$.
So for every large $n$ the error exceeds $(8/5)^{n/8192}-C_0$ on a compact subset of $K$ of area at least $c$, and no subsequence converges in capacity on $K$, by the proof of Corollary~\ref{co:C}.

Suppose that infinitely many blocks are omitted.
Let $i\ge1$ be an omitted index, and put $L=L_{i-1}=32^{2i+1}$ and $n=2L$.
Let $S=\sum_{k\in I,\,k<i}F_k$.
Each $F_k$ is a rational function in $z$ of the form $\Pi_k(z)/(1-b_kz)^{L_k}$ with $\deg\Pi_k\le L_k$ and $\Pi_k(0)=0$.
So $S$ has numerator and denominator degrees at most $\sum_{k<i}L_k<\frac32L\le n$.
The retained blocks with $k>i$ have $m_k\ge m_{i+1}=32L>2n$.
So $f_I-S=O(z^{32L})$ by Lemma~\ref{q:le-C-block}(b).
Hence the numerator and denominator of $S$ solve~\eqref{q:eq-pade} for $f_I$ at $n$, and $[n/n]_{f_I}=S$.
On $|z|\le1$, Lemma~\ref{q:le-C-block}(a) gives
\[
|f_I-S|\le\sum_{k>i}\Bigl(\frac{e^{5/4}}4\Bigr)^{m_k}.
\]
As $i$ runs through the omitted indices, this tends to zero.
So this subsequence converges uniformly on $\overline\DD$, hence in capacity on every compact subset of $\DD$.

Now let $g=f_I+e^{1+z}$, with $i$, $L$, $n$ and $S$ as in the previous paragraph.
Let $\tau(z)=\sum_{k\le L/2}e\,z^k/k!$ and $\varepsilon(z)=e^{1+z}-\tau(z)$.
Write $V=\prod_{k\in I,\,k<i}(1-b_kz)^{L_k}$ and $U=SV+\tau V$.
Then $\deg V<\frac32L$ and $\deg U\le2L=n$.
Let $(P,Q)$ be the Pad\'e pair of $g$ at $n$ with $\|Q\|_1=1$.
Then
\[
PV-QU=QV\varepsilon+QV(f_I-S)-V(Qg-P).
\]
The left side has degree at most $2n$.
The last two terms on the right are $O(z^{2n+1})$.
So $PV-QU$ is the truncation through degree $2n$ of $QV\varepsilon$.
Since $\|V\|_1\le2^n$ and the coefficients of $\varepsilon$ are $e/k!$ with $k>L/2=n/4$,
\[
\|PV-QU\|_1\le(2n+1)\,2^n\,\frac{e}{\lceil n/4\rceil!}\le e^{-n\log n/8}
\]
for large $n$.
On $|z|\le1$ we have $|V|\ge(1/16)^{\deg V}\ge16^{-n}$, since $1-|b_k|>1/16$.
Hence on $|z|\le1$, at points where $Q\ne0$,
\[
\Bigl|\frac PQ-g\Bigr|\le\frac{|PV-QU|}{|Q||V|}+|f_I-S|+|\varepsilon|\le\frac{16^ne^{-n\log n/8}}{|Q|}+|f_I-S|+|\varepsilon| .
\]
Let $B_n=\{|z|\le1:\ |Q(z)|\le e^{-n\log n/16}\}$.
Off $B_n$ the right side tends to zero uniformly as $i$ runs through the omitted indices.
The entry is in lowest terms, so its poles lie in $B_n$.
By Lemma~\ref{le:cap}(d), $\capa(B_n)\to0$.
So for every $\epsilon>0$ the exceptional set of the error on $\overline\DD$ lies in $B_n$ for large $n$ in the subsequence, and the subsequence converges in capacity on $\overline\DD$.
\end{proof}

\begin{proof}[Proof of (b)]
Fix a sign $\xi=\pm1$.
Let $I_\xi$ be the set of $i\in I$ with $(-1)^i=\xi$, and suppose $I_\xi$ is infinite.
Write $b=\xi(15/16-r)$, $a=\xi(1+3r)$, so $a-b=\xi(h+4r)$, and put
\[
\omega=\frac{a-b}{t-b},\qquad \zeta=\frac\omega{A_*},\qquad \varkappa=\frac{4r}{h+4r}.
\]
For $i\in I_\xi$, write $N=L_i$ and $m=m_i=\lambda N$.
Either $\xi=1$, or $i$ is odd and $m$ is even.
In both cases $\xi^m=1$, so
\[
F_i=\varkappa^{\lambda N}\sum_{k=\lambda N}^N\binom{k-1}{\lambda N-1}\omega^k=\sum_kc_k\zeta^k,\qquad c_k=\varkappa^{\lambda N}\binom{k-1}{\lambda N-1}A_*^k .
\]
The supports $[m_i,L_i]$ of the blocks in $I_\xi$ are disjoint.
The next block of the same sign starts at $m_{i+2}=32L_i$, and the previous one ends at $L_{i-2}=L_i/32^4$.
Put $c_k=0$ for $k$ outside the blocks.
On $|t-b|\ge h$ the series $\sum_{i\in I_\xi}F_i$ converges normally, and there $|\zeta|\le(h+4r)/(hA_*)<1$ by the bound on $A_*$ proved below.
So $F_{I_\xi}=\sum_kc_k\zeta^k$ on that region, and the identity theorem extends this to the disk of convergence of the power series.

\emph{The endpoint coefficient.}
Since $\binom{N-1}{\lambda N-1}=\lambda\binom N{\lambda N}$, Stirling's formula and~\eqref{q:eq-Kconst} give
\begin{equation}\label{q:eq-endpoint}
\sqrt N\,c_N\to C_*=\sqrt{\frac{\lambda}{2\pi(1-\lambda)}}>0
\end{equation}
as $N=L_i$, $i\in I_\xi$, tends to infinity.
Within a block the backward ratios are
\[
\frac{c_{k-1}}{c_k}=\frac{k-\lambda N}{(k-1)A_*}\le\frac1{A_*},
\]
and for fixed $s\ge0$ they give $c_{N-s}/c_N\to\gamma^s$ with $\gamma=(1-\lambda)/A_*$.

\emph{The size of $A_*$.}
At $|t-b|=h$ we have $|\omega|=(h+4r)/h$.
Lemma~\ref{q:le-C-block}(a) bounds the single term $k=N$ there: $\varkappa^{\lambda N}\binom{N-1}{\lambda N-1}((h+4r)/h)^N\le(e^{5/4}/4)^{\lambda N}$.
Taking $N$-th roots and letting $N\to\infty$ gives $A_*^{-1}(h+4r)/h\le(e^{5/4}/4)^\lambda<1$.
So $A_*>(h+4r)/h>1$, and $\rho_*<h$.

\emph{Radius one.}
The ratio bound gives $|c_k|\le c_N$ in each block, so the coefficients are bounded.
By~\eqref{q:eq-endpoint} and since $I_\xi$ is infinite, $\limsup|c_k|^{1/k}=1$.
So $F_{I_\xi}$ is holomorphic in $|\zeta|<1$, that is in $|t-b|>\rho_*$ including $t=\infty$, and the radius of convergence is one.

\emph{No arc is regular.}
Suppose $F_{I_\xi}$, as a function of $\zeta$, continued analytically from $|\zeta|<1$ to a neighborhood of a closed arc $\Gamma$ of the unit circle.
Let $\phi\ge0$ be a smooth function of $\theta$, not identically zero, supported in the interior of $\Gamma$.
Then $\psi(\theta)=\phi(\theta)F_{I_\xi}(e^{i\theta})$, extended by zero, is a smooth function on the circle.
So its Fourier coefficients satisfy $\sqrt N\,\widehat\psi(N)\to0$.
Let $\widehat\phi(\sigma)=\int\phi(\theta)e^{-i\sigma\theta}\,d\theta/2\pi$.
As $\varrho\uparrow1$ the functions $F_{I_\xi}(\varrho e^{i\theta})$ converge uniformly on the support of $\phi$.
Since the $c_k$ are bounded and $\widehat\phi$ decreases faster than any power, dominated convergence gives
\[
\widehat\psi(N)=\lim_{\varrho\uparrow1}\sum_kc_k\varrho^k\widehat\phi(N-k)=\sum_kc_k\widehat\phi(N-k).
\]
Take $N=L_i$ with $i\in I_\xi$.
The terms with $|k-N|>N/2$ contribute at most $\sup|c_k|\sum_{|\sigma|>N/2}|\widehat\phi(\sigma)|=o(N^{-1/2})$.
For $N<k\le3N/2$ we have $c_k=0$, by the gap after the block.
For $N/2\le k\le N$ the index $k$ lies in the block of $N$, since that block starts at $\lambda N<N/2$ and the previous block ends below $N/2$.
So
\[
\sqrt N\sum_{N/2\le k\le N}c_k\widehat\phi(N-k)=\sqrt N\,c_N\sum_{0\le s\le N/2}\frac{c_{N-s}}{c_N}\widehat\phi(s).
\]
The ratios are at most $A_*^{-s}$ and converge to $\gamma^s$.
By dominated convergence and~\eqref{q:eq-endpoint} the right side tends to
\[
C_*\sum_{s\ge0}\gamma^s\widehat\phi(s)=C_*\int\frac{\phi(\theta)}{1-\gamma e^{-i\theta}}\,\frac{d\theta}{2\pi}.
\]
Since $0<\gamma<1$, the real part of $1/(1-\gamma e^{-i\theta})$ equals $(1-\gamma\cos\theta)/|1-\gamma e^{-i\theta}|^2>0$.
So the limit has positive real part, and $\sqrt N\,\widehat\psi(N)\not\to0$.
This contradiction shows that no arc of $|t-b|=\rho_*$ can be crossed by continuation from $|t-b|>\rho_*$.

\emph{Conclusion.}
The sum $F_{I_{-\xi}}$ of the blocks of the other sign is holomorphic on $|t+b|>\rho_*$, which contains the closed disk $|t-b|\le h$.
So $F_I=F_{I_\xi}+F_{I_{-\xi}}$ is holomorphic on the complement of the two closed disks $|t\mp(15/16-r)|\le\rho_*$, including $t=\infty$, and every arc of either boundary circle is a natural boundary.
Under $z=1/t$ this region is the complement of $\mathcal D_+\cup\mathcal D_-$ on the sphere, with $t=\infty$ corresponding to $z=0$ and $t=0$ to $z=\infty$.
The radius $\rho_*$ and the centers do not depend on $I$.
Adding $e^{1+z}$, which is entire, changes neither circle.
It adds an isolated essential singularity at $z=\infty$.
\end{proof}

Theorem~\ref{th:D} leaves open how the full diagonal behaves for the successful subseries.
The next theorem decides it, and it extends the dichotomy of Theorem~\ref{th:D}(a) to independent complex weights on the blocks and to a background meromorphic in the plane.

\begin{theorem}\label{th:Dw}
Let $\varphi$ be meromorphic in $\C$ and regular at zero.
Let $w_0,w_1,\ldots$ be complex numbers with $w_i=0$ or $(3/4)^{m_i}\le|w_i|\le1$ for each $i$, and put
\[
g(z)=\varphi(z)+\sum_{i\ge0}w_iF_i(1/z).
\]
\begin{enumerate}
\item[(a)] A subsequence of the diagonal Pad\'e approximants of $g$ converges to $g$ in capacity on every compact subset of $\DD$ if and only if infinitely many $w_i$ vanish.
\item[(b)] The full diagonal converges to $g$ in capacity on every compact subset of $\DD$ if and only if only finitely many $w_i$ are nonzero.
\end{enumerate}
\end{theorem}

For the subseries $f_I$ and $f_I+e^{1+z}$ of Theorem~\ref{th:D}, part (b) says that the full diagonal converges in capacity on every compact subset of $\DD$ exactly when $I$ is finite.
So an infinite set $I$ with infinite complement gives a germ with a convergent subsequence and a divergent full diagonal.
The criterion is read off the weights of the representation.
Proposition~\ref{pr:Pi2} below shows that no algorithm decides the existence of a subsequence from the Taylor coefficients alone.

The proof uses a comparison with rational functions of lower type.

\begin{lemma}\label{q:le-compare}
Let $\varphi$ be meromorphic in $\C$ and regular at zero, let $g_0$ be analytic at zero, and put $g=g_0+\varphi$.
Let $0<\delta<1$ and let $S$ be an infinite set of indices.
For $n\in S$ let $A_n,V_n$ be polynomials of degree at most $(1-\delta)n$ with $V_n\ne0$ and $V_ng_0-A_n=O(z^{2n+1})$.
Then there are compact sets $Y_n\subset\overline\DD$, $n\in S$, with $\capa Y_n\to0$, such that $Y_n$ contains the poles of $[n/n]_g$ and of $A_n/V_n$ in $\overline\DD$ and
\[
\sup_{K\setminus Y_n}\Bigl|[n/n]_g-\frac{A_n}{V_n}-\varphi\Bigr|\to0\qquad(n\to\infty,\ n\in S)
\]
for every compact set $K\subset\overline\DD$ that contains no pole of $\varphi$.
\end{lemma}

\begin{proof}
Write $\varphi=\varphi_1/\varphi_0$ with entire $\varphi_0,\varphi_1$, where the zeros of $\varphi_0$ are the poles of $\varphi$ with their orders and $\varphi_0(0)=1$.
Let $b=\lfloor\delta n\rfloor$ and let $\varphi_{0,b},\varphi_{1,b}$ be the Taylor polynomials of degree $b$ of $\varphi_0,\varphi_1$.
Normalize $\|V_n\|_1=1$, and let $(P,Q)$ be a solution of~\eqref{q:eq-pade} for $g$ at $n$ with $\|Q\|_1=1$.
Put $X=PV_n\varphi_{0,b}-Q(A_n\varphi_{0,b}+V_n\varphi_{1,b})$, of degree at most $2n$.
Expanding,
\[
X=-V_n\varphi_{0,b}(Qg-P)+Q\varphi_{0,b}(V_ng_0-A_n)+QV_n(\varphi_{0,b}\varphi-\varphi_{1,b}).
\]
The first two terms are $O(z^{2n+1})$, so $X$ is the Taylor polynomial of degree $2n$ of $QV_n(\varphi_{0,b}\varphi-\varphi_{1,b})$.
Now $\varphi_{0,b}\varphi-\varphi_{1,b}=(\varphi_1-\varphi_{1,b})-(\varphi_0-\varphi_{0,b})\varphi$.
Let $\varphi$ be analytic on $|z|\le\rho_0$, and let $R'>1$.
By Cauchy's estimates the coefficients of $\varphi_0,\varphi_1$ of order $k$ are $O(R'^{-k})$, and those of $\varphi$ are $O(\rho_0^{-k})$.
So the coefficients of $\varphi_{0,b}\varphi-\varphi_{1,b}$ of order at most $2n$ have absolute sum at most $\epsilon_n=C_{R'}(2n+1)^2R'^{-b}\rho_0^{-2n}$.
As $R'$ is arbitrary, we may take $\epsilon_n$ with $\epsilon_n^{1/n}\to0$, and then $\|X\|_1\le\|Q\|_1\|V_n\|_1\epsilon_n=\epsilon_n$.

For a polynomial $\Pi$ let $\mathcal M(\Pi)$ be the geometric mean of $|\Pi|$ on the unit circle.
As in the proof of Theorem~\ref{th:C}, $\mathcal M(\Pi)\le\|\Pi\|_1\le2^{\deg\Pi}\mathcal M(\Pi)$.
Jensen's formula gives $\mathcal M(\varphi_{0,b})\ge|\varphi_{0,b}(0)|=1$.
Hence $\|QV_n\varphi_{0,b}\|_1\ge\mathcal M(Q)\mathcal M(V_n)\ge2^{-2n}$, and $QV_n\varphi_{0,b}$ has degree at most $3n$.
Let $Y_n=\{|z|\le1:\ |QV_n\varphi_{0,b}(z)|\le\epsilon_n^{1/2}\}$.
Lemma~\ref{le:cap}(d), applied with the degree bound $3n$, gives $\capa Y_n\to0$.
The set $Y_n$ contains the zeros of $Q$ and $V_n$ in $\overline\DD$, hence the poles of $[n/n]_g=P/Q$ and of $A_n/V_n$ there.
Off $Y_n$ in $\overline\DD$,
\[
\Bigl|\frac PQ-\frac{A_n}{V_n}-\frac{\varphi_{1,b}}{\varphi_{0,b}}\Bigr|=\frac{|X|}{|QV_n\varphi_{0,b}|}\le\epsilon_n^{1/2}.
\]
Finally $\varphi_{1,b}/\varphi_{0,b}\to\varphi$ uniformly on every compact subset of $\overline\DD$ without poles of $\varphi$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:Dw}]
Put $g_0=\sum_iw_iF_i(1/z)$.
By Lemma~\ref{q:le-C-block}(a) and~\eqref{q:eq-C-sum}, $g_0$ is holomorphic in $|z|<1/(1-r)$ and $|g_0|<1$ on $\overline\DD$.

\emph{Success.}
Suppose that for an infinite set $S$ of indices there are $A_n/V_n$ as in Lemma~\ref{q:le-compare}, without poles in $\overline\DD$, with $\sup_{\overline\DD}|g_0-A_n/V_n|\to0$ along $S$.
Let $K\subset\DD$ be compact, $\epsilon>0$, and let $Z_\eta$ be the union of the closed $\eta$-disks about the poles of $\varphi$ in $K$, say $a'$ of them.
Lemma~\ref{q:le-compare} with the compact set $K$ minus the open $\eta$-disks shows that, for large $n\in S$, the set of $z\in K$ where $g$ or $[n/n]_g$ has a pole or $|[n/n]_g-g|\ge\epsilon$ lies in $Y_n\cup Z_\eta$.
If $a'=0$, the exceptional set is contained in $Y_n$ and its capacity tends to zero. If $a'>0$, the following bound applies.
By Lemma~\ref{le:jet-union} below and Lemma~\ref{le:cap}(b) its capacity is at most $2(\max(\capa Y_n,2(2\eta)^{1/a'})/2)^{1/4}$.
As $\eta$ is arbitrary, the entries converge in capacity on $K$ along $S$.

If only finitely many $w_i$ are nonzero, $g_0$ is a rational function, and $A_n/V_n=g_0$ serves for all large $n$.
This proves the sufficiency in (b).
If infinitely many $w_i$ vanish, let $i\ge1$ be such an index, $n=2L_{i-1}$ and $A_n/V_n=\sum_{k<i}w_kF_k(1/z)$.
As in the proof of Theorem~\ref{th:D}(a), its type is less than $\frac32L_{i-1}=\frac34n$, the remainder $g_0-A_n/V_n=\sum_{k>i}w_kF_k(1/z)$ is $O(z^{32L_{i-1}})=O(z^{16n})$, and it is at most $\sum_{k>i}(e^{5/4}/4)^{m_k}$ on $\overline\DD$.
This proves the sufficiency in (a), with $\delta=1/4$.

\emph{The full diagonal.}
Suppose $w_i\ne0$, and put $m=m_i$ and $n=128m$.
Let $A_n/V_n=\sum_{k<i}w_kF_k(1/z)+w_iJ_i(1/z)$.
Its type is at most $\sum_{k<i}L_k+m<L_i/1023+m<34m<n/2$, and $g_0-A_n/V_n=w_i(F_i-J_i)(1/z)+\sum_{k>i}w_kF_k(1/z)=O(z^{2n+1})$, since $L_i=32^3m$ and $m_{i+1}=1024m$ exceed $2n$.
Let $K_0$ be the compact set $K$ of the proof of Theorem~\ref{th:C}, and let $\mathcal A_i\subset K_0$ be the image under $z=1/t$ of $r/2\le|t-a_i|\le5r/2$, of area at least $3\pi r^2/8$.
On $\mathcal A_i$, Lemma~\ref{q:le-ann} gives $|w_iJ_i|\ge(6/5)^m$ and $|w_iF_i+\sum_{k>i}w_kF_k|<1$, so $|A_n/V_n-g_0|\ge(6/5)^m-1$.
Let $Z$ be a union of open disks about the poles of $\varphi$ in $K_0$ of total area less than $3\pi r^2/16$.
By Lemma~\ref{q:le-compare} with $\delta=1/2$ and the compact set $K_0\setminus Z$, the error is at least $(6/5)^m-2$ on $\mathcal A_i\setminus(Z\cup Y_n)$ for large $i$.
Since $\capa Y_n\to0$, Lemma~\ref{le:cap}(a) gives $\operatorname{area}(Y_n)\to0$.
So for every $\epsilon>0$ the exceptional set on $K_0$ has area at least $3\pi r^2/32$ at these indices, hence capacity bounded below by Lemma~\ref{le:cap}(a), and the full diagonal does not converge in capacity on $K_0$.
This proves the necessity in (b).

\emph{No subsequence.}
Suppose that $w_i\ne0$ for all $i\ge i_0$.
We follow the part of the proof of Theorem~\ref{th:C} headed \emph{Estimates for $g$}, with the following changes.
Let $n$ be large and choose $j$ and $L$ by~\eqref{q:eq-scale}.
Give each change $C_k$ of~\eqref{q:eq-changes} the weight of its block, and let $S_j$, $U=S_jV$ and $C$ be formed with the weighted changes, keeping $V=V_j$.
Then Lemma~\ref{q:le-table}(a) holds for the weighted sums, and $C=Y/(Vy^L)$ with $Y$ multiplied by the weight of the current block, so that $|\mathrm{lead}(Y)|\ge(3/4)^L(4r)^{L+1}$.
The surviving phantom carries a nonzero weight, and Lemma~\ref{q:le-ann} gives $|w_vJ_v|\ge(6/5)^{m_v}$, $|S_j-w_vJ_v|<2$ and $|C|\le30^{-L}$ on $\mathcal A$, and $|g_0|<1$ on the disk $|t-a|\le5r/2$.
With $\varphi=\varphi_1/\varphi_0$ as in the proof of Lemma~\ref{q:le-compare} and $\beta=\lfloor L/1024\rfloor$, put
\[
\mathcal W(t)=t^\beta\varphi_{0,\beta}(1/t),\quad\mathcal X(t)=t^\beta\varphi_{1,\beta}(1/t),\quad\tilde V=V\mathcal W,\quad\tilde U=U\mathcal W+V\mathcal X,\quad\tilde Y=Y\mathcal W,
\]
and $E(t)=\varphi(1/t)-\mathcal X(t)/\mathcal W(t)$.
The polynomial $\mathcal W$ is monic, $\tilde U/\tilde V=S_j+\mathcal X/\mathcal W$, $C=\tilde Y/(\tilde Vy^L)$, and~\eqref{q:eq-dtilde} holds for $\tilde d=d+\beta$.
The identity $g(1/t)=\tilde U/\tilde V+C+E+R_1$ holds with $R_1=O(t^{-32L})$.
The polynomial parts of $q\tilde VE$ and $q\tilde Vy^LE$ involve only the coefficients of $\varphi_{0,\beta}\varphi-\varphi_{1,\beta}$ of order at most $n+\tilde d+L<12L$.
By the proof of Lemma~\ref{q:le-compare} their absolute sum is at most $\epsilon'_L$ with $(\epsilon'_L)^{1/L}\to0$.
So~\eqref{q:eq-negl} holds with $\eta_L=2\cdot3^{d+L}\|\mathcal W\|_1\epsilon'_L$, and $\eta_L^{1/L}\to0$.
That proof uses $\eta_L$ only through $\eta_Le^{CL}\to0$ for fixed $C$.
Since $\mathcal M(\mathcal W)\ge1$, the lower bounds for $\|\Delta\|_1$ and $\|\Delta_0\|_1$ acquire the factor $(3/4)^L$, which changes only the constants $C_1$, $C_2$ and $C_3$ there.
The two cases of that proof, including a constant $\Delta_0$, now give a closed set $\Lambda_n\subset[r/2,5r/2]$ of length at least $c_0r$ such that, on every circle $|t-a|=u$ with $u\in\Lambda_n$, we have $q\mathcal W\ne0$ and $|p/q-\tilde U/\tilde V|\le2(28\cdot1.01/30)^L$.
On such a circle,
\[
\frac pq-g(1/t)=\Bigl(\frac pq-\frac{\tilde U}{\tilde V}\Bigr)+\bigl(S_j-g_0(1/t)\bigr)-E,\qquad|S_j-g_0(1/t)|>(6/5)^{m_v}-3 .
\]
Let $Z$ be a union of open disks about the poles of $\varphi$ in $K_0$ of total area less than $\pi c_0r^2/32$.
On the fixed compact union of the two inverted annuli with these open disks removed, $\varphi-\varphi_{1,\beta}/\varphi_{0,\beta}$ tends to zero uniformly.
Hence the error is at least $(6/5)^{m_v}-5$ on the image of the selected circles minus $Z$, a set of area at least $\pi c_0r^2/32$, at every large $n$.
Since $m_v>n/8192$, Lemma~\ref{le:cap}(a) shows that no subsequence converges in capacity on $K_0$.
This proves the necessity in (a).
\end{proof}

\subsection{A finite-jet form of the whole-disk question}\label{su:jet}

Theorem~\ref{th:D} shows that the singular set does not decide whether one diagonal subsequence converges in capacity on every compact subset of $\DD$.
This subsection shows that the question can be restated through the Taylor coefficients alone.
At each index $n$ we compute from $c_0,\dots,c_{2n}$ a number in $[0,1]$, and a convergent subsequence exists exactly when these numbers have lower limit zero.
The restatement is asymptotic, and Remark~\ref{re:jet-asymp} shows that no bounded initial jet decides the question.

Two ingredients are needed.
The first is a comparison rational function, computed from the same jet by a least-squares problem, that converges in capacity along all indices, even beyond the first pole of $f$.
The second is a test that detects the capacity of a superlevel set of a rational function of bounded degree by one configuration of a fixed number of points.

Throughout, $f$ is meromorphic in $\DD$ and analytic at $0$, with $f(z)=\sum_{j\ge0}c_jz^j$ near $0$, and $R_n=[n/n]_f$ is the reduced diagonal entry at every index $n$, as in Subsection~\ref{su:padeprelim}.
No contact condition is imposed on the indices.
The notation of this subsection is local to it.
For $k\ge2$ put
\[
\varrho_k=1-\frac1k,\qquad\varrho_k^+=\frac{1+\varrho_k}2,\qquad\mathcal K_k=\{|z|\le\varrho_k\}.
\]
For a compact set $K\subset\DD$, a rational function $R$ and $\epsilon>0$ let
\[
\mathcal E_K(R,\epsilon)=\{z\in K:\ f\text{ or }R\text{ has a pole at }z,\text{ or }|R(z)-f(z)|\ge\epsilon\}.
\]
Off the finitely many poles of $f$ and $R$ in $K$ this set is closed, and its closure adds only such poles, which it contains.
So $\mathcal E_K(R,\epsilon)$ is compact.
By the definition in Subsection~\ref{su:capprelim}, rational functions $R_n$ converge to $f$ in capacity on $K$ along an index set $S$ exactly when $\capa\mathcal E_K(R_n,\epsilon)\to0$ along $S$ for every $\epsilon>0$.
For a Borel probability measure $\mu$ on the closed unit disk we write $I_2(\mu)=\iint\log(2/|z-w|)\,d\mu(z)\,d\mu(w)=I(\mu)+\log2$.
The kernel is nonnegative there, and the infimum of $I_2$ over probability measures on a compact set $E$ in the closed disk is $\log(2/\capa E)$.

\medskip
\noindent\textbf{The comparison pair.}
Fix $n\ge1$ and $k\ge2$, and put $j_n(z)=\sum_{i=0}^nc_iz^i$.
For a polynomial $\psi=\sum_{i=0}^n\psi_iz^i$ with $\psi_0=1$ let $\varphi=\sum_{i=0}^n\varphi_iz^i$ be the truncation of $\psi j_n$ at degree $n$, and minimize
\begin{equation}\label{eq:jet-ls}
\sum_{i=0}^n(\varrho_k^+)^{2i}\bigl(|\varphi_i|^2+|\psi_i|^2\bigr)
\end{equation}
over $(\psi_1,\dots,\psi_n)\in\C^n$.
Since $\varphi$ depends affinely on $(\psi_1,\dots,\psi_n)$, the quantity~\eqref{eq:jet-ls} is a quadratic function whose quadratic part is at least $\sum_{i\ge1}(\varrho_k^+)^{2i}|\psi_i|^2$.
So it has a unique minimizer, the solution of a nonsingular linear system.
We denote the minimizing pair by $(\Phi_{n,k},\Psi_{n,k})$.

\medskip
\noindent\textbf{The score.}
Write $R_n=P/Q$ in lowest terms with $\deg P,\deg Q\le n$.
The difference
\[
\mathcal G_{n,k}=R_n-\frac{\Phi_{n,k}}{\Psi_{n,k}}=\frac{P\Psi_{n,k}-Q\Phi_{n,k}}{Q\Psi_{n,k}}
\]
is a rational function.
Write it in lowest terms as $\alpha_{n,k}/\beta_{n,k}$, normalized by $\beta_{n,k}(0)=1$, with $\alpha_{n,k}=0$ and $\beta_{n,k}=1$ if $\mathcal G_{n,k}=0$.
This normalization is possible because both quotients in the difference are regular at $0$.
Both polynomials have degree at most $2n$.
For $\epsilon\ge0$ put
\[
\mathcal L_{n,k}(\epsilon)=\{z\in\mathcal K_k:\ |\alpha_{n,k}(z)|\ge\epsilon|\beta_{n,k}(z)|\},
\]
a compact set.
Let $\sigma_{n,k}$ be the largest $s\in[0,1]$ for which there are points $z_1,\dots,z_{12n}\in\mathcal L_{n,k}(s)$ with
\begin{equation}\label{eq:jet-conf}
\prod_{1\le i<j\le12n}|z_i-z_j|\ge(2s)^{\binom{12n}2}.
\end{equation}
The value $s=0$ is admissible.
If admissible values $s_\nu$ converge to $s$, a subsequence of their configurations converges in the compact set $\mathcal K_k^{12n}$, and the limit configuration satisfies the closed conditions at $s$.
So the largest admissible value exists.
For $n\ge2$ put
\[
\sigma_n=\max_{2\le k\le n}\min\Bigl(\frac1k,\sigma_{n,k}\Bigr).
\]

\begin{proposition}\label{pr:A}
Let $f$ be meromorphic in $\DD$ and analytic at $0$.
\begin{enumerate}
\item[(a)] The number $\sigma_{n,k}$ depends only on $k$ and $c_0,\dots,c_{2n}$.
For fixed $n\ge1$, $k\ge2$ and $s\in[0,1]$, the inequality $\sigma_{n,k}\ge s$ holds exactly when a finite system of polynomial inequalities in the real and imaginary parts of $z_1,\dots,z_{12n}$ has a solution, where the coefficients of the system are polynomials in $s$ and in the real and imaginary parts of the coefficients of $\alpha_{n,k}$ and $\beta_{n,k}$.
For fixed $n$ and $k$, the set of jets and thresholds $s\in[0,1]$ passing this test is semialgebraic in the real and imaginary parts of the jet and in $s$.
\item[(b)] For every infinite set $S$ of indices and every $k\ge2$, the entries $R_n$ converge to $f$ in capacity on $\mathcal K_k$ as $n\to\infty$ in $S$ if and only if $\sigma_{n,k}\to0$ as $n\to\infty$ in $S$.
\item[(c)] For every infinite set $S$ of indices, the entries $R_n$ converge to $f$ in capacity on every compact subset of $\DD$ as $n\to\infty$ in $S$ if and only if $\sigma_n\to0$ as $n\to\infty$ in $S$.
\item[(d)] Some diagonal subsequence converges to $f$ in capacity on every compact subset of $\DD$ if and only if $\liminf_{n\to\infty}\sigma_{n,k}=0$ for every $k\ge2$, and if and only if $\liminf_{n\to\infty}\sigma_n=0$.
No diagonal subsequence does so if and only if there are $k\ge2$ and $s>0$ with $\sigma_{n,k}\ge s$ for all large $n$.
\item[(e)] The answer to the existence question in (d) is unchanged if the subsequence is required to use only indices with normalized full contact, in the sense of Subsection~\ref{su:padeprelim}.
\end{enumerate}
\end{proposition}

The proof uses four lemmas.
The first lets us discard finitely many sets of small capacity.

\begin{lemma}\label{le:jet-union}
Let $E_1,\dots,E_b$ be compact subsets of the closed unit disk.
Then
\[
\capa(E_1\cup\dots\cup E_b)\le2\Bigl(\max_i\frac{\capa E_i}2\Bigr)^{1/b^2}.
\]
In particular, if each of finitely many sequences of compact subsets of the closed unit disk has capacity tending to zero, then so does the sequence of their unions.
\end{lemma}

\begin{proof}
Let $E$ be the union and let $\mu$ be a probability measure on $E$.
Put $F_1=E_1$ and $F_i=E_i\setminus(E_1\cup\dots\cup E_{i-1})$ for $i\ge2$.
These Borel sets partition $E$, so some $F_i$ has $m=\mu(F_i)\ge1/b$.
The restriction $\nu$ of $\mu$ to $F_i$ is carried by $E_i$, and $\nu/m$ is a probability measure on $E_i$.
Since the kernel is nonnegative,
\[
I_2(\mu)\ge\iint\log\frac2{|z-w|}\,d\nu(z)\,d\nu(w)=m^2I_2(\nu/m)\ge b^{-2}\log\frac2{\capa E_i}.
\]
Taking the infimum over $\mu$ gives $\log(2/\capa E)\ge b^{-2}\min_i\log(2/\capa E_i)$, which is the claim.
\end{proof}

The second lemma is the comparison.
It holds along all indices, and it uses the poles of $f$ only through a polynomial that cancels them.

\begin{lemma}\label{le:jet-comp}
For each $k\ge2$, $\Phi_{n,k}/\Psi_{n,k}\to f$ in capacity on $\mathcal K_k$ as $n\to\infty$.
\end{lemma}

\begin{proof}
Fix $k$ and $\varrho'\in(\varrho_k^+,1)$.
The function $f$ has finitely many poles in $|z|\le\varrho'$, none at $0$.
Let $b$ be the polynomial with $b(0)=1$ whose zeros are these poles, with their multiplicities, and let $d=\deg b$.
Then $bf$ is holomorphic in $|z|<\varrho'$.
Write $bf=\sum_ie_iz^i$ and $b=\sum_i\beta_iz^i$.
Since $\varrho_k^+<\varrho'$, the number $M_k=\sum_{i\ge0}(\varrho_k^+)^{2i}(|e_i|^2+|\beta_i|^2)$ is finite.
For $n\ge d$ the polynomial $\psi=b$ is admissible in~\eqref{eq:jet-ls}.
Since $b(f-j_n)=O(z^{n+1})$, the truncation of $bj_n$ at degree $n$ is $\sum_{i\le n}e_iz^i$.
So the minimum of~\eqref{eq:jet-ls} is at most $M_k$ for every $n\ge d$.

Let $\Phi_{n,k}=\sum_i\varphi_iz^i$ and $\Psi_{n,k}=\sum_i\psi_iz^i$.
For $|z|\le a\varrho_k^+$ with $0<a<1$ the Cauchy--Schwarz inequality gives
\[
|\Phi_{n,k}(z)|\le\Bigl(\sum_i(\varrho_k^+)^{2i}|\varphi_i|^2\Bigr)^{1/2}\Bigl(\sum_ia^{2i}\Bigr)^{1/2}\le M_k^{1/2}(1-a^2)^{-1/2},
\]
and the same bound holds for $\Psi_{n,k}$.
So the pairs are locally bounded in $|z|<\varrho_k^+$ for $n\ge d$.

Take any infinite set of indices.
By Montel's theorem a further infinite subset $S'$ gives $\Phi_{n,k}\to\varphi_*$ and $\Psi_{n,k}\to\psi_*$ locally uniformly in $|z|<\varrho_k^+$, and the Taylor coefficients at $0$ converge.
So $\psi_*(0)=1$.
For fixed $i$ and $n\ge i$ we have $\varphi_i=\sum_{l\le i}\psi_lc_{i-l}$, and in the limit the same relation holds for the coefficients of $\varphi_*$ and $\psi_*$.
Hence $\varphi_*=\psi_*f$ near $0$, and so on $|z|<\varrho_k^+$ as meromorphic functions.
Since $\psi_*\not\equiv0$, it has finitely many zeros $\zeta_1,\dots,\zeta_p$ in $\mathcal K_k$.
Every pole of $f$ in $\mathcal K_k$ is one of them, since $\varphi_*$ is holomorphic.

Fix $\delta$ with $0<\delta<\min(1/4,1-\varrho_k)$.
Let $W$ be $\mathcal K_k$ minus the open disks of radius $\delta$ about the $\zeta_i$.
On the compact set $W$, $|\psi_*|\ge2\eta$ for some $\eta>0$, and $f=\varphi_*/\psi_*$ is holomorphic.
For large $n\in S'$ we have $|\Psi_{n,k}|\ge\eta$ on $W$, so $\Phi_{n,k}/\Psi_{n,k}$ has no pole in $W$ and converges to $f$ uniformly on $W$.
Hence for every $\epsilon>0$ and all large $n\in S'$ the set $\mathcal E_{\mathcal K_k}(\Phi_{n,k}/\Psi_{n,k},\epsilon)$ lies in the union of the closed disks of radius $\delta$ about the $\zeta_i$.
These disks lie in $\DD$.
By Lemma~\ref{le:cap}(b) the capacity of that union is at most $2(2\delta)^{1/p}$, and the union is empty if $p=0$.
Since $\delta$ is arbitrary and $S'$ does not depend on $\delta$, the capacity tends to zero along $S'$.
Every infinite set of indices contains such an $S'$, so the capacity tends to zero along all $n$.
\end{proof}

The third lemma compares capacity with the largest normalized product of distances over configurations of $m$ points.
For a compact set $E$ in the closed unit disk and $m\ge2$ put
\[
d_m(E)=\max_{z_1,\dots,z_m\in E}\Bigl(\prod_{1\le i<j\le m}\frac{|z_i-z_j|}2\Bigr)^{1/\binom m2},
\]
with $d_m(E)=0$ if $E$ has fewer than $m$ points.
The maximum exists by compactness, and $d_m(E)\le1$.

\begin{lemma}\label{le:jet-config}
Let $E$ be a compact subset of the closed unit disk and $m\ge2$.
Then $\capa(E)/2\le d_m(E)$.
If $E$ has at most $m/2$ connected components, then $\capa(E)/2\ge e^{-4}d_m(E)^8$.
\end{lemma}

\begin{proof}
For the first inequality we may assume $\capa E>0$.
Let $\eta>0$ and choose a probability measure $\mu$ on $E$ with $I_2(\mu)\le\log(2/\capa E)+\eta$.
It has no atoms, since its energy is finite.
Take $z_1,\dots,z_m$ independent with law $\mu$.
By Tonelli's theorem the expected value of $\sum_{i<j}\log(2/|z_i-z_j|)$ is $\binom m2I_2(\mu)$.
So some configuration in $E$ has this sum at most $\binom m2I_2(\mu)$, which gives $d_m(E)\ge e^{-\eta}\capa(E)/2$.
Let $\eta\to0$.

For the second inequality assume $d=d_m(E)>0$, take a maximizing configuration $z_1,\dots,z_m$, and put $J=-\log d\ge0$.
Its points are distinct, and the sum of $\log(2/|z_i-z_j|)$ over ordered pairs $i\ne j$ is $m(m-1)J$.
Every term of this sum is nonnegative.
Discard each site that is the only site in its component of $E$.
At most $m/2$ sites are discarded, so the set $I$ of remaining indices has $\ell\ge m/2$ elements.
Each remaining site has another remaining site in its component, so $\ell\ge2$.
For $i\in I$ let $\delta_i=\min\{|z_i-z_j|:j\in I,\ j\ne i\}$, attained at $j=j(i)$.

Let $C_i$ be the component of $E$ that contains $z_i$.
It is compact and connected, and it contains another remaining site, at distance at least $\delta_i$ from $z_i$.
So the image of $C_i$ under $w\mapsto|w-z_i|$ contains $[0,\delta_i]$.
For $N\ge1$ choose points $w_k\in C_i$ with $|w_k-z_i|=k\delta_i/(4N)$ for $1\le k\le N$, and let $\lambda_i$ be a weak limit of the uniform measures on $\{w_1,\dots,w_N\}$ as $N\to\infty$.
Then $\lambda_i$ is a probability measure on $C_i$, and $|w-z_i|$ is uniformly distributed on $[0,\delta_i/4]$ under $\lambda_i$.
For $w,w'$ in the support of $\lambda_i$ we have $|w-w'|\ge\bigl||w-z_i|-|w'-z_i|\bigr|$.
With $\int_0^1\!\int_0^1\log(1/|u-v|)\,du\,dv=3/2$ this gives
\[
I_2(\lambda_i)\le\log\frac2{\delta_i}+\log4+\frac32 .
\]
For $i\ne l$ in $I$, points of the supports satisfy $|w-w'|\ge|z_i-z_l|-\delta_i/4-\delta_l/4\ge|z_i-z_l|/2$, since $\delta_i,\delta_l\le|z_i-z_l|$.
So the mutual energy of $\lambda_i$ and $\lambda_l$ is at most $\log(2/|z_i-z_l|)+\log2$.

Let $\lambda=\ell^{-1}\sum_{i\in I}\lambda_i$, a probability measure on $E$.
The term $\log(2/\delta_i)$ equals $\log(2/|z_i-z_{j(i)}|)$, and the ordered pairs $(i,j(i))$ are distinct.
So the sum of these terms is at most the sum of $\log(2/|z_i-z_l|)$ over ordered pairs $i\ne l$ in $I$.
Hence
\[
I_2(\lambda)\le\frac{2}{\ell^2}\sum_{\substack{i,l\in I\\ i\ne l}}\log\frac2{|z_i-z_l|}+\frac{\log4+3/2}{\ell}+\log2
\le\frac{2m(m-1)}{\ell^2}J+\frac{\log4+3/2}2+\log2\le8J+4,
\]
using $\ell\ge m/2$ and $\ell\ge2$.
So $\log(2/\capa E)\le8J+4$, that is, $\capa(E)/2\ge e^{-4}d^8$.
\end{proof}

The last lemma bounds the number of components of a superlevel set.

\begin{lemma}\label{le:jet-components}
Let $G=\alpha/\beta$ be a nonconstant rational function in lowest terms, with $d=\max(\deg\alpha,\deg\beta)$.
Let $0<\varrho<1$ and $\epsilon>0$.
Then $L=\{|z|\le\varrho:\ |\alpha(z)|\ge\epsilon|\beta(z)|\}$ has at most $3d$ connected components.
\end{lemma}

\begin{proof}
First let $C$ be a component of $L$ that does not meet the circle $|z|=\varrho$.
We claim that $C$ contains a zero of $\beta$.
Suppose not.
Then $G$ is holomorphic on a neighborhood of the compact set $C$, and $|G|\ge\epsilon$ on $C$.
Let $z_0\in C$ maximize $|G|$ on $C$.
Then $|z_0|<\varrho$.
If $|G(z_0)|>\epsilon$, an open disk about $z_0$ lies in $L$, hence in $C$, and $|G|$ has a local maximum at $z_0$.
By the maximum principle $G$ is constant near $z_0$, hence constant, which is excluded.
If $|G(z_0)|=\epsilon$, write $G(z)=G(z_0)+a(z-z_0)^k+O(|z-z_0|^{k+1})$ with $a\ne0$ and $k\ge1$.
Choose $\vartheta$ with $ae^{ik\vartheta}/G(z_0)>0$, which is possible since $G(z_0)\ne0$.
Then $|G(z_0+xe^{i\vartheta})|=\epsilon+|a|x^k+O(x^{k+1})>\epsilon$ for small $x>0$.
So a short segment from $z_0$ in this direction lies in $L$, hence in $C$, and $|G|$ exceeds $|G(z_0)|$ on it.
This contradicts the choice of $z_0$ and proves the claim.
Distinct components are disjoint, so at most $\deg\beta\le d$ components miss the circle.

Now consider the circle.
The function $\Upsilon(\vartheta)=|\alpha(\varrho e^{i\vartheta})|^2-\epsilon^2|\beta(\varrho e^{i\vartheta})|^2$ is a real trigonometric polynomial of degree at most $d$.
If $\Upsilon\equiv0$, the whole circle lies in $L$, and at most one component of $L$ meets it.
Otherwise $e^{id\vartheta}\Upsilon(\vartheta)$ is a nonzero polynomial of degree at most $2d$ in $e^{i\vartheta}$, so $\Upsilon$ has at most $2d$ zeros.
Let $A$ be the set of points of the circle where $\Upsilon\ge0$, which is the intersection of $L$ with the circle.
If $A$ is empty or the whole circle, at most one component of $L$ meets the circle.
Otherwise each component of $A$ is a point or a proper closed arc, and its endpoints are zeros of $\Upsilon$.
Distinct components have disjoint sets of endpoints, so $A$ has at most $2d$ components.
A component of $L$ that meets the circle contains the whole component of $A$ through a common point, and distinct components of $L$ contain disjoint components of $A$.
So at most $2d$ components of $L$ meet the circle, and $L$ has at most $3d$ components.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:A}]
(a) The entry $R_n$ depends only on $c_0,\dots,c_{2n}$, and the pair $(\Phi_{n,k},\Psi_{n,k})$ only on $c_0,\dots,c_n$ and $k$.
So $\alpha_{n,k}$, $\beta_{n,k}$ and $\sigma_{n,k}$ depend only on $k$ and $c_0,\dots,c_{2n}$.
Admissibility is downward closed in \(s\). Thus for \(s\in[0,1]\), \(\sigma_{n,k}\ge s\) if and only if the system $|z_i|^2\le\varrho_k^2$, $|\alpha_{n,k}(z_i)|^2\ge s^2|\beta_{n,k}(z_i)|^2$ for $1\le i\le12n$, and $\prod_{i<j}|z_i-z_j|^2\ge(2s)^{2\binom{12n}2}$ has a solution.
After expanding the squared moduli, these are polynomial inequalities of the stated kind.
To obtain a semialgebraic test directly in the jet, quantify over the coefficients of a homogeneous solution $(P_0,Q_0)$ of~\eqref{q:eq-pade}, of degrees at most $n$, with $Q_0\ne0$.
In coefficient form the contact equations are polynomial in this pair and the jet.
Quantify also over the comparison pair $(\Phi,\Psi)$, of degrees at most $n$, and impose $\Psi(0)=1$, $\Phi=[\Psi j_n]_{\le n}$ and the real stationary equations of~\eqref{eq:jet-ls} in the free coefficients of $\Psi$.
These are polynomial conditions in the jet and pair coefficients with $n$ and $k$ fixed, and strict convexity makes the stationary pair the unique minimizer.
For polynomials $\alpha,\beta$ of degrees at most $2n$ impose $\beta(0)=1$ and the coefficient identities
\[
\alpha Q_0\Psi=\beta(P_0\Psi-Q_0\Phi),\qquad U\alpha+V\beta=1
\]
with auxiliary polynomials $U,V$ of degrees at most $2n$.
The second identity expresses coprimality, with this degree bound supplied by the polynomial Euclidean algorithm, including constant polynomials.
Because $Q_0\Psi\ne0$, these conditions characterize the normalized reduced difference, including $(0,1)$ when the difference vanishes.
All complex coefficient equations are pairs of real polynomial equations.
Impose the configuration inequalities above and project out the coefficients of the auxiliary polynomials and the sites.
Real quantifier elimination gives the claimed semialgebraic set, including jets with defective Pad\'e entries.

(b) Fix $k$ and write $\mathcal E_n(\epsilon)=\mathcal E_{\mathcal K_k}(R_n,\epsilon)$, $\mathcal E'_n(\epsilon)=\mathcal E_{\mathcal K_k}(\Phi_{n,k}/\Psi_{n,k},\epsilon)$ and $\mathcal L_n(\epsilon)=\mathcal L_{n,k}(\epsilon)$.
We first show
\begin{equation}\label{eq:jet-incl}
\mathcal E_n(\epsilon)\subset\mathcal E'_n(\epsilon/2)\cup\mathcal L_n(\epsilon/2),\qquad
\mathcal L_n(\epsilon)\subset\mathcal E_n(\epsilon/2)\cup\mathcal E'_n(\epsilon/2).
\end{equation}
Let $z\in\mathcal K_k$.
If $f$ or $\Phi_{n,k}/\Psi_{n,k}$ has a pole at $z$, then $z\in\mathcal E'_n(\epsilon/2)$.
Suppose neither has a pole at $z$.
If $R_n$ has a pole at $z$, so does $\mathcal G_{n,k}$, so $\beta_{n,k}(z)=0$ and $z$ lies in $\mathcal L_n(\epsilon/2)$ and in $\mathcal E_n(\epsilon/2)$.
If $R_n$ has no pole at $z$, then $\mathcal G_{n,k}(z)$ is finite, $\beta_{n,k}(z)\ne0$ and $|\mathcal G_{n,k}(z)|=|\alpha_{n,k}(z)|/|\beta_{n,k}(z)|$.
In this case both inclusions follow from the triangle inequality for $R_n-f=\mathcal G_{n,k}+(\Phi_{n,k}/\Psi_{n,k}-f)$.

By Lemma~\ref{le:jet-comp}, $\capa\mathcal E'_n(\epsilon)\to0$ along all $n$ for every $\epsilon>0$.
All these sets are compact subsets of the closed unit disk.
So~\eqref{eq:jet-incl}, monotonicity and Lemma~\ref{le:jet-union} show that, along $S$, $\capa\mathcal E_n(\epsilon)\to0$ for every $\epsilon>0$ if and only if $\capa\mathcal L_n(\epsilon)\to0$ for every $\epsilon>0$.

Next we compare $\sigma_{n,k}$ with these capacities.
Suppose $\sigma_{n,k}\ge s>0$.
A configuration admissible at the level $\sigma_{n,k}$ lies in $\mathcal L_n(\sigma_{n,k})\subset\mathcal L_n(s)$, so $d_{12n}(\mathcal L_n(s))\ge\sigma_{n,k}\ge s$.
If $\mathcal G_{n,k}$ is not constant, Lemma~\ref{le:jet-components} with degree at most $2n$ shows that $\mathcal L_n(s)$ has at most $6n$ components.
If $\mathcal G_{n,k}$ is constant, $\mathcal L_n(s)$ is nonempty and hence equal to the connected set $\mathcal K_k$.
In both cases Lemma~\ref{le:jet-config} with $m=12n$ gives
\begin{equation}\label{eq:jet-low}
\capa\mathcal L_n(s)\ge2e^{-4}s^8 .
\end{equation}
Conversely suppose $0<\epsilon\le1$ and $\capa\mathcal L_n(\epsilon)\ge c>0$.
Lemma~\ref{le:jet-config} gives $d_{12n}(\mathcal L_n(\epsilon))\ge c/2$.
Put $s=\min(\epsilon,c/2)$.
A maximizing configuration in $\mathcal L_n(\epsilon)\subset\mathcal L_n(s)$ satisfies~\eqref{eq:jet-conf} at the level $s$, so
\begin{equation}\label{eq:jet-up}
\sigma_{n,k}\ge\min(\epsilon,c/2).
\end{equation}
If $\sigma_{n,k}\to0$ along $S$, then~\eqref{eq:jet-up} shows that $\capa\mathcal L_n(\epsilon)\to0$ along $S$ for every $\epsilon\in(0,1]$, and hence for every $\epsilon>0$ by monotonicity.
If $\sigma_{n,k}\ge s>0$ for infinitely many $n\in S$, then~\eqref{eq:jet-low} shows that $\capa\mathcal L_n(s)\not\to0$ along $S$.
Together with the first step this proves (b).

(c) Every compact subset of $\DD$ lies in some $\mathcal K_k$, and convergence in capacity on a compact set implies convergence in capacity on each of its compact subsets.
So convergence on every compact subset of $\DD$ along $S$ is equivalent to convergence on every $\mathcal K_k$, which by (b) is equivalent to $\sigma_{n,k}\to0$ along $S$ for every $k$.
If this holds and $m\ge2$, then for large $n\in S$ the terms with $k\le m$ in the definition of $\sigma_n$ are less than $1/m$, and the terms with $k>m$ are at most $1/m$.
So $\sigma_n\to0$ along $S$.
Conversely, if $\sigma_n\to0$ along $S$ and $k$ is fixed, then for large $n\in S$ we have $n\ge k$ and $\sigma_n<1/k$, so $\sigma_{n,k}\le\sigma_n$.
Hence $\sigma_{n,k}\to0$ along $S$.

(d) If a subsequence $S$ converges on every compact subset of $\DD$, then (b) and (c) give $\sigma_{n,k}\to0$ for every $k$ and $\sigma_n\to0$ along $S$, so both lower limits vanish.
If $\liminf_n\sigma_n=0$, an infinite set $S$ with $\sigma_n\to0$ along $S$ is a convergent subsequence by (c).
Suppose $\liminf_n\sigma_{n,k}=0$ for every $k\ge2$.
For each $k$ choose an infinite set $S_k$ with $\sigma_{n,k}\to0$ along $S_k$.
By (b) the entries converge in capacity on $\mathcal K_k$ along $S_k$, hence on $\mathcal K_j$ for $2\le j\le k$, and by (b) again $\sigma_{n,j}\to0$ along $S_k$ for these $j$.
So we can choose $n_k\in S_k$ with $n_k>n_{k-1}$ and $\max_{2\le j\le k}\sigma_{n_k,j}<1/k$.
For each fixed $j$ we get $\sigma_{n_k,j}\to0$ as $k\to\infty$, and (b) gives convergence on every $\mathcal K_j$ along $\{n_k\}$.
The last statement of (d) is the negation of the first condition.

(e) Suppose there is a convergent subsequence with indices $n_j$.
Let $P_j/Q_j=R_{n_j}$ be reduced with $Q_j(0)=1$, and set $\ell_j=\max(\deg P_j,\deg Q_j)$.
By Lemma~\ref{le:reduced}(b) this same rational function occurs with normalized full contact at index $\ell_j$.
Indeed, removing the common multiplier costs at most $n_j-\ell_j$ orders of contact at zero, leaving contact at least $n_j+\ell_j+1\ge2\ell_j+1$.
If the $\ell_j$ are unbounded, extract a subsequence on which they are strictly increasing, and use those indices.
Its rational functions are unchanged, so convergence holds on every compact subset of $\DD$.
If the $\ell_j$ are bounded, Lemma~\ref{le:reduced}(b) gives rationality of $f$.
Its reduced pair, with denominator normalized to have value $1$ at zero, then has normalized full contact and reproduces $f$ at every sufficiently large index.
Conversely, a subsequence of normalized-full-contact entries is also a subsequence of the reduced diagonal.
\end{proof}

\begin{remark}\label{re:jet-asymp}
The criterion is necessarily asymptotic.
Let $f$ be the function of Theorem~\ref{th:C}, for which no diagonal subsequence converges in capacity on every compact subset of $\DD$.
For $m\ge1$ the polynomial $p_m=\sum_{i\le2m}c_iz^i$ has the same coefficients through order $2m$, so by Proposition~\ref{pr:A}(a) its numbers $\sigma_{n,k}$ coincide with those of $f$ for $n\le m$ and all $k$.
By Lemma~\ref{le:reduced}(b) its diagonal entries equal $p_m$ for $n\ge2m$, so its full diagonal converges uniformly.
So no condition on finitely many of the numbers $\sigma_{n,k}$ decides the question.
\end{remark}

The criterion of Proposition~\ref{pr:A} has the logical form \emph{for every $j$ there is $n$}, and this form cannot be improved.
Consider Turing machines that compute, from $k\ge0$, the real and imaginary parts of the Taylor coefficient $c_k$ of a germ $g$ as exact rational numbers.
We say that such a machine satisfies the promise if it halts on every input and $g$ is meromorphic in $\DD$ and regular at zero.
Write $\Pi^0_2$ for the sets of natural numbers definable by a formula $\forall x\,\exists y\,\pi$ with a decidable predicate $\pi$.

\begin{proposition}\label{pr:Pi2}
\begin{enumerate}
\item[(a)] There is a $\Pi^0_2$ set of machines that contains, among the machines satisfying the promise, exactly those whose germ has a diagonal subsequence converging in capacity on every compact subset of $\DD$.
For each such machine a strictly increasing sequence of indices along which this holds is computable from the machine.
\item[(b)] For every $\Pi^0_2$ set $X$ there is a computable map from $x$ to a machine $e_x$ satisfying the promise such that $x\in X$ exactly when the germ of $e_x$ has such a subsequence.
The germ of $e_x$ is $f_{I_x}$ for a set $I_x$ that contains every index congruent to $1$ or $2$ modulo $4$.
So all these germs are holomorphic in $|z|<1/(1-r)$ and have the two natural boundaries of Theorem~\ref{th:D}(b).
\end{enumerate}
In particular no algorithm decides, from a machine satisfying the promise, whether a convergent subsequence exists, even for germs holomorphic beyond $\overline\DD$ with the same natural boundaries.
\end{proposition}

\begin{proof}
(a) By Proposition~\ref{pr:A}(d), a subsequence exists if and only if for every $j\ge2$ there is $n\ge j$ with $\sigma_n<1/j$.
Given $c_0,\dots,c_{2n}$ as exact complex rationals, the comparison pair, the entry $R_n$ and the polynomials $\alpha_{n,k},\beta_{n,k}$ have complex rational coefficients and are computed by exact linear algebra and Euclid's algorithm.
The inequality $\sigma_n<1/j$ holds exactly when, for each $2\le k\le n$, either $1/k<1/j$ or $\sigma_{n,k}<1/j$.
By Proposition~\ref{pr:A}(a), $\sigma_{n,k}\ge1/j$ is an existential sentence over the real numbers with rational parameters, so it is decidable by Tarski's decision procedure for real closed fields.
Hence the machines $e$ such that for every $j\ge2$ there are $n\ge j$ and a number of steps within which $e$ halts on the inputs $0,\dots,2n$ with a jet satisfying $\sigma_n<1/j$ form a $\Pi^0_2$ set.
On the machines satisfying the promise it is the set described in (a).
For such a machine with a convergent subsequence, search successively for $n_j>n_{j-1}$, $n_j\ge j$, with $\sigma_{n_j}<1/j$.
The search terminates since $\liminf\sigma_n=0$, and Proposition~\ref{pr:A}(c) gives convergence along $\{n_j\}$.

(b) Let $X=\{x:\forall k\ge1\ \exists l\ge1\ \pi(x,k,l)\}$ with $\pi$ decidable.
For $s\ge1$ let $J_x(s)$ be the largest $J\le s$ such that every $k\le J$ has a witness $l\le s$, with $J_x(0)=0$.
The function $J_x$ is nondecreasing, and it is unbounded exactly when $x\in X$.
Let $I_x$ be the set of all block indices except the indices $4s$ with $J_x(s)>J_x(s-1)$.
To compute the coefficient of $z^q$ in $f_{I_x}$ only the finitely many blocks with $m_i\le q$ contribute, by Lemma~\ref{q:le-C-block}(b), and membership of $i=4s$ in $I_x$ is decided by computing $J_x(s-1)$ and $J_x(s)$.
All these coefficients are rational.
So a machine $e_x$ for $f_{I_x}$ is computable from $x$, and it satisfies the promise.
The set $I_x$ contains all indices congruent to $1$ or $2$ modulo $4$, so Theorem~\ref{th:D}(b) applies.
Its complement is infinite exactly when $J_x$ is unbounded, that is when $x\in X$, and Theorem~\ref{th:D}(a) completes the proof.
The last assertion follows, since there are $\Pi^0_2$ sets that are not decidable.
\end{proof}

A structural criterion for the existence of a convergent subsequence in broader classes of germs remains open.
\subsection{A second family of examples}\label{q:su-three}

Proposition~\ref{q:pr-Cpert} shows that the counterexample of Theorem~\ref{th:C} survives the addition of an arbitrary rational function with algebraic coefficients, and this gives the density statement of Theorem~\ref{th:cat}.
This subsection constructs a second family with the same stability, by a different mechanism.
Its singularities lie on a segment and in the three directions of the cube roots of unity.
Its normality comes from the segment term, through a Gram determinant, rather than from an entire summand.
The rational summand is absorbed into the auxiliary polynomial of the proof rather than into a rational approximation of the germ.
Every diagonal entry is normal, and at every large degree the error is large on a set of area bounded below.
The construction gives no count of poles, and Theorem~\ref{th:C} remains the main counterexample.
The symbols $h$, $r$, $K$, $M$, $m_i$, $L_i$, $J_i$, $F_i$, $F$, $f$ and $E$ have the meanings fixed here, not those of Subsections~\ref{su:C}--\ref{su:D}.

\subsubsection*{The germ}

Fix
\begin{equation}\label{q:eq-const}
K=64,\quad M=K^3,\quad \tau=16^{-M},\quad h=\tau^8,\quad \rho=h^{64},\quad r=\frac{h\tau}4,\quad \omega=e^{2\pi i/3},
\end{equation}
and put $B_i=(1-2h)\omega^i$, $A_i=(1+h)\omega^i$, so $|A_i-B_i|=3h$, and $L_i=K^i$, $m_i=K^{i-3}$ for $i\ge3$.
With $t=1/z$ define
\begin{equation}\label{q:eq-blocks}
J_i(t)=\frac{(h\tau)^{m_i}}{(t-A_i)^{m_i}},\qquad
F_i(t)=(h\tau)^{m_i}\sum_{k=m_i}^{L_i}\binom{k-1}{m_i-1}\frac{(A_i-B_i)^{k-m_i}}{(t-B_i)^k},
\end{equation}
$F_\sigma(t)=\rho^{-1}\int_0^\rho(t-x)^{-1}\,dx$, and
\begin{equation}\label{q:eq-f}
F(t)=e\,F_\sigma(t)+\sum_{i\ge3}F_i(t),\qquad f(z)=F(1/z),\qquad f(0)=0.
\end{equation}
As in Subsection~\ref{su:C}, a finite Taylor table sees the block $F_i$ as a pole of order $m_i$ at $A_i$, that is at the point $1/A_i\in\DD$, until the degree is large.
At each large degree two directions show such an apparent pole and the third carries the blocks being truncated.
A polynomial factor of degree about $n$ cancels the third direction exactly, and at least one of the two apparent poles survives.

Let $U_i=\{t:\ r\le|t-A_i|\le2r\}$ for $i=0,1,2$ and $E=\{1/t:\ t\in U_0\cup U_1\cup U_2\}$, a compact subset of $\DD$ since $2r<h$.

\begin{definition}\label{q:def-area}
A germ $g$ regular at $0$ has the \emph{area property} if there are a compact set $E'\subset\DD$, a number $c>0$ and numbers $T_n\to\infty$ such that for every large $n$
\[
\operatorname{area}\bigl\{z\in E':\ |[n/n]_g(z)-g(z)|\ge T_n\bigr\}\ge c .
\]
The inequality is required at points where both functions are finite.
\end{definition}

\begin{proposition}\label{q:th-three}
The function $f$ of~\eqref{q:eq-f} is holomorphic in $|z|<1/(1-h)$, a neighborhood of $\overline\DD$.
For every $n\ge0$ the diagonal entry $[n/n]_f=P_n/Q_n$ in lowest terms with $Q_n(0)=1$ has $\deg Q_n=n$ and $\gcd(P_n,Q_n)=1$.
It has exact contact of order $2n+1$, that is $Q_nf-P_n=\kappa_nz^{2n+1}+O(z^{2n+2})$ with $\kappa_n\neq0$.
Let $n\ge M$ and let $j=j(n)$ be the integer with $K^{j-2}\le2n<K^{j-1}$.
Then there is a compact set $E_n\subset E$ of area at least $3\pi r^2/64$ such that $Q_n$ has no zero on $E_n$ and
\[
|[n/n]_f(z)-f(z)|\ge2^{m_{j-1}}-3\qquad(z\in E_n).
\]
Here $m_{j-1}=K^{j-4}>2n/M$.
In particular $f$ has the area property with $c=3\pi r^2/64$ and $T_n=2^{m_{j-1}}-3$.
\end{proposition}

We prove the more general Proposition~\ref{q:pr-family}, which gives a second proof of the density half of Theorem~\ref{th:cat}.
The finite numerical facts used are $h=2^{-32M}$, $2r<h$, $\rho<h$, $\sqrt3(1-2h)-3h-2r>1$, $(3/8)^L/5\le2^{-L}$,
\[
\xi:=\tfrac1{32}\bigl(2+\tfrac{64}{63}+\tfrac1{64}\bigr),\qquad \tfrac18-\xi=\tfrac{3905}{129024}>\tfrac1{34},\qquad 16^{9/8}4^{3/4}\tau^{1/4}=2^{6-M}\le\tfrac12,
\]
each an elementary inequality between powers of two and rational numbers.

\subsubsection*{One block}

For a polynomial $w$ and $i\ge3$ put
\[
\mathcal C_i[w](t)=\frac1{2\pi i}\oint_{|x-B_i|=h}\frac{w(x)F_i(x)}{t-x}\,dx\quad(|t-B_i|>h),\qquad
\mathcal C_\sigma[w](t)=\frac1\rho\int_0^\rho\frac{w(x)}{t-x}\,dx .
\]

\begin{lemma}\label{q:le-block}
Let $i\ge3$ and write $m=m_i$, $L=L_i$, $A=A_i$, $B=B_i$.
\begin{enumerate}
\item[(a)] For $|t-B|>3h$, $J_i(t)=(h\tau)^m\sum_{k\ge m}\binom{k-1}{m-1}(A-B)^{k-m}(t-B)^{-k}$, so $F_i-J_i=O(t^{-L-1})$ and $F_i=O(t^{-m})$.
\item[(b)] $|F_i(t)|\le2^{-L}$ for $|t-B|\ge h$.
\item[(c)] $F_i=\mathcal C_i[1]$ for $|t-B|>h$, and for every polynomial $w$ the function $wF_i-\mathcal C_i[w]$ is the polynomial part of $wF_i$ at infinity.
\item[(d)] If $(x-B)^L$ divides $w$, then $\mathcal C_i[w]=0$.
If $(x-A)^m$ divides $w$ and $\deg w\le L-1$, then $\mathcal C_i[w]=w\,(F_i-J_i)$.
If $\deg w\le m-1$, then $\mathcal C_i[w]=wF_i$.
\item[(e)] If $|t-x|\ge\delta>0$ on $|x-B|=h$, then $|\mathcal C_i[w](t)|\le h2^{-L}\delta^{-1}\max_{|x-B|=h}|w(x)|$.
\end{enumerate}
Also $F_\sigma=\mathcal C_\sigma[1]$, and $wF_\sigma-\mathcal C_\sigma[w]$ is a polynomial.
\end{lemma}

\begin{proof}
(a) is the binomial series, as in Lemma~\ref{q:le-C-block}(b).
(b) Each term is at most $\tau^m\binom{k-1}{m-1}3^{k-m}$, which is at most $\tau^m6^k/6$.
Since $\tau^m=16^{-L}$, $|F_i|\le(6/16)^L/5\le2^{-L}$.
(c) The residue of $(x-B)^{-k}(t-x)^{-1}$ at $B$ is $(t-B)^{-k}$, and $w(t)F_i(t)-\mathcal C_i[w](t)=\frac1{2\pi i}\oint F_i(x)(w(t)-w(x))/(t-x)\,dx$ is a polynomial in $t$, while $\mathcal C_i[w]\to0$ at infinity.
(d) follows from (c) and (a): in the three cases the polynomial part of $wF_i$ is $wF_i$, $wJ_i$ and $0$.
(e) The circle has length $2\pi h$, and (b) bounds $F_i$ on it.
\end{proof}

\begin{lemma}\label{q:le-holo}
The series $F=e F_\sigma+\sum_{i\ge3}F_i$ converges normally on $|t|\ge1-h$ including the point at infinity, and $F(\infty)=0$.
Hence $f$ is holomorphic in $|z|<1/(1-h)$ and $f(0)=0$.
For every polynomial $w$ the function $\mathcal C[w]=e\,\mathcal C_\sigma[w]+\sum_{i\ge3}\mathcal C_i[w]$ is defined and holomorphic for $|t|>1$.
It satisfies $\mathcal C[w](t)=O(1/t)$, and $wF-\mathcal C[w]$ is a polynomial.
Finally $F(t)=\sum_{\ell\ge0}u_\ell t^{-\ell-1}$ for $|t|>1-h$, where $u_\ell=\alpha_\ell+e\rho^\ell/(\ell+1)$ and each $\alpha_\ell$ is an algebraic number.
\end{lemma}

\begin{proof}
On $|t|\ge1-h$ we have $|t-B_i|\ge h$, so Lemma~\ref{q:le-block}(b) gives normal convergence.
For $|t|>1$ every point $x$ of $[0,\rho]$ or of the circles has $|t-x|\ge h$, and Lemma~\ref{q:le-block}(e) gives convergence of $\mathcal C[w]$ and, with $\delta=|t|-1$, the bound $O(1/t)$.
Only the finitely many $i$ with $m_i\le\deg w$ have a nonzero polynomial part of $wF_i$.
The coefficient of $t^{-\ell-1}$ in $F_\sigma$ is $\rho^\ell/(\ell+1)$, and in $F_i$ it is a finite algebraic expression in $h,\tau,\omega$ that vanishes when $\ell+1<m_i$.
\end{proof}

\begin{lemma}\label{q:le-hankel}
Let $R=Y/Z$ be a rational function with coefficients in $\overline{\mathbb Q}$, with $Y$ and $Z$ polynomials and $Z(0)\ne0$.
Let $\eta\neq0$ be algebraic.
Put $N=\max(\deg Y,\deg Z)$, $Y^*(t)=t^NY(1/t)$ and $V(t)=Z^*(t)=t^NZ(1/t)$.
Then $\deg V=N$.
Put $c_0=R(0)$ and $U=Y^*-c_0V$.
Then $\deg U<N$, and
\begin{equation}\label{q:eq-G}
G(t)=\eta F(t)+\frac{U(t)}{V(t)}
\end{equation}
satisfies $g(z)=R(z)+\eta f(z)=c_0+G(1/z)$.
Let $\gamma_\ell$ be the coefficients of $G=\sum\gamma_\ell t^{-\ell-1}$ at infinity.
Then $\Delta^{(s)}_m\ne0$ for all $m\ge1$ and $s\in\{0,1\}$, where the determinants are those of Lemma~\ref{q:le-pade}.
\end{lemma}

\begin{proof}
The first assertions are direct.
The Laurent coefficients $\lambda_\ell$ of $U/V$ are algebraic, so by Lemma~\ref{q:le-holo} $\gamma_\ell=\eta\alpha_\ell+\lambda_\ell+\eta e\beta_\ell$ with $\beta_\ell=\int x^\ell\,d\sigma$ for the uniform probability $\sigma$ on $[0,\rho]$.
So $\Delta^{(s)}_m=\Phi(e)$ for a polynomial $\Phi\in\overline{\mathbb Q}[X]$ whose coefficient of $X^m$ is $\eta^m$ times the Gram determinant of $1,\dots,x^{m-1}$ in $L^2(x^s\,d\sigma)$, which is positive.
Since $e$ is transcendental, $\Phi(e)\ne0$.
\end{proof}

\begin{lemma}\label{q:le-error}
Let $G$ be as in~\eqref{q:eq-G} and let $n\ge1$.
Let $q$ and $p$ be the polynomials of Lemma~\ref{q:le-pade} for $G$.
Let $s$ be a polynomial of degree at most $n$ divisible by $V$.
Put $W=qs$.
Then for $|t|>1$ with $W(t)\ne0$ one has
\[
\frac{p(t)}{q(t)}-G(t)=-\frac{\eta}{W(t)}\,\mathcal C[W](t).
\]
\end{lemma}

\begin{proof}
From $qG-p=O(t^{-n-1})$ we get $WG-ps=O(t^{-1})$.
Also $WG-ps=\bigl(\eta(WF-\mathcal C[W])+WU/V-ps\bigr)+\eta\,\mathcal C[W]$, where the bracket is a polynomial by Lemma~\ref{q:le-holo} and $V\mid s$, and $\mathcal C[W]=O(1/t)$.
So the bracket vanishes, and division by $W=qs$ gives the claim.
\end{proof}

\begin{lemma}\label{q:le-zero}
Let $a\in\C$ and let $H$ be a polynomial with at most $\kappa$ zeros, counted with multiplicity, in the open disk $|w-a|<1/2$.
Let $\mathcal N$ be the multiset of these zeros and let $0<r<1/8$.
Then the closed set
\[
G=\Bigl\{t:\ r\le|t-a|\le2r,\ \prod_{w\in \mathcal N}|t-w|\ge r^{4\kappa/3}\Bigr\}
\]
has area at least $3\pi r^2/4$.
\end{lemma}

\begin{proof}
On each circle $|t-a|=u\in[r,2r]$, Jensen's formula bounds the mean of $\sum_{w\in\mathcal N}\log(1/|t-w|)\ge0$ by $\kappa\log(1/r)$.
By Markov's inequality the product is at least $r^{4\kappa/3}$ on angles of measure at least $\pi/2$, and integrating in $u$ gives the area.
\end{proof}

\begin{proposition}\label{q:pr-family}
Let $R=Y/Z$ be a rational function with algebraic coefficients, $Z(0)\ne0$, and let $\eta\ne0$ be an algebraic number.
Let $N=\max(\deg Y,\deg Z)$ and put $g=R+\eta f$.
Then every diagonal entry $[n/n]_g$ has a reduced form $P/Q$ with $Q(0)=1$, $\deg Q=n$, $\gcd(P,Q)=1$ and exact contact of order $2n+1$.
Let $n\ge n_0=\max(M,34(N+1))$ and let $j$ be the integer with $K^{j-2}\le2n<K^{j-1}$.
Then there is a compact set $E_n\subset E$ of area at least $3\pi r^2/64$ on which $Q$ has no zero, the function $g$ is finite, and
\[
|[n/n]_g(z)-g(z)|\ge|\eta|\,(2^{m_{j-1}}-3)\qquad(z\in E_n).
\]
\end{proposition}

\begin{proof}
By Lemmas~\ref{q:le-hankel} and~\ref{q:le-pade} the entries exist with the stated properties, and for $z=1/t$ the error is $p(t)/q(t)-G(t)$.

\emph{Step 1: the auxiliary polynomial.}
Let $n\ge n_0$, so $j\ge5$.
The early blocks $3\le i\le j-3$ have $L_i\le2n/K$, the active blocks $i\in\{j-1,j\}$ have $L_i>2n$, the middle blocks $i\in\{j-2,j+1\}$ share the points $B=B_{j-2}=B_{j+1}$ and $A_{j-2}$, and the tail blocks $i\ge j+2$ have $m_i>2n$.
The active blocks lie in the two directions different from that of the middle blocks.
Put $\ell=\lceil n/32\rceil$, $D=\ell+\sum_{i=3}^{j-3}L_i+m_{j-1}+m_j+N$, $d=n-D$, and
\begin{equation}\label{q:eq-S}
S(x)=x^\ell\prod_{i=3}^{j-3}(x-B_i)^{L_i}\prod_{i=j-1}^{j}(x-A_i)^{m_i}\,V(x),\qquad s(x)=(x-B)^dS(x),
\end{equation}
$H=qS$ and $W=qs=(x-B)^dH$.
Then $D\le\xi n+1+N\le n/8$ by $n\ge34(N+1)$, so
\begin{equation}\label{q:eq-budget}
d\ge\frac{7n}8,\qquad \deg s=n,\qquad \deg W=2n,\qquad \deg H\le\frac{9n}8 ,
\end{equation}
and $V$ divides $s$.

\emph{Step 2: the error.}
By Lemma~\ref{q:le-block}(d), $\mathcal C_i[W]$ vanishes for early blocks, equals $W(F_i-J_i)$ for active blocks and $WF_i$ for tail blocks.
Lemma~\ref{q:le-error} gives, for $|t|>1$ with $W(t)\ne0$,
\begin{equation}\label{q:eq-err}
\frac{p}{q}-G=\eta\Bigl(J_{j-1}+J_j-F_{j-1}-F_j-\sum_{i\ge j+2}F_i-\mathcal R_n\Bigr),
\qquad
\mathcal R_n=\frac{\mathcal C_{j-2}[W]+\mathcal C_{j+1}[W]+e\,\mathcal C_\sigma[W]}{W}.
\end{equation}

\emph{Step 3: the set.}
Since $|A_{j-1}-A_j|>1$ and $H$ has at most $9n/8$ zeros, some $a=A_i$, $i\in\{j-1,j\}$, has at most $\kappa=\lfloor9n/16\rfloor$ zeros of $H$ within $1/2$. Call them near.
Let $G_n$ be the set of Lemma~\ref{q:le-zero}, of area at least $3\pi r^2/4$, on which
\begin{equation}\label{q:eq-near}
\prod_{w\ \text{near}}|t-w|\ge r^{3n/4}.
\end{equation}
For $t\in G_n$, $1<|t|<2$, far zeros have $|t-w|\ge1/4$, and $|t-B|\ge\sqrt3(1-2h)-3h-2r>1$, so $W(t)\ne0$.

\emph{Step 4: the remainder.}
For $t\in G_n$ and $|x|\le1$, near zeros give $|x-w|<4$ and far zeros $|x-w|/|t-w|\le13$, so
\begin{equation}\label{q:eq-Hratio}
\Bigl|\frac{H(x)}{H(t)}\Bigr|\le16^{9n/8}\,r^{-3n/4},
\end{equation}
with an extra factor $\rho^\ell\le h^{7n/8}$ for $x\in[0,\rho]$ from the zeros of $S$ at the origin.
The factor $((x-B)/(t-B))^d$ is at most $h^d\le h^{7n/8}$ on $|x-B|=h$ and at most one on $[0,\rho]$.
With $|t-x|>1/2$ on both supports and Lemma~\ref{q:le-block}(e),
\[
|\mathcal R_n(t)|\le8\cdot16^{9n/8}r^{-3n/4}h^{7n/8}=8\bigl(16^{9/8}4^{3/4}\tau^{1/4}\bigr)^n\le8\cdot2^{-n}<1 .
\]

\emph{Step 5: the main terms.}
On $G_n$, $|J_i(t)|\ge(h\tau/(2r))^{m_i}=2^{m_i}$, the other active phantom has modulus below one, and the blocks $F_{j-1},F_j$ and the tail have total modulus below one by Lemma~\ref{q:le-block}(b).
So~\eqref{q:eq-err} gives $|p/q-G|\ge|\eta|(2^{m_i}-3)\ge|\eta|(2^{m_{j-1}}-3)$.

\emph{Step 6.}
$E_n=\{1/t:t\in G_n\}\subset E$ has area at least $3\pi r^2/64$, since inversion has area Jacobian at least $1/16$ on $|t|<2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{q:th-three}]
Take $R=0$, $\eta=1$, $N=0$, so $n_0=M$, and use Lemma~\ref{q:le-holo} and $m_{j-1}=K^{j-4}>2n/M$.
\end{proof}

\begin{remark}\label{re:roundone}
Lemma~\ref{le:cap}(a) gives $\capa(E_n)\ge\exp(-32/(3r^2))$, so no subsequence of the diagonal of $f$ converges in capacity on $E$.
Compared with Theorem~\ref{th:C}, the construction gives no count of poles.
Its normality comes from the segment term $eF_\sigma$ instead of the summand $e^{1+z}$, and, as in Proposition~\ref{q:pr-Cpert}, the estimates survive the addition of $R$.
\end{remark}

\subsection{Genericity}\label{su:cat}

The opposite behavior is typical in the sense of category: for a function in a residual set a single diagonal subsequence converges locally uniformly in the chordal metric, yet functions with the area property are dense.
In the holomorphic setting the first statement is a theorem of Fournodavlos and Nestoridis~\cite{FN}. We give a proof that covers both settings in one topology.

Let $\mathcal M$ be the set of holomorphic maps $\DD\to\widehat\C$ with the metric
\[
d(g_1,g_2)=\sum_{k\ge2}2^{-k}\min\Bigl(1,\sup_{\overline D_{1-1/k}}\chi(g_1,g_2)\Bigr)
\]
of locally uniform chordal convergence.
Let $\mathcal X$ be the subset with $g(0)\ne\infty$, the meromorphic functions on $\DD$ regular at $0$, and $\mathcal H\subset\mathcal X$ the holomorphic ones.

\begin{theorem}[Success is generic, failure is dense]\label{th:cat}
In the space $\mathcal X$ of meromorphic functions on $\DD$ regular at zero, with locally uniform chordal convergence, a residual set admits a single diagonal subsequence that converges locally uniformly in the chordal metric, hence in capacity.
Functions with all diagonal denominators of full degree that have the area property of Definition~\ref{q:def-area} are dense in the same space.
Both statements hold in the holomorphic subspace $\mathcal H$.
\end{theorem}

Convergence in capacity is as in Subsection~\ref{su:capprelim}.

\begin{lemma}\label{q:le-space}
\begin{enumerate}
\item[(a)] $(\mathcal M,d)$ is a complete metric space, and $\mathcal X$ is open in it, hence a Baire space.
\item[(b)] On $\mathcal H$ the metric $d$ induces locally uniform convergence of values, and $\mathcal H$ is a Baire space.
\item[(c)] The Taylor coefficients $c_j(g)$ at $0$ are continuous on $\mathcal X$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A Cauchy sequence converges locally uniformly to a continuous map $g$ into the sphere.
Near a point with $g(z_0)\ne\infty$, Lemma~\ref{le:chordal}(b) shows that the $g_k$ are eventually bounded holomorphic functions converging uniformly, so $g$ is holomorphic there, and near $g(z_0)=\infty$ apply this to $1/g_k$.
Evaluation at $0$ is continuous, so $\mathcal X$ is open, and an open subset of a complete metric space is a Baire space.
(b) follows from Lemma~\ref{le:chordal}(a),(b), and (c) from Lemma~\ref{le:chordal}(b) and Cauchy's formula on a small circle.
\end{proof}

For $g\in\mathcal X$ and $n\ge1$ let $T_n(g)=(c_{n+a-b}(g))_{1\le a,b\le n}$, with $c_j=0$ for $j<0$.
If $\det T_n(g)\ne0$ there is a unique $Q_{n,g}=1+\sum_{b=1}^nq_bz^b$ with $\sum_bq_bc_{n+a-b}=-c_{n+a}$ for $1\le a\le n$, and with $P_{n,g}$ the part of $Q_{n,g}g$ of degree at most $n$ the ratio is $[n/n]_g$. The coefficients are rational functions of $c_0,\dots,c_{2n}$ with denominator $\det T_n(g)$.
For $k\ge2$ and $n\ge k$ let $\mathcal U_{k,n}$ be the set of $g\in\mathcal X$ such that
\begin{enumerate}
\item[(i)] $\det T_n(g)\ne0$,
\item[(ii)] $|P_{n,g}|^2+|Q_{n,g}|^2$ has no zero on $\overline D_{1-1/k}$, and
\item[(iii)] $\sup_{\overline D_{1-1/k}}\chi\bigl(P_{n,g}/Q_{n,g},\,g\bigr)<1/k$,
\end{enumerate}
and $\mathcal V_k=\bigcup_{n\ge k}\mathcal U_{k,n}$.

\begin{lemma}\label{q:le-open}
Each $\mathcal U_{k,n}$ is open in $\mathcal X$.
Hence each $\mathcal V_k$ is open, and $\mathcal V_k\cap\mathcal H$ is open in $\mathcal H$.
\end{lemma}

\begin{proof}
Near $g_0\in\mathcal U_{k,n}$ the coefficients of $P_{n,g},Q_{n,g}$ are continuous by Lemma~\ref{q:le-space}(c), the minimum $\mu$ of $|P|^2+|Q|^2$ on the closed disk stays above $\mu/2$, and~\eqref{eq:chordal} bounds the chordal distance between the two quotients by $\sup|P_{n,g}Q_{n,g_0}-P_{n,g_0}Q_{n,g}|/(\mu/2)$.
The supremum in (iii) is a maximum, hence has a margin, and the triangle inequality concludes.
\end{proof}

\begin{lemma}\label{q:le-dense}
Each $\mathcal V_k$ is dense in $\mathcal X$, and $\mathcal V_k\cap\mathcal H$ is dense in $\mathcal H$.
\end{lemma}

\begin{proof}
Given $g_0\in\mathcal X$, $N\ge2$ and $\epsilon>0$, subtracting the principal parts in $|z|<r_1$, $1-1/N<r_1<1$, and truncating the Taylor series gives a rational $R_0=Y/Z$ regular at $0$, a polynomial if $g_0\in\mathcal H$, with $\sup_{\overline D_{1-1/N}}\chi(R_0,g_0)<\epsilon/2$ by Lemma~\ref{le:chordal}(a).
Normalize $Z(0)=1$, choose $n>\max(k,\deg Y,\deg Z)$, and put $R_\delta=(Y+\delta z^n)/Z$ with $\delta\ne0$ small and outside the finitely many values that create a common factor.
Any normalized pair $(P',Q')$ of type $[n/n]$ for $R_\delta$ satisfies $Q'(Y+\delta z^n)=P'Z$, so $Q'=Z$ and $P'=Y+\delta z^n$ by coprimality and degrees.
So $\det T_n(R_\delta)\ne0$ and $R_\delta\in\mathcal U_{k,n}$, and~\eqref{eq:chordal} gives $\chi(R_\delta,R_0)=O(|\delta|)$ on the disk.
\end{proof}

\begin{proof}[Proof of the first assertion of Theorem~\ref{th:cat}]
By Lemmas~\ref{q:le-open}, \ref{q:le-dense} and~\ref{q:le-space}, $\mathcal S=\bigcap_{k\ge2}\mathcal V_k$ is residual in $\mathcal X$, and $\mathcal S\cap\mathcal H$ in $\mathcal H$.
For $g\in\mathcal S$ choose $n(k)\ge k$ with $g\in\mathcal U_{k,n(k)}$, and $k_1=2$, $k_{i+1}>n(k_i)$.
Then $\sup_{\overline D_{1-1/N}}\chi([n_i/n_i]_g,g)<1/k_i$ for $k_i\ge N$, which is locally uniform chordal convergence along $n_i=n(k_i)$, and Lemma~\ref{le:cap}(e) gives convergence in capacity.
\end{proof}

\begin{proof}[Proof of the second assertion of Theorem~\ref{th:cat}]
Let $g_0\in\mathcal X$, $N\ge2$, $\epsilon>0$, and choose $R_0=Y_0/Z_0$ as above with $\sup\chi(R_0,g_0)<\epsilon/3$ on $\overline D_{1-1/N}$.
Perturbing the coefficients into $\mathbb Q(i)$ with $Z_1(0)=1$ gives $R_1=Y_1/Z_1$ with algebraic coefficients and $\sup\chi(R_1,R_0)<\epsilon/3$, by~\eqref{eq:chordal} and $\min(|Y_0|^2+|Z_0|^2)>0$. In the holomorphic case $R_0,R_1$ are polynomials.
Let $f_C$ denote the function $f$ of~\eqref{q:eq-C-f} in Theorem~\ref{th:C}, and let $K_C$ and $c_C$ be the compact set $K$ and the constant $c$ of its proof.
Choose a rational $\eta\ne0$ with $|\eta|\max_{|z|\le1}|f_C+e^{1+z}|<\epsilon/3$ and put $g=R_1+\eta(f_C+e^{1+z})$.
Then $\sup\chi(g,g_0)<\epsilon$ by Lemma~\ref{le:chordal}(a).
Proposition~\ref{q:pr-Cpert} shows that every diagonal denominator of $g$ has full degree and that $g$ has the area property with $E'=K_C$, $c=c_C$ and $T_n=|\eta|((8/5)^{n/8192}-5)$.
In the holomorphic case $g$ is holomorphic in $\DD$.
Proposition~\ref{q:pr-family} gives the same conclusion for $g=R_1+\eta f$ with the function $f$ of~\eqref{q:eq-f}, with $E'=E$, $c=3\pi r^2/64$ and $T_n=|\eta|(2^{m_{j-1}}-3)$, if $\eta$ is chosen with $|\eta|\max_{|z|\le1}|f|<\epsilon/3$.
\end{proof}

\begin{corollary}\label{q:co-cat}
Let $g$ have the area property with $E'$, $c$ and $T_n$.
Then no subsequence of the diagonal Pad\'e approximants of $g$ converges in capacity on $E'$.
Hence the set of functions with the area property is disjoint from the residual set constructed in the proof of Theorem~\ref{th:cat}, although it is dense.
Let $g=R+\eta f$ be as in Proposition~\ref{q:pr-family}.
Then no subsequence converges in capacity on $E$ even in the chordal distance.
\end{corollary}

\begin{proof}
For large $n$ the set where the error is at least $T_n$ contains a compact set of area at least $c/2$, of capacity at least $\exp(-\pi/c)$ by Lemma~\ref{le:cap}(a), while functions of the residual set have a subsequence converging in capacity on $E'$.
For $g=R+\eta f$ remove from $E_n$ small disks about the poles of $R$, of total area below $c/4$.
On the rest $g$ is bounded by some $B'$ and $|[n/n]_g|\to\infty$, so the chordal error is at least $1/(2\sqrt{1+B'^2})$ on a compact set of area at least $3c/4$, and Lemma~\ref{le:cap}(a) applies.
\end{proof}
\section{Smaller disks and pointwise selection}\label{se:smalldisks}\label{k:su-intro}

Theorem~\ref{th:C} rules out one subsequence that works on every compact subset of $\DD$.
Lubinsky asked in~\cite[Problems 8.1 and 8.2]{Lubinsky03} what survives on a smaller disk about zero, near a regular point, or at a single point.
In his survey~\cite[Conjecture 3.10]{Lubinsky18} he conjectured that every function meromorphic in $\DD$ and analytic at zero has one diagonal subsequence that converges in measure or in capacity on some disk about zero, with a radius that may depend on the function.
This section treats these weaker forms.

Theorem~\ref{th:F} proves Lubinsky's conjecture for every germ analytic at zero, with a geometric error threshold.
Theorem~\ref{th:F2} gives the full diagonal in capacity when the constants that couple consecutive entries are very small.
Theorem~\ref{th:G} shows that each point of the disk of radius $1/44$ has its own convergent subsequence, and Theorem~\ref{th:Gopen} gives two fixed subsequences on a dense open part of that disk.
Theorem~\ref{th:hankel} gives convergence in capacity on the whole disk under a condition on Hankel matrices.
For functions meromorphic in the plane, Theorem~\ref{th:G1} gives one sequence of consecutive pairs whose smaller error tends to zero locally uniformly.
Theorem~\ref{th:H} shows that the counterexample of Theorem~\ref{th:C} passes the local tests with two subsequences.
Theorems~\ref{th:cesaro} and~\ref{th:dyadic} give uniform convergence near zero under a bound on the average number of poles and for a class of lacunary series.
Theorem~\ref{th:finite} shows that no finite list of subsequences suffices in general, which disproves Lubinsky's Conjecture~3.9 in~\cite{Lubinsky18}.
For capacity on one disk we do not have a complete answer.
This stronger form is the second part of Lubinsky's Problem 8.2(I) in~\cite{Lubinsky03}.
Theorems~\ref{th:J} and~\ref{th:K} give a necessary condition for failure and sufficient conditions for success, and Theorem~\ref{th:K1} gives an unconditional bound when the radius may vary.
Subsection~\ref{su:capwhich} collects what is decided.

All the proofs rest on two kinds of polynomial identities in one Pad\'e table.
The first kind expresses the difference of two entries by a cross polynomial whose degree is at most the difference of the indices minus one, unless the cross polynomial vanishes.
The second kind relates three cross polynomials.
Neither identity needs any information about the poles of the approximants.

\subsection{Homogeneous solutions and cross polynomials}\label{k:su-setup}

Let $f(z)=\sum_{k\ge0}c_kz^k$ have positive radius of convergence.
We use the homogeneous solutions of Subsection~\ref{su:padeprelim},
\begin{equation}\label{k:eq-hom}
\deg P\le n,\qquad\deg Q\le n,\qquad Q(z)f(z)-P(z)=O(z^{2n+1}),\qquad(P,Q)\ne(0,0).
\end{equation}
A homogeneous solution exists at every diagonal index, while normalized full contact at $n$ means that~\eqref{k:eq-hom} has a solution with $Q(0)=1$.
The poles of $[n/n]_f$ are the zeros of its reduced denominator.
By Lemma~\ref{le:reduced}(b), on a set of indices on which the reduced degree $h$ is unbounded we may pass to strictly increasing values of $h$, the rational functions are unchanged, and since $h\le n$ an error bound $e^{-n}$ implies the bound $e^{-h}$.
This is how the theorems below pass from the homogeneous indexing to entries with normalized full contact.

\medskip
\emph{Normalization.}
Replacing $f(z)$ by $f(\rho z)$ replaces $[n/n]_f(z)$ by $[n/n]_f(\rho z)$.
It multiplies areas by $\rho^{-2}$ and capacities by $\rho^{-1}$.
When a proof needs analyticity on a neighborhood of the closed unit disk, we choose the dilation accordingly. The meromorphic results below clear the poles separately.
We write $\|\cdot\|$ for the supremum norm on $|z|\le1$ and $\|\cdot\|_\rho$ for the supremum on $|z|\le\rho$.
At each index we fix a homogeneous solution $(P_n,Q_n)$ with $\|Q_n\|=1$.
We call these \emph{unit representatives}.
Capacity means inner logarithmic capacity, and area means planar Lebesgue measure.
For $0<s\le1$ and $\epsilon>0$ we put
\begin{equation}\label{k:eq-bad}
E_n(s,\epsilon)=\bigl\{|z|\le s:\ z\text{ is a pole of }[n/n]_f\text{ or }|[n/n]_f(z)-f(z)|\ge\epsilon\bigr\},
\qquad B_n(s)=E_n(s,e^{-n}).
\end{equation}
A subsequence converges in capacity on $|z|\le s$ exactly when the capacity of $E_n(s,\epsilon)$ tends to zero along it for every $\epsilon>0$.
If the capacity of $B_n(s)$ tends to zero, this holds, since $E_n(s,\epsilon)\subset B_n(s)$ once $e^{-n}<\epsilon$.

For $i<j$ define
\begin{equation}\label{k:eq-HW}
H_i=\frac{Q_if-P_i}{z^{2i+1}},\qquad
W_{ij}=\frac{Q_iP_j-P_iQ_j}{z^{2i+1}}=H_iQ_j-z^{2(j-i)}H_jQ_i .
\end{equation}
We call $W_{ij}$ the \emph{cross polynomial} of $i$ and $j$, and $W_{i,i+1}$ the \emph{consecutive cross constant}.

\begin{lemma}\label{k:le-cross}
\begin{enumerate}
\item Each $H_i$ is analytic on a neighborhood of $|z|\le1$ and $\|H_i\|\le(i+2)\|f\|$.
\item $W_{ij}$ is a polynomial of degree less than $j-i$, or zero. In particular $W_{i,i+1}$ is a constant.
\item For $i<j<k$,
\begin{equation}\label{k:eq-three}
W_{ik}Q_j=W_{ij}Q_k+z^{2(j-i)}W_{jk}Q_i .
\end{equation}
\item Off the zeros of $Q_i$, if $|[i/i]_f(z)-f(z)|\ge\epsilon$ then
\begin{equation}\label{k:eq-small}
|Q_i(z)|\le\epsilon^{-1}(i+2)\|f\|\,|z|^{2i+1}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\deg P_i\le i$ and $Q_if-P_i=O(z^{2i+1})$, the polynomial $P_i$ is the Taylor polynomial of degree $i$ of $Q_if$.
By Cauchy's estimate each of its $i+1$ coefficients is at most $\|Q_if\|\le\|f\|$.
So $\|Q_if-P_i\|\le(i+2)\|f\|$.
On $|z|=1$ division by $z^{2i+1}$ does not change the modulus, and the maximum principle gives (1).
The numerator of $W_{ij}$ equals $Q_j(Q_if-P_i)-Q_i(Q_jf-P_j)$.
It has degree at most $i+j$ and vanishes to order at least $2i+1$.
So $W_{ij}$ is a polynomial of degree at most $j-i-1$, or zero, and the second expression in~\eqref{k:eq-HW} follows by expanding.
For (3), multiply out both sides of~\eqref{k:eq-three} by $z^{2i+1}$.
The left side is $(Q_iP_k-P_iQ_k)Q_j$ and the right side is $(Q_iP_j-P_iQ_j)Q_k+(Q_jP_k-P_jQ_k)Q_i$.
The two agree.
For (4), off the zeros of $Q_i$ the error equals $|H_i(z)||z|^{2i+1}/|Q_i(z)|$, and we use (1).
\end{proof}

We also need three elementary facts about polynomials, besides Lemma~\ref{le:cap}(c).
Logarithmic means $M_\rho\log|V|$ on $|z|=\rho$ use normalized angular measure.
For a polynomial $V=c\prod(z-u)$ Jensen's formula gives $M_\rho\log|V|=\log|c|+\sum\log\max(\rho,|u|)$.

\begin{lemma}\label{k:le-poly}
Let $U,V$ be nonzero polynomials.
\begin{enumerate}
\item If $\deg U\le N$ and $\deg V\le h$ with $h\ge1$, then $\|UV\|\ge\|U\|\|V\|\bigl(h/(2e(N+h))\bigr)^h$.
In particular, if $1\le h\le N$,
\begin{equation}\label{k:eq-product}
\|UV\|\ge\|U\|\|V\|\exp\bigl[-h\bigl(1+\log(6N/h)\bigr)\bigr].
\end{equation}
Also $\|UV\|\ge2^{-\deg U-\deg V}\|U\|\|V\|$.
\item If $\|U\|=1$, $0<\rho<1$ and $|U(w)|\ge e^{-D}$ at some $|w|\le\rho/2$, then $M_\rho\log|U|\ge-3D$.
\item If $0<\rho\le1$ and $\deg V\le d$, then $M_\rho\log|V|\ge\log\|V\|+d\log(\rho/2)$.
\item If $\|U\|=1$, $\deg U\le N$ and $0\le v<1$, then $\|g\|_v\le(2/(1-v))^N\|gU\|$ for every function $g$ analytic on a neighborhood of $|z|\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $V=c\prod(z-u)$, so that $\|V\|\le|c|\prod(1+|u|)$.

(1) If $N=0$, then $U$ is constant and the first bound is immediate.
Put $\delta=h/(N+h)$.
The function $U(z)/z^N$ is analytic outside $|z|=1-\delta$ and bounded at infinity.
By the maximum principle its modulus on $|z|=1$ is at most $\max_{|z|=1-\delta}|U|/(1-\delta)^N$.
Choose $w$ with $|w|=1-\delta$ and $|U(w)|=\max_{|z|=1-\delta}|U|$.
Since $(1-\delta)^N=(1+h/N)^{-N}\ge e^{-h}$, we get $|U(w)|\ge e^{-h}\|U\|$.
The circle of radius $\delta$ about $w$ lies in the closed unit disk.
On it the mean of $\log|U|$ is at least $\log|U(w)|$.
The mean of $\log|z-u|$ is $\log\max(\delta,|w-u|)$.
If $|u|\le1$ this is at least $\log\delta\ge\log(\delta(1+|u|)/2)$.
If $|u|>1$ then $|w-u|\ge|u|-1+\delta\ge\delta(1+|u|)/2$.
Adding the means gives $\log\|UV\|\ge\log\|U\|-h+\log\|V\|+h\log(\delta/2)$, which is the first bound.
For $h\le N$ we have $2e(N+h)/h\le6eN/h$, which gives~\eqref{k:eq-product}.
For the cruder bound use the mean on $|z|=1$ and $\max(1,|u|)\ge(1+|u|)/2$.

(2) The function $\log|U|$ is subharmonic and at most zero on the unit disk.
The Poisson kernel of the disk $|z|<\rho$ at $w$ is at least $(\rho-|w|)/(\rho+|w|)\ge1/3$.
Hence $-D\le\log|U(w)|\le\frac13M_\rho\log|U|$.

(3) By Jensen's formula and $\max(\rho,|u|)\ge(\rho/2)(1+|u|)$, valid for $\rho\le1$, we get $M_\rho\log|V|\ge\log|c|+\sum\log(1+|u|)+d\log(\rho/2)\ge\log\|V\|+d\log(\rho/2)$.

(4) Write $U=c\prod(z-u)$, so that $|c|\prod(1+|u|)\ge1$, and let $|w|\le v$.
The Poisson integral at $w$ of $\log|e^{i\theta}-u|$ is $\log|1-\bar uw|$ if $|u|\le1$ and $\log|u-w|$ if $|u|>1$.
Both are at least $\log((1-|w|)(1+|u|)/2)$.
So the Poisson integral of $\log|U|$ at $w$ is at least $N\log((1-v)/2)$.
Since $\log|g|$ is subharmonic, $\log|g(w)|$ is at most the Poisson integral of $\log|gU|-\log|U|$, which is at most $\log\|gU\|+N\log(2/(1-v))$.
\end{proof}

\subsection{A disk of convergence in measure}\label{k:su-F}

We first treat the case in which all consecutive cross constants are very small.
In that case the whole diagonal converges in capacity on a small disk.
The argument bisects an interval of indices and loses only an exponential factor in the length of the interval.

\begin{theorem}\label{th:F2}
Let $f$ be analytic on a neighborhood of the closed unit disk, with unit representatives.
If $|W_{i,i+1}|^{1/i}\to0$, then there is $s>0$ such that the area and the capacity of $B_n(s)$ tend to zero along the full sequence of indices.
\end{theorem}

\begin{proof}
\emph{Step 1. For every fixed integer $K\ge2$ we have $\|W_{n,Kn}\|^{1/n}\to0$.}
Put $N=Kn$.
Bisect the interval $[n,Kn]$ of integers at an integer midpoint, and repeat until the intervals have length one.
At a node $[i,k]$ of length $h=k-i\ge2$ with midpoint $j$, identity~\eqref{k:eq-three} gives $\|W_{ik}Q_j\|\le\|W_{ij}\|+\|W_{jk}\|$.
If $W_{ik}\ne0$, apply~\eqref{k:eq-product} with $U=Q_j$, of degree at most $N$, and $V=W_{ik}$, of degree less than $h$.
Since $\|Q_j\|=1$ we obtain
\[
\|W_{ik}\|\le2e^{h(1+\log(6N/h))}\max(\|W_{ij}\|,\|W_{jk}\|).
\]
Follow from the root a path that always moves to a child with the larger norm.
The lengths $h_d$ at depth $d$ satisfy $h_{d+1}\le(h_d+1)/2$, so $h_d\le N/2^d+1\le2N/2^d$ while $h_d\ge2$.
The function $x\mapsto x(1+\log(6N/x))$ increases on $(0,6N]$.
The total logarithmic loss along the path is therefore at most
\[
\sum_{d\ge0}\Bigl(\log2+\frac{2N}{2^d}\bigl(1+\log3+d\log2\bigr)\Bigr),
\]
where the sum runs over at most $1+\log_2N$ values of $d$.
This is at most $c_KN$ for a constant $c_K$.
The path ends at a leaf $[l,l+1]$ with $l\ge n$.
Given $0<\alpha<1$, we have $|W_{l,l+1}|\le\alpha^l\le\alpha^n$ for all large $n$.
Hence $\limsup\|W_{n,Kn}\|^{1/n}\le e^{Kc_K}\alpha$ for every $\alpha$, and Step 1 follows.

\emph{Step 2. A circle on which $Q_{Kn}$ is not small.}
Fix $r$ with $0<r<1/4$ and let $m\ge1$.
We claim that some $u\in[r,2r]$ satisfies $\min_{|z|=u}|Q_m|\ge(r/(3e^2))^m$.
Write $Q_m=c\prod(z-v)$, so $|c|\prod(1+|v|)\ge1$.
On $|z|=u$ we have $|z-v|\ge|u-|v||$ and hence $\log|Q_m(z)|\ge-\sum_v\log\bigl((1+|v|)/|u-|v||\bigr)$.
Average each summand over $u\in[r,2r]$.
If $|v|>2$ the summand is at most $\log3$, since $|u-|v||\ge|v|-1\ge(1+|v|)/3$.
If $|v|\le2$, the average of $\log(1/|u-|v||)$ over an interval of length $r$ is at most $\log(1/r)+\int_{-1/2}^{1/2}\log(1/|x|)\,dx=\log(1/r)+1+\log2$.
So the average of the summand is at most $\log(3/r)+2$.
Since there are at most $m$ roots, some $u$ gives the claim.

\emph{Step 3. The error.}
Put $E_i=Q_if-P_i$ and $C=3e^2$.
Expanding gives
\begin{equation}\label{k:eq-EQ}
Q_mE_n=Q_nE_m+z^{2n+1}W_{nm}\qquad(n<m).
\end{equation}
Fix $r$ with $0<r<1/4$ and $4Cr<1$, and let $K\ge2$ and $m=Kn$.
On the circle of Step 2, $|E_m(z)|\le(m+2)\|f\|(2r)^{2m+1}$ by Lemma~\ref{k:le-cross}, and $|Q_n|\le1$.
So
\[
\|E_n\|_r\le\max_{|z|=u}|E_n|\le(C/r)^m\bigl((m+2)\|f\|(2r)^{2m+1}+\|W_{nm}\|\bigr).
\]
By Step 1, $\limsup_n\|E_n\|_r^{1/n}\le(C/r)^K(2r)^{2K}=(4Cr)^K$.
As $K$ is arbitrary, $\epsilon_n:=e^n\|E_n\|_r$ satisfies $\epsilon_n^{1/n}\to0$.
Off the finitely many zeros of $Q_n$, a point of $B_n(r)$ satisfies $|Q_n(z)|\le\epsilon_n$, since the error equals $|E_n|/|Q_n|$.
If the area or the capacity of $B_n(r)$ were at least $b>0$ for infinitely many $n$, Lemma~\ref{le:cap}(c) would give $\epsilon_n\ge e^{-L_bn}$ for those $n$.
This is false for large $n$.
So the theorem holds with $s=r$.
\end{proof}

The main theorem of this subsection removes the hypothesis on the cross constants, at the price of passing to a subsequence and of using area in place of capacity.

\begin{theorem}\label{th:F}
Let $f$ be analytic at zero.
There are $s>0$ and strictly increasing indices $n_\nu$, each with normalized full contact, such that
\begin{equation}\label{k:eq-F}
\operatorname{area}\bigl\{|z|\le s:\ |[n_\nu/n_\nu]_f(z)-f(z)|\ge e^{-n_\nu}\bigr\}\longrightarrow0 .
\end{equation}
The subsequence can be chosen so that it converges to $f$ at almost every point of $|z|\le s$.
For every $\eta>0$ it then converges uniformly on $|z|\le s$ outside a set of area less than $\eta$.
\end{theorem}

\begin{corollary}\label{k:co-310}
Lubinsky's Conjecture 3.10 in~\cite{Lubinsky18} holds.
For every function meromorphic in $\DD$ and analytic at zero there are $s>0$ and one diagonal subsequence that converges to it in planar measure on $|z|<s$.
\end{corollary}

\begin{proof}[Proof of the corollary]
Apply Theorem~\ref{th:F} to the germ at zero, with $s$ less than its radius of analyticity.
For a fixed $\epsilon>0$ we have $e^{-n_\nu}<\epsilon$ eventually, so the set where the error is at least $\epsilon$ has area tending to zero.
\end{proof}

The approximants in Theorem~\ref{th:F} are the actual reduced rational functions, and no restriction is placed on their poles.
The proof uses two facts about the table.
A single large consecutive cross constant forces many mutually separated entries just to its left, if every disk is bad.
On the other hand, bad sets of fixed positive area in the unit disk must overlap, and the overlap bounds the number of separated entries.

\begin{proof}[Proof of Theorem~\ref{th:F}]
By the normalization we may assume that $f$ is analytic on a neighborhood of $|z|\le1$, with unit representatives.
We first prove~\eqref{k:eq-F} along some subsequence of the homogeneous indexing.
Suppose this fails for every $s\in(0,1)$.
Then for every such $s$ there are $b_s>0$ and $i_s$ such that $B_i(s)$ has area at least $b_s$ for every $i\ge i_s$.
Removing the finitely many zeros of $Q_i$ does not change areas, and we remove them.
Theorem~\ref{th:F2} now shows that $|W_{i,i+1}|^{1/i}$ does not tend to zero.
So there are $C\ge1$ and arbitrarily large integers $N$ with
\begin{equation}\label{k:eq-large}
|W_{N,N+1}|\ge e^{-CN}.
\end{equation}
All statements below concern such $N$, taken sufficiently large.
Put $D=C+10$ and $B=100D$.
For indices $N/2\le m<l\le N+1$ we call the pair $m,l$ \emph{separated} if $\|W_{ml}\|>e^{-4BN}$.

\emph{Step 1. A bound on separated sets.}
Fix $s_0\in(0,1)$ with $e^{1+21B}s_0^2<1$.
For $N/2\le i\le N+1$ and $N$ large, \eqref{k:eq-small} with $\epsilon=e^{-i}$ gives $|Q_i|\le e^i(i+2)\|f\|s_0^{2i+1}\le e^{-10BN}$ on $B_i(s_0)$.
Put $b=b_{s_0}$, $\beta=b^2/(2\pi)$, and fix $\eta>0$ with $\eta L_\beta<5B$, where $L_\beta$ is the area constant of Lemma~\ref{le:cap}(c).
Let $N/2\le m<l\le N+1$ with $l-m\le\eta N$, and suppose that $B_m(s_0)\cap B_l(s_0)$ has area at least $\beta$.
On this intersection the second expression in~\eqref{k:eq-HW} and Lemma~\ref{k:le-cross}(1) give $|W_{ml}|\le2(N+3)\|f\|e^{-10BN}\le e^{-9BN}$.
Lemma~\ref{le:cap}(c) then gives $\|W_{ml}\|\le e^{L_\beta\eta N-9BN}<e^{-4BN}$.
So in an interval of indices of length $\eta N$, the sets $B_k(s_0)$ of a mutually separated family meet pairwise in area less than $\beta$.
Let there be $p$ such indices and let $S$ be the sum of the indicator functions of their sets.
Then $\int S\,d\mathrm{area}\ge pb$, while $\int S^2\,d\mathrm{area}\le p\pi+p(p-1)\beta$.
The Cauchy--Schwarz inequality on the unit disk gives $p^2b^2/\pi\le p\pi+p(p-1)\beta$.
Since $(p-1)\beta<pb^2/(2\pi)$, this gives $p\le2\pi^2/b^2$.
At most $1/(2\eta)+2$ intervals of length $\eta N$ cover $[N/2,N+1]$.
Hence every mutually separated family of indices in $[N/2,N+1]$ has at most $M=\lceil(1/(2\eta)+2)\cdot2\pi^2/b^2\rceil$ members, an integer independent of $N$.

\emph{Step 2. Separation from earlier entries.}
Fix $\epsilon\in(0,1/4)$.
We claim that there is $\delta\in(0,\epsilon/2)$ such that for all large $N$ satisfying~\eqref{k:eq-large},
\begin{equation}\label{k:eq-sep}
N/2\le m\le(1-\epsilon)N\quad\text{and}\quad(1-\delta)N\le l<N\quad\Longrightarrow\quad m,l\text{ are separated}.
\end{equation}
The precision $4B$ in the definition of separation does not depend on $\epsilon$.

Identity~\eqref{k:eq-three} for the indices $l,N,N+1$ reads $W_{l,N+1}Q_N=W_{lN}Q_{N+1}+z^{2(N-l)}W_{N,N+1}Q_l$.
On the unit disk the last term has norm $|W_{N,N+1}|\ge e^{-CN}$, and $\|Q_N\|=\|Q_{N+1}\|=1$.
So some $j\in\{N,N+1\}$ has $\|W_{lj}\|\ge e^{-CN}/2$.
Put $h=j-l$, $k=l-m$ and
\[
r=\exp(-BN/k),\qquad s=\tfrac14\exp(-2B/\epsilon).
\]
Then $k\ge\epsilon N/2$, hence $r\ge4s$.
Choose $\delta$ so small that $h\le\delta N+1$ implies $h\le k/4$ and $L_{b_s}h\le N$ for all large $N$.
Here $L_{b_s}$ is the area constant for $b_s$.
By Lemma~\ref{le:cap}(c) applied to $B_j(s)$ there is $w\in B_j(s)$ with $|W_{lj}(w)|\ge e^{-N}\|W_{lj}\|\ge e^{-(C+2)N}$.
At $w$, \eqref{k:eq-small} gives $|Q_j(w)|\le e^{N+1}(N+3)\|f\|s^{2N}$.
Since $s^{2N}\le e^{-4BN/\epsilon}$ and $4B/\epsilon>C+4$, we get $|H_l(w)Q_j(w)|\le e^{-(C+3)N}$ for large $N$.
By the second expression in~\eqref{k:eq-HW}, the term $w^{2h}H_j(w)Q_l(w)$ has modulus at least $e^{-(C+2)N}-e^{-(C+3)N}$.
As $|w|\le1$ and $\|H_j\|\le(N+3)\|f\|$, we conclude $|Q_l(w)|\ge e^{-DN}$.

Now suppose $\|W_{ml}\|\le e^{-4BN}$.
Identity~\eqref{k:eq-three} for $m,l,j$ reads
\begin{equation}\label{k:eq-three2}
W_{mj}Q_l=W_{ml}Q_j+z^{2k}W_{lj}Q_m.
\end{equation}
On $|z|=1$ the crude bound of Lemma~\ref{k:le-poly}(1) gives $\|W_{lj}Q_m\|\ge2^{-(h+m)}e^{-CN}/2$.
Since $h+m\le2N$ and $\|Q_l\|=\|Q_j\|=1$, we get $\|W_{mj}\|\ge2^{-2N}e^{-CN}/2-e^{-4BN}\ge e^{-DN}$.
On $|z|=r$, where $r^{2k}=e^{-2BN}$ and $\|W_{lj}\|\le\|H_l\|+\|H_j\|\le2(N+3)\|f\|$, the right side of~\eqref{k:eq-three2} has modulus at most $e^{-4BN}+2(N+3)\|f\|e^{-2BN}\le e^{-(2B-1)N}$.
So $M_r\log|W_{mj}Q_l|\le-(2B-1)N$.
For a lower bound, $W_{mj}$ has degree less than $j-m=k+h\le\min(5k/4,N+1)$.
Lemma~\ref{k:le-poly}(3) gives $M_r\log|W_{mj}|\ge-DN-(k+h)(BN/k+\log2)\ge-DN-5BN/4-2N$.
Lemma~\ref{k:le-poly}(2), with $|w|\le s\le r/4$, gives $M_r\log|Q_l|\ge-3DN$.
Adding, $M_r\log|W_{mj}Q_l|\ge-(4D+5B/4+2)N$.
Since $B=100D$ we have $3B/4>4D+3$, so this lower bound exceeds $-(2B-1)N$.
This contradiction proves~\eqref{k:eq-sep}.

\emph{Step 3. Too many separated indices.}
Put $x_1=3/4$.
Given $x_v<1$, apply Step 2 with $\epsilon_v=(1-x_v)/2$, let $\delta_v$ be the resulting number and put $x_{v+1}=1-\delta_v/2$.
Then $x_1<x_2<\cdots<1$.
For $u\le v$ we have $1/2<x_u\le x_v=1-2\epsilon_v$, and $1-\delta_v<x_{v+1}<1$.
Fix the positions $x_1,\dots,x_{M+1}$ and all the thresholds of Step 2 for them.
Then take $N$ satisfying~\eqref{k:eq-large} sufficiently large.
The integers $\lfloor x_vN\rfloor$ are distinct and lie in $[N/2,N)$.
For $u<w$, Step 2 with $\epsilon=\epsilon_{w-1}$ shows that $\lfloor x_uN\rfloor$ and $\lfloor x_wN\rfloor$ are separated.
This gives $M+1$ mutually separated indices, contrary to Step 1.
Hence~\eqref{k:eq-F} holds along some strictly increasing sequence of indices $n_\nu$ and some $s$.

\emph{Step 4. Normalized indices and the last assertions.}
Let $h_\nu$ be the reduced degree of $[n_\nu/n_\nu]_f$.
If the $h_\nu$ are bounded on an infinite set, $f$ is rational by Lemma~\ref{le:reduced}(b), and all large indices work.
Otherwise pass to strictly increasing $h_\nu$.
By Lemma~\ref{le:reduced}(b) the same rational functions are the entries with normalized full contact at the indices $h_\nu$.
Since $e^{-h_\nu}\ge e^{-n_\nu}$, the set where the error is at least $e^{-h_\nu}$ is contained in the set in~\eqref{k:eq-F}, so~\eqref{k:eq-F} holds for the indices $h_\nu$.
Pass to a further subsequence along which the areas in~\eqref{k:eq-F} are summable, and call the bad sets $X_\nu$.
By the Borel--Cantelli lemma almost every point lies in only finitely many $X_\nu$, and the error there is eventually below $e^{-n_\nu}$.
Given $\eta>0$, the union $\bigcup_{\nu\ge\nu_0}X_\nu$ has area less than $\eta$ for large $\nu_0$, and outside it the errors at $\nu\ge\nu_0$ are below $e^{-n_\nu}$.
\end{proof}

The area of overlaps is essential in Step 1.
The next proposition shows that the argument works for every fixed measure of finite logarithmic energy, but Remark~\ref{k:re-packing} shows that uniformly positive capacity alone gives no overlap.

\begin{proposition}\label{k:pr-measures}
Let $f$ be analytic at zero.
Let $\sigma_1,\sigma_2,\dots$ be a finite or countable list of finite positive Borel measures with finite logarithmic energy, each supported in a compact disk about zero.
There are $s>0$ and strictly increasing indices $n_\nu$ with normalized full contact such that, for every $j$,
\[
\sigma_j\bigl\{|z|\le s:\ |[n_\nu/n_\nu]_f(z)-f(z)|\ge e^{-n_\nu}\bigr\}\longrightarrow0 .
\]
\end{proposition}

\begin{proof}
After scaling the germ we may assume that $f$ is analytic beyond the closed unit disk.
Restrict each transported measure to the closed unit disk, drop the zero restrictions, and normalize the remaining ones to probabilities $\sigma_j$. Restriction preserves finite energy, since the shifted kernel $\log(2/|z-w|)$ is nonnegative there.
If every restriction is zero, the subsequence of Theorem~\ref{th:F} suffices.
Convergence for the restrictions implies the assertion on the resulting smaller disk.
For the kernel $\log(2/|z-w|)$, nonnegative on the disk, let $p_j$ be the potential of $\sigma_j$.
It is finite $\sigma_j$-almost everywhere, since $\int p_j\,d\sigma_j<\infty$.
For integers $k\ge1$ let $\sigma_{jk}$ be the restriction of $\sigma_j$ to the compact set $F_{jk}=\{p_j\le k\}\cap\supp\sigma_j$, and omit the $\sigma_{jk}$ of zero mass.
The potential of $\sigma_{jk}$ is at most $k$ on $F_{jk}$.
For $z$ in the disk and $\sigma_{jk}\ne0$ let $z_*$ be a nearest point of $F_{jk}$, so that $|w-z_*|\le2|w-z|$ for $w\in F_{jk}$.
Hence the potential of $\sigma_{jk}$ is at most $k+\log2$ everywhere on the disk.
Put $\tau=\sum_{j,k}2^{-j-k}\sigma_{jk}$.
It is a finite measure whose potential is bounded by $\sum2^{-j-k}(k+\log2)$, so $\tau$ has finite energy.

We repeat the proof of Theorem~\ref{th:F} with $\tau$, normalized to total mass one, in place of area.
Two facts are needed.
First, $\tau$ has no atoms, so finite sets have $\tau$-measure zero.
Second, a set $E$ of $\tau$-measure at least $b>0$ has capacity bounded below in terms of $b$.
Indeed, choose a compact $E'\subset E$ with $\tau(E')\ge b/2$ and let $\nu$ be the normalized restriction of $\tau$ to $E'$.
Since the kernel is nonnegative, $\nu$ has energy at most $4I(\tau)/b^2$, where $I(\tau)$ is the energy of $\tau$.
So $\operatorname{cap}E'\ge2\exp(-4I(\tau)/b^2)$.
Thus Lemma~\ref{le:cap}(c) holds for sets of $\tau$-measure at least $b$, with a constant depending on $b$ and $\tau$.
The conclusion of Theorem~\ref{th:F2} in capacity implies the same conclusion for $\tau$, by the second fact.
In Step 1 take $\beta=b^2/2$ and apply the Cauchy--Schwarz inequality for $\tau$, of total mass one.
This gives $p^2b^2\le p+p(p-1)\beta$ and hence $p\le2/b^2$.
Every other step is unchanged.
We obtain $s$ and indices with $\tau(X_\nu)\to0$, where $X_\nu$ is the bad set in the statement.
Then $\sigma_{jk}(X_\nu)\to0$ for all $j,k$.
Since $\sigma_j(X_\nu)\le\sigma_{jk}(X_\nu)+\sigma_j(\{p_j>k\})$ and the last term tends to zero as $k\to\infty$, we get $\sigma_j(X_\nu)\to0$.
The passage to normalized full contact is as in Step 4 of the proof of Theorem~\ref{th:F}.
\end{proof}

\begin{remark}\label{k:re-packing}
Exponentially small values of polynomials of norm one can occur on pairwise disjoint compact sets of uniformly positive capacity.
So the overlap argument of Step 1 does not transfer from area to capacity.
Fix $0<d<1/4$ and $A>1$, put $d_m=d(1+1/m)$, and for large $m$ let
\[
K_m=\bigcup_{\omega^m=1}\{|z-d_m\omega|\le e^{-Am}\},\qquad V_m=\frac{z^m-d_m^m}{1+d_m^m}.
\]
The sets $K_m$ are pairwise disjoint for large $m$, because the gaps $d_m-d_{m+1}=d/(m(m+1))$ exceed $2e^{-Am}$, and within one $K_m$ the disks are disjoint.
We have $\|V_m\|=1$, and the derivative bound gives $\sup_{K_m}|V_m|\le me^{-Am}$.
Place mass $1/m$ uniformly on each boundary circle of $K_m$.
For the kernel $\log(2/|z-w|)$ the self terms contribute $A+(\log2)/m$.
By the mean value property the mutual terms equal the kernel at the centers, and $\prod_{\omega\ne1}|1-\omega|=m$ gives their total
\[
\frac1{m^2}\sum_{\omega\ne\omega'}\log\frac2{d_m|\omega-\omega'|}=\Bigl(1-\frac1m\Bigr)\log\frac2{d_m}-\frac{\log m}m.
\]
The energies are bounded, so the capacities of the $K_m$ are bounded below.
This example tests the overlap inference only.
It makes no claim that these polynomials occur in one Pad\'e table.
\end{remark}

For capacity, a single fixed error threshold already suffices.
The next proposition upgrades it to a geometric threshold on a smaller disk about zero, along the same indices.

\begin{proposition}\label{k:pr-cutoff}
Let $f$ be analytic at zero and let $S$ be an infinite set of indices.
Suppose that for some closed disk $|z|\le s_1$ inside the disk of analyticity of $f$ at zero and some $\epsilon_0>0$, the capacity of $E_n(s_1,\epsilon_0)$ tends to zero as $n\to\infty$ in $S$.
Then for every $p>0$ there is $s>0$ such that the capacity of $E_n(s,e^{-pn})$ tends to zero as $n\to\infty$ in $S$.
\end{proposition}

With $p=1$ the capacity of $B_n(s)$ tends to zero along $S$.
So the ordinary and moving-threshold formulations of Problem~\ref{op:capdisk} in Section~\ref{se:open} below have the same answer, and both reduce to one disk, one subsequence and one fixed threshold.
The disks are centered at the expansion point, since translating them would change the diagonal under study.

\begin{proof}
By the normalization we may assume that $f$ is analytic on a neighborhood of $|z|\le1$ and that $s_1<1$.
Let $R_n=P/Q$ be reduced, with coefficient norm $\|Q\|_1=1$, and let $d_Q=\deg Q$.
By Lemma~\ref{le:reduced}(b), $Qf-P$ vanishes to order at least $n+1+d_Q$, and $P$ is the Taylor polynomial of degree $n$ of $Qf$.
As in Lemma~\ref{k:le-cross}(1), $|Qf-P|\le(n+2)\|f\|\,|z|^{n+1+d_Q}$ on $|z|\le1$.

\emph{A good circle.}
Let $0<u\le1/8$.
We claim that some $\rho\in[u,2u]$ satisfies $\min_{|z|=\rho}|Q|\ge(ue^{-5})^{d_Q}$.
Write $Q=c\prod(z-w)$, so $|c|\prod(1+|w|)\ge\|Q\|_1=1$ and $\log|Q(z)|\ge-\sum_w\log((1+|w|)/|\rho-|w||)$ on $|z|=\rho$.
For $|w|\le4u$ the average over $\rho\in[u,2u]$ of the summand is at most $\log2+\log(1/u)+\int_{-1/2}^{1/2}\log(1/|x|)\,dx\le\log(1/u)+5$.
For $|w|>4u$ the summand is at most $\log(2(1+|w|)/|w|)\le\log(1/u)$.
Since there are $d_Q$ roots, some $\rho$ gives the claim.
On that circle
\[
|f-R_n|\le(n+2)\|f\|(2u)^{n+1+d_Q}(ue^{-5})^{-d_Q}\le(n+2)\|f\|(2u)^{n+1}(2e^5)^n .
\]
Fix $u$ with $2u\le s_1$ and $4e^5u<e^{-4p}$.
Then the error is at most $e^{-4pn}$ on the circle $|z|=\rho$ for all large $n$.

\emph{A potential comparison.}
Write $e_n=f-R_n$ and fix $M>\max(\epsilon_0,1)$.
Let $E$ be the set of $|z|\le\rho$ where $R_n$ has a pole or $|e_n|\ge M$.
It is compact, contained in $E_n(s_1,\epsilon_0)$, and disjoint from the circle $|z|=\rho$ for large $n$.
If $E$ is empty, $e_n$ is analytic on $|z|\le\rho$, and the maximum principle gives $|e_n|\le e^{-4pn}$ on $|z|\le u$.
Otherwise $E$ contains a nonempty open set, by the open mapping theorem, so $\capa E>0$.
Use the kernel $\log(2/|z-w|)$, nonnegative on the disk.
Let $U_E$ be the potential of the equilibrium measure of $E$ and $I_E=\log(2/\capa E)$.
By Frostman's theorem, $U_E\le I_E$ everywhere and $U_E=I_E$ on $E$ outside a polar set.
On $\Omega=\{|z|<\rho\}\setminus E$ the function
\[
\log|e_n|+4pn-(4pn+\log M)\,U_E/I_E
\]
is subharmonic and bounded above.
Its upper limits are at most zero on the circle, since $U_E\ge0$, and at every point of $\partial E$ outside a polar set, since $U_E$ is lower semicontinuous.
By the extended maximum principle it is at most zero on $\Omega$.

Let $F$ be the set of $|z|\le u$ where $R_n$ has a pole or $|e_n|\ge e^{-pn}$.
At points of $F\setminus E$ the inequality just proved gives $U_E/I_E\ge3pn/(4pn+\log M)\ge1/2$ for large $n$.
On $F\cap E$ we have $U_E=I_E$ outside a polar set.
If $\capa F>0$, its equilibrium measure $\mu_F$ charges no polar set, so $\int U_E\,d\mu_F\ge I_E/2$.
By reciprocity and Frostman's bound $U_F\le\log(2/\capa F)$,
\[
\tfrac12\log\frac2{\capa E}\le\int U_E\,d\mu_F=\int U_F\,d\mu_E\le\log\frac2{\capa F}.
\]
Hence $\capa F\le(2\capa E)^{1/2}$, which tends to zero along $S$.
So the proposition holds with $s=u$, and undoing the normalization multiplies capacities by a fixed factor.
\end{proof}

\subsection{Pointwise selection near the origin}\label{k:su-G}

We now let each point choose its own subsequence.
Write $R_n=[n/n]_f$, and use the chordal metric $\chi$ and Lemma~\ref{le:chordal}.

\begin{theorem}\label{th:G}
Let $f$ be meromorphic on a neighborhood of $|z|\le R$ and regular at zero.
\begin{enumerate}
\item[(a)] There are infinitely many $n$ such that
\begin{equation}\label{k:eq-G44}
\sup_{|z|\le R/44}\ \min_{j\in\{n,n+1\}}\chi\bigl(f(z),R_j(z)\bigr)\le(19/20)^n.
\end{equation}
\item[(b)] For every $p\ge1$ there are infinitely many $n$ such that
\begin{equation}\label{k:eq-G}
\sup_{|z|\le Re^{-100p}}\ \min_{j\in\{n,n+1\}}\chi\bigl(f(z),R_j(z)\bigr)\le e^{-pn}.
\end{equation}
\item[(c)] For every compact set $K$ of regular points of $f$ in $|z|\le R/44$, respectively in $|z|\le Re^{-100p}$, there are infinitely many $n$ with $\sup_K\min_{j\in\{n,n+1\}}|f-R_j|\le(19/20)^n$, respectively $\le e^{-pn}$.
\end{enumerate}
In particular, if $f$ is meromorphic in $\DD$ and regular at zero, every point of $|z|<1/44$ has its own subsequence of entries with normalized full contact converging to $f$ there, chordally at poles of $f$.
\end{theorem}

The pairs here use the homogeneous indexing.
A point may choose a different member of each pair.
Part (a) gives the largest disk, at a fixed geometric rate.
Part (b) lets the rate grow as the disk shrinks, which Theorem~\ref{th:G1} below needs.

\begin{proof}
We first prove (b).
Replace $f(z)$ by $f(Re^{-100p}z)$.
The tested disk becomes $|z|\le1$, and $f$ is meromorphic on a neighborhood of $|z|\le L$ with $L=e^{100p}$.
If $f$ is rational, then $R_j=f$ for large $j$ by Lemma~\ref{le:reduced}(b), and there is nothing to prove.
Assume $f$ is not rational.
Choose $L'>L$ such that $f$ is meromorphic on a neighborhood of $|z|\le L'$ with no poles on $|z|=L'$.
Let $b$ be the polynomial whose zeros are the poles of $f$ in $|z|<L'$, with multiplicity, and with $b(0)=1$.
Then $a=bf$ is analytic on $|z|\le L'$ and has no common zero with $b$ there.
Take unit representatives $(P_i,Q_i)$ on the unit disk and put $E_i=aQ_i-bP_i=b(Q_if-P_i)$.
Then $E_i=O(z^{2i+1})$, and $E_i\ne0$ since $f$ is not rational.

\emph{Step 1. Growth of $E_i$.}
For $i\ge\deg b$ the polynomial $bP_i$ has degree at most $i+\deg b\le2i$.
So $bP_i$ is the Taylor polynomial of degree $i+\deg b$ of $aQ_i$.
Since $\|Q_i\|_L\le L^i$, Cauchy's estimates give $\|E_i\|_L\le(i+\deg b+2)L^i\|a\|_L\le e^{101pi}$ for large $i$.
The function $E_i/z^{2i+1}$ is analytic on $|z|\le L$.
On $|z|=1$ it has the same modulus as $E_i$, so the two have equal norms on the unit disk.
The maximum principle on $|z|\le L$ gives
\begin{equation}\label{k:eq-Ei}
0<\|E_i\|=\|E_i/z^{2i+1}\|\le e^{101pi}L^{-2i-1}\le e^{-99pi}.
\end{equation}
For large $N$ put $T=\sup_{i\ge N}\|E_i\|^{1/i}$.
Then $0<T\le e^{-99p}$.

\emph{Step 2. Failure gives small consecutive constants.}
Suppose~\eqref{k:eq-G} fails for every $n\ge N$.
Fix $n\ge N$.
There is $z$ with $|z|\le1$ at which $\chi(f,R_j)>e^{-pn}$ for $j=n$ and $j=n+1$.
At $z=0$ both errors vanish, since the reduced pair has contact at least $j+1$ and value one in the denominator.
So $z\ne0$.
Let $C_0=1/\min_{|z|\le1}|(a,b)|$.
If $(P_j,Q_j)(z)\ne(0,0)$, the formula for $\chi$ gives $\chi(f,R_j)=|E_j(z)|/(|(a,b)(z)||(P_j,Q_j)(z)|)$.
In every case
\[
|(P_j,Q_j)(z)|\le C_0e^{pn}|E_j(z)|,\qquad j=n,n+1.
\]
Since $W_{n,n+1}$ is a constant,
\[
|z|^{2n+1}|W_{n,n+1}|=|(Q_nP_{n+1}-P_nQ_{n+1})(z)|\le|(P_n,Q_n)(z)|\,|(P_{n+1},Q_{n+1})(z)|.
\]
By~\eqref{k:eq-Ei}, $|E_j(z)|\le|z|^{2j+1}T^j$.
Dividing by $|z|^{2n+1}$ and using $|z|\le1$ we obtain
\begin{equation}\label{k:eq-G3}
|W_{n,n+1}|\le C_0^2e^{2pn}T^{2n+1}\qquad(n\ge N).
\end{equation}

\emph{Step 3. Bisection.}
Let $n\ge N$ and bisect $[n,2n]$ as in the proof of Theorem~\ref{th:F2}, now with polynomials of degree at most $2n$.
At a node of length $h\ge2$ the loss factor is $2e^{h(1+\log(12n/h))}$.
At depth $d$ the length is at most $2n/2^d$, and $x(1+\log(12n/x))$ increases on $(0,12n]$.
So the total logarithmic loss is at most $\sum_d\bigl(\log2+2n2^{-d}(1+\log6+d\log2)\bigr)<25n$ for large $n$.
Each leaf $[l,l+1]$ has $n\le l<2n$ and, by~\eqref{k:eq-G3}, $|W_{l,l+1}|\le C_0^2e^{4pn}T^{2n}$.
Hence $\|W_{n,2n}\|\le C_0^2e^{25n+4pn}T^{2n}\le e^{30pn}T^{2n}$ for large $n$.

\emph{Step 4. A good circle and three circles.}
There is $u\in[1,2]$ with $\min_{|z|=u}|Q_{2n}|\ge e^{-8n}$.
To see this, average $\log\bigl((1+|v|)/|u-|v||\bigr)$ over $u\in[1,2]$ for each root $v$ of $Q_{2n}$, as in Step 2 of the proof of Theorem~\ref{th:F2}.
For $|v|\le4$ the average is at most $\log5+1+\log2<4$.
For $|v|>4$ the summand is at most $\log(5/2)<4$.
There are at most $2n$ roots.
By Hadamard's three circles theorem on $|z|\le L$, with $\theta=(\log2)/(100p)$ and $\|E_{2n}\|_L\le e^{202pn}$,
\[
\|E_{2n}\|_2\le\|E_{2n}\|^{1-\theta}\|E_{2n}\|_L^{\theta}\le T^{2n(1-\theta)}e^{202pn\theta}\le e^{3pn}T^{1.98n},
\]
since $\theta<1/100$ and $T<1$.

\emph{Step 5. Contradiction.}
Expanding as in~\eqref{k:eq-EQ} gives $Q_{2n}E_n=Q_nE_{2n}+bz^{2n+1}W_{n,2n}$.
On $|z|=u\le2$ we have $|Q_n|\le2^n$ and $|W_{n,2n}|\le2^n\|W_{n,2n}\|$, since a polynomial of degree at most $n$ grows by at most $2^n$ from the unit disk to radius two.
So
\[
\|E_n\|\le\max_{|z|=u}|E_n|\le e^{8n}\bigl(2^ne^{3pn}T^{1.98n}+\|b\|_22^{3n+1}e^{30pn}T^{2n}\bigr)\le e^{45pn}T^{1.98n}
\]
for large $n$, because $8+\log2+3p<45p$ and $8+3\log2+30p<45p$.
All thresholds for large $n$ depend only on $p$, $a$ and $b$, so we may take $N$ beyond them.
Taking $n$-th roots and the supremum over $n\ge N$ gives $T\le e^{45p}T^{1.98}$.
Hence $1\le e^{45p}T^{0.98}\le e^{(45-0.98\cdot99)p}<1$, a contradiction.
This proves~\eqref{k:eq-G}.

For the absolute version on $K$, let $M=\max_K|f|$.
Suppose $|f-R_j|>e^{-pn}$ at a point of $K$ for $j=n,n+1$, where a pole of $R_j$ counts as infinite error.
By Lemma~\ref{le:chordal}(c), $\chi(f,R_j)>c_Me^{-pn}$ there.
The proof above goes through with $C_0$ replaced by $C_0/c_M$.

The same argument proves more when the remainders decay faster than every geometric rate.
Suppose that $f$ is meromorphic on a neighborhood of $|z|\le L_1$ for some $L_1>4$, and that, with $a$, $b$ and $E_i$ as above for the tested disk $|z|\le1$, the numbers $T_N=\sup_{i\ge N}\|E_i\|^{1/i}$ tend to zero.
We claim that~\eqref{k:eq-G} with $R=e^{100p}$, that is on $|z|\le1$, holds for infinitely many $n$, for every $p\ge1$.
Indeed, Steps~2 and~3 use only $T<1$, and give $\|W_{n,2n}\|\le C_0^2e^{(25+4p)n}T_N^{2n}$ for $n\ge N$ if~\eqref{k:eq-G} fails for all $n\ge N$.
In Step~4 apply the three circles theorem on $|z|\le L_1$ with $\theta=\log2/\log L_1<1/2$, together with $\|E_{2n}\|_{L_1}\le C_1^n$ from Step~1.
This gives $\|E_{2n}\|_2\le C_1^nT_N^{2n(1-\theta)}$.
Step~5 then gives $\|E_n\|\le C_2^nT_N^{2n(1-\theta)}$ for all $n\ge N$, with $C_2$ independent of $N$, hence $T_N\le C_2T_N^{2(1-\theta)}$.
Since $2(1-\theta)>1$ and $T_N>0$, this fails for large $N$.

\medskip
\emph{Proof of (a).}
Replace $f(z)$ by $f(Rz/36)$.
Then $f$ is meromorphic on a neighborhood of $|z|\le36$, and the disk of~\eqref{k:eq-G44} becomes $|z|\le9/11$.
Assume that $f$ is not rational.
Choose $L'>36$ such that $f$ is meromorphic on a neighborhood of $|z|\le L'$ with no poles on $|z|=L'$, let $b$ be the polynomial with $b(0)=1$ whose zeros are the poles of $f$ in $|z|<L'$, and put $a=bf$.
Take unit representatives $(P_i,Q_i)$.
The functions $bH_i=(aQ_i-bP_i)/z^{2i+1}$ are analytic on $|z|\le L'$ and not identically zero.
As in Step~1, for $i\ge\deg b$,
\begin{equation}\label{k:eq-Ga}
\|bH_i\|_{36}\le(i+\deg b+2)\,\|a\|_{36}\,36^{-i-1}.
\end{equation}
Multiplying~\eqref{k:eq-HW} by $b$ gives, for $i<j$,
\begin{equation}\label{k:eq-Gb}
bW_{ij}=bH_iQ_j-z^{2(j-i)}bH_jQ_i .
\end{equation}
Put $\rho=36^{-2/5}$, so that $\rho<1/4$, and
\[
T=\limsup_{i\to\infty}\|bH_i\|_\rho^{1/i},\qquad d=\limsup_{i\to\infty}|W_{i,i+1}|^{1/i}.
\]
By~\eqref{k:eq-Ga} and the maximum principle, $T\le1/36$.

\emph{Step A. We have $T\le48d$.}
This is clear if $d\ge1/1152$.
Otherwise fix $q$ with $d<q<1/1152$, so that $|W_{v,v+1}|\le q^v$ for all large $v$.
Let $m=\lceil7n/5\rceil$.
We first show that $\limsup_n\|W_{n,m}\|^{1/n}\le12q$.
For $i<l<j$ in $[n,m]$, identity~\eqref{k:eq-three} and $\|Q_i\|=\|Q_j\|=1$ give $\|W_{ij}Q_l\|\le\|W_{il}\|+\|W_{lj}\|$.
Lemma~\ref{k:le-poly}(1) with $U=Q_l$, of degree at most $m$, and $V=W_{ij}$, of degree less than $h=j-i$, gives
\[
\|W_{ij}\|\le2\Bigl(\frac{2e(m+h)}h\Bigr)^h\max\bigl(\|W_{il}\|,\|W_{lj}\|\bigr).
\]
Split $[n,m]$ at $l=n+\lfloor(m-n)/3\rfloor$, split each of the two children in the same way, and then bisect every interval at an integer midpoint until the intervals have length one.
Following the larger child at every node, $\|W_{n,m}\|$ is at most the product of the factors along some path from the root to a leaf $[v,v+1]$, times $|W_{v,v+1}|$.
In units of $n/45$, and up to $O(1)$, the lengths at the first three levels of the path are $18$, $6i$ and $2ij$, where $i=2$ if the path enters the longer child at the root and $i=1$ otherwise, and $j$ records the second level in the same way.
The first two moves advance the left end by $\ell n/45-O(1)$ with $\ell=6(i-1)+2i(j-1)$.
So the leaf contributes at most $q^v\le q^nq^{\ell n/45-O(1)}$.
Put $D(y)=2e(7/5+y)/y$.
A node of length $yn+O(1)$ costs $yn\log D(y)+O(\log n)$ in the logarithm, since $m+h\le(7/5+y)n+O(1)$.
Below a node of length $yn$ the bisection has lengths $yn2^{-b'}+O(1)$ at depth $b'$, so it costs at most
\[
\sum_{b'\ge0}\frac{yn}{2^{b'}}\log\bigl(2^{b'}D(y)\bigr)+O(\log^2n)=2yn\log\bigl(2D(y)\bigr)+O(\log^2n),
\]
by $\sum_{b'}2^{-b'}=\sum_{b'}b'2^{-b'}=2$.
The rounding to integers changes each term by $O(\log n)$, over $O(\log n)$ levels.
Write $D_c=D(c/45)=2e(63+c)/c$.
The total cost along the path is therefore at most $\exp(O(\log^2n))$ times $\bigl(D_{18}^{18}D_{6i}^{6i}(2D_{2ij})^{4ij}\bigr)^{n/45}$.
With $e<68/25$, clearing denominators verifies
\[
D_{18}^{18}D_{6i}^{6i}(2D_{2ij})^{4ij}<12^{45}\cdot1152^{6(i-1)+2i(j-1)}\qquad(i,j\in\{1,2\}).
\]
Since $q<1/1152$, every path gives at most $\exp(O(\log^2n))(12q)^n$, which proves the bound for $\|W_{n,m}\|$.

Now~\eqref{k:eq-Gb} with $(i,j)=(n,m)$ gives $\|bH_nQ_m\|\le\|b\|\|W_{n,m}\|+\|bH_m\|$.
Lemma~\ref{k:le-poly}(4) with $U=Q_m$ and $v=\rho$ gives $\|bH_n\|_\rho\le(2/(1-\rho))^m\|bH_nQ_m\|$.
Since $\rho<1/4$ and $(8/3)^7<4^5$, the $n$-th root of $(2/(1-\rho))^m$ has upper limit less than $4$.
By the three circles theorem on the radii $\rho<1<36$, with exponent $\log(1/\rho)/\log(36/\rho)=2/7$, and by~\eqref{k:eq-Ga}, $\limsup\|bH_m\|^{1/n}\le(T^{5/7}36^{-2/7})^{7/5}=\rho T$.
Hence $T\le4\max(12q,\rho T)$.
As $4\rho<1$, this gives $T\le48q$, and letting $q$ decrease to $d$ proves Step~A.

\emph{Step B. A bound along subsequences.}
Let $S$ be an infinite set of indices with $d_S=\liminf_{n\in S}|W_{n,n+1}|^{1/n}>0$.
We claim that
\begin{equation}\label{k:eq-Gc}
\limsup_{n\in S}\ \sup_{|z|\le9/11}\Bigl(\frac{|z|^{2n+3}|bH_n(z)\,bH_{n+1}(z)|}{|W_{n,n+1}|}\Bigr)^{1/n}\le\frac{108}{121}\cdot\frac d{d_S}.
\end{equation}
By the three circles theorem on the radii $\rho<9/11<36$, $\limsup\|bH_i\|_{9/11}^{1/i}\le T^{1-\lambda}36^{-\lambda}$ with $\lambda=\log(9/(11\rho))/\log(36/\rho)$.
Since $(9/11)^2<36\rho$, we have $\lambda<1/2$.
So the upper limit in~\eqref{k:eq-Gc} is at most $(9/11)^2T^{2-2\lambda}36^{-2\lambda}/d_S\le(81/121)\,T/(36d_S)$, using $T\le1/36$.
Step~A gives~\eqref{k:eq-Gc}, since $81\cdot48/(121\cdot36)=108/121$.

\emph{Step C. Conclusion.}
Suppose first $T>0$.
Then $d>0$ by Step~A, and we choose $S$ with $|W_{n,n+1}|^{1/n}\to d$ along $S$.
Let $0<|z|\le9/11$ and suppose $\chi(f,R_j)>\eta$ at $z$ for $j=n,n+1$.
As in Step~2, $|(P_j,Q_j)(z)|\le C_0\eta^{-1}|z|^{2j+1}|bH_j(z)|$ with $C_0=1/\min_{|z|\le9/11}|(a,b)|$, and $|z|^{2n+1}|W_{n,n+1}|\le|(P_n,Q_n)(z)||(P_{n+1},Q_{n+1})(z)|$.
Hence $\eta^2\le C_0^2|z|^{2n+3}|bH_n(z)bH_{n+1}(z)|/|W_{n,n+1}|$.
Both errors vanish at $z=0$.
By~\eqref{k:eq-Gc} with $d_S=d$, the $n$-th root of the supremum in~\eqref{k:eq-G44} has upper limit at most $(108/121)^{1/2}<19/20$ along $S$.

Suppose next $T=0$.
By the three circles theorem and~\eqref{k:eq-Ga}, $\|bH_i\|_{9/11}^{1/i}\to0$.
Replace $f(z)$ by $f(9z/11)$, so that $f$ is meromorphic on a neighborhood of $|z|\le44$.
Unit representatives for the new disk differ from the old ones by factors between $1$ and $(11/9)^i$, and $E_i=z^{2i+1}bH_i$.
So the numbers $T_N$ defined above for the new unit disk tend to zero, and the claim proved after part (b), with $L_1=44$, gives~\eqref{k:eq-G} on $|z|\le1$ for every $p$.
With $e^{-p}\le19/20$ this proves~\eqref{k:eq-G44}.

\medskip
In both cases the rate obtained is strictly less than $19/20$, or arbitrarily small.
So the absolute version of (c) for the disk $|z|\le R/44$ follows from Lemma~\ref{le:chordal}(c) as for (b).
For the last assertion take $R<1$ with $|z|<R/44$.
Choose disjoint pairs satisfying~\eqref{k:eq-G44} and take from each pair the member with the smaller chordal error at $z$.
At a regular point Lemma~\ref{le:chordal}(b) turns chordal into absolute convergence.
Lemma~\ref{le:reduced}(b) passes to entries with normalized full contact.
\end{proof}

The proof of Theorem~\ref{th:G}(a) also produces two fixed subsequences that work on a dense open part of the disk of radius $1/44$.
We say that $f$, analytic at zero, has \emph{zero rate} if, for homogeneous solutions with $\|Q_i\|=1$, $\|Q_if-P_i\|_r^{1/i}\to0$ for some $r>0$ less than the radius of analyticity at zero.
Changing the radius on which $Q_i$ is normalized multiplies $Q_i$ by at most an exponential factor in $i$.
By the three circles theorem applied to $b(Q_if-P_i)$, with the growth bound of Step~1 in the proof of Theorem~\ref{th:G}, the property then holds for every such $r$, and for $f$ meromorphic in a disk it holds for $b(Q_if-P_i)$ on every smaller closed disk.
In the proof of Theorem~\ref{th:G}(a), $T=0$ exactly when $f$ has zero rate.

\begin{theorem}\label{th:Gopen}
Let $f$ be meromorphic in $\DD$ and regular at zero, and let $\Omega$ be the set of regular points of $f$ in $|z|<1/44$.
There are open sets $U,V\subset\Omega$ with $U\cup V$ dense in $\Omega$ and strictly increasing indices $n_\nu$ such that $[n_\nu/n_\nu]_f\to f$ in area on every compact subset of $U$ and $[n_\nu+1/n_\nu+1]_f\to f$ uniformly on every compact subset of $V$.
If $f$ has zero rate, the full diagonal converges to $f$ in capacity on every compact subset of $\DD$.
\end{theorem}

So every point of $U\cup V$ has a neighborhood and one subsequence that converges there, in area or uniformly.
The two subsequences are fixed in advance.
The proof does not decide the common boundary of the two open sets.

\begin{proof}
\emph{Zero rate.}
This case includes rational $f$.
Fix $0<u<u'<1$ with no pole of $f$ on $|z|=u'$, let $b$ be the polynomial with $b(0)=1$ whose zeros are the poles of $f$ in $|z|<u'$, and put $a=bf$.
Take unit representatives.
For $i\ge\deg b$ the polynomial $bP_i$ is the Taylor polynomial of degree $i+\deg b$ of $aQ_i$, so $\|aQ_i-bP_i\|_{u'}\le(i+\deg b+2)\|a\|_{u'}$ by Cauchy's estimates.
Zero rate and the three circles theorem give $\epsilon_i^{1/i}\to0$ for $\epsilon_i=\|aQ_i-bP_i\|_u$.
For $\epsilon>0$ the set of $|z|\le u$ where $f$ or $[i/i]_f$ has a pole or $|[i/i]_f-f|\ge\epsilon$ lies in $\{|z|\le u:\ |bQ_i(z)|\le\epsilon_i/\epsilon\}$.
By Lemma~\ref{k:le-poly}(1), $\|bQ_i\|\ge2^{-\deg b-i}\|b\|$.
Lemma~\ref{le:cap}(c) shows that the capacity of this set tends to zero.
As $u$ is arbitrary, the full diagonal converges in capacity on every compact subset of $\DD$, hence in area by Lemma~\ref{le:cap}(a).
Take $U=\Omega$, $V=\emptyset$ and $n_\nu=\nu$.

\emph{Two functions independent of all normalizations.}
Suppose now that $f$ does not have zero rate, so that $f$ is not rational.
Fix homogeneous solutions $(P_i,Q_i)$ of $f$.
For an index $n$ with $\Delta_n=Q_nP_{n+1}-P_nQ_{n+1}\ne0$, which is a constant multiple of $z^{2n+1}$ by Lemma~\ref{k:le-cross}(2), put
\[
\gamma_n=\frac{(fQ_{n+1}-P_{n+1})Q_n}{\Delta_n},\qquad j_n=\frac{(fQ_n-P_n)(fQ_{n+1}-P_{n+1})}{\Delta_n}.
\]
These functions do not change when the solutions are multiplied by constants, and for $f(cz)$ they are $\gamma_n(cz)$ and $j_n(cz)$.
They are analytic at every regular point of $f$, including $0$ by the orders of contact, and $\gamma_n\ne0$ since $f$ is not rational.
Expanding gives
\begin{equation}\label{k:eq-gamma}
(f-R_n)\gamma_n=j_n,\qquad(f-R_{n+1})(1+\gamma_n)=j_n .
\end{equation}

\emph{One subsequence for all dilations.}
For $\tau\in[\tau_0,1)$, with $\tau_0=999/1000$, apply the proof of Theorem~\ref{th:G}(a) with $R=\tau$, in the variable $\zeta=36z/\tau$.
Write $T(\tau)$, $d(\tau)$, $b_\tau$ and $W^\tau_{n,n+1}$ for the quantities of that proof.
Since $f$ does not have zero rate, $T(\tau)>0$, so $d(\tau)>0$ by Step~A.
In the variable $\zeta$, with the unit representatives of that proof,
\[
b_\tau^2j_n=\frac{\zeta^{2n+3}(b_\tau H_n)(b_\tau H_{n+1})}{W^\tau_{n,n+1}},\qquad b_\tau\gamma_n=\frac{\zeta^2(b_\tau H_{n+1})Q_n}{W^\tau_{n,n+1}} .
\]
Put $M_i(\tau)=\|Q_i\|_{\tau/36}$ and write $\Delta_n=c_nz^{2n+1}$.
For $\tau$ the unit representatives are $Q_i(\tau\zeta/36)/M_i(\tau)$, so
\[
W^\tau_{n,n+1}=\frac{c_n(\tau/36)^{2n+1}}{M_n(\tau)M_{n+1}(\tau)} .
\]
For $\tau_0\le\tau<1$ we have $M_i(\tau_0)\le M_i(\tau)\le(\tau/\tau_0)^iM_i(\tau_0)$.
Hence $1\le|W^\tau_{n,n+1}/W^{\tau_0}_{n,n+1}|\le\tau_0^{-2n-1}$.
Consequently $d(\tau)\le\tau_0^{-2}d(\tau_0)$.
Choose an infinite set $S$ with $|W^{\tau_0}_{n,n+1}|^{1/n}\to d(\tau_0)$ along $S$.
Then $\liminf_{n\in S}|W^\tau_{n,n+1}|^{1/n}\ge d(\tau_0)\ge\tau_0^2d(\tau)$ for every $\tau\in[\tau_0,1)$.
By~\eqref{k:eq-Gc}, $\limsup_{n\in S}\sup_{|z|\le\tau/44}|b_\tau^2j_n|^{1/n}\le(108/121)\tau_0^{-2}<9/10$.
By~\eqref{k:eq-Ga}, $\sup_{|z|\le\tau/44}n^{-1}\log|b_\tau\gamma_n|$ is bounded for large $n\in S$.
Let $K\subset\Omega$ be compact, and take $\tau\in[\tau_0,1)$ with $K\subset\{|z|\le\tau/44\}$.
Since $b_\tau$ has no zero on $K$, for large $n\in S$,
\begin{equation}\label{k:eq-jn}
\sup_K|j_n|\le(9/10)^n,\qquad\sup_Ku_n\le C_K,\qquad u_n=\tfrac1n\log|\gamma_n| .
\end{equation}

\emph{Extraction.}
The functions $u_n$ are subharmonic on the connected open set $\Omega$ and, by~\eqref{k:eq-jn}, locally uniformly bounded above along $S$.
By the compactness theorem for such sequences~\cite[Theorem~4.1.9(a)]{Hormander}, after passing to a subsequence of $S$ either $u_n\to-\infty$ uniformly on compact subsets of $\Omega$, or $u_n\to u$ in $L^1_{\mathrm{loc}}(\Omega)$ for a subharmonic function $u$.
In the first case $\gamma_n\to0$ locally uniformly, and~\eqref{k:eq-gamma} and~\eqref{k:eq-jn} give $R_{n+1}\to f$ uniformly on compact subsets of $\Omega$.
Take $V=\Omega$ and $U=\emptyset$.
In the second case put
\[
V=\{z\in\Omega:\ u(z)<-1/40\},\qquad U=\operatorname{int}\{z\in\Omega:\ u(z)\ge-1/40\}.
\]
Both are open, since $u$ is upper semicontinuous.
The complement of $U\cup V$ in $\Omega$ is the boundary of the relatively closed set $\{u\ge-1/40\}$, which has empty interior.
So $U\cup V$ is dense in $\Omega$.

Let $K\subset V$ be compact.
Choose $\delta>0$ such that the closed $2\delta$-neighborhood $K_{2\delta}$ of $K$ lies in $V$.
Then $\max_{K_{2\delta}}u=-1/40-\eta$ for some $\eta>0$.
For $z\in K$ the submean inequality gives
\[
u_n(z)\le\frac1{\pi\delta^2}\int_{|w-z|<\delta}u_n\,dA\le-\frac1{40}-\eta+\frac1{\pi\delta^2}\int_{K_{2\delta}}|u_n-u|\,dA .
\]
So $\sup_Ku_n\le-1/40$ for large $n$, and $|\gamma_n|\le e^{-n/40}$ on $K$.
By~\eqref{k:eq-gamma} and~\eqref{k:eq-jn}, $R_{n+1}$ has no pole on $K$ for large $n$ and $R_{n+1}\to f$ uniformly on $K$.

Let $K\subset U$ be compact.
Since $u\ge-1/40$ on $U$, the area of $\{z\in K:\ u_n(z)<-1/20\}$ is at most $40\int_K|u_n-u|\,dA$, which tends to zero.
Off this set $|\gamma_n|\ge e^{-n/20}$, and~\eqref{k:eq-gamma} and~\eqref{k:eq-jn} give $|f-R_n|\le((9/10)e^{1/20})^n$, which tends to zero.
The poles of $R_n$ on $K$ are zeros of $\gamma_n$ and lie in the small set.
So $R_n\to f$ in area on $K$.
\end{proof}

The next theorem gives convergence in capacity on the whole disk under a condition on the Hankel matrices of the Taylor coefficients.
Let $f(z)=\sum_kc_kz^k$ near zero and $\mathcal H_n=(c_{1+i+k})_{0\le i,k<n}$, the Hankel matrix of order $n$ of the functional of Lemma~\ref{le:hankel} at shift one.
We write $\|\cdot\|_{\mathrm{op}}$ for the Euclidean operator norm.

\begin{theorem}\label{th:hankel}
Let $f$ be meromorphic in $\DD$ and regular at zero.
Suppose that for an infinite set $\mathcal N$ of indices the matrices $\mathcal H_n$ are invertible and
\[
\limsup_{\mathcal N\ni n\to\infty}\|\mathcal H_n^{-1}\|_{\mathrm{op}}^{1/n}\le1 .
\]
Then $[n/n]_f\to f$ in capacity on every compact subset of $\DD$ as $n\to\infty$ in $\mathcal N$.
For every $0<r<1$,
\begin{equation}\label{k:eq-hpair}
\limsup_{\mathcal N\ni n\to\infty}\Bigl(\sup_{|z|\le r}\ \min_{j\in\{n-1,n\}}\chi\bigl(f(z),R_j(z)\bigr)\Bigr)^{1/n}\le r .
\end{equation}
In particular every regular point of $\DD$ has its own subsequence converging to $f$ there.
\end{theorem}

Solving the Hankel system and passing from few denominator zeros to capacity are standard steps.
The new points are a comparison that clears the poles while keeping the original matrices, and a second solution, at index $n-1$, built from the same inverse.

\begin{proof}
Let $\Lambda(x^k)=c_{k+1}$ and fix $n\in\mathcal N$.
By Lemma~\ref{le:hankel}(a) the normalized pair $(P_n,Q_n)$ exists, with $Q_n(z)=z^nq_n(1/z)$ for the monic polynomial $q_n$ of degree $n$ with $\Lambda(x^iq_n)=0$ for $i<n$.
Let $\tilde q$ be the polynomial of degree less than $n$ whose coefficient vector, in ascending powers, is $\mathcal H_n^{-1}e_n$, with $e_n$ the last unit vector.
Then $\Lambda(x^i\tilde q)=0$ for $i<n-1$ and $\Lambda(x^{n-1}\tilde q)=1$.
Put $Q_{n-1}(z)=z^{n-1}\tilde q(1/z)$ and let $P_{n-1}$ be the Taylor polynomial of degree $n-1$ of $Q_{n-1}f$.
By the remark before Lemma~\ref{le:hankel}, the coefficient of $z^{n+i}$ in $Q_{n-1}f$ is $\Lambda(x^i\tilde q)$.
So $Q_{n-1}f-P_{n-1}=z^{2n-1}+O(z^{2n})$, and $(P_{n-1},Q_{n-1})$ is a homogeneous solution at $n-1$.
The polynomial $Q_{n-1}P_n-P_{n-1}Q_n=Q_n(Q_{n-1}f-P_{n-1})-Q_{n-1}(Q_nf-P_n)$ has degree at most $2n-1$ and equals $z^{2n-1}+O(z^{2n})$, since $Q_n(0)=1$.
Hence
\begin{equation}\label{k:eq-hcross}
Q_{n-1}P_n-P_{n-1}Q_n=z^{2n-1}.
\end{equation}

\emph{The denominators.}
The coefficients of $Q_{n-1}$ have Euclidean norm at most $\|\mathcal H_n^{-1}\|_{\mathrm{op}}$, so $\|Q_{n-1}\|\le\sqrt n\,\|\mathcal H_n^{-1}\|_{\mathrm{op}}$.
Fix $0<\rho<1$ with no pole of $f$ on $|z|=\rho$.
Let $b_\rho$ be the polynomial with $b_\rho(0)=1$ whose zeros are the poles of $f$ in $|z|<\rho$, and put $a_\rho=b_\rho f$.
For $n\ge\deg b_\rho$ the polynomial $q^0(x)=x^nb_\rho(1/x)$ is monic of degree $n$, and $\Lambda(x^iq^0)$ is the coefficient of $z^{n+1+i}$ in $a_\rho$, of modulus at most $\|a_\rho\|_\rho\rho^{-2n}$ for $i<n$.
The coefficient vector of $q_n-q^0$, of degree less than $n$, is $-\mathcal H_n^{-1}(\Lambda(x^iq^0))_{i<n}$.
Hence $\|Q_n\|\le\|b_\rho\|+n\|\mathcal H_n^{-1}\|_{\mathrm{op}}\|a_\rho\|_\rho\rho^{-2n}$.
As $\rho$ can be taken close to one, $\limsup_{n\in\mathcal N}\|Q_j\|^{1/n}\le1$ for $j=n-1,n$.

\emph{The errors.}
Put $E_j=a_\rho Q_j-b_\rho P_j$.
For $j\ge\deg b_\rho$ the polynomial $b_\rho P_j$ is the Taylor polynomial of degree $j+\deg b_\rho$ of $a_\rho Q_j$.
Cauchy's estimates and the maximum principle for $E_j/z^{2j+1}$ give
\begin{equation}\label{k:eq-hE}
|E_j(z)|\le(j+\deg b_\rho+2)\|a_\rho\|_\rho\|Q_j\|\,(|z|/\rho)^{2j+1}\qquad(|z|\le\rho).
\end{equation}

\emph{Pairs.}
Let $0<|z|\le r<\rho$ and suppose that both chordal errors at $z$ exceed $\eta$.
As in Step~2 of the proof of Theorem~\ref{th:G}, $|(P_j,Q_j)(z)|\le C_\rho\eta^{-1}|E_j(z)|$ with $C_\rho=1/\min_{|z|\le\rho}|(a_\rho,b_\rho)|$.
By~\eqref{k:eq-hcross}, $|z|^{2n-1}\le|(P_{n-1},Q_{n-1})(z)||(P_n,Q_n)(z)|$.
With~\eqref{k:eq-hE} this gives $\eta^2\le e^{o(n)}C_\rho^2r^{2n+1}\rho^{-4n}$.
Both errors vanish at $z=0$.
Letting $\rho$ tend to one proves~\eqref{k:eq-hpair}.

\emph{Capacity.}
Fix $0<r<r'<\rho<1$.
By Jensen's formula on the unit circle and $Q_n(0)=1$, the number $m_n$ of zeros of $Q_n$ in $|z|\le r'$ satisfies $m_n\log(1/r')\le\log\|Q_n\|=o(n)$.
Divide $Q_n$ by the Blaschke product of these zeros to obtain $\mathcal U_n$, analytic on a neighborhood of $|z|\le1$, zero-free on $|z|\le r'$, with $|\mathcal U_n|=|Q_n|$ on $|z|=1$ and $|\mathcal U_n(0)|\ge1$.
Harnack's inequality for the nonnegative harmonic function $\log(\|\mathcal U_n\|/|\mathcal U_n|)$ on $|z|<r'$ gives $|\mathcal U_n|\ge e^{-o(n)}$ on $|z|\le r$.
Each Blaschke factor has modulus at least $|z-u|/2$ there.
So $|b_\rho Q_n|\ge e^{-o(n)}|\Pi_n|$ on $|z|\le r$, where $\Pi_n=b_\rho\prod(z-u)$ over the zeros $u$ of $Q_n$ in $|z|\le r'$.
The polynomial $\Pi_n$ has degree $o(n)$ and the leading coefficient of $b_\rho$.
By~\eqref{k:eq-hE}, for $\epsilon>0$ the set of $|z|\le r$ where $f$ or $R_n$ has a pole or $|f-R_n|\ge\epsilon$ lies in $\{|\Pi_n|\le\epsilon^{-1}e^{o(n)}(r/\rho)^{2n}\}$.
If this set had capacity at least $\beta>0$ for infinitely many $n\in\mathcal N$, Lemma~\ref{le:cap}(c) and $\|\Pi_n\|\ge|\mathrm{lead}(b_\rho)|$ would give $\epsilon^{-1}e^{o(n)}(r/\rho)^{2n}\ge e^{-o(n)}|\mathrm{lead}(b_\rho)|$, which is false.
\end{proof}

\begin{theorem}\label{th:G1}
Let $f$ be meromorphic in $\C$ and regular at zero.
There is one sequence of disjoint consecutive pairs $\{n_k,n_k+1\}$ such that
\[
\Bigl(\min_{j\in\{n_k,n_k+1\}}\chi\bigl(f(z),R_j(z)\bigr)\Bigr)^{1/n_k}\longrightarrow0
\]
uniformly on compact subsets of $\C$.
On every compact set of regular points the same holds for the absolute error $|f-R_j|$.
\end{theorem}

\begin{proof}
For $k=1,2,\dots$ apply Theorem~\ref{th:G} with $p=k$ and $R=ke^{100k}$.
It gives infinitely many $n$ with $\min_j\chi(f,R_j)\le e^{-kn}$ on $|z|\le k$.
Choose such $n_k$ inductively with $n_{k+1}>n_k+1$.
On $|z|\le k_0$ the $n_k$-th root of the smaller chordal error is at most $e^{-k}$ for $k\ge k_0$.
On a compact set $K$ of regular points with $\max_K|f|=M$, Lemma~\ref{le:chordal}(b) gives absolute errors at most $2(1+M^2)$ times the chordal ones, once the latter are small.
\end{proof}

Lubinsky proved the conclusion of Theorem~\ref{th:G1} for entire functions whose errors of best rational approximation on the unit disk satisfy $\lim_nE_{nn}(f)^{1/(n\sqrt{\log n})}=0$, which includes all entire functions of finite order~\cite[Theorem 1.1]{LubinskyPatchwork}.
He remarked there that he believed the result holds for all entire functions.
Theorem~\ref{th:G1} proves this, and extends it to functions meromorphic in the plane in the chordal metric.
As Lubinsky also remarks, a uniform minimum over pairs does not imply that either fixed sequence of members converges.
Theorem~\ref{th:G1} concerns neither the finite list of fixed subsequences in Lubinsky's Conjecture 3.9 nor the single locally uniform subsequence in his Conjecture 3.11~\cite{Lubinsky18}.
The finite list fails by Theorem~\ref{th:finite} below.
For the single subsequence we prove a reduction and a growth condition.

\begin{proposition}\label{k:pr-plane}
Let $f$ be meromorphic in $\C$ and regular at zero.
\begin{enumerate}
\item[(a)] A diagonal subsequence converges to $f$ locally uniformly on $\C$ off the poles of $f$ if and only if, for every compact set $K$ of regular points of $f$, infinitely many entries $[n/n]_f$ have no pole in $K$.
The convergence is then faster than every geometric rate on every such $K$.
\item[(b)] Suppose that $f$ has finitely many poles, let $b$ be a polynomial with $b(0)=1$ whose zeros are these poles with their multiplicities, and put $a=bf$.
If
\[
\liminf_{Y\to\infty}Y^{-3}\log^+\max_{|z|=e^Y}|a(z)|=0,
\]
then the condition of (a) holds.
\end{enumerate}
\end{proposition}

Lubinsky proved that a subsequence converges uniformly on compact subsets of the plane off the poles if the errors $E_{nn}$ of best rational approximation of type $(n,n)$ on a disk about zero satisfy $\limsup E_{nn}^{1/n^2}<1$~\cite{Lubinsky96,LubinskyBGW}.
For entire $f$ this holds if $\limsup|a_n|^{1/n^2}<1$ for the Taylor coefficients $a_n$.
That coefficient condition gives $\log\max_{|z|=e^Y}|f|=O(Y^2)$, so it is covered by (b).
Part (b) also covers, for instance, $a_n=e^{-n^{7/4}}$, for which $\log\max_{|z|=e^Y}|f|=O(Y^{7/3})$ while $|a_n|^{1/n^2}\to1$.
We do not know whether (b) contains his condition on $E_{nn}$.
The proof of (b) uses the angular estimate~\eqref{k:eq-kernel} of Subsection~\ref{k:su-K} below on expanding circles, and no normality.

\begin{proof}
(a) If a subsequence converges locally uniformly off the poles, then on each compact set $K$ of regular points its entries are eventually bounded, so they have no pole in $K$.
Conversely, let $K_1\subset K_2\subset\cdots$ be compact sets of regular points, each in the interior of the next, whose union is the set of regular points.
Choose increasing indices $n_\nu$ such that $[n_\nu/n_\nu]_f$ has no pole in $K_{\nu+1}$.
Fix $K=K_\mu$, and let $\delta>0$ be the distance from $K_\mu$ to the complement of $K_{\mu+1}$.
For $\nu\ge\mu$ every pole of $[n_\nu/n_\nu]_f$ has distance at least $\delta$ from $K$.
Choose $x>0$ with $K\subset\{|z|<e^x\}$, and $Y>x$ with no pole of $f$ on $|z|=e^Y$.
Let $b_Y$ be the polynomial with $b_Y(0)=1$ whose zeros are the poles of $f$ in $|z|<e^Y$, and $a_Y=b_Yf$.
Let $(\tilde P,\tilde Q)$ be the reduced pair at index $i=n_\nu$, of type $d$, with $\|\tilde Q\|_1=1$.
By Lemma~\ref{le:reduced}(b) the contact is at least $i+d+1$, so for $i\ge\deg b_Y$ the polynomial $b_Y\tilde P$ is the Taylor polynomial of degree $i+d$ of $a_Y\tilde Q$.
On $|z|=e^Y$ we have $|\tilde Q|\le e^{dY}$.
Cauchy's estimates and the maximum principle for $(a_Y\tilde Q-b_Y\tilde P)/z^{i+d+1}$ give, on $|z|\le e^x$,
\[
|a_Y\tilde Q-b_Y\tilde P|\le(i+d+2)\|a_Y\|_{e^Y}e^{-(i+1)Y+(i+d+1)x}.
\]
Writing $\tilde Q=c\prod(z-w)$ with $|c|\prod(1+|w|)\ge1$, we get $|\tilde Q|\ge\kappa^d$ on $K$, where $\kappa>0$ is the infimum of $|z-w|/(1+|w|)$ over $z\in K$ and $\operatorname{dist}(w,K)\ge\delta$.
Since $d\le i$, on $K$
\[
|f-[i/i]_f|\le\frac{(2i+2)\|a_Y\|_{e^Y}}{\min_K|b_Y|}\exp\bigl(-(i+1)(Y-2x-\log(1/\kappa))\bigr).
\]
As $Y$ is arbitrary, the convergence on $K$ is faster than every geometric rate.

(b) We may assume $f$ not rational.
Suppose the condition of (a) fails.
Then there are a compact set $K$ of regular points and $i_0\ge m=\deg b$ such that $[i/i]_f$ has a pole in $K$ for every $i>i_0$.
Take homogeneous solutions $(P_i,Q_i)$ with $\|Q_i\|_1=1$ and put $E_i=aQ_i-bP_i$.
For $i\ge m$, $bP_i$ is the degree-$2i$ Taylor truncation of $aQ_i$, and has degree at most $i+m$, so $E_i\ne0$ vanishes to order at least $2i+1$, and for $0\le x<Y$
\begin{equation}\label{k:eq-planeE}
\log\|E_i\|_{e^x}\le\log\|a\|_{e^Y}+iY+(2i+1)(x-Y)+\log(2i+2).
\end{equation}
Fix $x_0\ge1$ with $K\subset\{|z|<e^{x_0}\}$, let $x\ge x_0$ and $R=e^x$.
Put $M_i=M_R\log|Q_i|$, $S_i=\log\|E_iQ_i\|_R-2M_i$ and $u_i=\sup_{|z|=R}|\log|Q_i(z)|-M_i|$, for each $i$ and $R$ off the finitely many radii of zeros of $Q_i$.
Expanding gives $E_iQ_{i+1}-E_{i+1}Q_i=bz^{2i+1}W_{i,i+1}$.
Let $w\in K$ be a pole of $[i+1/i+1]_f$, so $Q_{i+1}(w)=0$ and $w\ne0$.
Since $E_{i+1}Q_i$ vanishes to order at least $2i+3$, $|E_{i+1}Q_i(w)|\le(|w|/R)^{2i+3}\|E_{i+1}Q_i\|_R$, and evaluating the identity at $w$ bounds $|W_{i,i+1}|$.
This gives $\|E_iQ_{i+1}\|_R\le(1+\|b\|_R/\min_K|b|)\|E_{i+1}Q_i\|_R$.
Using $\max_{|z|=R}|Q_i/Q_{i+1}|$ twice, first to compare $\|E_iQ_i\|_R$ with $\|E_iQ_{i+1}\|_R$ and then to compare $\|E_{i+1}Q_i\|_R$ with $\|E_{i+1}Q_{i+1}\|_R$, and subtracting the logarithmic means, we get
\[
S_i-S_{i+1}\le C+mx+2(u_i+u_{i+1}),
\]
with $C$ independent of $i$ and $x$.
By~\eqref{k:eq-kernel} below, each nonzero root of $Q_i$ contributes to $u_i$ an amount whose integral over $x\in\R$ is at most $\pi^2/3$, so $\int_\R u_i\,dx\le\pi^2i/3$.
At the first endpoint, a nonzero Taylor coefficient of $E_{i_0}Q_{i_0}$ and $M_{i_0}\le i_0x$ give $S_{i_0}\ge-C(1+x)$.
At the last endpoint, Jensen's formula gives $M_N\ge-N\log2$, and $\|Q_N\|_R\le e^{Nx}$, so~\eqref{k:eq-planeE} gives $S_N\le\log\|a\|_{e^Y}-NY+(3N+1)x+O(N)$ for $x<Y$.
Summing from $i_0$ to $N$,
\[
NY\le\log\|a\|_{e^Y}+(3N+1)x+N(C+mx)+C(1+x)+O(N)+4\sum_{i\le N}u_i .
\]
Fix $c>0$ with $(m+4)c<1/4$ and average over $x\in[cY/2,cY]$.
For large $N$ and $Y$ this gives
\[
NY/2\le\log\|a\|_{e^Y}+O(N+Y)+O_c(N^2/Y).
\]
Let $Y\to\infty$ along values with $A_Y=1+\log^+\|a\|_{e^Y}/Y=o(Y^2)$, and put $N=\lceil Y\sqrt{A_Y}\rceil$.
Then $A_Y=o(N)$, $N=o(Y^2)$ and $N\to\infty$, so the right side is $o(NY)$, a contradiction.
\end{proof}

Part (a) isolates what remains of Lubinsky's Conjecture~3.11: to exclude, or to construct, a compact set of regular points that contains a pole of every late entry.

\subsection{Two subsequences for the counterexample}\label{k:su-H}

Baker observed that two subsequences together repair the classical counterexamples to the Baker--Gammel--Wills conjecture~\cite{Baker03}.
The counterexample of Theorem~\ref{th:C} behaves the same way.
Recall its blocks $F_i$ from~\eqref{eq:Fi}, with $r=2^{-23}$, $a_i=(-1)^i(1+3r)$, $b_i=(-1)^i(15/16-r)$, $m_i=32^{2i}$ and $L_i=32^{2i+3}$.
Put $J_i(t)=(4r/(t-a_i))^{m_i}$.
By the negative binomial expansion $F_i(t)-J_i(t)=O(t^{-L_i-1})$ as $t\to\infty$.
For $\xi=\pm1$ let
\[
U_\xi=\bigl\{z\in\DD:\ |1+\xi(1+3r)z|>4r|z|\bigr\}.
\]
Since $|1-(1+3r)z|+|1+(1+3r)z|\ge2$ and $4r<1$, the open sets $U_{+1}$ and $U_{-1}$ cover $\DD$.

\begin{theorem}\label{th:H}
Let $I\subseteq\{0,1,2,\dots\}$ and $f_I(z)=\sum_{i\in I}F_i(1/z)$, so that $f_I=f$ for $I=\{0,1,2,\dots\}$.
Along the indices $2L_i$ with $i$ even the diagonal approximants of $f_I$ converge to $f_I$ locally uniformly on $U_{+1}$.
Along the indices $2L_i$ with $i$ odd they converge locally uniformly on $U_{-1}$.
For $f_I(z)+e^{1+z}$ the same two index sets give convergence in capacity on every compact subset of $U_{+1}$ and of $U_{-1}$, respectively.
\end{theorem}

\begin{proof}
Fix $i$, put $n=2L_i$ and write $\sum'$ for a sum over retained blocks.
In the variable $t=1/z$ consider
\[
S_i=\sideset{}{'}\sum_{j\le i}F_j+J_{i+1},
\]
where $J_{i+1}$ is omitted if $i+1\notin I$.
The blocks with $j\ge i+2$ begin with the power $t^{-m_{i+2}}$, and $m_{i+2}=32L_i>2n$.
The difference $F_{i+1}-J_{i+1}$ is $O(t^{-L_{i+1}-1})$, and $L_{i+1}>2n$.
So $f_I(z)-S_i(1/z)=O(z^{2n+1})$.
The denominator of $S_i$ is $\prod'_{j\le i}(t-b_j)^{L_j}(t-a_{i+1})^{m_{i+1}}$, of degree
\[
D\le\sum_{j\le i}L_j+m_{i+1}\le\frac{L_i}{1-32^{-2}}+\frac{L_i}{32}<\frac32L_i<n .
\]
Each term of $S_i$ vanishes at $t=\infty$.
Hence $S_i(1/z)=\hat P(z)/\hat Q(z)$, where $\hat Q(z)=\prod'_{j\le i}(1-b_jz)^{L_j}(1-a_{i+1}z)^{m_{i+1}}$ has $\hat Q(0)=1$ and degree $D$, and $\hat P$ has degree at most $D$.
So $(\hat P,\hat Q)$ is a solution of~\eqref{k:eq-hom} with normalized full contact at $n$, and $[n/n]_{f_I}=S_i(1/z)$.

For $|t|\ge1$ we have $|t-b_j|\ge1-15/16+r>1/16$.
By Lemma~\ref{q:le-C-block}(a) and~\eqref{q:eq-C-sum} the series $\sum_jF_j(1/z)$ converges uniformly on $|z|\le1$, and so does every subseries.
Hence $\sum'_{j\le i}F_j(1/z)\to f_I$ uniformly on the closed disk as $i\to\infty$.
Now $J_{i+1}(1/z)=\bigl(4rz/(1-a_{i+1}z)\bigr)^{m_{i+1}}$.
For $i$ even, $a_{i+1}=-(1+3r)$, and on a compact subset of $U_{+1}$ the ratio $4r|z|/|1+(1+3r)z|$ has a maximum strictly less than one.
So $J_{i+1}(1/z)\to0$ uniformly there.
The odd case is the same with $U_{-1}$.

Now let $g=f_I+e^{1+z}$.
Let $\tau=\lfloor L_i/2\rfloor$ and let $T$ be the Taylor polynomial of degree $\tau$ of $e^{1+z}$.
Put $V=\hat Q$ and $U=\hat P+TV$.
Then $\deg U\le D+\tau<2L_i=n$, so $U/V$ has type at most $(n,n)$.
Let $(P_n,Q_n)$ be a homogeneous solution for $g$ at index $n$ with $\|Q_n\|=1$.
We have
\[
P_nV-Q_nU=-(Q_ng-P_n)V+Q_nV(f_I-S_i(1/z))+Q_nV(e^{1+z}-T).
\]
The left side has degree at most $2n$, and the first two terms on the right are $O(z^{2n+1})$.
So $P_nV-Q_nU$ is the Taylor polynomial of degree $2n$ of $Q_nV(e^{1+z}-T)$.
On the unit disk $\|V\|\le3^n$, since $|b_j|<1$ and $|a_{i+1}|<2$.
Also $\|e^{1+z}-T\|\le\sum_{k>\tau}e/k!\le2e/(\tau+1)!$.
By Cauchy's estimates $\|P_nV-Q_nU\|\le(2n+1)3^n\cdot2e/(\tau+1)!\le e^{-cn\log n}$ for some $c>0$ and all large $n$.
Let $K$ be a compact subset of $U_{+1}$, with $i$ even.
On the closed disk each factor $1-b_jz$ has modulus at least $1/16$, and on $K$ the factor $1-a_{i+1}z$ is bounded below by a positive constant.
So $|V|\ge c_K^n$ on $K$ for some $c_K\in(0,1]$.
Let $Y_n=\{z\in K:|Q_n(z)|\le e^{-cn\log n/2}\}$.
Off $Y_n$,
\[
\Bigl|\frac{P_n}{Q_n}-\frac UV\Bigr|=\frac{|P_nV-Q_nU|}{|Q_nV|}\le e^{-cn\log n/2}c_K^{-n}\longrightarrow0 .
\]
As above $U/V=S_i(1/z)+T\to g$ uniformly on $K$.
Hence $|[n/n]_g-g|\to0$ uniformly on $K\setminus Y_n$.
If $Y_n$ had capacity at least $b>0$, Lemma~\ref{le:cap}(c) would give $e^{-cn\log n/2}\ge e^{-L_bn}$, which fails for large $n$.
So the capacity of $Y_n$ tends to zero.
The odd case is the same.
\end{proof}

By contrast, one fixed subsequence cannot work pointwise on all of $\DD$, nor even almost everywhere.
If $[n_\nu/n_\nu]_f\to f$ almost everywhere on the compact set $K$ of Theorem~\ref{th:C}, then the indicator functions of the sets where the error exceeds one tend to zero almost everywhere on $K$.
By dominated convergence these sets would have area tending to zero, contrary to Theorem~\ref{th:C}.

\subsection{Uniform convergence near the origin}\label{k:su-unif}

Lubinsky's Problem~8.1(I) asks whether every function analytic in $\DD$ has one diagonal subsequence that converges uniformly on some neighborhood of zero, and whether the radius can be chosen independently of the function~\cite{Lubinsky03}.
We give two sufficient conditions.
The first bounds the number of poles near zero on average over the indices.
The second is a class of lacunary series, for which the radius is also universal.

The first condition rests on an estimate for meromorphic functions on an annulus that omit three values often.
We write $\operatorname{osc}$ for the supremum minus the infimum of a real function on a circle.
Constants $C$ and $c$ in the next proof are absolute and may change at each occurrence.

\begin{lemma}\label{k:le-annulus}
Let $F$ be nonconstant and meromorphic on $1/4<|z|<8$, with at most $m$ preimages of $0$, $1$ and $\infty$ there in total, counted with multiplicity.
Suppose that on every circle $|z|=r$, $1\le r\le2$, that avoids these preimages, $\min|F|\le2$ and $\max|F|\ge1/2$.
Then
\begin{equation}\label{k:eq-annulus}
\int_1^2\sup_{|z|=r}\bigl|\log|F(z)|\bigr|\,dr\le C(1+m).
\end{equation}
\end{lemma}

\begin{proof}
Let
\[
\lambda(w)=\frac{(1+|w|^{1/2})^{1/4}(1+|w-1|^{1/2})^{1/4}}{|w|^{3/4}|w-1|^{3/4}} .
\]
Off $0$ and $1$ we have $\Delta\log(1+|w|^{1/2})=|w|^{-3/2}/(4(1+|w|^{1/2})^2)$, and the same for $w-1$, while $\log|w|$ and $\log|w-1|$ are harmonic.
Near $0$ and $1$ both $\Delta\log\lambda$ and $\lambda^2$ have the order of the distance to the power $-3/2$, and at infinity both have order $|w|^{-5/2}$.
By positivity and compactness elsewhere, $\Delta\log\lambda\ge c\lambda^2$ and $\lambda(w)\ge c/(1+|w|^2)$.

Put $\phi=\log(\lambda(F)|F'|)$, computed in the reciprocal chart at poles, where the density becomes $\lambda(1/w)/|w|^2$, of order $|w|^{-3/4}$ at $w=0$.
Away from critical points and preimages of $0,1,\infty$ we get $\Delta\phi\ge ce^{2\phi}$.
At a preimage of local degree $d$ of one of the three values, $\phi=(d/4-1)\log|z-z_0|+O(1)$.
At other critical points the coefficient of $\log|z-z_0|$ is positive.
So $v=\max(\phi,0)$ satisfies, in the sense of distributions,
\[
\Delta v\ge c\,\mathbf1_{\{\phi>0\}}e^{2\phi}-2\pi\sum_{F(z)\in\{0,1,\infty\}}\delta_z ,
\]
with one atom of mass at most $2\pi$ at each such point.
Indeed, at a point with negative coefficient $v=\phi$ nearby and the atom is $2\pi(d/4-1)\ge-2\pi$, at a positive coefficient $v=0$ nearby, and at coefficient zero $v$ is bounded and has no negative atom.
The local powers show that $e^{2\phi}$ is integrable.

Let $0\le\psi\le1$ be a smooth function supported in $1/4<|z|<8$ and equal to one on $1/2\le|z|\le4$, so that $|\Delta\psi^4|\le C\psi^2$.
Testing against $\psi^4$ and using $v\le e^\phi$ where $\phi>0$,
\[
c\int_{\{\phi>0\}}\psi^4e^{2\phi}-2\pi m\le\int v\,\Delta\psi^4\le C\int_{\{\phi>0\}}\psi^2e^\phi\le\frac c2\int_{\{\phi>0\}}\psi^4e^{2\phi}+C.
\]
We have $e^{\phi}\le1$ elsewhere and $e^\phi\ge cF^\#$, with $F^\#=|F'|/(1+|F|^2)$.
So the integral of $(F^\#)^2$ over $1/2<|z|<4$ is at most $C(1+m)$.

Let $D=\{1/2<|z|<4\}$ and $U=\frac12\log(1+|F|^2)$.
Then $\Delta U/(2\pi)=\alpha-\beta$ on $D$, where $\alpha=(F^\#)^2dA/\pi$ and $\beta$ is the divisor of poles.
For a positive measure $\gamma$ on $D$ put $p_\gamma(z)=\int_D\log(8/|z-w|)\,d\gamma(w)$, which is nonnegative on $D$.
The function $h=U+p_\alpha-p_\beta$ is harmonic on $D$.
Since $U,p_\alpha\ge0$ and $\beta(D)\le m$, the mean value property on disks of radius $1/4$ gives $h\ge-Cm$ on $3/4<|z|<3$.
For $1\le r\le2$ we have $\sup_{|z|=r}p_\gamma\le\int_D\log(8/|r-|w||)\,d\gamma(w)$, so $\int_1^2\sup_{|z|=r}p_\gamma\,dr\le C\gamma(D)$.
Choose an admissible radius on which $\sup p_\alpha\le C(1+m)$, and on it a point with $|F|\le2$.
There $h\le U+p_\alpha\le C(1+m)$.
Harnack's inequality for $h+Cm+1>0$ along a fixed chain of disks in $3/4<|z|<3$ gives $h\le C(1+m)$ on $1\le|z|\le2$.
As $\log^+|F|\le U\le h+p_\beta$, the integral of $\sup_{|z|=r}\log^+|F|$ over $[1,2]$ is at most $C(1+m)$.
The same argument for $1/F$, which has the same spherical derivative and satisfies $\min|1/F|\le2$ on the admissible circles, completes the proof.
\end{proof}

\begin{theorem}\label{th:cesaro}
Let $f$ be analytic at zero.
For a fixed closed disk about zero of positive radius, let $p_i$ be the number of poles of $[i/i]_f$ in it, counted with multiplicity.
If
\begin{equation}\label{k:eq-cesaro}
\liminf_{N\to\infty}\frac1N\sum_{i=1}^Np_i<\infty,
\end{equation}
then a subsequence of entries with normalized full contact converges to $f$ uniformly on some disk about zero.
\end{theorem}

So a function with no uniformly convergent subsequence near zero must have Ces\`aro means of its pole counts tending to infinity in every disk about zero.
The proof shows that it must also have a pole in every disk about zero at every late index.
Gonchar's theorem~\cite{Gonchar82} and Proposition~\ref{k:pr-I} start from the absence or the scarcity of poles.
Here the poles may be present at every index, and the gaps between distinct entries are not restricted.

\begin{proof}
By the normalization $f$ is analytic on a neighborhood of $|z|\le1$, and the counting disk is $|z|\le s_0$ with $s_0\le1/2$, since shrinking the disk only lowers the counts.
If $f$ is rational, Lemma~\ref{le:reduced}(b) gives the conclusion.
Otherwise list the distinct entries by increasing reduced degree $d$, and write each in lowest terms as $P_d/Q_d$ with $Q_d(0)=1$.

\emph{Step 1. Consecutive entries.}
Let $d<e$ be consecutive degrees in the list.
An entry of degree $d$ and exact order of contact $k$ is, by Lemma~\ref{le:reduced}(b), the diagonal entry exactly at the indices $d\le i\le k-d-1$.
These blocks of indices partition the indices, so $e=k-d$.
Hence
\begin{equation}\label{k:eq-cons}
Q_df-P_d=z^{d+e}H_d,\quad H_d(0)\ne0,\qquad Q_dP_e-P_dQ_e=c_{de}z^{d+e},\quad c_{de}=H_d(0),
\end{equation}
since the cross-difference has degree at most $d+e$ and vanishes to order $d+e$ with that leading coefficient.
As in Lemma~\ref{k:le-cross}(1), $\|H_d\|\le(d+2)\|f\|\|Q_d\|$.
If $k$ is the successor of $e$, then~\eqref{k:eq-cons} gives
\begin{equation}\label{k:eq-consid}
H_dQ_e-z^{k-d}H_eQ_d=c_{de}.
\end{equation}
The entry of degree $d$ is the entry at every index of its block, so $p_d$ is the number of zeros of $Q_d$ in $|z|\le s_0$.

\emph{Step 2. Angular comparison.}
Fix $0<s<\min(1/4,s_0/8)$.
We show that for every listed degree $D$,
\begin{equation}\label{k:eq-angsum}
\sum_{d<e\le D}\int_1^2\operatorname{osc}_{|z|=rs}\log|Q_d/Q_e|\,dr\le C\Bigl(D+\sum_{i\le D}p_i\Bigr),
\end{equation}
the sum running over consecutive listed degrees.
For one root $\xi$ the oscillation of $\log|z-\xi|$ on $|z|=rs$ is $\log((r+v)/|r-v|)$ with $v=|\xi|/s$, whose integral over $r\in[1,2]$ is bounded by an absolute constant.
Let $d<e$ be consecutive and put $M=1+\max(p_d,p_e)$.
If $d<2M$, summing over the at most $d+e<4M+(e-d)$ roots of $Q_dQ_e$ bounds the term of $d$ by $C(M+e-d)$.

Let $d\ge2M$.
Choose $u$ in $I_d=[d-2M+1,d-M]\cap\mathbb Z$ with $p_u$ minimal, let $l$ be the reduced degree of the entry at index $u$, and $l'$ the next listed degree.
Then $l\le u<l'\le d$, $p_l=p_u$, $d-l\ge M$ and $d-l'<2M$.
For $j\in\{d,e\}$ the polynomial $W_{lj}=(Q_lP_j-P_lQ_j)/z^{l+l'}$ is nonzero of degree at most $j-l'$, by~\eqref{k:eq-cons}.
Put $A=W_{ld}Q_e$ and $B=W_{le}Q_d$.
Multiplying out,
\[
B-A=c_{de}\,z^{d+e-l-l'}Q_l .
\]
In $|z|\le s_0$ the polynomial $A$ has at most $d-l'+p_e$ zeros and $B$ at most $e-l'+p_d$, while $B-A$ has at least $d+e-l-l'$, which is larger than both since $d-l\ge M>\max(p_d,p_e)$.
By Rouch\'e's theorem neither $|A|>|B|$ nor $|B|>|A|$ holds on a whole circle $|z|=rs$, $1\le r\le2$, that avoids their zeros.
The ratio $A/B$ is not constant, since otherwise $B-A$ would have as many zeros as $A$ or $B$.
On $s/4<|z|<8s$ its preimages of $0$, $\infty$ and $1$ are among the zeros of $A$, of $B$ and of $Q_l$, at most $(d-l')+(e-l')+p_d+p_e+p_u$ in total, since the power of $z$ lies outside the annulus.
Lemma~\ref{k:le-annulus} applied to $A(sz)/B(sz)$, and the root bound for the $(d-l')+(e-l')$ roots of $W_{ld}W_{le}$, bound the term of $d$ by $C(M+e-d+\min_{I_d}p_i)$.

The gaps $e-d$ add up to at most $D$, and the numbers $M$ add up to at most $D+2\sum_{i\le D}p_i$.
For an integer $a\ge1$ decompose $\{i\le D:\ p_i\ge a\}$ into maximal intervals of integers.
If $\min_{I_d}p_i\ge a$, then $I_d$ lies in one of them, say $[b',c']$, so $M\le c'-b'+1$ and $b'\le d\le c'+(c'-b'+1)$.
So each interval serves at most twice its length of degrees $d$.
Summing over the intervals and over $a$ bounds the sum of the minima by $2\sum_{i\le D}p_i$, which proves~\eqref{k:eq-angsum}.

\emph{Step 3. A pole in every small disk.}
Suppose that no diagonal subsequence converges uniformly on a disk about zero.
If infinitely many listed $Q_d$ had no zero in $|z|\le u$, with $0<u<1$, then on $|z|\le v<u/2$ each root $\xi$ would satisfy $|z-\xi|\ge(1+|\xi|)u/(2+2u)$.
With $\|Q_d\|\le\prod(1+|\xi|)$ this gives $|f-P_d/Q_d|\le(d+2)\|f\|v^{d+e}((2+2u)/u)^d$, which tends to zero for small fixed $v$.
So for every $u>0$, every late listed $Q_e$ has a zero in $|z|<u$.

\emph{Step 4. Telescoping.}
For $R=rs$ with $1\le r\le2$ put $m_d=M_R\log|Q_d|$ and $S_d=\log\|H_dQ_d\|_R-2m_d$.
Let $d<e<k$ be consecutive and late.
At a zero $\xi$ of $Q_e$ with $|\xi|<s$, identity~\eqref{k:eq-consid} gives $|c_{de}|\le|\xi|^{k-d}|H_eQ_d(\xi)|\le R^{k-d}\|H_eQ_d\|_R$.
Hence $\|H_dQ_e\|_R\le2R^{k-d}\|H_eQ_d\|_R$.
Multiplying twice by $\max_{|z|=R}|Q_d/Q_e|$ and subtracting the means gives, for almost every $r$,
\begin{equation}\label{k:eq-telescope}
S_d-S_e+(k-d)\log(1/R)\le\log2+2\operatorname{osc}_{|z|=R}\log|Q_d/Q_e| .
\end{equation}
For any listed $D$, Jensen's formula gives $\log\|Q_D\|_R-m_D\le D\log2$ and $\log\|Q_D\|-m_D\le D\log(2/R)$, so $S_D\le D\log(4/R)+\log((D+2)\|f\|)$.

By~\eqref{k:eq-cesaro} there are $C_0$ and arbitrarily large $N$ with $\sum_{i\le N}p_i\le C_0N$.
Let $D$ be the reduced degree of the entry at index $N$ and $D'$ the next listed degree, so $D\le N<D'$.
Fix a late listed degree $d_0$ with successor $d_1$ and sum~\eqref{k:eq-telescope} over consecutive triples from $d_0$ to $D'$.
The numbers $k-d$ add up to $D+D'-d_0-d_1$.
Integrating over $r\in[1,2]$ and using~\eqref{k:eq-angsum},
\[
(D+D'-d_0-d_1)\log\frac1{2s}\le D\log\frac4s+C(D+C_0N)+O_{s,d_0,f}(\log N).
\]
Since $D'>N$ and $D\le N$, dividing by $N$ and letting $N\to\infty$ gives $\log(1/(2s))\le\log8+C(1+C_0)$.
This fails for small $s$.
By Lemma~\ref{le:reduced}(b) the subsequence may consist of entries with normalized full contact.
\end{proof}

The second condition is a class of lacunary series.
Write $\mathcal L$ for the set of functions $f(z)=\alpha+\sum_{j\ge0}a_jz^{2^j}$ with complex coefficients, analytic in $\DD$, and $c_i=[z^i]f$.
The proof rests on an exact identity that reflects a fixed Pad\'e pair across a gap of the series.

\begin{theorem}\label{th:dyadic}
Let $f\in\mathcal L$.
\begin{enumerate}
\item[(a)] There are two diagonal subsequences and two open sets covering $\DD$ such that each subsequence converges to $f$ locally uniformly on its open set.
\item[(b)] For every $s<1/2$ one diagonal subsequence converges to $f$ uniformly on $|z|\le s$.
\end{enumerate}
\end{theorem}

By scaling, for such a series analytic in $|z|<\varrho$ part (b) holds for every $s<\varrho/2$.
So in the class $\mathcal L$ both parts of Lubinsky's Problem~8.1(I) have positive answers, with the radius $s$ independent of the function.
No restriction is placed on the size of the coefficients.

\begin{proof}
Adding a constant replaces each pair $(P,Q)$ by $(P+\alpha Q,Q)$ and changes no error, so we take $\alpha=0$.
If $f$ is rational, Lemma~\ref{le:reduced}(b) gives both assertions.
Assume that $f$ is not rational.

\emph{The reflection.}
Let $(P,Q)$ be a homogeneous solution at a fixed index $k$.
Let $L=2^j>2k+1$, let $g$ be the sum of the terms of $f$ of degree less than $L$, and put $u=a_jz^L$.
Then $\deg g\le L/2$ and $f-g-u=O(z^{2L})$.
Define polynomials $P^*,Q^*$ by
\[
z^{2k+1}Q^*=(g-u)Q-P,\qquad z^{2k+1}P^*=g^2Q-(g+u)P .
\]
The right sides vanish to order $2k+1$, because $Qf-P=O(z^{2k+1})$, $g(f-g)=O(z^{L+1})$ and $L\ge2k+2$.
They have degree at most $L+k$, so $P^*$ and $Q^*$ have degree at most $n=L-k-1$.
Multiplying out,
\[
z^{2k+1}(fQ^*-P^*)=-u^2Q+(f-g-u)\bigl((g-u)Q-P\bigr)=O(z^{2L}),
\]
and $2L-2k-1=2n+1$.
So $(P^*,Q^*)$ is a homogeneous solution at $n$ whenever it is not zero.
As $j\to\infty$ we have $g\to f$ and $u\to0$ locally uniformly on $\DD$.
Dividing by $z^{2k+1}$ with the maximum principle on slightly larger circles, $Q^*\to V$ and $P^*\to fV$ locally uniformly, where $V=(fQ-P)/z^{2k+1}$ is analytic on $\DD$ and not identically zero.
Hence the entries $[n/n]_f=P^*/Q^*$ at $n=2^j-k-1$ converge to $f$ locally uniformly on $\{V\ne0\}$.

(a) Let $b$ be the first exponent with $c_b=[z^b]f\ne0$, a power of two, and $c_{2b}=[z^{2b}]f$.
The pair $(0,z^{b-1})$ at index $b-1$ has $V_1=f/z^b$, which is nonzero at $0$ and at every point where $f\ne0$.
The pair $(c_bz^b,1-(c_{2b}/c_b)z^b)$ at index $b$ is a homogeneous solution, since the exponents of $f$ up to $3b$ are $b$ and $2b$.
At a zero $w\ne0$ of $f$ its function $V_2$ satisfies $w^{2b+1}V_2(w)=-c_bw^b\ne0$.
So $\{V_1\ne0\}$ and $\{V_2\ne0\}$ cover $\DD$.

(b) Fix $s<1/2$ and $2s<\varrho<1$.
Since $|c_i|\varrho^i\to0$, there is a power of two $h$ maximizing $|c_h|\varrho^h$.
Let $g=\sum_{i<h}c_iz^i$, $u=c_hz^h$ and $T=(f-g-u)/z^{2h}$.
The pair $Q=(g-u)/z$, $P=g^2/z$ at index $h-1$ satisfies
\[
\frac{fQ-P}{z^{2h-1}}=V=-c_h^2+T(g-u),
\]
by multiplication.
Put $x=s/\varrho<1/2$.
The exponents in $T$ are multiples of $2h$, so $|T|\le|c_h|\varrho^{-h}/(1-x^{2h})$ on $|z|\le s$, and $|g-u|\le|c_h|\varrho^h\sum_{i=1}^hx^i$.
Hence
\[
|T(g-u)|\le|c_h|^2\frac{x}{(1-x)(1+x^h)}<|c_h|^2,
\]
so $V$ has no zero on $|z|\le s$.
The reflection with this fixed pair gives uniform convergence on $|z|\le s$.
\end{proof}

\subsection{No finite list of subsequences}\label{k:su-finite}

After his observation recalled before Theorem~\ref{th:H}, Baker conjectured that finitely many subsequences always suffice~\cite{Baker05}.
His formulation, as reproduced in~\cite{LubinskyPatchwork}, concerns functions analytic on the closed unit disk except for finitely many poles in its interior, with chordal convergence at every point of the closed disk.
Lubinsky's Conjecture~3.9 in~\cite{Lubinsky18} states it on the open disk: if $f$ is analytic in $\DD$ except for finitely many poles, none at zero, then there are finitely many subsequences of the diagonal such that at every regular point of $\DD$ one of them converges to $f$.
The next theorem shows that this open-disk form fails, already for functions analytic in $\DD$.
It does not address Baker's closed-disk form.

\begin{theorem}\label{th:finite}
For every $p\in\{0,1,2,\dots\}\cup\{\infty\}$ there are a function $f_p$, meromorphic in $\DD$ and regular at zero, with exactly $p$ poles in $\DD$, all simple, and distinct regular points $z_1,z_2,\ldots$ of $\DD$ with the following property.
For every integer $K\ge10$ and every sufficiently large $n$, at most one of the points $z_K,\dots,z_{2K}$ satisfies $|[n/n]_{f_p}(z_k)-f_p(z_k)|\le1$.
Every index has normalized full contact.
\end{theorem}

\begin{corollary}\label{k:co-finite}
For every finite list of subsequences of the diagonal Pad\'e approximants of $f_p$ there is a regular point of $\DD$ at which no member of the list converges to $f_p$.
In particular Lubinsky's Conjecture~3.9 in~\cite{Lubinsky18} is false, also for functions analytic in $\DD$, and no bound on the length of the list in terms of the number of poles holds.
\end{corollary}

\begin{proof}
Given a list of $d$ subsequences take $K\ge\max(10,d)$.
A subsequence that converges at two of the points $z_K,\dots,z_{2K}$ would eventually have error at most one at both, which Theorem~\ref{th:finite} excludes.
So each member of the list converges at no more than one of these $K+1>d$ points.
\end{proof}

The points $z_k$ tend to the unit circle, so there is no conflict with Theorems~\ref{th:F} and~\ref{th:G}.
The construction gives no single point at which every subsequence fails, so it does not decide Problem~\ref{op:pointwise} of Section~\ref{se:open} below.

The construction places a sequence of sites near the unit circle.
At each site, blocks of the kind used in Theorem~\ref{th:C} are renewed on a dyadic schedule, so that among any $K+1$ fixed sites all but one carry, at each large degree, a block that the Taylor table sees only as a pole of high order.
At such a site the Pad\'e value is computed exactly from the moments, and the pole jet is removed by a polynomial filter that is small on the rest of the support.
The filter is controlled through the inverse moment kernel, which a random choice of small background masses keeps polynomially bounded at every degree and every site.
The notation of this subsection is local to it.
Integrals and transposes are bilinear, with no complex conjugation.

\subsubsection*{The function}
Work in $t=1/z$.
A mass at $x$ means a term $1/(t-x)$ times that mass.
For $k\ge1$ put
\[
\lambda_k=2^{k+12},\qquad h_k=2^{-\lambda_k},\qquad M_k=2^{2^k},\qquad r_k=\frac{h_k}{16M_k},\qquad\zeta_k=\frac{1+i2^{-k}}{1-i2^{-k}},
\]
\[
b_k=(1-h_k)\zeta_k,\qquad a_k=(1+3r_k)\zeta_k,\qquad t_k=(1+r_k)\zeta_k,\qquad z_k=1/t_k .
\]
Let $\mathcal D_k=\{|x-b_k|\le h_k\}$, $\mathcal E_k=\{|x-b_k|\le h_k/4\}$ and $\mathcal E_0=\{|x|\le2^{-12}\}$.
The $\mathcal D_k$ lie in the closed unit disk, and the points $t_k$ are distinct, outside it and not real.

For each integer $s\ge1$ let $k=1+v_2(s)$, where $v_2(s)$ is the exponent of $2$ in $s$, and call $s$ an occurrence of the site $k$.
Put $m=2^s$ and $L=2^{s+2^k}=M_km$, and define
\begin{equation}\label{k:eq-fblock}
\Phi_s(t)=(4r_k\zeta_k)^m\sum_{\ell=m}^L\binom{\ell-1}{m-1}\frac{(a_k-b_k)^{\ell-m}}{(t-b_k)^\ell},\qquad\Psi_s(t)=\Bigl(\frac{4r_k\zeta_k}{t-a_k}\Bigr)^m .
\end{equation}
The occurrences of the site $k$ are the integers congruent to $2^{k-1}$ modulo $2^k$, and the next one after $s$ is $s+2^k$, where the new $m$ equals the present $L$.
As in Lemma~\ref{q:le-C-block}(b), $\Phi_s=O(t^{-m})$ and $\Phi_s-\Psi_s=O(t^{-L-1})$ at infinity, and $\Psi_s(t_k)=(-2)^m$.
Since $|a_k-b_k|=h_k+3r_k$ and $4r_k/h_k=1/(4M_k)$, the argument of Lemma~\ref{q:le-C-block}(a) gives, for $|t-b_k|\ge h_k$,
\begin{equation}\label{k:eq-fbound}
(4r_k)^m\sum_{\ell=m}^L\binom{\ell-1}{m-1}\frac{|a_k-b_k|^{\ell-m}}{|t-b_k|^\ell}\le\theta^m,\qquad\theta=e^{19/16}/4<1 .
\end{equation}
On $|t-b_k|=h_k/4$ the same sum is at most $4^L\theta^m$.
On either positively oriented circle about $b_k$ the measure $\Phi_s(x)\,dx/(2\pi i)$ has Cauchy transform $\Phi_s(t)$ outside the circle, by residues, and total variation at most the radius times the bound for $|\Phi_s|$ there.
Unless said otherwise we use the circle of radius $h_k$.

For the poles add the masses $2^{-j}$ at $u_j=1+2^{-j}$ for $1\le j\le p$, and for all $j\ge1$ if $p=\infty$.
For the background, for integers $\ell\ge1$ and $j\ge0$ let $\xi_{\ell,j,d}$, $0\le d<\ell$, be the $\ell$ equally spaced points on $\partial\mathcal E_j$ starting in the positive real direction from its center.
Put the mass $\beta_{\ell,j}y_{\ell,j,d}$ at $\xi_{\ell,j,d}$, with
\[
\beta_{\ell,j}=2^{-j-1}\ell^{-4},\qquad y_{\ell,j,d}\in[-1,1],
\]
counting coincident points as separate summands.
The real numbers $y_{\ell,j,d}$ are chosen below.
Let $\mu$ be the sum of the block measures, the pole masses and the background, and put
\[
f_p(z)=\int\frac{z\,d\mu(x)}{1-xz},\qquad f_p(1/t)=\int\frac{d\mu(x)}{t-x}.
\]
The total variation of $\mu$ is finite by~\eqref{k:eq-fbound} and $\sum_{\ell,j}\ell\beta_{\ell,j}<\infty$.
The part of $\mu$ in $|x|\le1$ gives a function analytic in $\DD$.
The pole masses give simple poles at $1/u_j$ with nonzero residues, and their sum converges locally uniformly off these poles in $\DD$, since $u_j\to1$.
So $f_p$ has the asserted poles for every choice of the $y_{\ell,j,d}$, and $f_p(0)=0$.
The points $t_k$ have positive distance from the support of $\mu$, so the $z_k$ are regular points.

\subsubsection*{An exact formula for the approximant}
For $n\ge1$ let $v(x)=(1,x,\dots,x^{n-1})^T$ and
\[
\mathbf G=\int vv^T\,d\mu,\qquad\mathbf H(t)=\int(t-x)vv^T\,d\mu,\qquad\mathbf c=\int v\,d\mu,
\]
and $\mathcal K_t(x,y)=v(x)^T\mathbf H(t)^{-1}v(y)$.
We shall have $\det\mathbf G\ne0$ and $\det\mathbf H(t_k)\ne0$ for all $n$ and $k$.
Then
\begin{equation}\label{k:eq-fexact}
[n/n]_{f_p}(1/t)=\mathbf c^T\mathbf H(t)^{-1}\mathbf c .
\end{equation}
Indeed, for a polynomial $\mathcal Q=v^T\mathbf d$ of degree less than $n$ put $\mathcal S(x)=1-(t-x)\mathcal Q(x)$ and $\mathbf w=\mathbf c-\mathbf H(t)\mathbf d=\int v\mathcal S\,d\mu$.
Expanding both sides,
\begin{equation}\label{k:eq-fresid}
\int\frac{d\mu(x)}{t-x}-\mathbf c^T\mathbf H(t)^{-1}\mathbf c=\int\frac{\mathcal S(x)^2}{t-x}\,d\mu(x)-\mathbf w^T\mathbf H(t)^{-1}\mathbf w .
\end{equation}
With $\mathcal Q=\sum_{j<n}x^j/t^{j+1}$ we have $\mathcal S=(x/t)^n$, $\mathbf w=O(t^{-n})$ and $\mathbf H(t)^{-1}=O(t^{-1})$, so the left side is $O(t^{-2n-1})$.
The denominator $\det\mathbf H(t)$ has leading term $t^n\det\mathbf G$, and the numerator $\mathbf c^T\operatorname{adj}\mathbf H(t)\,\mathbf c$ has degree at most $n-1$.
After $t=1/z$ this is a normalized pair of type $(n,n)$ with contact of order $2n+1$, which proves~\eqref{k:eq-fexact} and normalized full contact.
The identity~\eqref{k:eq-fresid} is algebraic.
It uses only the values of $\mu$ on polynomials of degree at most $2n-1$ and on $1/(t-x)$ and $\mathcal S^2/(t-x)$.
So it holds for every linear functional that agrees with $\mu$ on polynomials of degree at most $2n-1$, with its own value on $1/(t-x)$ on the left.
Also $\mathcal S$ may be any polynomial of degree at most $n$ with $\mathcal S(t)=1$, since $\mathcal Q=(1-\mathcal S)/(t-x)$ is then a polynomial of degree less than $n$.

\subsubsection*{The inverse kernel}
We choose the $y_{\ell,j,d}$ so that $\det\mathbf G\ne0$, $\det\mathbf H(t_k)\ne0$, and for every $k\ge1$ and $n\ge1$
\begin{equation}\label{k:eq-fkernel}
|\mathcal K_{t_k}(x,y)|\le C_k(n+1)^{12}\omega_{n,k}(x)\omega_{n,k}(y)\qquad(|x|,|y|\le2),
\end{equation}
where $\omega_{n,k}=1$ on $\mathcal E_0\cup\mathcal E_k$ and $\omega_{n,k}=2^{13n}$ elsewhere, and $C_k$ does not depend on $n$.

Let the $y_{\ell,j,d}$ be independent and uniformly distributed on $[-1,1]$.
For $n\ge1$ let $\Xi=\det\mathbf G$ when $k=0$, and $\Xi=\det\mathbf H(t_k)$ when $k\ge1$.
Select the $n$ variables $y_{n,0,d}$ and, if $k\ge1$, also the $n$ variables $y_{n,k,d}$, numbering the first group first.
A selected variable at the node $\xi_i$ enters $\mathbf H(t_k)$ as $y_i\gamma_iv(\xi_i)v(\xi_i)^T$ with $\gamma_i=\beta_{n,j}(t_k-\xi_i)$, and $\mathbf G$ with $\gamma_i=\beta_{n,0}$.
So $\Xi$ is affine in each selected variable.
Write $\Xi_I$ for its mixed derivative in the distinct selected variables of $I$.
The coefficient of the product of the first $n$ variables is $\det(\mathcal V)^2\prod_i\gamma_i\ne0$, where $\mathcal V$ is the Vandermonde matrix of the nodes on $\partial\mathcal E_0$, whatever the other variables are.
Put $A=2^{k+10}(n+1)^6$ and require
\begin{equation}\label{k:eq-fineq}
|\Xi_i|\le A|\Xi|,\qquad|\Xi_{ij}|\le A|\Xi_i|,\qquad|\Xi_{\{1,\dots,l\}}|\le A|\Xi_{\{1,\dots,l-1\}}|\quad(1\le l\le n)
\end{equation}
for all distinct selected $i$, $j$.
Each inequality compares an affine function $\alpha y+\beta$ of one selected variable with its slope, conditionally on all other variables.
If $\alpha\ne0$, the set of $y\in[-1,1]$ with $|\alpha y+\beta|<|\alpha|/A$ has length at most $2/A$, and if $\alpha=0$ it is empty.
So each inequality fails with probability at most $1/A$.
There are at most $4n^2+3n$ inequalities for each $n$ and $k$, and
\[
\sum_{k\ge0}\sum_{n\ge1}\frac{4n^2+3n}{2^{k+10}(n+1)^6}<1 .
\]
Hence some choice satisfies all the inequalities~\eqref{k:eq-fineq} for all $n$ and $k$, and we fix it.
The last group of inequalities and $\Xi_{\{1,\dots,n\}}\ne0$ give $\Xi\ne0$.

To prove~\eqref{k:eq-fkernel}, let $k\ge1$ and $K_{ij}=\mathcal K_{t_k}(\xi_i,\xi_j)$ for selected nodes.
Factoring out $\mathbf H(t_k)$ and using $\det(I+\mathcal U\mathcal W)=\det(I+\mathcal W\mathcal U)$ for one or two columns,
\[
\Xi_i/\Xi=\gamma_iK_{ii},\qquad\Xi_{ij}/\Xi=\gamma_i\gamma_j(K_{ii}K_{jj}-K_{ij}^2)\quad(i\ne j),
\]
where $\mathbf H(t_k)^{-1}$ is symmetric.
By~\eqref{k:eq-fineq}, $|K_{ii}|\le A/|\gamma_i|$ and $|K_{ij}|^2\le2A^2/|\gamma_i\gamma_j|$.
Since $|t_k-\xi_i|\ge|t_k|-1=r_k$, we have $|\gamma_i|\ge2^{-k-1}n^{-4}r_k$, so $|K_{ij}|\le C_k(n+1)^{10}$ for all selected $i,j$.
In each variable $\mathcal K_{t_k}$ is a polynomial of degree less than $n$.
On the scaled grid $\{\omega^d\}$ of $n$-th roots of unity the Lagrange polynomial at $\omega^d$ is $n^{-1}\sum_{l<n}(w/\omega^d)^l$, so the sum of the moduli of the basis polynomials is at most $n$ for $|w|\le1$ and at most $n2^{13n}$ for $|w|\le2^{13}$.
Use the grid on $\partial\mathcal E_k$ for points of $\mathcal E_k$ and the grid on $\partial\mathcal E_0$ for all other points of $|x|\le2$, since $2/2^{-12}=2^{13}$.
Interpolating in each variable gives~\eqref{k:eq-fkernel}.

\subsubsection*{A filter at one site}
Fix $k\ge1$ and write $t=t_k$, $\lambda=\lambda_k$, $h=h_k$.
Let $1\le m\le n/(100\lambda^2)$.
We claim that for all large $n$, depending on $k$, there is a polynomial $\mathcal S$ of degree at most $n$ with $\mathcal S(t)=1$ and a zero of order at least $m$ at $a_k$ such that, with $\log$ to base two,
\begin{equation}\label{k:eq-ffilter}
\begin{split}
&\log|\mathcal S|\le-n/\lambda\ \text{on }\mathcal E_k,\qquad\log|\mathcal S|\le-n\ \text{on }\mathcal E_0,\\
&\log|\mathcal S|\le-32n\ \text{on }\textstyle\bigcup_{j\ge1,\,j\ne k}\mathcal D_j\cup\{u_j:j\ge1\}.
\end{split}
\end{equation}
For a point $c'$ put $L_{c'}(x)=(x-c')/(t-c')$, let $J=1024(k+3)$, and take
\[
\mathcal S=L_{a_k}^m\,L_0^{\lfloor n/2\rfloor}\,L_{b_k}^{\lfloor n/\lambda\rfloor}\,L_1^{\lfloor n/(16(k+3))\rfloor}\prod_{1\le j\le J,\,j\ne k}L_{b_j}^{\lfloor64n/\lambda_j\rfloor}\prod_{j=1}^JL_{u_j}.
\]
Its degree is at most $n(1/(100\lambda^2)+1/2+1/\lambda+1/16+1/64)+J<n$ for large $n$, since $\sum_{j\ge1}64/\lambda_j=1/64$.
For $j\ne k$ and $d=\min(j,k)$,
\[
|\zeta_j-\zeta_k|=\frac{2|2^{-j}-2^{-k}|}{\sqrt{1+2^{-2j}}\sqrt{1+2^{-2k}}}\ge\frac45\,2^{-d},
\]
hence $|t-b_j|\ge2^{-d-1}$.
Since $\Im t>2^{-k}$, we have $|t-u|\ge2^{-k}$ for real $u$, in particular for $u=1$ and $u=u_j$.
Also $|t-b_k|=h+r_k$ and $|t-a_k|=2r_k$.

For $|x|\le2$ the factor $L_{a_k}^m$ contributes at most $m(\lambda+2^k+5)\le2\lambda m$ to $\log|\mathcal S|$, the factor $L_{b_k}^{\lfloor n/\lambda\rfloor}$ at most $n(\lambda+2)/\lambda$, the factor $L_1$ at most $n(k+2)/(16(k+3))$, the factors $L_{b_j}$, $j\ne k$, together at most $n\sum_{j\ge1}64(j+3)/\lambda_j=5n/64$, and the last product at most $J(k+2)$.
So, for large $n$, any subset of these factors contributes at most $2n$, and $L_0^{\lfloor n/2\rfloor}$ contributes at most $n/2$ on $|x|\le2$ and at most $-12\lfloor n/2\rfloor$ on $\mathcal E_0$.
This gives the bound on $\mathcal E_0$.
For $j\le J$, $j\ne k$, and $x\in\mathcal D_j$, the factor $L_{b_j}$ contributes at most $-(\lambda_j-j-1)\lfloor64n/\lambda_j\rfloor\le-60n+O_k(1)$.
For $j>J$ and $x\in\mathcal D_j$ or $x=u_j$ we have $|x-1|\le2^{2-j}$, and $L_1$ contributes at most $-(J-k-2)\lfloor n/(16(k+3))\rfloor\le-60n+O_k(1)$.
The points $u_j$, $j\le J$, are zeros of $\mathcal S$.
The other factors contribute at most $5n/2$, which gives the third bound.
For $x\in\mathcal E_k$ we have $|x-t|\le2h$, and every center other than $a_k,b_k$ has distance at least $2^{-k-1}$ from $t$.
Those factors together contribute at most $n\log(1+2^{k+2}h)\le n/(8\lambda)$, the factor $L_{a_k}^m$ at most $2\lambda m\le n/(50\lambda)$, and $L_{b_k}^{\lfloor n/\lambda\rfloor}$ at most $-2\lfloor n/\lambda\rfloor$.
The sum is at most $-n/\lambda$ for large $n$.

\subsubsection*{The error at a site of sufficient age}
Let $s=\lfloor\log_2(2n)\rfloor$.
For fixed $k$ and large $n$ let $s'\le s$ be the last occurrence of the site $k$ and $m=2^{s'}$, and suppose
\begin{equation}\label{k:eq-fage}
s-s'\ge4k+50 .
\end{equation}
Then $m/n\le2^{1-(s-s')}\le1/(100\lambda_k^2)$.
The present block at the site $k$ has $L=2^{s'+2^k}\ge2^{s+1}>2n$.
Later blocks at this site start at order $L$ or later, and earlier ones end at order at most $m$.

Let $\sigma$ be the measure obtained from $\mu$ by deleting $\Phi_{s'}$ and the later blocks at the site $k$, and moving the earlier blocks at the site $k$ to the circle $|x-b_k|=h_k/4$.
Let $\Lambda(g)=(4r_k\zeta_k)^mg^{(m-1)}(a_k)/(m-1)!$, with the derivative in $x$, so that $\Lambda(1/(t-x))=\Psi_{s'}(t)$.
Since $\Phi_{s'}-\Psi_{s'}=O(t^{-L-1})$ and the later blocks are $O(t^{-L})$, the functional $\sigma+\Lambda$ agrees with $\mu$ on polynomials of degree at most $2n-1$.
By the bound after~\eqref{k:eq-fbound}, $\|\sigma\|\le C4^m$.
At $t=t_k$ every measure is evaluated outside its circle, so
\[
\int\frac{d\sigma(x)}{t_k-x}+\Lambda\Bigl(\frac1{t_k-x}\Bigr)=f_p(z_k)+(-2)^m-\sum_{l\ge s'}\Phi_l(t_k)=f_p(z_k)+(-2)^m+o(1),
\]
the sum running over the occurrences of the site $k$, by~\eqref{k:eq-fbound}, since $s'\ge s-2^k+1\to\infty$.

Apply~\eqref{k:eq-fresid} to the functional $\sigma+\Lambda$ at $t=t_k$, with the filter $\mathcal S$ of~\eqref{k:eq-ffilter}.
Since $\mathcal S$ vanishes to order at least $m$ at $a_k\ne t_k$, the terms of $\Lambda$ on the right vanish.
The support of $\sigma$ has positive distance from $t_k$, depending on $k$, and on it $|\mathcal S|\omega_{n,k}\le2^{-n/\lambda_k}$ by~\eqref{k:eq-ffilter}.
By~\eqref{k:eq-fkernel}, with the double integral for the quadratic term, the right side of~\eqref{k:eq-fresid} has modulus at most
\[
C_k2^{-2n/\lambda_k}\bigl(\|\sigma\|+(n+1)^{12}\|\sigma\|^2\bigr)\le C_k'(n+1)^{12}2^{-2n/\lambda_k+4m}=o(1),
\]
since $4m\le n/(25\lambda_k^2)$.
With~\eqref{k:eq-fexact} this gives
\begin{equation}\label{k:eq-ferr}
[n/n]_{f_p}(z_k)-f_p(z_k)=(-2)^{2^{s'}}+o(1)
\end{equation}
under~\eqref{k:eq-fage}, for fixed $k$.
This is the value of the reduced rational function itself.

\subsubsection*{Counting}
\begin{proof}[Proof of Theorem~\ref{th:finite}]
Let $K\ge10$ and $K\le k\le2K$.
Every occurrence of such a site is a multiple of $2^{K-1}$, and different sites never occur at the same integer.
Since $8K+51<2^{K-1}$, at most one of these sites has an occurrence in $[s-8K-50,s]$.
For large $n$ every site in this finite set has occurred, and all but at most one satisfy~\eqref{k:eq-fage}.
By~\eqref{k:eq-ferr}, applied with the largest of the finitely many thresholds, the errors at the other points exceed one.
The normalized full contact was shown after~\eqref{k:eq-fexact}.
\end{proof}

\subsection{Necessary conditions for failure on a small disk}\label{k:su-J}

It is not known whether every germ has one subsequence that converges in capacity on some disk about zero.
This subsection shows what a counterexample would have to look like.
Its entries need a linear number of poles near zero, and the zeros of the denominators must grow quickly between two circles.

\begin{proposition}\label{k:pr-I}
Let $f$ be analytic on a neighborhood of the closed unit disk, let $0<s<1/4$, and consider a sequence of indices along which the reduced entries $[n/n]_f$ have $o(n)$ poles in $|z|\le2s$, counted with multiplicity.
Then the capacity of $E_n(s,\epsilon)$ tends to zero along the sequence for every $\epsilon>0$.
If moreover $s(1+2s)^2<e^{-1}$, the capacity of $B_n(s)$ tends to zero.
\end{proposition}

\begin{proof}
Let $\tilde P/\tilde Q=[n/n]_f$ be the reduced pair, rescaled so that $\|\tilde Q\|=1$, and let $d=\max(\deg\tilde P,\deg\tilde Q)\le n$.
By Lemma~\ref{le:reduced}(b) the contact is at least $n+d+1$.
Since $\tilde P$ is the Taylor polynomial of degree $d$ of $\tilde Qf$, the argument of Lemma~\ref{k:le-cross}(1) gives $\|\tilde Qf-\tilde P\|\le(n+2)\|f\|$.
So $|\tilde Qf-\tilde P|\le(n+2)\|f\|s^{n+d+1}$ on $|z|\le s$.
Write $\tilde Q=cV\prod_{|u|>2s}(z-u)$, where $V$ is the monic product over the $m$ roots in $|z|\le2s$.
Then $|c|\prod_u(1+|u|)\ge\|\tilde Q\|=1$.
For $|z|\le s$ and $|u|>2s$ we have $|z-u|/(1+|u|)\ge s/(1+2s)$, and for $|u|\le2s$ we have $1+|u|\le1+2s$.
Hence $|\tilde Q(z)|\ge|V(z)|(1+2s)^{-m}(s/(1+2s))^{d}$, and off the zeros of $\tilde Q$
\begin{equation}\label{k:eq-I}
|f-\tilde P/\tilde Q|\le(n+2)\|f\|s^{n+1}(1+2s)^{d+m}/|V(z)|\le(n+2)\|f\|s\bigl[s(1+2s)^2\bigr]^n/|V(z)|.
\end{equation}
The base $s(1+2s)^2$ is less than one for $s<1/4$.
So for fixed $\epsilon$ the set $E_n(s,\epsilon)$ lies in $\{|V|\le\epsilon^{-1}(n+2)\|f\|s[s(1+2s)^2]^n\}$, together with the roots of $V$.
Since $V$ is monic, $\|V\|\ge1$.
If this set had capacity at least $b>0$, Lemma~\ref{le:cap}(c) would give a lower bound $e^{-L_bm}$ for the right side, which is impossible when $m=o(n)$.
For $B_n(s)$ replace $\epsilon^{-1}$ by $e^n$ and use $es(1+2s)^2<1$.
\end{proof}

Consequently, suppose that no closed disk about zero carries a subsequence along which the capacity of $B_n(s)$ tends to zero.
Then for every $s$ with $s(1+2s)^2<e^{-1}$ there is $c_s>0$ such that every sufficiently late entry has at least $c_sn$ poles in $|z|\le2s$.
By Theorem~\ref{th:F2}, \eqref{k:eq-large} holds for infinitely many $N$ with some $C$, for every choice of unit representatives.
These conditions are necessary for failure.
We do not claim that they are sufficient, and a pole count alone gives no lower bound on the actual errors.

The next theorem gives a stronger necessary condition.
It uses the following comparison for a difference of two polynomials.
Write $Z_\rho(V)$ for the number of zeros of a nonzero polynomial $V$ in $|z|\le\rho$, with multiplicity.

\begin{lemma}\label{k:le-compare}
Let $0<R<1/4$ and $d\ge1$.
Let $A,B$ and $W=A-B$ be nonzero polynomials of degree at most $d$ with $Z_{R/4}(A)>\deg W$.
Then
\begin{equation}\label{k:eq-compare}
M_R\log|A/B|\le100\bigl(Z_R(A)+\deg W\bigr)+c_R\log(2d),
\end{equation}
where $c_R$ depends only on $R$.
\end{lemma}

No zero count of $B$ appears in the main term.

\begin{proof}
Cancel a common factor $G$ of $A$ and $B$ from $A$, $B$ and $W$.
The ratio is unchanged and the right side can only decrease.
The hypothesis persists, since $Z_{R/4}(A/G)\ge Z_{R/4}(A)-\deg G>\deg W-\deg G$.
So we may assume $A$ and $B$ coprime.
The ratio $A/B$ is not constant.
Indeed $A=\gamma B$ would give $W=(1-\gamma)B$ with $\gamma\ne1$, so $Z_{R/4}(A)=Z_{R/4}(W)\le\deg W$.
Put
\[
U=\tfrac12\log(|A|^2+|B|^2),\quad J_0=A'B-AB',\quad v=U-\log|B|,\quad\phi=U+\log|J_0|-\log|ABW|.
\]
Then $J_0\ne0$, $U$ is smooth, $v\ge0$ and $v\ge\log|A/B|$.
Let $\mathcal L=\Delta/(2\pi)$, so that $\mathcal L\log|V|$ is the zero counting measure $\nu_V$ of a polynomial $V$.

\emph{Step 1. A bound for $\mathcal L(v-\phi^+)$.}
We claim that, as distributions,
\begin{equation}\label{k:eq-Lap}
\mathcal L(v-\phi^+)\le\nu_A+\nu_W+\tfrac1\pi\,d\mathrm{area},\qquad\phi^+=\max(\phi,0).
\end{equation}
A direct computation gives $\Delta\log(|A|^2+|B|^2)=4|J_0|^2/(|A|^2+|B|^2)^2$, so $\mathcal LU$ has density $|J_0|^2/(\pi e^{4U})$.
Since $|A||B|\le e^{2U}/2$ and $|W|\le|A|+|B|\le\sqrt2e^U$, we have $|ABW|\le e^{3U}$.
So where $\phi\le0$ we get $|J_0|\le|ABW|e^{-U}\le e^{2U}$, and the density is at most $1/\pi$.
Off the zeros of $ABWJ_0$ the function $\phi$ differs from $U$ by a harmonic function.
Kato's inequality gives $\mathcal L\phi^+\ge\mathbf1_{\{\phi>0\}}\mathcal LU$ there.
At a zero $u$ of $ABWJ_0$ write $\phi=\kappa\log|z-u|+(\text{smooth})$ near $u$, with $\kappa=\operatorname{ord}_uJ_0-\operatorname{ord}_u(ABW)$.
If $\kappa>0$ then $\phi^+=0$ near $u$.
If $\kappa<0$ then $\phi^+=\phi$ near $u$, and $\mathcal L\phi^+$ has the atom $\kappa\ge-\operatorname{ord}_u(ABW)$ at $u$.
Hence $\mathcal L\phi^+\ge\mathcal LU-\tfrac1\pi\,d\mathrm{area}-\nu_A-\nu_B-\nu_W$.
Subtracting this from $\mathcal Lv=\mathcal LU-\nu_B$ gives~\eqref{k:eq-Lap}.

\emph{Step 2. The mean of $\phi^+$.}
From $B=A-W$ and $A=B+W$ we get $J_0=W'A-WA'=W'B-WB'$.
Since $e^U\le|A|+|B|$,
\[
e^\phi\le\frac{|J_0|}{|BW|}+\frac{|J_0|}{|AW|}\le\Bigl|\frac{A'}A\Bigr|+\Bigl|\frac{B'}B\Bigr|+2\Bigl|\frac{W'}W\Bigr|.
\]
The right side is at most $\sum_k|z-u_k|^{-1}$ over a list of at most $4d$ points $u_k$.
By subadditivity of the square root, $e^{\phi/2}\le\sum_k|z-u_k|^{-1/2}$.
Rotating $u_k$ onto the real axis and using $|Re^{it}-u_k|\ge R|\sin t|$, the mean of $|z-u_k|^{-1/2}$ on $|z|=R$ is at most $c_0R^{-1/2}$ with an absolute $c_0$.
Since $\phi^+\le2\log(1+e^{\phi/2})$ and the logarithm is concave, Jensen's inequality gives $M_R\phi^+\le2\log(1+4dc_0R^{-1/2})$.
This is at most $c_R'\log(2d)$.

\emph{Step 3. A lower bound for $v$ inside.}
Put $g=v-\phi^+$.
For $|z|<R$ the Green function of the disk is $G(z,w)=\log|(R^2-\bar wz)/(R(z-w))|\ge0$, with $\mathcal LG(\cdot,w)=-\delta_w$.
The Riesz decomposition and~\eqref{k:eq-Lap} give, for $|z|\le R/2$ off the singularities,
\[
g(z)\ge\int P(z,\zeta)g(\zeta)\,\frac{|d\zeta|}{2\pi R}-\int G(z,w)\,d\Bigl(\nu_A+\nu_W+\tfrac1\pi\,d\mathrm{area}\Bigr)(w),
\]
where the measures are restricted to $|w|<R$ and $P$ is the Poisson kernel.
Here we use radii increasing to $R$ that avoid the finitely many singular circles, and the continuity in $\rho$ of the circle means of $v$ and $\phi^+$.
The circle integrals converge by uniform integrability.
For a root on $|z|=R$, the logarithm on circles with radii $\rho\to R$ is bounded in absolute value by $C+|\log|\theta-\arg u||$ near its angular singularity, using $|\rho e^{i\theta}-Re^{i\arg u}|\ge c|\theta-\arg u|$ for $\rho\ge R/2$.
For other roots it is uniformly continuous near the limiting circle.
The same bound works after taking positive parts and multiplying by the Poisson kernel.
For $|z|\le R/2$ the Poisson kernel lies between $1/3$ and $3$.
As $v\ge0$ and $\phi^+\ge0$, the boundary term is at least $\frac13M_Rv-3M_R\phi^+$.
The area term is at most an absolute constant, since $\int_{|w|<R}G(z,w)\,d\mathrm{area}(w)=O(R^2)$.
For $|z|,|u|<R$ we have $G(z,u)\le\log(2R/|z-u|)$.
Since $v\ge g$, we obtain
\begin{equation}\label{k:eq-inner}
v(z)\ge\tfrac13M_Rv-c_R''\log(2d)-\sum_{\substack{u\text{ root of }AW\\|u|<R}}\log\frac{2R}{|z-u|}\qquad(|z|\le R/2).
\end{equation}

\emph{Step 4. Rouch\'e.}
For a root $u$ with $|u|<R$ and $|z|=t$ we have $|z-u|\ge|t-|u||$.
The average over $t\in[R/3,R/2]$ of $\log(2R/|t-|u||)$ is at most $\log2+6\int_\R\log^+(1/|x|)\,dx=\log2+12$.
The number of roots of $AW$ in $|u|<R$ is at most $Z_R(A)+\deg W$.
So there is $t\in[R/3,R/2]$, avoiding any given finite set, on which the sum in~\eqref{k:eq-inner} is at most $2(\log2+12)(Z_R(A)+\deg W)$.
Suppose the right side of~\eqref{k:eq-inner} exceeds $\log\sqrt2$ on $|z|=t$.
Then $\frac12\log(1+|A/B|^2)>\frac12\log2$, that is, $|A|>|B|=|A-W|$ there.
By Rouch\'e's theorem $A$ and $W$ have the same number of zeros in $|z|<t$.
But $t>R/4$, so $A$ has more than $\deg W$ zeros there.
This contradiction shows $\frac13M_Rv\le\log\sqrt2+c_R''\log(2d)+2(\log2+12)(Z_R(A)+\deg W)$.
Since $6(\log2+12)<100$ and $M_R\log|A/B|\le M_Rv$, the lemma follows.
\end{proof}

\begin{remark}\label{k:re-sameradius}
The hypothesis $Z_{R/4}(A)>\deg W$ cannot be replaced by $Z_R(A)>\deg W$, even at the price of any bound linear in $Z_R(A)+\deg W$ plus a multiple of $\log(2d)$.
Let $x=z/R$, $d\ge1$, $B=-(1+\varepsilon)x^2((1+x)/2)^d$, $A=1+B$ and $W=1$.
For $\varepsilon=0$ the term $x^2((1+x)/2)^d$ has modulus less than one on $|x|\le1$ except at $x=1$, where it equals one with nonzero derivative.
For small $\varepsilon>0$ the polynomial $A$ therefore has exactly one zero in $|x|\le1$, a simple real zero in $(0,1)$, so $Z_R(A)=1>\deg W$.
But Jensen's formula gives $M_R\log|A|\ge0$ and $M_R\log|B|=\log(1+\varepsilon)-d\log2$, so $M_R\log|A/B|\ge d\log2-\log(1+\varepsilon)$.
This is why the proof of Theorem~\ref{th:J} below counts zeros on two circles.
\end{remark}

We now fix the setting of the next two theorems.
Let $f$ be analytic on a neighborhood of the closed unit disk, with unit representatives.
For a positive integer $N$ and $N\le i\le3N$ put
\[
T_N(z)=\sum_{k=0}^{6N}c_kz^k+z^{6N+1},\qquad \tilde H_i=\frac{Q_iT_N-P_i}{z^{2i+1}}.
\]
The contact equations for $i\le3N$ involve only the coefficients through $z^{6N}$, so $Q_iT_N-P_i$ vanishes to order $2i+1$.
Since $\deg(Q_iT_N)=\deg Q_i+6N+1>\deg P_i$, each $\tilde H_i$ is a nonzero polynomial of degree at most $6N-i$.
As in Lemma~\ref{k:le-cross}, $\|\tilde H_i\|\le(i+2)\|T_N\|$, and $\|T_N\|\le1+\sum_k|c_k|$ is bounded independently of $N$.
Expanding gives, for $N\le i<j\le3N$,
\begin{equation}\label{k:eq-WD}
W_{ij}=\tilde H_iQ_j-z^{2(j-i)}\tilde H_jQ_i .
\end{equation}

\begin{theorem}\label{th:J}
Let $f$ be analytic on a neighborhood of the closed unit disk, with unit representatives.
Suppose that for every $s>0$ the capacity of $B_n(s)$ has positive lower limit as $n\to\infty$.
This holds in particular if no subsequence converges to $f$ in capacity on any disk about zero.
Then there is $C\ge1$ for which~\eqref{k:eq-large} holds for infinitely many $N$.
For any such $C$ fix $0<R<1/4$ and put $r=R/4$ and $L=\log(1/R)$.
Form the directed graph on the integers $N,\dots,3N$ with an edge $i\to j$ exactly when
\[
0<j-i\le a_{ij}(r),\qquad a_{ij}(\rho)=Z_\rho(\tilde H_i)+Z_\rho(Q_j).
\]
For all sufficiently large $N$ satisfying~\eqref{k:eq-large} there is a path from $N$ to $3N$.
Every shortest such path has a number of edges bounded independently of $N$, and satisfies
\begin{equation}\label{k:eq-J}
\sum_{i\to j}a_{ij}(r)\le12N,\qquad
\sum_{i\to j}\bigl(a_{ij}(R)-a_{ij}(r)\bigr)\ge N\Bigl(\frac{L-C-3\log2}{100}-14-o(1)\Bigr),
\end{equation}
with sums over the edges of the path and $o(1)$ for fixed $R$ as $N\to\infty$.
In particular some edge of the path has $a_{ij}(R)/a_{ij}(r)\ge\bigl((L-C-3\log2)/100-2-o(1)\bigr)/12$.
\end{theorem}

Thus, if~\eqref{k:eq-large} holds infinitely often and, for arbitrarily small $R$, the ratios $a_{ij}(R)/a_{ij}(r)$ on the edges of the graph are $o(\log(1/R))$ along infinitely many of those $N$, then some disk about zero carries a subsequence along which the capacity of $B_n(s)$ tends to zero.
By Lemma~\ref{le:reduced}(b) one may then use entries with normalized full contact.

\begin{proof}
The hypothesis in the second sentence implies the first, because $E_n(s,\epsilon)\subset B_n(s)$ once $e^{-n}<\epsilon$.
Theorem~\ref{th:F2} gives $C$.
Since $r<1/16$, the number $s=r/2$ satisfies $s(1+2s)^2<e^{-1}$.
By Proposition~\ref{k:pr-I} and the hypothesis, there is $c_r>0$ such that the reduced denominator at every large index $i$ has at least $c_ri$ zeros in $|z|\le r$.
Every homogeneous $Q_i$ is a multiple of the reduced denominator, so $Z_r(Q_i)\ge c_ri$.
Hence every step of length at most $\lfloor c_rN\rfloor$ is an edge, and a shortest path $N=i_0<i_1<\dots<i_p=3N$ has $p\le\lceil2N/\lfloor c_rN\rfloor\rceil\le4/c_r+1$ for all sufficiently large $N$.

For $0\le k\le p-2$ minimality excludes the edge $i_k\to i_{k+2}$, so $Z_r(\tilde H_{i_k})+Z_r(Q_{i_{k+2}})<i_{k+2}-i_k$.
Summing over $k$, the left sides contain every term of $\sum a_{ij}(r)$ except $Z_r(\tilde H_{i_{p-1}})\le5N$ and $Z_r(Q_{i_1})\le3N$.
The right sides sum to at most $4N$.
This gives the first bound in~\eqref{k:eq-J}, which is also clear when $p=1$.

Put $\lambda_i=M_R\log|\tilde H_i|-M_R\log|Q_i|$.
For an edge $i\to j$ let $h=j-i$ and apply Lemma~\ref{k:le-compare} with $A=\tilde H_iQ_j$, $B=z^{2h}\tilde H_jQ_i$ and $W=W_{ij}$.
These have degree at most $8N$.
If $W\ne0$, then $Z_r(A)=a_{ij}(r)\ge h>\deg W$.
Since $M_R\log|A/B|=\lambda_i-\lambda_j+2hL$ and $Z_R(A)=a_{ij}(R)$, we get
\begin{equation}\label{k:eq-J9}
\lambda_i-\lambda_j+2hL\le100\bigl(a_{ij}(R)+h\bigr)+c_R\log(16N).
\end{equation}
If $W=0$ then $A=B$ and the left side is zero, so~\eqref{k:eq-J9} holds as well.
At the first endpoint, \eqref{k:eq-WD} with $j=N+1$ gives $\tilde H_N(0)Q_{N+1}(0)=W_{N,N+1}$.
Since $|Q_{N+1}(0)|\le1$ and $M_R\log|Q_N|\le0$, subharmonicity gives $\lambda_N\ge\log|\tilde H_N(0)|\ge-CN$.
At the last endpoint, Lemma~\ref{k:le-poly}(3) gives $M_R\log|Q_{3N}|\ge3N\log(R/2)$, so $\lambda_{3N}\le3N\log(2/R)+O_f(\log N)$.
Summing~\eqref{k:eq-J9} along the path, where $\sum h=2N$ and the number of edges is bounded,
\[
N(L-C-3\log2)-O_f(\log N)\le100\sum a_{ij}(R)+200N+o(N).
\]
Subtracting the first bound of~\eqref{k:eq-J} gives the second.
Finally $\sum a_{ij}(r)\ge\sum h=2N$, so the largest ratio $a_{ij}(R)/a_{ij}(r)$ on the path is at least $\sum a_{ij}(R)/\sum a_{ij}(r)\ge\sum a_{ij}(R)/(12N)$.
\end{proof}

\subsection{Weak limits of the denominator zeros}\label{k:su-K}

The next sufficient condition involves only the denominators.
Pad the degree to the index by zeros at infinity, and put
\begin{equation}\label{k:eq-sigma}
\sigma_i=\frac1i\Bigl(\sum_{Q_i(u)=0}\delta_u+(i-\deg Q_i)\delta_\infty\Bigr),
\end{equation}
a probability on the Riemann sphere, with zeros counted by multiplicity.

\begin{theorem}\label{th:K}
Let $f$ be analytic at zero, with unit representatives after the normalization.
If the probabilities $\sigma_i$ converge weakly on the Riemann sphere, then there are a closed disk of positive radius about zero and one diagonal subsequence along which the capacity of $B_n(s)$ tends to zero.
The same conclusion holds under each of the following weaker hypotheses, for a sequence of $N$ satisfying~\eqref{k:eq-large}.
\begin{enumerate}
\item For every dyadic rational $t\in[1,3]$ the probabilities $\sigma_{\lfloor tN\rfloor}$ converge weakly to one common limit.
\item For every dyadic rational $t\in[1,3]$ they converge weakly to a rotation invariant limit $\sigma(t)$, possibly depending on $t$.
\item For every dyadic rational $t\in[1,3]$ they converge weakly to a limit $\sigma(t)$, and the sums $\sum\|t\sigma(t)-s\sigma(s)\|$ over successive points of the uniform dyadic partitions of $[1,3]$ are bounded, where $\|\cdot\|$ is the total variation norm.
\end{enumerate}
The assertions also hold when $Q_i$ in~\eqref{k:eq-sigma} is replaced by the reduced denominator, with padding at infinity to degree $i$.
By Lemma~\ref{le:reduced}(b) the subsequence may consist of entries with normalized full contact.
\end{theorem}

\begin{proof}
By the normalization $f$ is analytic beyond the closed unit disk.
If for every $C$ the inequality~\eqref{k:eq-large} holds for only finitely many $N$, then $|W_{i,i+1}|^{1/i}\to0$ and Theorem~\ref{th:F2} gives the full sequence.
Under full weak convergence, every sequence of $N$ satisfying~\eqref{k:eq-large} satisfies hypothesis (1).
So it suffices to treat a sequence of $N$ satisfying~\eqref{k:eq-large} and one of (1)--(3).
Suppose that the conclusion fails.

\emph{Step 1. Angular functions.}
For $R>0$ and $u$ on the sphere let
\[
k_R(\theta,u)=\log\frac{|Re^{i\theta}-u|}{\max(R,|u|)},\qquad k_R(\theta,0)=k_R(\theta,\infty)=0,
\]
and $b_t(\theta)=t\int k_R(\theta,u)\,d\sigma(t)(u)$, with the dependence on $R$ implicit.
By Jensen's formula $k_R(\cdot,u)$ has angular mean zero.
For a root $u\ne0$ put $x=\min(R/|u|,|u|/R)$.
Then $|Re^{i\theta}-u|/\max(R,|u|)\in[1-x,1+x]$, so
\begin{equation}\label{k:eq-kernel}
\sup_\theta|k_R(\theta,u)|\le-\log(1-x),\qquad\int_0^\infty\sup_\theta|k_R(\theta,u)|\,\frac{dR}R\le2\int_0^1\frac{-\log(1-x)}x\,dx=\frac{\pi^2}3 .
\end{equation}
For $|z|=R$ off the roots of $Q_i$, put $m_i=M_R\log|Q_i|$ and $b_{i,N}(\theta)=(\log|Q_i(Re^{i\theta})|-m_i)/N$.
By Jensen's formula $b_{i,N}(\theta)=(i/N)\int k_R(\theta,u)\,d\sigma_i(u)$.

\emph{Step 2. Uniform convergence of the angular functions.}
We claim that after one further extraction of $N$, for almost every $R\in(0,1/4)$ and every dyadic $t$,
\begin{equation}\label{k:eq-K3}
\sup_\theta|b_{\lfloor tN\rfloor,N}(\theta)-b_t(\theta)|\longrightarrow0 .
\end{equation}
Truncate the kernel from below at $-m$, with $m\ge2$.
On a compact interval of radii in $(0,1/4)$ the truncated kernels form a compact family of continuous functions of $u$ on the sphere, in the uniform norm.
Weak convergence and $\lfloor tN\rfloor/N\to t$ therefore give uniform convergence of their integrals in $\theta$ and $R$.
The discarded part vanishes for $|u|>1$, since then $|Re^{i\theta}-u|/|u|\ge3/4$.
For $|u|\le1$ its angular supremum is at most $\log^+\bigl(e^{-m}/|R-|u||\bigr)$, whose integral over all $R$ is $2e^{-m}$.
Hence the integral over the compact interval of radii of the left side of~\eqref{k:eq-K3} has upper limit at most $12e^{-m}$, for every $m$.
This is convergence in $L^1(dR)$.
For each fixed dyadic $t$, summability of the integrated tail upper bounds gives, for almost every $R$, uniform convergence in $\theta$ of the truncated integrals defining $b_t$, so $b_t$ is continuous in $\theta$ at these radii.
Extracting for countably many intervals and all dyadic $t$, intersecting these sets of full measure, and omitting the countably many radii that meet roots, gives~\eqref{k:eq-K3}.

\emph{Step 3. A comparison along a partition.}
Fix $R$ satisfying~\eqref{k:eq-K3} and put $L=\log(1/R)$.
We claim that
\begin{equation}\label{k:eq-K4}
\sup_{\mathcal T}\sum_{(s,t)\in\mathcal T}\max_\theta\bigl(b_s(\theta)-b_t(\theta)\bigr)\ge\tfrac12\bigl(L-C-3\log4\bigr),
\end{equation}
where $\mathcal T$ runs over the uniform dyadic partitions of $[1,3]$ and the sum is over successive points.
Since the conclusion fails, Proposition~\ref{k:pr-I} gives $c>0$ such that every late reduced denominator at index $j$ has at least $cj$ zeros in $|z|\le R/32$.
Choose a uniform dyadic partition so fine that for all large $N$ every successive pair $i=\lfloor sN\rfloor$, $j=\lfloor tN\rfloor$ has $h=j-i\le cN$.
Then $Q_j$ has at least $h$ zeros in $|z|\le R/32$.
Let $V$ be the monic product of $h$ of them and put $F=z^{2h}\tilde H_jQ_i$.
By~\eqref{k:eq-WD}, $F+W_{ij}=\tilde H_iQ_j$ is divisible by $V$, and $\deg W_{ij}<h$.
So $-W_{ij}$ is the remainder of $F$ modulo $V$.
For $|z|=R$ this remainder equals
\[
\frac1{2\pi i}\int_{|\zeta|=R/4}\frac{F(\zeta)}{V(\zeta)}\,\frac{V(\zeta)-V(z)}{\zeta-z}\,d\zeta .
\]
Indeed the integral is a polynomial in $z$ of degree less than $h$.
For $|z|<R/4$ Cauchy's formula shows that it equals $F(z)$ minus $V(z)$ times an analytic function, so it agrees with $F$ modulo $V$, with multiplicity.
On the two circles $|V(z)/V(\zeta)|\le(33/7)^h$, $|\zeta-z|\ge3R/4$, and $|F(\zeta)|\le(R/4)^{2h}\|\tilde H_jQ_i\|_R$.
Hence, using the maximum principle,
\[
\|W_{ij}\|_R\le\tfrac13\bigl(1+(33/7)^h\bigr)16^{-h}R^{2h}\|\tilde H_jQ_i\|_R\le R^{2h}\|\tilde H_jQ_i\|_R,
\]
and so $\|\tilde H_iQ_j\|_R\le2R^{2h}\|\tilde H_jQ_i\|_R$.
This compares products of polynomials, and avoids splitting either norm into two factors.
Let $\varrho=\max_{|z|=R}|Q_i/Q_j|$ and $s_i=\log\|\tilde H_iQ_i\|_R-2m_i$.
Then $\|\tilde H_iQ_i\|_R\le\varrho\|\tilde H_iQ_j\|_R\le2R^{2h}\varrho^2\|\tilde H_jQ_j\|_R$.
Since $\log\varrho=N\max_\theta(b_{i,N}-b_{j,N})+m_i-m_j$, taking logarithms gives
\begin{equation}\label{k:eq-K5}
s_i-s_j+2hL\le2N\max_\theta\bigl(b_{i,N}(\theta)-b_{j,N}(\theta)\bigr)+\log2 .
\end{equation}
At the first endpoint $\log\|\tilde H_NQ_N\|_R\ge M_R\log|\tilde H_NQ_N|\ge\log|\tilde H_N(0)|+m_N$, so $s_N\ge\log|\tilde H_N(0)|-m_N\ge-CN$, using $m_N\le0$ and $|\tilde H_N(0)|\ge|W_{N,N+1}|$.
At the last endpoint $\log\|Q_{3N}\|_R\le m_{3N}+3N\log2$ by Jensen's formula and $|z-u|\le2\max(R,|u|)$, and $m_{3N}\ge3N\log(R/2)$ by Lemma~\ref{k:le-poly}(3).
So $s_{3N}\le3N\log(4/R)+O_f(\log N)$.
Summing~\eqref{k:eq-K5} over the partition, with $\sum h=2N$,
\begin{equation}\label{k:eq-Ksum}
N(L-C-3\log4)-p\log2-O_f(\log N)\le2N\sum_{i\to j}\max_\theta(b_{i,N}-b_{j,N}),
\end{equation}
where $p$ is the number of steps.
Dividing by $2N$ and letting $N\to\infty$ along the extracted sequence, \eqref{k:eq-K3} gives~\eqref{k:eq-K4}.

\emph{Step 4. Contradiction.}
Each term in~\eqref{k:eq-K4} is nonnegative, since $b_s-b_t$ has angular mean zero.
Under (2) every $b_t$ is constant in $\theta$ with mean zero, hence zero, and~\eqref{k:eq-K4} fails for small $R$.
Under (1), with common limit $\sigma$, we have $b_t=tb_1$ and the left side of~\eqref{k:eq-K4} is $2\max_\theta(-b_1)$.
By~\eqref{k:eq-kernel} and Tonelli's theorem, $\int_0^{1/4}\max_\theta|b_1|\,dR/R\le\pi^2/3$.
The right side of~\eqref{k:eq-K4} has divergent integral against $dR/R$ near zero, a contradiction.
Under (3), $b_s-b_t=\int k_R\,d(s\sigma(s)-t\sigma(t))$, so $\max_\theta(b_s-b_t)\le\int\sup_\theta|k_R(\theta,u)|\,d|s\sigma(s)-t\sigma(t)|(u)$.
By~\eqref{k:eq-kernel} the integral against $dR/R$ of the sum over a uniform partition is at most $\pi^2/3$ times the bound on the variation sums.
The sums increase under refinement, by $\max(\alpha+\beta)\le\max\alpha+\max\beta$.
Monotone convergence bounds the integral of the left side of~\eqref{k:eq-K4}, again a contradiction.

\emph{Step 5. Reduced denominators.}
Let $\tilde Q_i$ be the reduced denominator and $h_i$ the reduced degree.
By Lemma~\ref{le:reduced}(b), $(z^{i-h_i}\tilde P_i,z^{i-h_i}\tilde Q_i)$, rescaled to unit norm, are unit representatives.
Their padded zero measures differ from those of the reduced denominators only by moving mass between $0$ and $\infty$.
Both points contribute zero to $k_R$, so Steps 1--4 apply verbatim.
It remains to see that~\eqref{k:eq-large} for one choice of representatives implies it for this choice, at the same $N$.
Write two representatives at $N$ and $N+1$ as $g_N(\tilde P_N,\tilde Q_N)$ and $g_{N+1}(\tilde P_{N+1},\tilde Q_{N+1})$.
Their cross polynomial times $z^{2N+1}$ is $g_Ng_{N+1}(\tilde P_{N+1}\tilde Q_N-\tilde P_N\tilde Q_{N+1})$, a nonzero constant times $z^{2N+1}$.
So $g_N$ and $g_{N+1}$ are constant multiples of powers $z^{e_N}$ and $z^{e_{N+1}}$.
Comparing degrees, $2N+1\le e_N+e_{N+1}+h_N+h_{N+1}$ with $e_N\le N-h_N$ and $e_{N+1}\le N+1-h_{N+1}$, so both are equalities.
Hence the two choices agree up to unimodular scalars at $N$ and $N+1$, and $|W_{N,N+1}|$ is the same.
\end{proof}

When the radius may vary, the comparison~\eqref{k:eq-K5} gives a bound with no hypothesis at all.

\begin{theorem}\label{th:K1}
Let $f$ be analytic on a neighborhood of the closed unit disk, with unit representatives, and suppose that~\eqref{k:eq-large} holds for infinitely many $N$.
Fix $X\ge8(C+12)$.
For every sufficiently large such $N$ there is an index $i\in[N,3N]$ such that $[i/i]_f$ has at most $2304N/X^2$ poles in $|z|\le e^{-X}$, counted with multiplicity, and
\begin{equation}\label{k:eq-K6}
\operatorname{cap}\bigl\{|z|\le e^{-X}/2:\ |[i/i]_f(z)-f(z)|\ge e^{-i}\bigr\}\le\exp(-X^3/100000).
\end{equation}
Consequently, for every germ analytic at zero, after the normalization, \eqref{k:eq-K6} holds for infinitely many $i$, for each sufficiently large fixed $X$.
\end{theorem}

The bound in~\eqref{k:eq-K6} becomes small only by shrinking the disk.
It does not give a single disk on which the capacity tends to zero.

\begin{proof}
Let $m$ be the minimum over $i\in[N,3N]$ of the number of poles of $[i/i]_f$ in $|z|\le e^{-X}$.
If $m=0$ the pole bound is trivial.
Let $m>0$, so that $m\le N$.
Partition the integers from $N$ to $3N$ into $p=\lceil2N/m\rceil\le3N/m$ steps of length $m$, the last possibly shorter, so that $p\le2N$.
Let $X/2\le L\le3X/4$ and $R=e^{-L}$.
Then $e^{-X}\le e^{-X/4}R\le R/32$.
Every homogeneous $Q_j$ contains the reduced poles, so it has at least $m\ge h$ zeros in $|z|\le R/32$ for every step of length $h$.
The derivation of~\eqref{k:eq-K5} and~\eqref{k:eq-Ksum} uses no limiting measure.
So~\eqref{k:eq-Ksum} holds for this partition, for every such $R$ outside the finitely many radii of roots.
Its left side is at least $N(X/2-C-8\log2-o(1))\ge NX/4$ for large $N$, uniformly in $L$, since $X/4>C+8\log2$.
Integrating over $L\in[X/2,3X/4]$ gives
\[
\frac{X^2}{32}\le\sum_{i\to j}\int\max_\theta(b_{i,N}-b_{j,N})\,dL\le\sum_{i\to j}\int_0^\infty\bigl(\sup_\theta|b_{i,N}|+\sup_\theta|b_{j,N}|\bigr)\,dL .
\]
By~\eqref{k:eq-kernel}, with $dL=dR/R$ and at most $i\le3N$ roots, each integral of $\sup_\theta|b_{i,N}|$ is at most $(i/N)\pi^2/3\le\pi^2<12$.
So $X^2/32\le24p\le72N/m$, that is, $m\le2304N/X^2$.

Take $i$ attaining the minimum and let $s=e^{-X}/2$.
Apply~\eqref{k:eq-I} with this $s$, so $2s=e^{-X}$ and $V$ is the monic product over the $m$ poles in $|z|\le e^{-X}$.
Since $(1+e^{-X})^2\le2$ we have $s(1+2s)^2\le e^{-X}$.
As $X/2-1>0$, the set in~\eqref{k:eq-K6} lies in $\{|V|\le e^{-iX/2}\}$ for large $N$, poles of $[i/i]_f$ included.
If $m=0$ this set is empty.
Otherwise suppose its capacity exceeds $b=\exp(-X^3/100000)$.
Take a compact subset $E$ of capacity greater than $b$, and its equilibrium measure $\mu$.
For the kernel $\log(2/|z-w|)$ the energy is $I_0=\log(2/\operatorname{cap}E)<\log(2/b)$.
As in the proof of Lemma~\ref{le:cap}(c), the normalized restriction $\nu$ of $\mu$ to $\{p\le2I_0\}$ satisfies $\int\log(1/|z-u|)\,d\nu\le4I_0$ for every $u\in\C$.
Hence $\sup_E|V|\ge\exp(-4mI_0)$, and
\[
\frac{NX}2\le\frac{iX}2\le4m\log\frac2b\le\frac{9216N}{X^2}\Bigl(\log2+\frac{X^3}{100000}\Bigr).
\]
Since $X\ge104$, the right side is less than $NX(9216\log2/104^3+0.0922)<NX/2$.
This contradiction proves~\eqref{k:eq-K6}.

For the last assertion, if~\eqref{k:eq-large} holds infinitely often for some $C$, take $X\ge8(C+12)$.
Otherwise $|W_{i,i+1}|^{1/i}\to0$, and Theorem~\ref{th:F2} gives a disk $|z|\le s$ on which the capacity of $B_n(s)$ tends to zero.
For $e^{-X}/2\le s$ the set in~\eqref{k:eq-K6} is contained in $B_i(s)$, so~\eqref{k:eq-K6} holds for all large $i$.
\end{proof}

Lubinsky proved in~\cite[Theorem 1.1]{Lubinsky95} that for every $0<\delta<1$ there are infinitely many indices with at most $\delta n$ poles in $|z|<\exp(-19/\delta)$.
His Theorem~1.3 and its proof bound the capacity of the exceptional set on a disk whose radius is chosen in terms of the desired bound, using the inner factor of the denominator.
Combining the inverse linear pole fraction in $\log(1/\text{radius})$ with that estimate yields a bound of the form $\exp(-cX^2)$.
Theorem~\ref{th:K1} gives an inverse square pole fraction and a cubic exponent, at an index in every late window of~\eqref{k:eq-large}.
Neither result gives a limit zero on one fixed disk.

\subsection{Which forms of the subsequence question are decided}\label{su:capwhich}

The question of Baker, Gammel and Wills has many weaker forms.
They differ in the domain, in the mode of convergence and in whether the subsequence may depend on the point.
The table records what this paper proves for functions meromorphic in $\DD$ and regular at zero, unless another class is named.
Each open form is stated in full, with its source and the partial results, once, in Section~\ref{se:open}, and the table points to it.
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{p{6.6cm}p{7.4cm}}
Form of the question&Status\\\hline
One subsequence in area on all compact subsets of $\DD$&False, by Theorem~\ref{th:C}.\\
One subsequence in capacity on all compact subsets of $\DD$&False, by Theorem~\ref{th:C}, since area bounded below gives capacity bounded below.\\
One subsequence converging pointwise at all regular points, or almost everywhere in $\DD$&False, by Theorem~\ref{th:C} and dominated convergence. Two fixed subsequences suffice for the unperturbed example of Theorem~\ref{th:C} (Theorem~\ref{th:H}).\\
One subsequence in planar measure on one disk about zero&True, by Theorem~\ref{th:F}. This proves Lubinsky's Conjecture 3.10, which asks for measure or capacity.\\
One subsequence in capacity on all compact subsets of $\DD$, under the Hankel condition of Theorem~\ref{th:hankel} or for zero rate&True, by Theorems~\ref{th:hankel} and~\ref{th:Gopen}.\\
Subseries of the counterexample, weighted blocks: one subsequence, or the full diagonal, in capacity on all compact subsets of $\DD$&Decided by the support of the weights (Theorem~\ref{th:Dw}). For computable germs the existence question is $\Pi^0_2$-complete (Proposition~\ref{pr:Pi2}).\\
One subsequence in capacity on one disk about zero&Open in general, Problem~\ref{op:capdisk} of Section~\ref{se:open}. Equivalent to the form with threshold $e^{-n}$ (Proposition~\ref{k:pr-cutoff}).\\
Small capacity of the exceptional set on varying disks about zero&True: for each large $X$, infinitely many indices satisfy~\eqref{k:eq-K6} (Theorem~\ref{th:K1}).\\
One subsequence converging uniformly on a neighborhood of zero&Open, Problem~\ref{op:unif}. True under~\eqref{k:eq-cesaro} (Theorem~\ref{th:cesaro}) and in the class $\mathcal L$, with every radius below $1/2$ (Theorem~\ref{th:dyadic}).\\
At each regular point, a neighborhood and a subsequence converging there in measure, in capacity or uniformly&Open in general, Problem~\ref{op:regular}. True on a dense open subset of $|z|<1/44$ (Theorem~\ref{th:Gopen}).\\
At each regular point, a subsequence converging at that point&True for $|z|<1/44$, by Theorem~\ref{th:G}, and throughout $\DD$ under the Hankel condition (Theorem~\ref{th:hankel}). Open throughout $\DD$, Problem~\ref{op:pointwise}.\\
A finite list of fixed subsequences that converge pointwise at every regular point&False, also for functions analytic in $\DD$ (Theorem~\ref{th:finite}). Two suffice for the unperturbed example of Theorem~\ref{th:C} (Theorem~\ref{th:H}) and in the class $\mathcal L$ (Theorem~\ref{th:dyadic}).\\
Functions meromorphic in $\C$: one sequence of consecutive pairs whose smaller error tends to zero locally uniformly&True, by Theorem~\ref{th:G1}, in the chordal error, with absolute error on compact sets of regular points.\\
Functions meromorphic in $\C$ or entire: one locally uniformly convergent subsequence&Open, Problem~\ref{op:entire}. True under the growth condition of Proposition~\ref{k:pr-plane}(b).\\
A residual set of functions: one subsequence converging locally uniformly in the chordal metric&True, by Theorem~\ref{th:cat}.
\end{tabular}
\end{center}
The conjectures named in the table are Conjectures~3.9 and~3.10 of~\cite{Lubinsky18}.
\section{Coefficient tests and exact weights on a rotation}\label{se:complements}

This section proves convergence tests that use only the Taylor coefficients, and applies them to poles on the unit circle with exact geometric weights.
Proposition~\ref{pr:U} characterizes locally uniform convergence of the full diagonal, and of a diagonal subsequence, on the domain of meromorphy.
The conditions are the absence of zeros of the reduced denominators in rational disks and the boundedness of a residue sum, and at each index both are computed from finitely many coefficients.
Proposition~\ref{m:pr:H} gives the exact region of convergence of an arbitrary subsequence of a fixed row, with the rate and with an obstruction from poles beyond the disk.
These tests concern locally uniform convergence off the poles, the mode of the positive result in Theorem~\ref{th:D}(a).
Proposition~\ref{pr:A} in Subsection~\ref{su:jet} restates the whole-disk question for convergence in capacity through the Taylor coefficients in the same way.

Proposition~\ref{pr:V} treats $F(z)=\sum_{i\ge0}b^i/(1-q^iz)$ with $|q|=1$ and $0<|b|<1$.
Its singularities rotate by the angle of $q$, as the poles of the Rogers--Ramanujan fraction $H_q$ of Section~\ref{se:angles} do, but its weights are exactly geometric.
At an irrational angle no diagonal subsequence of $H_q$ converges locally uniformly on the disk minus its poles (Theorem~\ref{th:16}(3)).
For $F$, by contrast, the approximants along the returns $q^N\to1$ converge locally uniformly on $\DD$, although the full diagonal and every positive fixed row fail.
So rotation by an irrational angle does not by itself rule out a convergent diagonal subsequence.
The proof of Proposition~\ref{pr:V} uses the tests of the first two subsections, which is why they are placed here.

\subsection{Entries from the moments}\label{m:su:entries}

Let $F(z)=\sum_{k\ge0}u_kz^k$ be a power series, with $u_k=0$ for $k<0$, and fix $m,r\ge0$.
For $h\le r$ consider the linear system
\begin{equation}\label{eq:U1}
d_0=1,\qquad\sum_{\ell=0}^hd_\ell u_{k-\ell}=0\qquad(m+1\le k\le m+r)
\end{equation}
in $d_1,\dots,d_h$.
A polynomial $d$ of degree at most $h$ solves~\eqref{eq:U1} exactly when $(A,d)$ is a normalized pair of type $[m/r]$, with $A$ the truncation of $dF$ at degree $m$.
As in Subsection~\ref{su:padeprelim}, we say that the entry of type $[m/r]$ exists when~\eqref{eq:U1} is solvable for some $h\le r$, that is, when the normalized contact equations are solvable.
A homogeneous solution exists at every diagonal index, but normalized solvability may fail.
By Lemma~\ref{le:reduced}(a), when the entry exists the reduced pair $(A,d)$ is the unique solution with $h$ least, $\deg d=h$, and $[m/r]_F=A/d$, whose poles are the zeros of $d$.
For a closed disk $\overline{D(c,s)}$ and $d(c)\ne0$, the zeros of the monic polynomial $t^hd(c+s/t)/d(c)$ are the numbers $s/(\zeta-c)$ over the zeros $\zeta$ of $d$.
So absence of zeros of $d$ in the disk is a finite algebraic test on the coefficients.
We write $\spr(p)$ for the largest modulus of a root of a polynomial $p$, with $\spr(p)=0$ for a constant.

Throughout this section $0<R\le\infty$, $D_\infty=\C$, $F$ is meromorphic in $D_R$ and analytic at $0$, $Z$ is its set of poles in $D_R$, and $\Omega=D_R\setminus Z$, a connected open set containing $0$.
For an infinite set $\Sigma$ of indices, the entries converge along $\Sigma$ on an open set $U\subset\Omega$ if they exist for all large indices in $\Sigma$ and $\sup_K|F-[m/r]_F|\to0$ along $\Sigma$ for every compact $K\subset U$.
Every compact subset of $\Omega$ is covered by finitely many closed disks in $\Omega$ with rational centers and radii, so in all tests it suffices to use such disks.

\subsection{The full diagonal and its subsequences}\label{su:U}

Here $m=r$.
For a solvable index $r$ write $(A_r,d_r)$ for the reduced pair, $h_r=\deg d_r$ and $p_r(t)=t^{h_r}d_r(1/t)$, whose roots are the reciprocals of the poles of $[r/r]_F$.
For a closed disk $B=\overline{D(c,s)}\subset\Omega$ on which $d_r$ has no zero put
\[
M_r(B)=\frac1{2\pi}\int_0^{2\pi}\Bigl|\frac{A_r}{d_r}(c+se^{i\varphi})\Bigr|^2d\varphi .
\]
With $\tilde A(w)=A_r(c+sw)$, $\tilde d(w)=d_r(c+sw)$, $\tilde A^\#(w)=\overline{\tilde A(1/\bar w)}$ and $\tilde d^\#(w)=\overline{\tilde d(1/\bar w)}$, the residue theorem gives
\begin{equation}\label{eq:U4}
M_r(B)=\sum_{|v|<1}\operatorname{Res}_{w=v}\frac{\tilde A(w)\tilde A^\#(w)}{w\tilde d(w)\tilde d^\#(w)} ,
\end{equation}
so $M_r(B)$ is computed from $A_r$ and $d_r$ alone.

\begin{proposition}\label{pr:U}
Let $F$, $R$, $Z$ and $\Omega$ be as above.
\begin{enumerate}
\item[(a)] Suppose that the entry of type $[r/r]$ exists for every large $r$.
Then the full diagonal converges on $\Omega$ if and only if, for every closed disk $B\subset\Omega$,
$d_r$ has no zero in $B$ for all large $r$.
If $Z$ is empty, this holds if and only if $\limsup_{r\to\infty}\spr(p_r)\le1/R$, with $1/\infty=0$.
\item[(b)] Let $\Sigma$ be an infinite set of indices $r$ for which the entry exists.
The diagonal converges along $\Sigma$ on $\Omega$ if and only if, for every closed disk $B\subset\Omega$,
$d_r$ has no zero in $B$ for all large $r\in\Sigma$ and $M_r(B)$ is bounded for large $r\in\Sigma$.
\item[(c)] Let $B_1,B_2,\dots$ enumerate the closed disks in $\Omega$ with rational centers and radii.
Some infinite set $\Sigma$ of indices gives convergence along $\Sigma$ on $\Omega$ if and only if there are constants
$M_1,M_2,\dots$ with the following property.
For every $k$ there are infinitely many $r$ for which the entry exists, $d_r$ has no zero in $B_1\cup\dots\cup B_k$,
and $M_r(B_i)\le M_i$ for $i\le k$.
\end{enumerate}
\end{proposition}

Part~(a) rests on a theorem of Gonchar~\cite{Gonchar82}.
Let $f(z)=1+c_1z+\cdots$, and let every $f_n=[n/n]_f$ exist with $(f-f_n)(z)=A_nz^{2n+1}+\cdots$, $A_n\ne0$.
After $z\mapsto1/z$ let $\Omega^*=W\setminus E\ni\infty$, where $W$ is a domain whose boundary lies in the boundary of the complement of the convex hull of $\partial W$, and $E$ is relatively closed in $W$ of capacity zero.
If for every compact $K\subset\Omega^*$ the functions $f_n(1/z)$ have no poles on $K$ for large $n$, then they converge locally uniformly on $\Omega^*$ to the continuation of the series at $\infty$.
His proof uses exact contact only through identities among boundedly many consecutive indices and upper limits, so it applies when exact contact holds for $n\ge n_0$.

\begin{proof}[Proof of Proposition~\ref{pr:U}]
\emph{Necessity} in (a) and (b): a reduced entry is unbounded near each zero of its denominator, and uniform convergence on $\partial B$ bounds $M_r(B)$.

\emph{Sufficiency in (b).}
For $|z-c|\le s/2$, Cauchy's formula and the Cauchy--Schwarz inequality give $|A_r/d_r(z)|\le2M_r(B)^{1/2}$.
So the entries along $\Sigma$ form a normal family on $\Omega$.
Every limit has the Taylor series of $F$ at $0$, since the first $2r+1$ coefficients agree, and as $\Omega$ is connected every limit is $F$.

\emph{(c)} follows from (b).
One direction takes $M_i$ one more than the supremum of $M_r(B_i)$, and the other a diagonal choice $r_1<r_2<\cdots$, to which the proof of (b) applies since it uses only rational disks.

\emph{Sufficiency in (a).}
If the germ is rational, the entries are eventually $F$ by Lemma~\ref{le:reduced}(a).
Otherwise let the entries exist for $r\ge r_0$, and put $C_j=A_jd_{j+1}-A_{j+1}d_j$, of degree at most $2j+1$ and vanishing to order $2j+1$, so $C_j=\kappa_jz^{2j+1}$.
If $\kappa_j=0$, induction on $k$ shows $[j+k/j+k]_F=A_j/d_j$ for all $k$, since $A_jd_{j+k+1}-A_{j+k+1}d_j$ has degree at most $2j+k+1$ and vanishes to order $2j+2k+1$.
Then the germ is rational.
So $\kappa_j\ne0$, which forces exact contact of order $2j+1$ and $\max(\deg A_j,\deg d_j)=j$.
Apply Gonchar's theorem to $f=F+1-F(0)$, which has the same denominators, with $W=\{|z|>1/R\}\cup\{\infty\}$, or $\overline\C\setminus\{0\}$ if $R=\infty$, and with $E=\{1/\zeta:\zeta\in Z\setminus\{0\}\}$, which is countable and relatively closed.
Then $\Omega^*=W\setminus E$ is the image of $\Omega$ together with $\infty$, and the hypothesis of (a) is that of the theorem.

If $Z$ is empty, both conditions say that every disk $\{|z|\le s\}$, $s<R$, is eventually zero-free.
\end{proof}

\subsection{Fixed rows}\label{su:H}

For a fixed row the theorem of de Montessus de Ballore~\cite{Montessus} treats a function with exactly $r$ poles in the disk, and Adukov studied the last intermediate row~\cite{Adukov}.
The next proposition gives the exact region of convergence of an arbitrary subsequence of a row in terms of the limits of the normalized denominators, the rate, and an obstruction from outside.
It goes in the direct direction: it assumes the poles of $F$ in $D_R$.

Inverse results go the other way, from the poles of a row to the continuation of the function.
Gonchar characterized meromorphic continuation through the asymptotic behavior of the poles of the rows~\cite{Gonchar81}.
Vavilov, L\'opez Lagomasino and Prokhorov proved an inverse theorem for rows~\cite{VLP}.
For the row of denominator degree $r$, Suetin related the poles to meromorphic continuation with $r$ poles and to the singular points on the boundary of the largest such disk~\cite{Suetin84,Suetin85}.
Buslaev proved a conjecture of Gonchar that analogues of Fabry's ratio theorem hold for rows of generalized Pad\'e approximants, such as those of orthogonal expansions and multipoint approximants~\cite{Buslaev09}.
A recent preprint claims Gonchar's conjecture that convergence of a single pole along a whole fixed row forces meromorphic continuation to the disk through the limit point, which is then singular~\cite{Hexagon00117}.
That claim has not been refereed and we do not use it.

For a polynomial $d$ of degree at most $r$ let $\|d\|$ be the Euclidean norm of its coefficient vector.
Let $\Sigma$ be an infinite set of indices $m$ for which the entry of type $[m/r]$ exists, with reduced pair $(A_m,d_m)$, and put $\hat d_m=d_m/\|d_m\|$ and $\hat A_m=A_m/\|d_m\|$.
Let $\mathcal L$ be the set of limits of convergent subsequences of $(\hat d_m)_{m\in\Sigma}$, nonzero polynomials of degree at most $r$, and $Z_\infty$ the set of their zeros in $D_R$.

\begin{proposition}\label{m:pr:H}
Let $F$, $R$, $Z$ and $\Omega$ be as above, and let $r\ge0$ be fixed.
\begin{enumerate}
\item[(a)] Suppose that $F$ has at most $r$ poles in $D_R$, counted with multiplicity.
Then $Z_\infty$ is closed in $D_R$, and $\Omega\setminus Z_\infty$ is the largest open subset of $\Omega$
on which the entries of type $[m/r]$ converge along $\Sigma$.
In particular they converge along $\Sigma$ on all of $\Omega$ if and only if, for every closed disk $B\subset\Omega$,
$d_m$ has no zero in $B$ for all large $m\in\Sigma$.
\item[(b)] Under the hypothesis of (a), for every compact $K\subset\Omega\setminus Z_\infty$,
\begin{equation}\label{eq:H1}
\limsup_{m\in\Sigma}\ \sup_K\bigl|F-[m/r]_F\bigr|^{1/m}\le\frac{\max_K|z|}R .
\end{equation}
\item[(c)] If $F$ has more than $r$ poles in $D_R$, counted with multiplicity, then the entries of type $[m/r]$
converge on $\Omega$ along no infinite set of indices.
\item[(d)] Suppose the hypothesis of (a), that $R<\infty$, that $F$ is meromorphic in a larger disk $D_{R''}$, and that
$F$ has more than $r$ poles in $\{|z|\le R\}$, counted with multiplicity.
Then equality holds in~\eqref{eq:H1} for every closed disk $K\subset\Omega\setminus Z_\infty$ of positive radius.
Moreover, for every nonempty open set $U\subset\{|z|>R\}$ the entries do not converge along $\Sigma$
uniformly on compact subsets of $U$ to a finite limit.
\end{enumerate}
\end{proposition}

The sharpness in (d) concerns disks of positive radius, and at $z=0$ the error vanishes.

\begin{proof}
(a) $\mathcal L$ is compact, so $Z_\infty$ is closed.
At $z_0\in\Omega\cap Z_\infty$, Hurwitz's theorem gives poles of the entries tending to $z_0$ along a subsequence, so no open set of convergence meets $Z_\infty$.
For compact $K\subset\Omega\setminus Z_\infty$, compactness of $\mathcal L$ gives $\eta>0$ with $|\hat d_m|\ge\eta$ on $K$ for large $m\in\Sigma$, and (b) gives convergence.
The last assertion follows from Hurwitz's theorem and this lower bound.

(b) Choose $R'<R$ above $\max_K|z|$ and above the moduli of the poles, which are at the points $1/\xi$ with orders $\mu_\xi$, $\mu=\sum\mu_\xi\le r$.
Write $F=\Pi+G$ with $\Pi$ the sum of the principal parts and $G$ holomorphic near $|z|\le R'$, so $|[z^k](\hat d_mG)|\le C(R')^{-k}$.
For $k\ge r$, $[z^k](\hat d_m\Pi)=\sum_\xi\xi^kP_{\xi,m}(k)$ with $\deg P_{\xi,m}<\mu_\xi$ and coefficients linear in $\hat d_m$.
Let $E_m=\hat d_mF-\hat A_m$, whose coefficients vanish up to degree $m+r$, and $M=m+1$.
With $\tilde P_{\xi,m}(i)=\xi^MP_{\xi,m}(M+i)=\sum_ac_{\xi,a}i^a$,
\[
\sum_\xi\xi^i\tilde P_{\xi,m}(i)=-[z^{M+i}](\hat d_mG)=O\bigl((R')^{-M}\bigr)\qquad(0\le i<r).
\]
The left side solves the recurrence with characteristic polynomial $\prod(x-\xi)^{\mu_\xi}$, and a solution vanishing for $i<\mu$ is zero, so all $c_{\xi,a}=O((R')^{-M})$.
Then
\[
E_m(z)=z^M\sum_\xi\sum_{a<\mu_\xi}c_{\xi,a}K_{\xi,a}(z)+\sum_{k\ge M}[z^k](\hat d_mG)\,z^k,
\qquad K_{\xi,a}(z)=\sum_{i\ge0}i^a(\xi z)^i ,
\]
where $K_{\xi,a}$ is rational with a pole of order $a+1$ at $1/\xi$.
So $\sup_K|E_m|\le C(\max_K|z|/R')^M$.
Since $F-[m/r]_F=E_m/\hat d_m$ and $|\hat d_m|\ge\eta$, letting $R'\uparrow R$ gives~\eqref{eq:H1}, and the limit $0$ if $R=\infty$.

(c) Around poles of total order greater than $r$ take disjoint small circles in $\Omega$.
Uniform convergence on them and the argument principle would give more than $r$ poles of an entry.

(d) Shrink $R''$ so that $F$ has no poles in $R<|z|<R''$, and fix $R<R'''<R''$.
Let $\Pi$ now collect the principal parts at all poles in $\{|z|\le R\}$, of total order $\mu>r$, so $|\xi|\ge\lambda=1/R$.
If all $P_{\xi,m}$ vanished, $\hat d_m$ would vanish to total order $\mu>r$.
So by compactness the $P_{\xi,m}$ have coefficient norm at least $c_1>0$, and expanding $(k-M)^a$ gives $\max|c_{\xi,a}|\ge c(1+M)^{-r}\lambda^M$.
Let $K\subset\Omega\setminus Z_\infty$ be a closed disk with $\rho=\max_K|z|$ and $K'\subset K$ a subdisk with $\min_{K'}|z|\ge\rho-\varepsilon$.
Linear independence of the $K_{\xi,a}$ and equivalence of norms give
\[
\sup_K|E_m|\ge c\,(1+M)^{-r}\Bigl(\frac{\rho-\varepsilon}R\Bigr)^M-C\Bigl(\frac\rho{R'''}\Bigr)^M ,
\]
and $|\hat d_m|\le(r+1)\max(1,|z|)^r$ gives the reverse of~\eqref{eq:H1}.
Finally let $B\subset U$ be a closed disk with $\rho=\min_B|z|$ and $\rho_1=\max_B|z|$, $\rho_1/\rho<R'''/R$.
Convergence would bound $\hat A_m=\hat d_m[m/r]_F$ on $B$.
But $\hat A_m$ is the sum of $\hat d_m\Pi$, which is bounded on $B$, minus the tail $z^M\sum c_{\xi,a}K_{\xi,a}$, of supremum at least $c(1+M)^{-r}(\rho/R)^M$, and of the truncation of $\hat d_mG$, at most $C(m+1)\max(1,\rho_1/R''')^m$, while $\rho/R>\max(1,\rho_1/R''')$.
\end{proof}

\subsection{Exact geometric weights on a rotation}\label{su:V}

Let $|q|=1$ and $0<|b|<1$, and put
\[
F(z)=\sum_{i\ge0}\frac{b^i}{1-q^iz}=\sum_{k\ge0}u_kz^k,\qquad u_k=\frac1{1-bq^k},
\]
which is holomorphic in $\DD$.
In this subsection, as in Lemma~\ref{le:hankel}, $n\ge0$ is the shift and $r\ge1$ the denominator degree.
We consider the entries of type $[n+r-1/r]$ and put $c=bq^n$.
Let $\Lambda(X^k)=u_{n+k}=1/(1-cq^k)$ and $p(t)=t^rQ(1/t)$ for $Q(0)=1$.
The coefficient of $z^{n+r+i}$ in $QF$ is $\Lambda(X^ip)$, so $Q$ is the denominator of a normalized pair exactly when $\Lambda(X^ip)=0$ for $0\le i<r$.
The Hankel determinants of $\Lambda$ are the Cauchy determinants~\eqref{eq:cauchy}, which are nonzero when $1,q,\dots,q^{j-1}$ are distinct.

\begin{lemma}\label{m:le:Vcoef}
Let $r\ge1$ and suppose that $1,q,\dots,q^r$ are distinct.
Then the entry of type $[n+r-1/r]$ exists, its reduced denominator $Q_{r,c}$ has degree $r$, the pair is coprime,
and the contact has order exactly $n+2r$.
Its coefficients are
\begin{equation}\label{eq:V3}
[z^k]Q_{r,c}=(-1)^kq^{k(k-1)/2}\genfrac{[}{]}{0pt}{}{r}{k}_q\frac{(cq^{r-k};q)_k}{(cq^{2r-k};q)_k},\qquad
\genfrac{[}{]}{0pt}{}{r}{k}_q=\prod_{h=1}^k\frac{1-q^{r-k+h}}{1-q^h}.
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{le:hankel}(a) and~\eqref{eq:cauchy} there is a unique monic $p$ of degree $r$ with $\Lambda(X^ip)=0$ for $i<r$, and the coefficient $\Lambda(X^rp)=\Delta_{r+1}/\Delta_r$ of $z^{n+2r}$ in $QF$ is nonzero, so the contact is exact.
Coprimality follows from uniqueness and Lemma~\ref{le:reduced}(a).
Write $p=\sum_jp_jt^j$ with $p_r=1$, and $S(v)=\sum_jp_j/(1-vq^j)=\mathcal N(v)/\prod_{l\le r}(1-vq^l)$ with $\deg\mathcal N\le r$.
Since $S(cq^i)=\Lambda(X^ip)=0$ for $i<r$, $\mathcal N(v)=K\prod_{i<r}(v-cq^i)$, and the residue at $v=q^{-j}$ gives
\[
p_j=K\frac{(-1)^jq^{j(j+1)/2-jr}(cq^j;q)_r}{(q;q)_j(q;q)_{r-j}} ,
\]
which is nonzero.
Then $[z^k]Q=p_{r-k}/p_r$, which simplifies to~\eqref{eq:V3}, and $[z^r]Q=p_0\ne0$.
\end{proof}

For $0<|c|<1$ put $S_j(c)=\sum_{h=0}^{j-1}\log|1-cq^h|$.

\begin{lemma}\label{m:le:sign}
Let $q=e^{2\pi i\theta}$ with $\theta$ irrational and $0<|c|<1$.
Then $2S_j(c)-S_{2j}(c)>0$ for some $j\ge1$.
\end{lemma}

\begin{proof}
Put $\rho=|c|$, $\delta_k=\|k\theta\|$ for integers $k\ge1$ and $a_m=-c^m/(m(1-q^m))$, and recall $4\delta_k\le|1-q^k|\le2\pi\delta_k$.
Expanding the logarithms gives
\begin{equation}\label{m:eq:V5}
2S_j-S_{2j}=\Re\sum_{m\ge1}a_m(1-q^{jm})^2 ,
\end{equation}
absolutely convergent for fixed $j$, since $|(1-q^{jm})^2/(1-q^m)|\le2j$.
Suppose that $2S_j-S_{2j}\le0$ for every $j\ge1$.

\emph{Step 1: $\sum_mm|a_m|<\infty$.}
Call $\nu$ exceptional if $\delta_\nu<\rho^{\nu/2}$ and the nearest integer to $\nu\theta$ is coprime to $\nu$.
Indices with $\delta_m\ge\rho^{m/2}$ contribute a finite sum.
If $\delta_m<\rho^{m/2}$, reducing the nearest fraction gives $m=k\nu$ with $\nu$ exceptional and $\delta_{k\nu}=k\delta_\nu$, with only finitely many $k$ for each $\nu$, and
\begin{equation}\label{m:eq:group}
|a_{k\nu}|\le\frac\pi2|a_\nu|\frac{\rho^{(k-1)\nu}}{k^2}.
\end{equation}
For exceptional $\nu<\nu'$ the reduced fractions differ, so $1\le \nu'\delta_\nu+\nu\delta_{\nu'}$, and for large $\nu'$, $\nu'>\rho^{-\nu/2}/2$.
Fix a large exceptional $\nu$.
The points $q^{l\nu}=e^{it_l}$ with $t_l=2\pi l\sigma\delta_\nu$ and $l\le\lceil1/(\nu\delta_\nu)\rceil$ make $\nu t_l$ run once around the circle in small steps.
Since $\Re[A(1-e^{ix})^2]=-4|A|\sin^2(x/2)\cos(x+\alpha)$ for $A=|A|e^{i\alpha}$, some $l$ gives $\Re[a_\nu(1-e^{i\nu t_l})^2]\ge|a_\nu|/4$.
Take $j=l\nu\le2/\delta_\nu$, so that $|t_l|\le7/\nu$.
In~\eqref{m:eq:V5} the terms $m<\nu$ cost at most $49\nu^{-2}\sum_{m<\nu}m^2|a_m|$.
The terms $\nu<m<2\nu$ have $|1-q^m|\ge2/\nu$ and cost $O(\rho^\nu)$, and the terms $m\ge2\nu$ cost $O(\rho^{2\nu}/(\nu\delta_\nu))=O(\rho^\nu|a_\nu|)$.
So $\nu^2|a_\nu|\le C(1+\sum_{m<\nu}m^2|a_m|)$.
With~\eqref{m:eq:group}, the large exceptional integers $\nu_1<\nu_2<\cdots$ satisfy $x_i=\nu_i^2|a_{\nu_i}|\le C(1+C)^i$, while $\nu_{i+1}>\rho^{-\nu_i/2}/2$.
So $\sum_i\nu_i|a_{\nu_i}|<\infty$, and~\eqref{m:eq:group} gives Step 1.

\emph{Step 2.}
Now $g(x)=\Re\sum_ma_me^{imx}$ is $C^1$ and $2\pi$-periodic, and $g(0)-2g(x)+g(2x)\le0$ on the dense set $x=2\pi j\theta$, hence everywhere.
For $\psi=g-g(0)$ this says $\psi(2x)\le2\psi(x)$.
So $\psi\ge-2^{-k}\sup|\psi|$ for all $k$, hence $\psi\ge0$ and $\psi'(0)=0$, and $\psi(x)\le2^k\psi(2^{-k}x)\to0$.
So $g$ is constant, contradicting $a_1\ne0$.
\end{proof}

\begin{proposition}\label{pr:V}
Let $|q|=1$, $0<|b|<1$, and let $F$ and $c=bq^n$ be as above.
\begin{enumerate}
\item[(a)] Let $q$ have infinite order.
Every entry of type $[n+r-1/r]$, $n\ge0$, $r\ge1$, exists, has full denominator degree $r$, is coprime and has exact contact.
Let $q=e^{2\pi i\theta}$ and let $N$ run through the denominators of the continued fraction convergents of $\theta$.
For every fixed $n\ge0$ and $s\ge0$,
\begin{equation}\label{eq:V1}
Q_{N+s,c}\to Q_{s,c}\quad\text{locally uniformly on }\DD,\qquad Q_{0,c}=1,
\end{equation}
and the entries of type $[n+N-1/N]$ converge to $F$ locally uniformly on $\DD$.
\item[(b)] Let $q$ have infinite order and fix $n\ge0$.
Some $Q_{s,c}$ with $s\ge1$ has a zero in $\DD$.
The entries of type $[n+r-1/r]$, $r\to\infty$, do not converge on $\DD$.
Their largest open disk of convergence centered at $0$ has radius
\begin{equation}\label{eq:V6}
R_c=\Bigl(\sup_{s\ge1}\spr\bigl(t^sQ_{s,c}(1/t)\bigr)\Bigr)^{-1},\qquad0<R_c<1 .
\end{equation}
\item[(c)] Let $q$ have infinite order and fix $r\ge1$.
The row of type $[m/r]$, $m\to\infty$, does not converge on $\DD$.
Its largest open disk of convergence centered at $0$ has radius
\begin{equation}\label{eq:V2}
\Bigl(\max_{|c'|=|b|}\spr\bigl(t^rQ_{r,c'}(1/t)\bigr)\Bigr)^{-1}<1 .
\end{equation}
\item[(d)] Let $q$ have finite order $L$.
Then $F$ is rational, the fixed-shift entries of type $[n+r-1/r]$ with fixed $n$ and the rows $r\ge L$ are eventually equal to $F$,
and the row $r=0$ converges on $\DD$.
For $0<r<L$ the row of type $[m/r]$ does not converge on $\DD$, except when $L=2$, $r=1$ and $\Re b=0$.
In that case it converges on $\DD$.
\end{enumerate}
\end{proposition}

In the infinite-order case $\T$ is a natural boundary of $F$, since $(1-t)F(tq^{-i})\to b^i\ne0$ as $t\uparrow1$.
Driver and Lubinsky studied Wynn's power series III~\cite{DriverLubinsky}, whose coefficients for $A=C=b^{-1}$, $\alpha=0$, $\gamma=1$ are those of $(1-b)F$.
Their work contains a convergent diagonal subsequence along the returns $q^N\to1$ and the natural boundary.
Proposition~\ref{pr:V} adds~\eqref{eq:V1} for every shift $s$, the failure of the full diagonal at every irrational angle with the exact radius~\eqref{eq:V6}, the failure of every positive fixed row with the radius~\eqref{eq:V2}, and the periodic case.
Lubinsky and Saff found a returning diagonal subsequence for the partial theta function~\cite{LubinskySaff}.

\begin{proof}
(a) The first assertion is Lemma~\ref{m:le:Vcoef}.
For fixed $k$ the factors of~\eqref{eq:V3} at $r=N+s$ converge since $q^N\to1$, to the coefficient of $Q_{s,c}$, which is zero for $k>s$ because the factor $h=k-s$ tends to $0$.
It suffices to show that for each $\delta>0$, $|[z^k]Q_{N+s,c}|\le Ce^{2\delta k}$ for all $k$ and large $N$.
The logarithm of the Pochhammer quotient is a difference of sums of $\phi(h\theta)=-\Re\sum_mc^me^{2\pi imh\theta}/m$ over $k$ consecutive $h$, and truncating at $m\le M$ and summing the geometric series bounds it by $\delta k+C_\delta$.
For the Gaussian binomial let $l=\min(k,r-k)$.
If $l\le s$ it is bounded.
If $l>s$, pair $1-q^{N-h}$ with $1-q^h$ for $h\le l-s-1$.
Best approximation gives $|1-q^h|>|1-q^N|$, so each ratio is at most $\min(2,1+|1-q^N|/|1-q^h|)$.
By equidistribution at most $(\varepsilon/2)l+o(l)$ indices have $|1-q^h|<\varepsilon$, and the others contribute at most $l|1-q^N|/\varepsilon\le2\pi(1+s)/\varepsilon$ to the logarithm.
Of the remaining $s+1$ denominator factors at most one is below $\eta=\frac12\min_{g\le s}|1-q^g|$, and it exceeds $|1-q^N|$, which is a numerator factor.
So the binomial is at most $Ce^{\delta k}$.
For $s=0$, $Q_{N,c}\to1$, and the numerator of the entry differs from $Q_{N,c}F$ by a tail $O(\sum_{k\ge N}(\rho/\rho')^k)$ on $|z|\le\rho<\rho'<1$.

(b) The constant term of the monic polynomial $p_s(t)=t^sQ_{s,c}(1/t)$ is $[z^s]Q_{s,c}=(-1)^sq^{s(s-1)/2}(c;q)_s/(cq^s;q)_s$.
Its logarithmic modulus is $2S_s(c)-S_{2s}(c)$, positive for some $s$ by Lemma~\ref{m:le:sign}.
So $Q_{s,c}$ has a zero $\zeta\in\DD$, and by~\eqref{eq:V1} and Hurwitz's theorem poles of the coprime entries accumulate at $\zeta$.
The $p_j$ satisfy the three-term recurrence $tp_j=p_{j+1}+\alpha_jp_j+\gamma_jp_{j-1}$ with $\gamma_j=h_j/h_{j-1}$, $h_j=\Lambda(X^jp_j)=\Delta_{j+1}/\Delta_j$, $\alpha_j=\beta_j-\beta_{j+1}$ and $\beta_j=[z]Q_{j,c}$.
By~\eqref{eq:V3} and~\eqref{eq:cauchy} the $\alpha_j,\gamma_j$ are bounded, so the roots of $p_s$, which are eigenvalues of the tridiagonal Jacobi matrix, are bounded, and $0<R_c<1$.
For convergence on $D_{R_c}$ write $F=T+z^{n-1}G$ with $T$ the Taylor polynomial of degree $n-2$ and $G(z)=\sum_ku_{k+n-1}z^k$.
Then $[n+r-1/r]_F=T+z^{n-1}[r/r]_G$ with denominators $Q_{r,c}$, for $n=0$ use $[r/r]_{zF}=z[r-1/r]_F$, and Proposition~\ref{pr:U}(a) applies.
For $R_c<R_1<1$, some $Q_{s,c}$ has a zero in $D_{R_1}$, and~\eqref{eq:V1} blocks convergence there.

(c) Now $c=bq^n$ is dense on $|c'|=|b|$ and~\eqref{eq:V3} is continuous in $c'$, so the limits of the normalized denominators are the normalized $Q_{r,c'}$, and Proposition~\ref{m:pr:H}(a) gives~\eqref{eq:V2}.
The function $2S_r(c')-S_{2r}(c')$ of $\arg c'$ has mean zero and first Fourier coefficient proportional to $(1-q^r)^2/(1-q)\ne0$.
So it is positive somewhere, and the radius is less than one.

(d) $F(z)=\sum_{i<L}b^i(1-b^L)^{-1}(1-q^iz)^{-1}$ is rational of type $(L-1,L)$, so the entries with $r\ge L$, $m\ge L-1$ are $F$ by Lemma~\ref{le:reduced}(a), and the row $r=0$ consists of Taylor polynomials.
Let $0<r<L$, $f_i=\log|1-bq^i|$ and $\sigma(n)=\sum_{h<r}f_{n+h}$, so that $2S_r(bq^n)-S_{2r}(bq^n)=\sigma(n)-\sigma(n+r)$ has mean zero over $n$ modulo $L$.
A positive value gives a recurring denominator with a zero in $\DD$.
Otherwise $f_{n+2r}-2f_{n+r}+f_n=0$, so $f_{n+kr}$ is a periodic arithmetic progression, hence constant, and $\Re(bq^i(q^r-1))=0$ for all $i$.
The ratio $q$ of two such purely imaginary numbers is real, so $q=-1$, $L=2$, $r=1$ and $\Re b=0$.
In that case $|1-b|=|1+b|$, the zeros of $Q_{1,\pm b}$ lie on $\T$, and Proposition~\ref{m:pr:H}(a) gives convergence on $\DD$.
\end{proof}

\section{Open problems}\label{se:open}

We list the questions that the results above leave open.
All five concern weaker forms of the question of Baker, Gammel and Wills.
The first four are for a function meromorphic in $\DD$ and regular at the origin, and the last is for functions meromorphic in the plane.
Each is stated here once, with its source and the partial results.
The table of Subsection~\ref{su:capwhich} places them among the forms that this paper decides.
We call the items below Problems~1--\ref{op:entire}.

\begin{enumerate}
\item\label{op:capdisk} \emph{Capacity on one disk about the origin.}
Is there always one diagonal subsequence that converges in capacity on some disk about the origin?
This is the second part of Lubinsky's Problem~8.2(I)~\cite{Lubinsky03}.
Theorem~\ref{th:F} proves Conjecture~3.10 of~\cite{Lubinsky18}, which asks for convergence in measure or in capacity.
The answer is yes if the consecutive cross constants are supergeometrically small (Theorem~\ref{th:F2}) and under the weak limit hypotheses of Theorem~\ref{th:K}.
Failure forces linear pole counts (Proposition~\ref{k:pr-I}) and annular growth of zero counts (Theorem~\ref{th:J}).
Remark~\ref{k:re-sameradius} shows why that growth is measured between two circles.
By Proposition~\ref{k:pr-cutoff}, in the notation of Section~\ref{se:smalldisks}, it suffices to find one $s>0$, one $\epsilon_0>0$ and one subsequence along which $\operatorname{cap}E_n(s,\epsilon_0)$ tends to zero.
This also gives $\liminf_{n\to\infty}\operatorname{cap}B_n(s')=0$ for some $s'>0$, so the two forms of the question are equivalent.
\item\label{op:unif} \emph{Uniform convergence near the origin.}
Is there always one diagonal subsequence that converges uniformly on some neighborhood of the origin, and can the radius be chosen independently of the function?
This extends Lubinsky's Problem~8.1(I)~\cite{Lubinsky03} from functions analytic in $\DD$ to the meromorphic class above.
The answer is yes if the lower Ces\`aro mean of the pole counts in some disk about the origin is finite (Theorem~\ref{th:cesaro}).
So a negative answer needs these means to tend to infinity in every disk about the origin, with a pole near the origin at every late index.
For the lacunary class $\mathcal L$ the answer is yes, with every radius below $1/2$ for all functions of the class (Theorem~\ref{th:dyadic}).
\item\label{op:regular} \emph{Neighborhoods of regular points.}
Does every regular point have a neighborhood and a subsequence, depending on the point, that converges there uniformly, in capacity or in measure?
For functions analytic in $\DD$, the uniform version is Lubinsky's Problem~8.1(II)~\cite{Lubinsky03}.
Theorem~\ref{th:F} treats a neighborhood of the origin in measure, and Theorem~\ref{th:H} treats the examples of Theorem~\ref{th:C}, locally uniformly for the unperturbed example and locally in capacity for its entire perturbation.
Theorem~\ref{th:Gopen} answers the question on a dense open subset of the regular points of $|z|<1/44$, with two fixed subsequences.
Theorem~\ref{th:hankel}, for functions satisfying its Hankel condition, and Theorem~\ref{th:Gopen}, for functions of zero rate, give one subsequence in capacity on every compact subset of $\DD$.
Theorem~\ref{th:dyadic} answers the uniform version in the class $\mathcal L$.
\item\label{op:pointwise} \emph{Pointwise selection in the whole disk.}
Does every regular point of $\DD$ have its own subsequence that converges at that point?
This is Lubinsky's Problem~8.2(II)~\cite{Lubinsky03}.
Theorem~\ref{th:G} proves this on $|z|<1/44$, and Theorem~\ref{th:hankel} proves it throughout $\DD$ under its Hankel condition.
\item\label{op:entire} \emph{Functions meromorphic in the plane.}
Does every function meromorphic in $\C$ and regular at the origin have one diagonal subsequence that converges locally uniformly off its poles?
This is Lubinsky's Conjecture~3.11.
Theorem~\ref{th:G1} gives one sequence of consecutive pairs whose smaller error tends to zero.
By Proposition~\ref{k:pr-plane}(a), the question is whether a compact set of regular points can contain a pole of every late entry.
Proposition~\ref{k:pr-plane}(b) excludes this for functions with finitely many poles whose numerator $a$ satisfies $\liminf_{Y\to\infty}Y^{-3}\log^+\max_{|z|=e^Y}|a|=0$.
\end{enumerate}

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5, Claude Haiku 5.5
and Claude Fable 5.2 from Anthropic in Claude Code. It also used GPT-6.2 Sol and GPT-6.3 Astra from OpenAI in Codex.

\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}

\bibitem{Adukov}
Victor~M. Adukov, \emph{The uniform convergence of subsequences of the last
  intermediate row of the {P}ad\'e table}, J. Approx. Theory \textbf{122}
  (2003), no.~2, 160--207.

\bibitem{ABMS}
A.~I. Aptekarev, V.~I. Buslaev, A.~Mart\'inez-Finkelshtein, and S.~P. Suetin,
  \emph{{Pad\'e approximants, continued fractions, and orthogonal
  polynomials}}, Russian Math. Surveys \textbf{66} (2011), no.~6, 1049--1131.

\bibitem{Baker03}
G.~A. Baker, Jr., \emph{Some structural properties of two counter-examples to
  the {B}aker--{G}ammel--{W}ills conjecture}, J. Comput. Appl. Math.
  \textbf{161} (2003), no.~2, 371--391.

\bibitem{Baker05}
George~A. Baker, Jr., \emph{Counter-examples to the {B}aker--{G}ammel--{W}ills
  conjecture and patchwork convergence}, J. Comput. Appl. Math. \textbf{179}
  (2005), no.~1-2, 1--14.

\bibitem{BGW}
George~A. Baker, Jr., John~L. Gammel, and John~G. Wills, \emph{{An
  investigation of the applicability of the Pad\'e approximant method}}, J.
  Math. Anal. Appl. \textbf{2} (1961), 405--418.

\bibitem{BakerGM}
George~A. Baker, Jr. and Peter Graves-Morris, \emph{{Pad\'e Approximants}}, 2
  ed., Encyclopedia of Mathematics and its Applications, vol.~59, Cambridge
  University Press, 1996.

\bibitem{Buslaev02}
V.~I. Buslaev, \emph{On the {B}aker--{G}ammel--{W}ills conjecture in the theory
  of {P}ad\'e approximants}, Sb. Math. \textbf{193} (2002), no.~6, 811--823.

\bibitem{Buslaev03}
\bysame, \emph{Convergence of the {R}ogers--{R}amanujan continued fraction},
  Sb. Math. \textbf{194} (2003), no.~6, 833--856.

\bibitem{Buslaev09}
\bysame, \emph{An analogue of {F}abry's theorem for generalized {P}ad\'e
  approximants}, Sb. Math. \textbf{200} (2009), no.~7, 981--1050.

\bibitem{BuslaevBuslaeva}
V.~I. Buslaev and S.~F. Buslaeva, \emph{On the {R}ogers--{R}amanujan periodic
  continued fraction}, Math. Notes \textbf{74} (2003), no.~6, 783--793.

\bibitem{CzubiakGundersen}
Thomas~P. Czubiak and Gary~G. Gundersen, \emph{Meromorphic functions that share
  pairs of values}, Complex Variables Theory Appl. \textbf{34} (1997), 35--46.

\bibitem{Montessus}
R.~de~Montessus~de Ballore, \emph{Sur les fractions continues alg\'ebriques},
  Bull. Soc. Math. France \textbf{30} (1902), 28--36.

\bibitem{DLMF}
\emph{{NIST} digital library of mathematical functions},
  \url{https://dlmf.nist.gov/}, Release 1.2.9 of 2026-12-15, 2026.

\bibitem{DriverLubinsky}
K.~A. Driver and D.~S. Lubinsky, \emph{Convergence of {P}ad\'e approximants for
  a {$q$}-hypergeometric series ({W}ynn's power series {III})}, Aequationes
  Math. \textbf{45} (1993), no.~1, 1--23.

\bibitem{FN}
G.~Fournodavlos and V.~Nestoridis, \emph{Generic approximation of functions by
  their {P}ad\'e approximants}, J. Math. Anal. Appl. \textbf{408} (2013),
  no.~2, 744--750, Preprint arXiv:1106.0169.

\bibitem{GaroufalidisKashaev}
Stavros Garoufalidis and Rinat Kashaev, \emph{From state integrals to
  {$q$}-series}, arXiv:1304.2705, 2013.

\bibitem{GaroufalidisWheeler}
Stavros Garoufalidis and Campbell Wheeler, \emph{Modular {$q$}-holonomic
  modules}, arXiv:2203.17029, 2022.

\bibitem{Hexagon00117}
\emph{A proof of {G}onchar's fixed-row conjecture}, Hexagon preprint
  2612.00117v1, no author listed, posted by Q. Tang, 2026.

\bibitem{Gonchar81}
A.~A. Gonchar, \emph{Poles of rows of the {P}ad\'e table and meromorphic
  continuation of functions}, Math. USSR-Sb. \textbf{43} (1982), no.~4,
  527--546, Russian original: Mat. Sb. 115(157) (1981), no. 4.

\bibitem{Gonchar82}
\bysame, \emph{On uniform convergence of diagonal {P}ad\'e approximants}, Math.
  USSR-Sb. \textbf{46} (1983), no.~4, 539--559, Russian original: Mat. Sb.
  118(160) (1982), no. 4, 535--556.

\bibitem{Hormander}
Lars H{\"o}rmander, \emph{The analysis of linear partial differential operators
  {I}}, Classics in Mathematics, Springer, Berlin, 2003, Reprint of the second
  edition (1990).

\bibitem{Khinchin}
A.~Ya. Khinchin, \emph{Continued fractions}, Dover Publications, Mineola, NY,
  1997.

\bibitem{Kingman68}
J.~F.~C. Kingman, \emph{The ergodic theory of subadditive stochastic
  processes}, J. Roy. Statist. Soc. Ser. B \textbf{30} (1968), 499--510.

\bibitem{LiYang}
Ping Li and Chung-Chun Yang, \emph{Meromorphic functions that share some pairs
  of small functions}, Kodai Math. J. \textbf{32} (2009), no.~1, 130--145.

\bibitem{PadeHeights}
Sean Litsey, \emph{{Hankel pivots, Pad\'e heights and the reduced denominators
  of Lambert sums, with an application to the {F}eigenbaum resolvent}}, Hexagon
  2612.05580v1, 2026.

\bibitem{PadeGeometric}
\bysame, \emph{{Strong asymptotics for the whole Pad\'e table of functions with
  geometrically receding poles}}, Hexagon 2612.05575v1, 2026.

\bibitem{PadeSlowGrids}
\bysame, \emph{{Which defects can Pad\'e poles detect? {A}iry vacancies on
  slowly receding grids}}, Hexagon 2612.05574v1, 2026.

\bibitem{Lubinsky83}
D.~S. Lubinsky, \emph{Divergence of complex rational approximations}, Pacific
  J. Math. \textbf{108} (1983), no.~1, 141--153.

\bibitem{Lubinsky95}
\bysame, \emph{Convergence of diagonal {P}ad\'e approximants for functions
  analytic near 0}, Trans. Amer. Math. Soc. \textbf{347} (1995), no.~8,
  3149--3157.

\bibitem{Lubinsky96}
\bysame, \emph{On the diagonal {P}ad\'e approximants of meromorphic functions},
  Indag. Math. (N.S.) \textbf{7} (1996), no.~1, 97--110.

\bibitem{Lubinsky00}
\bysame, \emph{On the maximum and minimum modulus of rational functions},
  Canad. J. Math. \textbf{52} (2000), no.~4, 815--832.

\bibitem{Lubinsky03}
\bysame, \emph{{Rogers--Ramanujan and the Baker--Gammel--Wills (Pad\'e)
  conjecture}}, Ann. of Math. (2) \textbf{157} (2003), no.~3, 847--889.

\bibitem{LubinskyBGW}
\bysame, \emph{Reflections on the {B}aker--{G}ammel--{W}ills ({P}ad\'e)
  conjecture}, Author's survey, preprint, 2012.

\bibitem{Lubinsky18}
\bysame, \emph{The spurious side of diagonal multipoint {P}ad\'e approximants},
  Topics in Classical and Modern Analysis (M.~Abell et~al., eds.), Appl. Numer.
  Harmon. Anal., Birkh\"auser/Springer, Cham, 2019, Conjecture numbers as in
  the author's preprint of 26 February 2018 on his web page, pp.~241--259.

\bibitem{LubinskyPatchwork}
\bysame, \emph{On {B}aker's patchwork conjecture for diagonal {P}ad\'e
  approximants}, Constr. Approx. \textbf{53} (2021), no.~3, 545--567.

\bibitem{LubinskySaff}
D.~S. Lubinsky and E.~B. Saff, \emph{Convergence of {P}ad\'e approximants of
  partial theta functions and the {R}ogers--{S}zeg{\H{o}} polynomials}, Constr.
  Approx. \textbf{3} (1987), no.~1, 331--361.

\bibitem{Hexagon00395}
\emph{Proofs of the {M}ason--{E}lliott, {S}mith, {S}tahl--{N}uttall, and
  {G}onchar--{C}hudnovskies conjectures}, Hexagon preprint 2612.00395v1, no
  author listed, posted by Q. Tang, 2026.

\bibitem{Nuttall}
J.~Nuttall, \emph{The convergence of {P}ad\'e approximants of meromorphic
  functions}, J. Math. Anal. Appl. \textbf{31} (1970), 147--153.

\bibitem{Pommerenke}
Ch. Pommerenke, \emph{{Pad\'e} approximants and convergence in capacity}, J.
  Math. Anal. Appl. \textbf{41} (1973), 775--780.

\bibitem{Rakhmanov}
E.~A. Rakhmanov, \emph{On the convergence of {P}ad\'e approximants in classes
  of holomorphic functions}, Math. USSR-Sb. \textbf{40} (1981), no.~2,
  149--155, Russian original: Mat. Sb. 112(154) (1980), no. 2.

\bibitem{Stahl97}
Herbert Stahl, \emph{The convergence of {P}ad\'e approximants to functions with
  branch points}, J. Approx. Theory \textbf{91} (1997), no.~2, 139--204.

\bibitem{Stahl12}
Herbert~R. Stahl, \emph{Sets of minimal capacity and extremal domains}, arXiv
  preprint, 2012.

\bibitem{Suetin84}
S.~P. Suetin, \emph{On poles of the $m$th row of a {P}ad\'e table}, Math.
  USSR-Sb. \textbf{48} (1984), no.~2, 493--497.

\bibitem{Suetin85}
\bysame, \emph{On an inverse problem for the $m$th row of a {P}ad\'e table},
  Math. USSR-Sb. \textbf{52} (1985), no.~1, 231--244, Russian original: Mat.
  Sb. 124(166) (1984), no. 2.

\bibitem{VLP}
V.~V. Vavilov, G.~L\'opez~Lagomasino, and V.~A. Prokhorov, \emph{On an inverse
  problem for the rows of a {P}ad\'e table}, Math. USSR-Sb. \textbf{38} (1981),
  no.~1, 109--118, Russian original: Mat. Sb. 110(152) (1979), no. 1.

\end{thebibliography}
\end{document}